\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={With Odd-Prime Radical-Layer and Steenrod Criteria, Carlsson's (1986) Rank Conjecture Holds},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Carlsson's rank conjecture with odd-prime radical-layer and Steenrod criteria]{With Odd-Prime Radical-Layer and Steenrod Criteria, Carlsson's (1986) Rank Conjecture Holds}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25821389}{December 31, 2026, 04:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/HGHCL.XGKPX}{mathpreprints.org/HGHCL.XGKPX}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $p$ be an odd prime, let $h\ge 1$, let $E=(\mathbb Z/p)^h$, and let $X$ be a connected nonempty finite free $E$-CW complex with ordinary mod-$p$ cohomology $M=H^*(X;\mathbb F_p)=\bigoplus_{i\ge 0} M_i$ and group-algebra augmentation ideal $J$. Carlsson's (1986) rank conjecture predicts that the total mod-$p$ Betti number satisfies $\dim_{\mathbb F_p} M\ge 2^h$ without Poincar\'e duality or trivial-action hypotheses. Assume $M$ is generated as a unital algebra by its first nonzero positive group $V$ in odd degree $m$. First, for every prime $p\ge 13$ with $J^p V=0$ and $P=p-1$, we prove $\dim_{\mathbb F_p} M\ge 2^h$ with no rank cutoff and no auxiliary grading whenever any intermediate radical layer $J^i V/J^{i+1}V$ ($1\le i\le P-1$) has dimension below $2P$, whenever $\dim_{\mathbb F_p} JV<2P^2$, or whenever $\dim_{\mathbb F_p} V<h+2P^2-2$; the same holds whenever the first connecting evaluation rank $t$ on $J^P V$ (or $\dim_{\mathbb F_p} J^P V$ itself) satisfies $(m+1)(t+2)<2p$, or $m=1$ and $t<p$. Second, allowing completely arbitrary $E$-action on $V$ without assuming $J^p V=0$, we prove $\dim_{\mathbb F_p} M\ge 2^h$ uniformly in $h$ and $m$ for all sufficiently large $p$ whenever $\dim_{\mathbb F_p} V\le p^{5/3}/100$, whenever a middle radical layer has width $d$ with $p>116\,d^{3/2}$ (sharpened to linear thresholds under spread, kernel-generation, or graded-action hypotheses, where $\dim_{\mathbb F_p} V\le p(p-1)/160$ suffices), or under corresponding bounds on generic matrix-coefficient ranks $\alpha,\beta\le\min(u,P-u)$ on $J^u\times J^{P-u}$ ($1\le u<P$); we also show that all reduced Steenrod powers preserve the R\"uping--Stephan augmentation filtration in weights $0\le s\le p-1$, yielding $\dim_{\mathbb F_p} M\ge 2^h$ (with equality forcing an exterior algebra with trivial action) under generation by odd classes in the Steenrod module generated by weight one and positive even classes of weight at most $\lfloor\log_2 p\rfloor$. Third, under $J^p V=0$ with no dimension cutoff on $V$, we prove $\dim_{\mathbb F_p} M\ge 2^h$ through rank $h\le 2p$ for every $p\ge 13$ (extending past $2p$ and asymptotically through $h\le (1-\varepsilon)p\log_2\log_2 p$ for every fixed $0<\varepsilon<1$ and large $p$, for $m>1$ or for $m=1$ with top Bockstein rank below $41p/95$), and for $m=1$ with highest occupied degree $h-1$ through $h<p^2$ for every prime $19\le p\le 53$, through $h\le 24p$ for every $p\ge 29$, and in all ranks at every odd prime whenever the top group has a $p$-dimensional module direct summand with $(J^{p-1}V)M_{h-2}=0$. The unrestricted odd-prime topological conjecture remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/HGHCL.XGKPX}{mathpreprints.org/HGHCL.XGKPX} and \href{https://github.com/david44hello/paper_carlsson_rank_quadratic_generators_odd_primes/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-31, 04:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25821389}{doi:10.5281/zenodo.25821389} (latest \href{https://doi.org/10.5281/zenodo.25821388}{25821388}) \textperiodcentered{} \href{https://github.com/david44hello/paper_carlsson_rank_quadratic_generators_odd_primes/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_carlsson_rank_quadratic_generators_odd_primes/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Let $p$ be an odd prime, let $h\ge 1$, and let $E=(\mathbb Z/p)^h$ act freely on a connected nonempty finite $E$-CW complex $X$. Carlsson's (1986) rank conjecture \cite[Conjecture~I.3]{Car} (compare Halperin's toral rank conjecture \cite{Hal}) asks whether the total ordinary mod-$p$ Betti number
\[
  b(X)=\sum_{i\ge 0}\dim_{\mathbb F_p}H^i(X;\mathbb F_p)
\]
satisfies $b(X)\ge 2^h$, without assumptions on dimension, Poincar\'e duality, or triviality of the $E$-action on cohomology. At $p=2$, the bound was established by VandeBogert \cite{VB}. At odd primes, by contrast, the purely algebraic analogue for bounded complexes of finite free $\mathbb F_p E$-modules fails in every rank $h\ge 8$ by the examples of Iyengar and Walker \cite{IW}, which R\"uping and Stephan \cite{RS} showed cannot be realized as cellular cochains of free $E$-spaces while introducing the multiplicative augmentation filtration $F_0 M\subseteq F_1 M\subseteq\cdots$ on cohomology. In small rank, Peng and Wu \cite{PW5} proved the $2^h$ bound through rank five under projected transgression without duality.

\paragraph{Relation to prior work in this series.}
In our earlier papers on the odd-prime Carlsson rank conjecture, we treated coverings of rank $h$ with at most $h+2$ characteristic relations \cite{Goel26a}, spaces supported through cohomological degree four \cite{Goel26b}, spaces within one Loewy layer of the minimum \cite{Goel26c}, and transgressive subalgebras, small-weight generators, and cyclic norm bounds \cite{Goel26d}. In particular, \cite[Section~5]{Goel26d} initiated the study of cohomology generated by its first nonzero positive group $V$ in odd degree $m$ with \emph{arbitrary} $E$-action, proving $b(X)\ge 2^h$ whenever $J^{p-1}V=0$ (\cite[Corollary~5.2]{Goel26d}) and, without any Loewy-length assumption, whenever $\dim V\le (1-\eta)p^{3/2}$ for large $p$ via a single maximal evaluation (\cite[Theorem~5.7]{Goel26d}). The present paper builds directly on \cite{Goel26d} (especially its cochain filtration and transfer bounds in \cite[Sections~4--5]{Goel26d}) and pushes the theory substantially farther in three directions:
\begin{enumerate}[leftmargin=1.8em]
\item breaking the $p^{3/2}$ arbitrary-action barrier to $p^{5/3}/100$ (and quadratic $p(p-1)/160$ for graded actions), replacing total generator dimension by single radical-layer widths and generic matrix-coefficient ranks, and proving that all reduced Steenrod powers preserve the R\"uping--Stephan augmentation filtration through weight $p-1$ (Part~I, Sections~\ref{sec:nil}--\ref{sec:top});
\item removing all generator-size cutoffs under $J^p V=0$ to establish the $2^h$ bound through rank $h\le 2p$ for every $p\ge 13$ and asymptotically through superlinear ranks $h\le (1-\varepsilon)p\log_2\log_2 p$ for large $p$ (when $m>1$, or $m=1$ with top Bockstein rank below $41p/95$, later sharpened to $123p/95$), analyzing the $E$-action on top cohomology via alternating forms, derivations, symplectic subalgebras, and string estimates, and reaching quadratic rank ranges $h<p^2$ at primes $19\le p\le 47$ when $m=1$ and the top degree is $h-1$ (Part~II, Sections~\ref{sec:lt2p}--\ref{sec:eff}); and
\item proving unconditional quadratic generator-dimension bounds ($\dim V<h+2(p-1)^2-2$, $\dim JV<2(p-1)^2$, and intermediate radical-layer width $<2(p-1)$) and linear terminal connecting-evaluation bounds for every prime $p\ge 13$ with $J^p V=0$, with no rank cutoff and no grading assumption, while extending the degree-one top-degree $h-1$ quadratic range $h<p^2$ to $p=53$ (Part~III, Sections~\ref{sec:qgb}--\ref{sec:trm}).
\end{enumerate}
The unrestricted odd-prime topological Carlsson conjecture remains open.

\paragraph{Standing notation.}
Throughout, $p$ is an odd prime, $P=p-1$, $h\ge 1$, $E=(\mathbb Z/p)^h$, $k=\overline{\mathbb F}_p$, $R=kE$ is the group algebra with augmentation ideal $J\subseteq R$, and $M=H^*(X;k)=\bigoplus_{i\ge 0} M^i$. For a subgroup $H\le E$, we write $J_H$ for the augmentation ideal of $kH$. In sections with generation in degree $m=1$ (or indexed by length in multiples of $m$), we also write $M_i$ for the $i$th graded piece ($M^i$ when $m=1$, or $M^{im}$ in general), as specified locally in each section. Extending scalars from $\mathbb F_p$ to $k$ preserves Betti numbers, radical-layer dimensions, and ranks of cohomological transfer and Bocksteins. A \emph{deficit} means $\dim_k M<2^h$. When $M$ is generated as a unital algebra by its first nonzero positive cohomology group $V=M^m$ (with $m$ odd; Section~\ref{sec:nil} locally writes $n$ for this degree and $m=\dim_k V$), the radical layers of $V$ are $J^i V/J^{i+1}V$ ($i\ge 0$). Let $F_0 M\subseteq F_1 M\subseteq\cdots$ denote the multiplicative augmentation filtration of R\"uping and Stephan \cite[Definition~3.3 and Proposition~4.4]{RS}, so that $F_s M$ consists of classes represented by equivariant cochains killed by $J^{s+1}$. Local symbols introduced at the beginning of each section remain in force within that section.

\paragraph{Main results.}
We summarize the principal theorems proved across the three parts of this paper.

\begin{enumerate}[leftmargin=1.8em]
\item \textbf{Part~I: Filtration invariance, commuting nilpotents, radical layers, and matrix coefficients (Sections~\ref{sec:nil}--\ref{sec:top}).}
\begin{itemize}[leftmargin=1.2em]
\item \emph{Commuting nilpotent cuts and arbitrary-action generator bounds} (Section~\ref{sec:nil}): Theorem~\ref{nil:orb:nil} proves an independent linear-algebra bound for commuting nilpotent endomorphisms on a $d$-dimensional vector space over an infinite field of characteristic zero or greater than a positive integer $b$: imposing at most $\lfloor d/(b+1)\rfloor$ linear conditions forces all products of $2b+2$ remaining operators to vanish. Letting $A_0\subseteq M$ be the unital subalgebra generated by $V$ and the positive even classes of filtration weight at most $1$ and assuming cohomological transfer is nonzero on $A_0$, applying this on quotients retaining long products yields Theorem~\ref{nil:str:main} ($\dim A_0\ge 2^h$ whenever $p>560\,q^{3/2}$ with $q=\lceil\dim V/p\rceil$, hence $\dim V\le p^{5/3}/100$ for all sufficiently large $p$ uniformly in $h$ and the generating degree) and Theorem~\ref{nil:gradedaction:main} (the same conclusion asymptotically as $p\to\infty$ for $\dim V=o(p^2/\log p)$ under an auxiliary grading on $V$).
\item \emph{Cup powers, single radical layers, and Steenrod operations} (Sections~\ref{sec:cup}--\ref{sec:stn}): For homogeneous classes of even degree, taking $p$th cup powers preserves the augmentation filtration in weights $0\le s\le p-1$ (Theorem~\ref{cup:pw:power}), giving $b(X)\ge 2^h$ for uniform generation by odd classes of weight $\le p-1$ and positive even classes of weight $\le\lfloor\log_2 p\rfloor$ with equality forcing an exterior algebra with trivial action (Theorem~\ref{cup:pw:concl} and Corollary~\ref{cup:pw:rigid}), and for a single middle radical layer of width $d$ with $p>116\,d^{3/2}$ (Theorem~\ref{cup:mid:main}). Section~\ref{sec:stn} extends filtration preservation to all reduced Steenrod powers $\mathcal P^i$ in weights $0\le s\le p-1$ (Theorem~\ref{stn:stmt_1}), bounds the Bockstein shift sharply (Theorem~\ref{stn:stmt_2} and Corollary~\ref{stn:stmt_3}), and proves $b(X)\ge 2^h$ (with exterior rigidity at equality) under generation by odd classes in the Steenrod module generated by $F_1 M$ and positive even classes of weight $\le\lfloor\log_2 p\rfloor$ (Theorem~\ref{stn:stmt_4} and Corollary~\ref{stn:stmt_5}).
\item \emph{Linear layer-width tests and generic matrix coefficients} (Sections~\ref{sec:grd}--\ref{sec:top}): Under an auxiliary grading on $V$, Section~\ref{sec:grd} reaches $\dim V\le p(p-1)/160$ and middle-layer width $p>78d$ (Theorems~\ref{grd:ht:main} and~\ref{grd:cg:main}). For filtered commuting actions without grading, Section~\ref{sec:obs} introduces an observation filtration giving linear thresholds $p>100d$ with spread control and $p>252d$ with kernel generation (Theorems~\ref{obs:tele:lemma}, \ref{obs:tele:heightthm}, and~\ref{obs:peel:main}). Sections~\ref{sec:mat}--\ref{sec:top} replace layer dimensions by generic matrix-coefficient ranks $\alpha,\beta\le\min(u,P-u)$ on $J^u\times J^{P-u}$ ($1\le u<P$) and the first coefficient rank $d_1$ on $J\times J^{P-1}$ (Theorems~\ref{mat:gen:main}, \ref{fcr:more:rank}, \ref{top:last:criterion}, \ref{top:smalltop:main}, and Corollaries~\ref{top:last:line} and~\ref{top:end:all}), proving in particular $b(X)\ge 2^h$ whenever $\dim J^P V\le 1$, whenever $J_H^P V=0$ for an index-$p$ subgroup $H\le E$, or (for $p\ge 5$) whenever $d_1\le P$ with $J^p V=0$.
\end{itemize}

\item \textbf{Part~II: Superlinear rank ranges and the action on top cohomology under $J^p V=0$ (Sections~\ref{sec:lt2p}--\ref{sec:eff}).}
\begin{itemize}[leftmargin=1.2em]
\item \emph{Rank bounds without size cutoffs} (Sections~\ref{sec:lt2p}--\ref{sec:sup}): Assuming $p\ge 13$ and $J^p V=0$ with no dimension cutoff on $V$, Sections~\ref{sec:lt2p}--\ref{sec:gt2p} prove $b(X)\ge 2^h$ for $h<2p$ (Theorem~\ref{lt2p:change:main}), at $h=2p$ in degree one (Theorem~\ref{eq2p:result:main}), and through $h\le 2p+\lfloor(p-13)/21\rfloor$ for $m>1$ (Theorem~\ref{gt2p:away:main}, using \cite[Proposition~2.9]{KL}). Section~\ref{sec:bck} extends the degree-one range when the Bockstein into the top group has rank $<41p/95$ (Theorem~\ref{bck:beyond:main}), and Section~\ref{sec:sup} pushes the rank bound to the superlinear range $h\le (1-\varepsilon)p\log_2\log_2 p$ for every fixed $0<\varepsilon<1$ and sufficiently large $p$, for $m>1$ or for $m=1$ with top Bockstein rank $<41p/95$ (Theorem~\ref{sup:pack:main}).
\item \emph{Top-cohomology action, derivations, symplectic bounds, and prime-dimensional summands} (Sections~\ref{sec:ind}--\ref{sec:str}): For $m=1$, $J^p V=0$, highest occupied degree $s$, and $(J^{p-1}V)M_{s-1}=0$, Sections~\ref{sec:ind}--\ref{sec:der} bound the action of $J$ and $J^2$ under a deficit $\dim_k M<2^h$ on a nonzero top module direct summand $T\subseteq M_s$ killed by $J^{p-1}$ (with $j=h-s$ and $q=\dim T/p$): Section~\ref{sec:alt} rules out $J^2 T=0$, Sections~\ref{sec:jor}--\ref{sec:iso} establish quadratic and square-root operator-product bounds, and Section~\ref{sec:der} upgrades this to the linear lower bound $e=\dim\operatorname{im}(J^2\to\operatorname{End}(T))\ge jp-q$ (improved to $jp$ when $p\nmid q$; Theorems~\ref{der:annih:main} and~\ref{der:application:main}). When $\dim T=p$ under a deficit, Section~\ref{sec:sym} proves that every alternating connecting form of rank $2a$ from $J^{p-1}V$ satisfies $p\ge (3+\sqrt{15})a/2$ (for $a\ge 3$, and for $a<3$ at $p\ge 11$, using \cite{SCSH}; Theorem~\ref{sym:span:bound}) and settles $p$-dimensional summands for $p\le 31$ (Theorem~\ref{sym:dual:prime}); Section~\ref{sec:str} removes both the prime cutoff and the $J^{p-1}T=0$ hypothesis: a $p$-dimensional top direct summand suffices in all ranks at every odd prime, while for $s=h-1$ and $p\ge 17$, either $h<17p$ or a top summand of dimension $<9p$ suffices (Corollary~\ref{str:final:top}), and Corollary~\ref{str:final:range} raises the degree-one top Bockstein threshold to $123p/95$ and rules out top summands of dimension $<3p$ in the corresponding range.
\item \emph{Quadratic rank ranges at top degree $h-1$} (Sections~\ref{sec:hmo}--\ref{sec:eff}): For $m=1$, $J^p V=0$, $p\ge 19$, and highest occupied degree $h-1$, Sections~\ref{sec:hmo}--\ref{sec:eff} prove that a deficit with $h<p^2$ forces $(J^{p-1}V)M_{h-2}=0$ (Corollary~\ref{hmo:auto:main} and Theorem~\ref{eff:sub:main}), thereby removing the penultimate multiplication assumption and establishing $b(X)\ge 2^h$ for all $h<p^2$ at every prime $19\le p\le 47$ and for all $h\le 24p$ at every $p\ge 29$ (Theorem~\ref{eff:nine:main} and Corollary~\ref{eff:nine:range}).
\end{itemize}

\item \textbf{Part~III: Quadratic generator bounds and terminal evaluations (Sections~\ref{sec:qgb}--\ref{sec:trm}).}
\begin{itemize}[leftmargin=1.2em]
\item \emph{Unconditional quadratic generator bounds and $p=53$} (Section~\ref{sec:qgb}): For $p\ge 13$ and $J^p V=0$, Theorems~\ref{qgb:width:main} and~\ref{qgb:all:main} prove $b(X)\ge 2^h$ with no rank cutoff and no grading whenever some intermediate radical layer $J^i V/J^{i+1}V$ ($1\le i\le P-1$) has dimension $<2P$, whenever $\dim JV<2P^2-1$, or whenever $\dim V<h+2P^2-3$. Theorem~\ref{qgb:mix:prime} further extends the $m=1$, top-degree $h-1$, $h<p^2$ theorem to $p=53$ without any dimension cutoff.
\item \emph{Terminal radical powers and connecting evaluation ranks} (Section~\ref{sec:trm}): Assuming $p\ge 13$ and $J^p V=0$, let $t$ be the rank of the first connecting evaluation on $J^{p-1}V$ (so $t\le\dim J^{p-1}V$). Theorem~\ref{trm:lastapp:main} proves $b(X)\ge 2^h$ whenever $(m+1)(t+2)<2p$, or whenever $m=1$ and $t<p$, while Theorem~\ref{trm:extra:main} sharpens the quadratic cutoffs of Section~\ref{sec:qgb} by one to $\dim JV<2P^2$ and $\dim V<h+2P^2-2$.
\end{itemize}
\end{enumerate}

\section{Idea of the proof}\label{sec:sketch}

Every argument in this paper tests a hypothetical deficit $\dim_k M<2^h$ against the interaction of three topological structures on a finite free equivariant cochain model $C$ of $X$: the R\"uping--Stephan augmentation filtration $F_s M$ (where nonzero cohomological transfer on a unital subalgebra $A\subseteq M$ forces the top nonzero filtration weight of $A$ to be at least $h(p-1)$, whereas the filtration theorems bound that weight above by $(p-1)\lfloor\log_2\dim_k A\rfloor$ plus any excess weight from the generators), the cohomological transfer and Bockstein connecting morphisms induced by cyclic and elementary abelian subgroups, and the cup-product pairing into the top occupied degree of $M$.

In \textbf{Part~I}, we move beyond the single maximal-evaluation argument of \cite[Subsection~5.4]{Goel26d} by constructing divided operators and low-codimension subspaces on which long products of commuting nilpotent endomorphisms vanish. For a positive integer $b$, Theorem~\ref{nil:orb:nil} bounds the codimension needed to kill $(2b+2)$-fold products of commuting nilpotent maps; passing to a quotient of $V$ that preserves nonvanishing transfer products improves the arbitrary-action threshold from $p^{3/2}$ to $p^{5/3}/100$. To test a single radical layer or a matrix-coefficient pairing rather than all of $V$, we show that $p$th cup powers (on even classes) and all reduced Steenrod powers preserve $F_s M$ for $0\le s\le p-1$ (Sections~\ref{sec:cup}--\ref{sec:stn}), use dyadic growth and observation filtrations to achieve linear width bounds (Sections~\ref{sec:grd}--\ref{sec:obs}), and pass from generic matrix coefficients on $J^u\times J^{P-u}$ ($1\le u<P$) to annihilator quotients via differentiation and cyclic transfers (Sections~\ref{sec:mat}--\ref{sec:top}).

In \textbf{Part~II}, we specialize to $J^p V=0$ and eliminate all dimension cutoffs on $V$. Under a deficit, the divisors of the longest transfer-detected product leave so little room in $M$ that the top multiplication pairing and the first connecting evaluation are tightly constrained by alternating bilinear forms. When the top Betti number is divisible by $p$, we shift a trace argument to degree $(h-p)m$ (Section~\ref{sec:lt2p}); at $h=2p$ in degree one, a shadow bound forces a two-generator free top summand contradicting exterior product counts (Section~\ref{sec:eq2p}); and for $m>1$ (or $m=1$ with bounded top Bockstein rank), packing many products from a single letter set yields the superlinear rank bound $(1-\varepsilon)p\log_2\log_2 p$ (Sections~\ref{sec:gt2p}--\ref{sec:sup}). To analyze the top cohomology module $M_s$ in degree-one generation when $(J^{p-1}V)M_{s-1}=0$, we study alternating connecting forms, quadratic relations, and derivations on a direct summand $T\subseteq M_s$ with $J^{p-1}T=0$, upgrading square-root bounds on $e=\dim\operatorname{im}(J^2\to\operatorname{End}(T))$ to linear bounds $e\ge jp-q$ (Sections~\ref{sec:ind}--\ref{sec:der}), then combining a four-party linear rank inequality in symplectic Lie subalgebras with two-endpoint string counts and subgroup transfer to settle $p$-dimensional summands at every odd prime (under $(J^{p-1}V)M_{s-1}=0$) and push the top-degree $h-1$ range up to $h<p^2$ for $19\le p\le 47$ (Sections~\ref{sec:sym}--\ref{sec:eff}).

In \textbf{Part~III}, we feed these top-action and transfer-product estimates back into the radical filtration of $V$ for $p\ge 13$ and $J^p V=0$. In any deficit, every intermediate radical layer $J^i V/J^{i+1}V$ ($1\le i\le P-1$) must carry dimension at least $2P$ (otherwise restricting to the active layer quotient triggers a contradiction with the cyclic transfer and top-action counts); summing over the $P-1$ intermediate layers yields $\dim JV\ge 2P^2-1$ and $\dim V\ge h+2P^2-3$, while combining length-eight and length-nine evaluations closes $p=53$ throughout $h<p^2$ (Section~\ref{sec:qgb}). Finally, using flags of evaluation kernels over $\mathbb F_p$, ordered contractions on the cyclic tensor resolution, and a Schur-complement mixed coefficient sharpens the quadratic bounds by one to $\dim JV\ge 2P^2$ and $\dim V\ge h+2P^2-2$ and yields linear thresholds in the terminal connecting rank $t$ on $J^{p-1}V$ (Section~\ref{sec:trm}).

\part{Augmentation filtration, commuting nilpotent operators, and generic matrix coefficients}

\section{First generators and commuting nilpotent operators}\label{sec:nil}
\subsection{The hypotheses and the cochain estimates}\label{nil:plateau:sec}
Write $E=(\mathbb Z/p)^h$, $k=\overline{\mathbb F}_p$,
$R=kE$, and let $J$ be the augmentation ideal.
Assume throughout the topological arguments that $p$ is
an odd prime, $h\ge1$ and $X$ is a connected nonempty
finite free $E$-CW complex. Generation by the first positive
group is only needed for the cohomology-generation specializations in Theorems~\ref{nil:str:main} and~\ref{nil:gradedaction:main}.
Let $M=H^*(X;k)$, $V=M^n$ the first nonzero positive
group, with $n$ odd, and set
\[
 P=p-1,\qquad m=\dim_k V,\qquad q=\lceil m/p\rceil .
\]
Let $L$ be the span of the variables $g_i-1$ for a fixed
group basis $g_1,\ldots,g_h$. Write $V_i=J^iV/J^{i+1}V$
and $g_i'=\dim V_i$. The additional grading assumption
in Subsection~\ref{nil:gradedaction:sec} refers only to the module $V$.

\begin{itemize}
\item We improve the dimension test of \cite[Theorem~5.7]{Goel26d}
from a range of order $p^{3/2}$ to one of order $p^{5/3}$.
Theorem~\ref{nil:str:main} gives an explicit finite test.
We divide the variable actions by a linear form on a
quotient retaining long products. We then bound the
number of independent characters contributing to each
range of degrees.
\item Theorem~\ref{nil:gradedaction:main} uses an additional
grading to separate the small simultaneous generalized
eigenspaces by successive choices of bases.
\item Theorem~\ref{nil:orb:nil} gives the commuting-nilpotent estimate
by differentiating first at an annihilator
and then at a generic vector.
\end{itemize}
These are sufficient conditions for the rank conjecture
of Carlsson. The unrestricted odd-prime conjecture remains open.

\paragraph{The transfer test.}
Use a bounded finite free cellular cochain complex $C$.
A class has weight at most $i$ if it has a cocycle
representative killed by $J^{i+1}$. This is the multiplicative
filtration of R\"uping and Stephan \cite[Definition 3.3
and Proposition 4.4]{RS}. Take $A_0$ to be the unital
subalgebra generated by $V$ and all positive even classes
of weight at most one. Transfer means cohomological
transfer from $X$ to $X/E$, given by reduction modulo
$J$ on cochains. It is nonzero on $M$ by top truncation
\cite[Theorem~4.4, proof]{Goel26d}. Thus generation implies
nonzero transfer on $A_0$.

We recall the inputs of \cite[Theorems~5.1, 5.4, 5.7 and Lemma~5.5]{Goel26d}. Assume transfer is nonzero on $A_0$
and $\dim A_0<2^h$. Then $J^P V\ne0$ by the weight
estimate for the first group and the divisor count.
Independently of transfer and the size of $A_0$, if $q<p$
then $J^{P+q}V=0$ by the base-$p$ digit estimate.
For $1\le j<p$ with $g_j'\le j$, a general $x\in L$
maps $V_{j-1}$ onto $V_j$ and therefore induces all
subsequent surjections. This is the polarization argument
in the proof of \cite[Theorem~5.7]{Goel26d}.

In our uses $q<P$. In any basis of $L$ each vector in $V$
has a representative of weight at most $P+q$. Suppose
every monomial of degree at least $r\ge P$ with at least
$D$ factors from a chosen subset of the basis kills $V$.
The same representative is killed by every monomial
of degree at least $r+1$ with more than $D$ factors from
that subset. Several such tests can be imposed at once.
Indeed in the proof of \cite[Lemma~5.3 and Theorem~5.7]{Goel26d},
the connecting cocycle inherits every annihilator.
The linear Koszul contraction adds one complementary
exponent, and all new norm errors have weight at most
$q<P$. Hence the same choice works for every test.

Choose a retained product with nonzero transfer as in
\cite[Theorem~5.7, proof]{Goel26d}. Its square-free divisors
give at most $h-1$ distinct letters. Group all repetitions
of each even letter into one slot of weight at most $P$.
In a nonzero term of the diagonal norm on the tensor of
representatives, write $l_i$ for the degree assigned
to slot $i$. Such a term exists since the product is
equivariant and a cocycle killed by the norm in a free
term reduces to zero modulo $J$. Then
\[
 l_i\le P+q,\qquad e=\sum_i l_i-hP\ge0.
\]
For any subspace of codimension $c$ spanned by basis
variables, at most $cP+2e$ assigned factors can be outside
it. Each variable in the norm contributes that same
variable to one slot in its linear part. Any other choice
of degree $u\ge2$ contributes $u-1$ to $e$.

\subsection{A bound using a single orbit}\label{nil:orb:sec}

We vary a multiplication operator in a commutative algebra and
then vary a vector in the original module.

\begin{theorem}\label{nil:orb:nil}
Let $\mathcal N$ be a linear space of commuting nilpotent
endomorphisms of a $d$-dimensional space $W$, $d\ge1$,
over an infinite field. Let $b_0\ge1$ be an integer.
Suppose the characteristic is zero or greater than $b_0$.
There exists a linear subspace $\mathcal H\subseteq\mathcal N$
of codimension at most $\lfloor d/(b_0+1)\rfloor$
such that every product of $2b_0+2$ members of
$\mathcal H$ is zero.
\end{theorem}

\begin{proof}
\textbf{Reduction to one orbit.}
Pass from the ground field $k$ to $K=k(z_1,\ldots,z_d)$
and put $v=\sum_i z_i e_i\in W_K$ in a fixed basis.
Let $S$ be the unital algebra generated by $\mathcal N_K$.
It is commutative and local with nilpotent maximal ideal
generated by $\mathcal N_K$, since any basis of $\mathcal N$
consists of finitely many commuting nilpotents.
Put $A=S/\operatorname{ann}_S(v)$. Its dimension over
$K$ is $\dim_K Sv\le d$. Write $\mathfrak m$ for the
maximal ideal of $A$. We first find a subspace of
$\mathfrak m$ of codimension at most $\lfloor d/(b_0+1)\rfloor$
on which all products of $2b_0+1$ elements vanish.

\paragraph{Differentiating the annihilator.}
Choose $X\in\mathfrak m$ so multiplication by $X^{b_0}$
on $A$ has maximal rank. Put $K_X=(0:_A X^{b_0})$.
For every $X$ in this rank open and $0\le i\le b_0$ we have
\[
               X^{b_0-i} K_X^{i+1}\mathfrak m^i=0 .
\]
The assertion for $i=0$ is the definition. Suppose it holds
for $i<b_0$. Fix $Y\in\mathfrak m$ and $u_1,\ldots,u_{i+1}\in K_X$.
Extend these vectors to sections $u_j(z)\in K_{X+zY}$
rational in $z$ and regular at zero, with $u_j(0)=u_j$.
This is possible by solving on a maximal minor invertible
at zero, since the rank is constant on an open neighbourhood
of zero. For any $w\in\mathfrak m^i$ take the linear
coefficient at zero in the inductive identity
\[
             (X+zY)^{b_0-i} \prod_{j=1}^{i+1} u_j(z)\, w=0 .
\]
Multiply by an arbitrary further $u\in K_X$. Each term
involving a derivative of a section vanishes by the
inductive identity at $X$, since $u$ replaces that factor.
The remaining term gives
\[
        (b_0-i) X^{b_0-i-1}Y u\prod_{j=1}^{i+1} u_j\,w=0.
\]
The integer coefficient is invertible, proving the next
identity. In particular
\[
                         K_X^{b_0+1}\mathfrak m^{b_0}=0 .
\]

\paragraph{The linear conditions.}
If $X^{b_0}=0$, then $K_X=A$ and the last identity
already suffices for $\mathfrak m$. Otherwise
$K_X\subseteq\mathfrak m$.
Take a Jordan basis of the operator of multiplication
by $X$ on $A$. A block of length $u$ has basis
$e,Xe,\ldots,X^{u-1}e$. Call it short if $u\le b_0$.
For each remaining block impose that the coefficients
of $X^j e$ vanish for
\[
                     0\le j<\left\lceil u/(2b_0+1)\right\rceil .
\]
For $u>b_0$ this costs at most $u/(b_0+1)$ conditions.
Indeed if the ceiling is $a\ge2$ then
$u\ge(a-1)(2b_0+1)+1\ge a(b_0+1)$, and for $a=1$
the inequality follows from $u>b_0$.
Summing over the blocks proves the codimension bound.

Expand a product of $2b_0+1$ allowed vectors in this basis.
Each short term is in $K_X$, and each remaining term is
divisible by $X$, hence all terms belong to $\mathfrak m$.
If at least $b_0+1$ terms are short, use
$K_X^{b_0+1}\mathfrak m^{b_0}=0$.
If at least one and at most $b_0$ are short, the other
terms supply a factor $X^{b_0}$, killing every short term.
If none are short, let $u$ be the least length of a
block used. Every term supplies at least $u/(2b_0+1)$
powers of $X$, so the product has enough powers to
kill the generator of the shortest block.

\paragraph{Varying the vector.}
Take the inverse image of this subspace in $\mathcal N_K$
and denote it by $U$. For $Y_1,\ldots,Y_{2b_0+1}\in U$
we have
\[
                          Y_1\cdots Y_{2b_0+1}v=0 .
\]
Differentiate in $z_i$ and multiply by any further $Y\in U$.
Each differentiated matrix still belongs to $\mathcal N_K$,
because that space is defined over $k$. Hence it commutes
with all the other factors. Moving it to the left leaves
a product killing $v$, since $Y$ replaces the differentiated
matrix. Only the term differentiating the vector remains,
so $YY_1\cdots Y_{2b_0+1}e_i=0$ for every $i$.
Thus all products of $2b_0+2$ elements of $U$ vanish.

Specialize a basis of $U$ at a point of $k^d$ where its
entries are regular and it retains full rank, possible
over the infinite ground field. The product identities
on basis elements persist. Their span gives the required
$\mathcal H$.
\end{proof}

\subsection{Commuting operators for the filtered module}\label{nil:str:sec}

We treat the actual module $V$ throughout. Passing to its
associated graded alone could lose nonzero products that
land in a higher radical power than their degree predicts.

\begin{theorem}\label{nil:str:main}
Suppose
\[
                       p>560\,q^{3/2},
                   \qquad q=\lceil m/p\rceil .
\]
If transfer is nonzero on $A_0$, then $\dim A_0\ge2^h$.
In particular this proves the Carlsson bound when $A_0=M$.
For all sufficiently large primes the test holds if
$m\le p^{5/3}/100$, uniformly in $n$ and $h$.
The action on cohomology is arbitrary.
\end{theorem}

We first record the filtered construction over the
algebraically closed field $k$. Choose $t\ge1$ and $x\in L$
nonzero such that $W=J^t V$ satisfies $JW=xW$.
Write $d=\dim W/xW$, the number of Jordan strings of $x$
on $W$. Assume $W\ne0$.

\begin{lemma}\label{nil:str:divide}
There is a quotient $\rho:W\to W'$ by a submodule killed
by $x^{d+1}$, with commuting $k[x]$-linear operators $B_y$
on $W'$ linear in $y\in L$, satisfying
\[
           B_x=1,\qquad \rho(yw)=x B_y\rho(w).
\]
Write $\mathcal B$ for the unital $k[x]$-algebra generated
by the $B_y$. Then $\mathcal B\,\rho(x^t V)=W'$.
For $l\ge d+1$ the map
\[
       \psi_l:W'\to W,\qquad \rho(w)\longmapsto x^l w
\]
is well defined, and for $0\le j\le l$ we have
\[
           \psi_l(B_{y_1}\cdots B_{y_j}\rho(w))
                       =x^{l-j}y_1\cdots y_j w .
\]
\end{lemma}

\begin{proof}
Present $W$ as the sum of $k[X]/X^{l_i}$ for the
positive string lengths $l_i$, where $X$ acts as $x$.
Use polynomial matrices on a free $k[X]$-module before
passing to this quotient. For $y$ in a basis of $L$
containing $x$, lift the action to $X C_y$ since
$yW\subseteq xW$. Take $C_x=1$ and extend linearly.
An entry of $C_y$ from string $j$ to string $i$
is divisible by $X^{\max(0,l_i-l_j-1)}$, since $X C_y$
respects the defining relations. Also row $i$ of
$[C_y,C_z]$ is divisible by $X^{\max(0,l_i-2)}$ by
commutation of the actions on $W$.

If $l_i$ is the $a$th distinct length in increasing order,
replace it by
\[
                          l'_i=\max(0,l_i-a-1).
\]
The new lengths are nondecreasing with the old lengths.
For $l_i>l_j$ the increase is at most $l_i-l_j-1$,
so the $C_y$ induce well-defined operators $B_y$ on
the shortened quotient $W'$. They commute by the row
divisibility. The kernel of the quotient map is killed
by $x^{d+1}$ and contains the kernel of $x$ on $W$.
The formula for $\psi_l$ follows by using the polynomial
lifts before reducing to the original strings.

For generation, write $w=y_1\cdots y_t v$, with
$v\in V$. Put $w'=xy_2\cdots y_t v$. We have $xw=y_1w'$.
Hence the difference between a lift of $w$ and $C_{y_1}$
applied to a lift of $w'$ is killed by $X$ after passing
to $W$, so $\rho(w)=B_{y_1}\rho(w')$.
Repeating replaces all the $y_i$ by $x$, proving the claim.
\end{proof}

\subsection{Separation and growth}\label{nil:fgr:sec}

Decompose $W'$ into simultaneous generalized eigenspaces
$W'_i$ for the commuting $B_y$, with distinct linear
forms $\chi_i\in L^*$ satisfying $\chi_i(x)=1$.
They are $k[x]$-submodules. Set
$d_i=\dim W'_i/xW'_i$, so $\sum_i d_i\le d$.
For this section assume $p-t\ge d+1$, $q<p$ and put
$\psi=\psi_{p-t}$. The digit estimate of
\cite[Lemma~5.5]{Goel26d} gives $J^{P+q}V=0$.
In particular $\psi(x^q W')=0$.

Call $i$ active at $a\ge1$ if
$\psi(x^{2a} W'_i)\ne0$. The key point is to retain the
entire linear map into $W$, including contributions beyond
the expected radical degree.

\begin{lemma}\label{nil:fgr:rank}
There are nonnegative integers $G_a$, indexed by powers
of two $a\ge2$, with
\[
                       \sum_a G_a\le dq ,
\]
such that for every such $a$ and every power of two
$s\le a/8$, a linearly independent set of $r$ characters
active at $a$, each with $d_i\le s$, satisfies
\[
                            r a^2\le 8s G_a .
\]
\end{lemma}

\begin{proof}
We may assume there is an active index, since otherwise
we can take every $G_a=0$.

\paragraph{One cyclic input.}
By Lemma~\ref{nil:str:divide} we can choose a single
$u\in\rho(x^t V)$ such that for every $a$
and every $i$ active at $a$, $\psi$ is nonzero on $x^{2a}(\mathcal B u)_i$.
Here the subscript denotes projection onto $W'_i$.
Indeed these projections are given by elements of
$\mathcal B$, by polynomial interpolation on a single
operator distinguishing all the characters, with powers
of its distinct linear factors for the generalized spaces.
Each selection excludes a proper linear subspace of inputs.
There are only finitely many selections since $2a<q$
whenever there is activity.

The cyclic module $\mathcal B u$ is identified with
$\mathcal B/\operatorname{ann}_{\mathcal B}(u)$ by
evaluation on $u$. Use this algebra structure and write
$T=(\mathcal B u)/x^q(\mathcal B u)$ and $T_i$ for its
component at $\chi_i$, allowing zero components.
The number of generators over $k[x]$ of $T_i$ is at
most $d_i$. Indeed $(\mathcal B u)_i\subseteq W'_i$
inherits the kernel bound for $x$, which equals the
dimension of the cokernel, and passing to a quotient
cannot increase that dimension. Thus $\dim T\le dq$.
The map $\psi$ induces a $k[x]$-linear map $f:T\to W$.
Set $f_a=x^a f$. Then
\[
                 \dim f_a(T_i)\ge a+1\qquad(i\text{ active at }a),
\]
since $x^a f_a(T_i)\ne0$ and $x$ is nilpotent.

For $j\ge0$ write $F_j$ for the $k[x]$-span in $T$
of products of at most $j$ operators $B_y$ applied to $u$,
the unit of the algebra. Products satisfy $F_j F_l\subseteq
F_{j+l}$. We have
\[
                              f_a(F_a)=0 .
\]
In fact for $u=\rho(x^t v)$ the map in
Lemma~\ref{nil:str:divide} with $l=p-t+a$ sends a product
of $j\le a$ such operators applied to $u$ to
$x^{p+a-j} y_1\cdots y_j v=0$, since $x^p=0$.

Define $G_a=\dim F_a-\dim F_{a/2}$ for $a=2,4,8,\ldots$.
Their sum is at most $\dim T\le dq$ by telescoping.
Only now fix $a,s$ as in the statement and a nonempty
selected index set $I$ of size $r$.

\paragraph{Projection onto the selected components.}
Write $T=S\oplus R'$ for the product of the selected
components and the remaining ones. Projection $F_{2s}\to S$
is surjective. To see this first reduce modulo $x$.
Each selected local algebra $T_i/xT_i$ has dimension
at most $s$, so its maximal ideal has $s$th power zero.
Its words of degree at most $s-1$ span by successive
multiplication, since equality of two successive spans
gives stabilization. For each selected index choose
$y\in L$ on which its character evaluates to one and
all other selected characters to zero, by independence.
Then $B_y^s$ is a unit on that component and zero on
the others modulo $x$. This proves the claimed spanning
modulo $x$, and nilpotence of $x$ proves surjectivity.

There is a $G\in F_{2s}$ zero on $S$ and invertible on $R'$.
Indeed a quadratic form on $L^*$ can be chosen vanishing
at all the selected characters and at none of the others.
Extend the selected characters to a basis. Any other
character either has a nonzero coordinate outside the
selected span or has at least two nonzero coordinates
inside it, since distinct normalized characters are
not proportional. The corresponding square or cross
term separates it from the selected set. Avoid the
finitely many proper subspaces in the space of quadrics.
Evaluate this quadric on the commuting operators and
raise to the $s$th power. Its value on $S$ is in $xS$,
so subtract a member of $xF_{2s}$ with that projection.
The residue at every other character stays nonzero,
proving the assertion.

\paragraph{Growth on the remainder.}
Put $E_j=\operatorname{pr}_{R'} F_j$.
For $2s\le j\le a-2s$ there is a surjection
\[
 E_j\longrightarrow\bigoplus_{i\in I} f_a(T_i),\qquad
          \operatorname{pr}_{R'}w\longmapsto
                    ( f_a(w_i) )_{i\in I},\quad w\in F_j .
\]
To see well-definedness, if $w\in F_j$ is zero on $R'$,
multiply it by a lift in $F_{2s}$ of an individual
idempotent of $S$ that selects one component $T_i$.
The result is $w_i$ alone and belongs to $F_a$, hence
is killed by $f_a$. Surjectivity follows from the projection
onto $S$. The kernel contains $G E_{j-2s}$ by lifting
the product, and multiplication by $G$ preserves dimension
on $R'$. Thus
\[
                   \dim E_j-\dim E_{j-2s}\ge r(a+1).
\]
Since $E_j$ is a projection of $F_j$, the same lower
bound holds for $\dim F_j-\dim F_{j-2s}$. Take
$j=a/2+2si$ for $1\le i\le a/(4s)-1$.
Then $2s\le j\le a-2s$. As $a,s$ are powers of two with
$a\ge8s$, there are at least $a/(8s)$ steps.
The intervals are disjoint except for endpoints,
and the increases sum to at most $G_a$.
Thus $G_a\ge r(a+1)a/(8s)$, as required.
\end{proof}

\subsection{Counting the assigned variables}\label{nil:fc:sec}
\begin{proof}[Proof of Theorem~\ref{nil:str:main}]
Suppose transfer is nonzero on $A_0$ and $\dim A_0<2^h$.
Then $J^P V\ne0$ by Subsection~\ref{nil:plateau:sec}.
Since $m\le pq$ and $p>560q^{3/2}$, some layer
$V_t=J^t V/J^{t+1}V$ with $p/4\le t\le p/2$ has
dimension at most $5q$. Indeed the interval has more
than $p/5$ integers. As $5q<t<p$, a general $x$ maps
$V_{t-1}$ onto $V_t$ and $V_t$ onto $V_{t+1}$ by the
linear surjectivity argument in \cite[Theorem~5.7, proof]{Goel26d}.
Thus $W=J^t V$ satisfies $JW=xW$ by nilpotence of $J$.
We have $1\le d=\dim W/xW\le5q$ and $P-t\ge d+1$.
Use $W'$ and the $B_y$ from Lemma~\ref{nil:str:divide}.

\paragraph{The sum of the active ranks.}
For $a=1,2,4,\ldots$ let $r_a$ be the rank of the
characters active at $a$. Take $r_0$ to be the rank of
all the characters. We claim
\[
                         \sum_{a=1,2,4,\ldots} a r_a
                                    \le 24d\sqrt q .
\]
Group the characters by $s/2<d_i\le s$, for
$s=1,2,4,\ldots$, and let $n_s$ be the sizes of these
groups. Then $\sum_s s n_s\le2d$.
Write $r_{a,s}$ for the rank of the active characters
in group $s$ at $a$. We have $r_a\le\sum_s r_{a,s}$.

Group the pairs $(a,s)$ instead by their ratio $R=a/s$,
a power of two with possibly negative exponent. At each
fixed $R$ the contribution is at most
\[
             \sum_{a/s=R} a r_{a,s}
                      \le R\sum_s s n_s\le 2Rd .
\]
If $R\ge8$ then Lemma~\ref{nil:fgr:rank} gives a second bound
\[
             \sum_{a/s=R} a r_{a,s}
                 \le \frac{8}{R}\sum_{a/s=R} G_a
                 \le \frac{8dq}{R}.
\]
It is essential that the same filtration was used for all
pairs. Take $R_0$ to be the largest power of two at most
$\max(4,2\sqrt q)$, so $\sqrt q\le R_0\le4\sqrt q$.
Summing the first bound through $R_0$ and the second
thereafter gives at most $4dR_0+8dq/R_0\le24d\sqrt q$.

\paragraph{One basis of variables.}
On $W'/xW'$ take the linear family with the scalar part
subtracted on each component, namely the direct sum of
the reductions of $B_y-\chi_i(y)$ on the $W'_i$.
It consists of commuting nilpotents. Put
$b_0=\lceil\sqrt d\rceil$, $D=2b_0+2$.
Since $b_0<p$, Theorem~\ref{nil:orb:nil} gives a subspace
$H_*\subseteq L$ of codimension at most $\sqrt d$ on which
all products of $D$ such operators vanish. If $W'=0$
use $H_*=L$.

For $a=0$ and the positive dyadic indices $a\le q$,
let $H_a$ be the intersection of $H_*$ and the kernels
of the characters counted at $a$. These spaces are nested
in increasing order since activity can only be lost on
multiplying by further powers of $x$. Use a basis of $L$
adapted to all of them, and write $c_a=\operatorname{codim}_L H_a$.
The preceding bound gives
\[
        c_0\le2d,\qquad
        \sum_{\substack{a=1,2,4,\ldots\\a\le q}} a c_a
                             \le24d\sqrt q+2q\sqrt d .
\]
In the rest of the proof sums over $a$ run through these
positive dyadic indices only. We have $t+Dq\le P$,
since $D\le2\sqrt d+4$, $d\le5q$ and $t\le p/2$.

Consider a product of $l\ge P$ variables in this
basis with at least $Dq$ factors in $H_a$, requiring
also $l\ge p+2a$ for $a>0$. It kills $V$.
Reserve $Dq$ such factors and use any $t$ others
to reach $W$. By Lemma~\ref{nil:str:divide} the remaining
product acts on $w\in W$ by applying the corresponding
$l-t$ operators $B_y$ to $\rho(w)$ followed by
$\psi_{l-t}$. For $a>0$ this last map kills every
inactive component since $\psi_{l-t}=x^{l-p}\psi$.
On the counted components each $D$ reserved operators
give image in $xW'_i$. Thus the $Dq$ operators give
image in $x^qW'_i$, killed by $\psi_{l-t}$ since
$x^{l-t+q} W\subseteq J^{P+q}V=0$.
At $a=0$ all components were counted. This proves
vanishing in the original module.

\paragraph{Transfer.}
Use the common basis in the primitive calculation
of \cite[Theorem~5.7, proof]{Goel26d}. For every $v\in V$ we
obtain one representative of weight at most $P+q$
killed by every monomial of degree at least $p$ with
more than $Dq$ factors from $H_0$. For each $a>0$
it is also killed by every monomial of degree at least
$p+2a+1$ with more than $Dq$ factors from $H_a$.
Indeed the connecting cocycle inherits the annihilators
just proved on $V$. Its complementary monomials of
degree at least $P$ use fewer than $Dq$ factors from
$H_0$, and those of degree at least $p+2a$ use fewer
than $Dq$ factors from $H_a$. The linear homotopy
adds only one complementary exponent. All norm errors
have weight at most $q<P$ as before. The same annihilators
apply to $v$ itself.

Take a retained word with nonzero transfer, with at most
$h-1$ distinct letters. Group even repetitions and take
a surviving term of the diagonal norm expansion as in
\cite[Theorem~5.7, proof]{Goel26d}. Write $b_i$ for the assigned
degrees, $e=\sum_i b_i-hP\ge0$ and $w_i=\max(0,b_i-P)$.
Each $w_i\le q$ since the grouped even letters have weight
at most $P$. Thus $P+e\le\sum_i w_i$.

Let $k_0$ count positive $w_i$ and $k_a$ count
$w_i\ge2a+2$ for $a>0$. Each counted slot requires
at least $p-Dq$ assigned variables outside the corresponding
$H_a$. The bound $2e$ on nonlinear contributions in the
same norm expansion gives
\[
                 k_a(p-Dq)\le c_a P+2e
                  \quad\text{including }a=0.
\]
We have $\sum_i w_i\le3k_0+4\sum_a a k_a$. Indeed for
$w_i\ge4$ the largest dyadic $a$ with $2a+2\le w_i$
satisfies $w_i<4a+2$. Consequently
\[
  (p-Dq)(P+e)
       \le (102d\sqrt q+8q\sqrt d)P+(6+16q)e .
\]
This is impossible since
\[
   Dq+102d\sqrt q+8q\sqrt d+6+16q
       \le (536+10\sqrt5)q^{3/2}<p .
\]
Finally $m\le p^{5/3}/100$ implies
$q\le p^{2/3}/100+1$, so the numerical hypothesis holds
for all sufficiently large $p$.
\end{proof}

\subsection{Actions compatible with a grading}\label{nil:gradedaction:sec}
Use the notation of Subsection~\ref{nil:plateau:sec}. Suppose
that $V=M^n$ has an auxiliary nonnegative grading in which
it is generated in degree zero and the variables in $L$
act in degree one. Thus $V$ identifies as a module with
its radical graded module. No compatibility with cup
product is required.

\begin{theorem}\label{nil:gradedaction:main}
For all sufficiently large odd primes $p$, if
$m\le p^2/(1+\log_2 p)^2$ and transfer is nonzero on
$A_0$, then $\dim A_0\ge2^h$. More generally, under this grading
hypothesis there is no sequence with $p\to\infty$,
$m=o(p^2/\log p)$, transfer nonzero on $A_0$ and
$\dim A_0<2^h$.
\end{theorem}

\begin{proof}
It suffices to rule out the sequence in the last assertion,
since the explicit bound implies the little-$o$ condition.
Suppose such a sequence exists. Then $q=\lceil m/p\rceil$
satisfies $q\log(2p)=o(p)$. We have $J^P V\ne0$ by Subsection~\ref{nil:plateau:sec}.
By averaging in $p/5\le j\le p/4$ some $g_j'=O(q)$.
Eventually $g_j'<j$. Thus a general $x\in L$ maps
$V_{j-1}$ onto $V_j$ and induces all subsequent
surjections. The dimensions are nonincreasing, remain
positive through degree $P$, and have only $O(q)=o(p)$
strict drops. Hence some $p/3\le t\le p/2$ has
$g_t'=g_{t+1}'=g_{t+2}'=d=O(q)$ and the two maps from
$V_t$ to $V_{t+1}$ and from $V_{t+1}$ to $V_{t+2}$ are
isomorphisms. In particular $g_{p-2q}'\le d$ eventually.

\paragraph{Normalizing the products.}
Set $W=V_t$ and $U=x^t V_0\subset W$. Use $x$ to identify these three layers.
The two consecutive maps induced by $y\in L$ are given
by one matrix $B_y$ on $W$, since $xy=yx$. These matrices
commute by comparing products over the two steps and
$B_x=1$. Denote by $F_j$ the span of all products of at
most $j$ such operators applied to $U$.
For $0\le j\le t$,
\[
          F_j=x^{t-j}L^j V_0,
\]
where powers of a space denote spans of products.
Indeed for a product of $j<t$ variables the next $B_y$
replaces an $x$ by $y$, as seen after multiplying by $x$
and using injectivity on $W$. Thus $F_t=W$.
In particular $x^{r-t}F_j=0$ when $r\ge p+j$, $j\le t$.

\paragraph{Separating the characters.}
Fix an integer $1\le b\le q$. Split $W$ into simultaneous
generalized eigenspaces $W_i$ of the commuting operators.
Write $d_i=\dim W_i$ and $\chi_i$ for the distinct
characters on $L$. This decomposition follows by successively
splitting for a basis of $L$ over the algebraically closed
field. The characters are pairwise nonproportional since
$\chi_i(x)=1$. The nilpotent parts on each component are
simultaneously strictly upper triangular.
Apply Theorem~\ref{nil:orb:nil} to the family of direct sums of
$B_y-\chi_i(y)$ on the respective components, and take the
inverse image in $L$. At cost at most $d/(b+1)$ in
codimension, all products of $D=2b+2$ such nilpotent
parts vanish.

Take the multiset of $d_i$ copies of each $\chi_i$.
Successively remove a basis for the span of the remaining
multiset $b$ times, allowing empty bases. The final
remaining span has dimension at most $d/(b+1)$ since each
removed basis and the remaining multiset have at least
that span's dimension. Intersect the preceding subspace
of $L$ with the annihilator of this span, obtaining $H_b$
of codimension at most $2d/(b+1)$.

If $\chi_i$ is nonzero on $H_b$ then $d_i\le b$ and
\[
                              W_i\subseteq F_{5b+1}.
\]
To prove this choose $y\in H_b$ with $\chi_i(y)\ne0$.
The operator $B_y^D$ is invertible on $W_i$ and kills
all components whose characters vanish on $H_b$.
In each removed basis omit $\chi_i$ if present.
Partition what remains into at most two parts neither
of which spans $\chi_i$. Indeed if it is spanned,
separate out one member with a nonzero coefficient in
the unique expansion. That singleton works by
nonproportionality. For each part choose an element of
$L$ annihilated by its members but not by $\chi_i$.
Multiply $B_y^D$ by the resulting at most $2b$ operators.
The product kills every other component, since each
remaining competing character $\chi_j$ had all $d_j$
copies removed and receives at least $d_j$ strictly
upper triangular factors in a common basis. The product
is invertible on $W_i$. The projections of $F_{d_i-1}$
onto $W_i$ already fill it, since they start nonzero and
any failure of strict growth persists, whereas $F_t=W$.
Applying the isolating product proves the inclusion.

Take $r_b=p+5b+1$. Any product of $r_b$ variables with
at least $D$ factors from $H_b$ kills $V$. Indeed set
aside $D$ such factors, take $t$ others to reach $W$
from $V_0$, then commute $x$ through all further factors.
The resulting image lies in $x^{r_b-t}$ times the image
of the corresponding product of $B$ operators on $W$.
The $D$ chosen factors kill all components where the
character vanishes on $H_b$. The remaining components
are killed by $x^{r_b-t}$ by the inclusion just proved
and $5b+1\le t$ for large $p$. Generation from $V_0$
and commutation complete the argument. It is here that
we use the grading on the actual module.

\paragraph{Counting at all scales.}
Take $b$ among powers of two at most $q$. Replace each
$H_b$ by the intersection $H'_b$ over these scales at
least $b$, so $\operatorname{codim}H'_b\le4d/b$.
Intersect $H'_1$ further with the subspace in the
proof of \cite[Theorem~5.7]{Goel26d} at layer $P-2q$,
calling the new space $H_*$. Its codimension is at most
$5d$. Use a basis adapted to this nested family.

The argument of \cite[Theorem~5.7, proof]{Goel26d} supplies one
choice of representatives for all these tests.
Indeed in each connecting cocycle every complementary
monomial of degree at least $r_b$ contains fewer than
$D$ variables from $H'_b$, by the annihilator above.
The linear contraction adds at most one such variable.
The resulting norm errors have weight at most $q<P$,
so subsequent low-weight terms give no further restriction.
Thus a monomial of degree at least $r_b+1$ acting
nontrivially on the representative has at most $D$
factors from $H'_b$. The original bound of $2q$ factors
from $H_*$ in degrees at least $p$ holds at the same time.

Use a retained word of nonzero transfer with at most
$h-1$ distinct letters and a surviving term of the
diagonal norm, as in \cite[Theorem~5.7, proof]{Goel26d}. Denote
the degree in each slot by $l_i$, write
$e=\sum_i l_i-hP\ge0$ and $w_i=\max(0,l_i-P)\le q$.
Let $k_*$ count the positive $w_i$ and $k_b$ count the
$w_i\ge8b$. The latter slots have $l_i\ge r_b+1$.
Since nonlinear choices use at most $2e$ variables,
\[
  (p-2q)k_*\le 5dP+2e,\qquad
  (p-2q-2)k_b\le (4d/b)P+2e .
\]
The second inequality uses $D\le2q+2$.
Group positive $w_i$ below eight together and the rest
in intervals $[8b,16b)$. It follows that
\[
 P+e\le\sum_i w_i\le8k_*+16\sum_b b k_b
       =O\big(d\log(2q)+e q/p\big).
\]
But $d=O(q)$ and $q\log(2p)=o(p)$, a contradiction.
\end{proof}

\section{Cup powers, radical layers, and uniform weight generation}\label{sec:cup}
\subsection{A test on one radical layer}\label{cup:mid:sec}
Retain the setting of Subsection~\ref{nil:plateau:sec}. Thus $X$ is
a connected nonempty finite free $(\mathbb Z/p)^h$-CW
complex at an odd prime, $h\ge1$, with $M$ its ordinary
cohomology over the algebraic closure of $\mathbb F_p$.
Write $V=M^n$ for its first positive group and assume $n$
odd. Put $P=p-1$ and let $J$ be the augmentation ideal.
Write $A_0$ for the unital subalgebra generated by $V$
and all positive even classes represented by cocycles
killed by $J^2$.

\begin{theorem}\label{cup:mid:main}
Suppose transfer is nonzero on $A_0$. Write
\[
                  d=\dim J^t V/J^{t+1}V,\qquad P/4\le t\le3P/4
\]
for a single integer $t$, for example $t=P/2$.
If $p>116d^{3/2}$ then $\dim A_0\ge2^h$.
In particular this proves the Carlsson bound if $A_0=M$.
If $V$ has an auxiliary grading generated in degree zero
with the chosen augmentation variables acting in degree one
as in Subsection~\ref{nil:gradedaction:sec},
the conclusion holds eventually along sequences with
$p\to\infty$ and $d=o(p/\log p)$.
Neither test imposes a bound on $\dim V$.
\end{theorem}

\begin{lemma}\label{cup:mid:width}
For any finite module $V$ over the group algebra, if
$d=\dim J^t V/J^{t+1}V$ and $d\le t\le P$ then
$J^{P+d}V=0$.
\end{lemma}
\begin{proof}
If this power is nonzero, nilpotence implies that
degree $P+d$ of the radical graded module is nonzero.
Take a retained monomial of this degree in one free
position as in \cite[Lemma~5.5, proof]{Goel26d}. Its exponents
$e_i$ are at most $P$, and all divisors in the same
position are retained. Hence $d$ is at least the
coefficient of $z^t$ in $\prod_i S_{e_i}(z)$, with
$S_j(z)=\sum_{l=0}^j z^l$.

If $0<a\le b<P$, replacing $a,b$ by $a-1,b+1$
does not increase any coefficient, since
\[
                        S_a S_b-S_{a-1}S_{b+1}
                              =z^a+\cdots+z^b .
\]
Iterating concentrates the exponents into $P,d$,
with a zero part omitted if necessary.
But the coefficient in $S_P S_d$ is $d+1$ throughout
$d\le t\le P$, a contradiction.
\end{proof}

The exponent is best possible as a module statement
for $1\le d\le t\le P$ and $h\ge2$.
The cyclic quotient on two variables with relations
$x_1^p=x_2^d=0$ and the other variables acting by zero
has layer dimension $d$ at $t$ and last nonzero layer
$P+d-1$.

\begin{proof}[Proof of Theorem~\ref{cup:mid:main}]
Assume $\dim A_0<2^h$. Then $J^P V\ne0$ by
Subsection~\ref{nil:plateau:sec}, so $d>0$. We have $d<t$ under
the finite hypothesis, and eventually in the asymptotic
case. By Lemma~\ref{cup:mid:width}, $J^{P+d}V=0$.
By the linear surjectivity argument of \cite[Theorem~5.7, proof]{Goel26d}, multiplication by a general $x$ in the span
of the augmentation variables maps layer $t-1$ onto
layer $t$ and induces all subsequent surjections.

In the proofs of Subsections~\ref{nil:plateau:sec} and \ref{nil:str:sec}--\ref{nil:gradedaction:sec} we
can now replace $q$ by $d$ after the initial choice
of a layer. Indeed the weight bound and simultaneous
annihilators of Subsection~\ref{nil:plateau:sec} use only
$J^{P+q}V=0$ and $q<P$, by the proof of
\cite[Lemma~5.3]{Goel26d} and the first-degree truncation.
The use of the digit estimate in Subsection~\ref{nil:fgr:sec}
is solely to obtain the same power vanishing.

For the finite test take $W=J^t V$, so $JW=xW$ by
nilpotence and $\dim W/xW=d$. With
$D=2\lceil\sqrt d\rceil+2$ we have $P-t\ge d+1$
and $t+Dd\le P$, since $P>116d^{3/2}-1\ge115d^{3/2}$.
The quotient and active rank sum of Subsections~\ref{nil:str:sec}--\ref{nil:fc:sec}
therefore apply with $q=d$. The final count gives for the
nonnegative excess $e$ in the norm expansion
\[
                  (p-Dd)(P+e)
                     \le 110d^{3/2}P+(6+16d)e .
\]
This is impossible since
\[
       Dd+\max(110d^{3/2},6+16d)
                   \le112d^{3/2}+4d\le116d^{3/2}<p.
\]

For the graded test suppose a sequence of failures exists.
From $t$ through $P$ the layer dimensions are nonincreasing,
positive, and at most $d=o(p/\log p)$. A triple of successive
equal dimensions $d'\le d$ starts at some $t'\in[t,7P/8]$
for large $p$, since there are at most $d-1=o(p)$ strict
drops whereas the interval has length at least $P/8$.
The two maps there are isomorphisms. Eventually
$5d+1\le t'$, $t'+2d+2\le P$ and the dimension at $p-2d$
is at most $d'$. These are the position requirements
for the separation and common basis argument in
Subsection~\ref{nil:gradedaction:sec}, with $q=d$ and the selected
triple of width $d'$. Its norm count gives
$P+e=O(d'\log(2d)+ed/p)$, contradicting
$d\log(2d)=o(p)$ and $e\ge0$.
\end{proof}

\subsection{Odd generators in different degrees}\label{cup:mix:sec}

Keep the connected finite free cover of Subsection~\ref{cup:mid:sec},
but drop all restrictions on the first positive degree.
Let $k=\overline{\mathbb F}_p$, $R=kE$ with $E=(\mathbb Z/p)^h$,
and use the bounded finite free cellular cochain complex
$C$ over $R$. As in \cite[Subsection~4.3]{Goel26d}, $F_i M$ consists
of classes represented by cocycles killed by $J^{i+1}$,
where $M=H^*(C)$.

In the bounded derived category of finite $R$-modules
take any morphism
\[
                 U=\bigoplus_{\alpha} k[-e_\alpha]
                           \longrightarrow C
\]
from a finite sum with all $e_\alpha$ nonnegative and even.
Assume the induced map on ordinary cohomology is injective.
For example one can take the unit, or choose maps representing
a basis of the even part of the pullback image from $X/E$,
since the ordinary image of derived maps from shifts of $k$
is exactly this pullback image in the corresponding degrees.
Write $Q_U$ for the cone. In each odd degree $n$ the map
$M^n\to H^n(Q_U)$ is an isomorphism by the exact sequence.

Choose a finite family of morphisms
\[
               V_\beta[-n_\beta]\longrightarrow Q_U
\]
where $V_\beta$ are finite $R$-modules and $n_\beta>0$
are odd. Put $V=\bigoplus_\beta V_\beta$, ignoring shifts
in forming this module. Let $A$ be the unital subalgebra
of $M$ generated by their ordinary images, all positive odd
classes in $F_P M$, and all positive even classes in $F_1 M$.

\begin{theorem}\label{cup:mix:main}
Suppose transfer is nonzero on $A$. Then $\dim A\ge2^h$
under either finite test below.
\begin{enumerate}
\item $p>560\lceil\dim(V)/p\rceil^{3/2}$.
\item $p>116d^{3/2}$, with $d=\dim J^t V/J^{t+1}V$
for some $P/4\le t\le3P/4$.
\end{enumerate}
If $V$ admits the auxiliary grading of Subsection~\ref{nil:gradedaction:sec},
the conclusion holds eventually along sequences with
$p\to\infty$ and either $\dim V=o(p^2/\log p)$ or
$d=o(p/\log p)$.
In particular generation of $M$ by the indicated classes
suffices in place of the transfer assumption.
\end{theorem}

\begin{proof}
The only additional input to the norm argument is how to
represent the odd generators coming from the given maps.
For a fixed $\beta$ put $n=n_\beta$. Complete the given
map to a map of triangles
\[
\begin{array}{ccccccc}
 U&\longrightarrow&D_\beta&\longrightarrow& V_\beta[-n]
                   &\longrightarrow& U[1]\\
 \Vert&&\downarrow&&\downarrow&&\Vert\\
 U&\longrightarrow&C&\longrightarrow& Q_U
                   &\longrightarrow& U[1].
\end{array}
\]
The upper connecting map is the composite into $U[1]$.
Use for $U$ a direct sum of the shifts of the cyclic
tensor injective resolution $I$ of $k$ from \cite[Subsection~5.1]{Goel26d}.
The corresponding model of $D_\beta$ is this sum plus
$V_\beta[-n]$, with off-diagonal entries
\[
                    V_\beta\longrightarrow I^{n+1-e_\alpha}
\]
representing the connecting map up to the shift signs.
They have image in cocycles. Negative indices give zero.
An entry into $I^0$ is zero as well, since the connecting
map on ordinary cohomology vanishes by injectivity of
$H^*(U)\to M$ and $I^0$ has no incoming differential.

For a positive index $n+1-e_\alpha$ the integer $n-e_\alpha$
is positive and odd. Thus the primitive calculation of
\cite[Lemma~5.3 and Theorem~5.7, proofs]{Goel26d} applies to
this component with its given coordinates. In detail,
when $J^{P+q}V=0$ with $0<q<P$, the image of any vector
of $V_\beta$ has weight at most $P+q-1$. The upper bound
on weight here uses annihilation on the injective terms.
The linear Koszul contraction of its highest positive
weight increases one complementary exponent by one.
No cohomology projection occurs there, because the
index is even and this weight is below $2P$.
The norm errors have weight at most $q<P$, and the
last socle primitives have weight at most $P$.
Consequently the primitive has weight at most $P+q$.
For every test killing $V$ by monomials of degree at
least $r\ge P$ with at least $l$ factors from a
specified coordinate subspace, the primitive is killed
by the monomials of degree at least $r+1$ with more
than $l$ such factors. This is the same complementary
exponent argument as in Subsection~\ref{nil:plateau:sec}. All tests
use the same adapted coordinate basis.

Pair the original vector with the signed primitives in
all components. This is a cocycle of $D_\beta$ with all
the indicated bounds, inducing the prescribed class in
$M^n$. Its bounds pass to $C$ because the map there is
represented by an $R$-linear cochain map, using bounded
injectivity of $C$. If $J^P V=0$ we instead obtain weight
at most $P$ immediately by \cite[Theorem~5.1, proof]{Goel26d}
on each positive index. This includes the case of an empty
family by omitting the lifted letters.

Choose a homogeneous basis of the odd generator space
from the union of the indicated images and $(F_PM)^{\rm odd}$.
A letter from the latter space already has all required
annihilators in degrees above $P$. The even letters obey
the same power reduction as in \cite[Lemma~4.5]{Goel26d}.
Hence under a strict deficit $\dim A<2^h$ a retained
word detected by transfer gives exactly the norm count
of Subsection~\ref{nil:plateau:sec}, with at most $h-1$ distinct
letters. If $J^P V=0$ this is already impossible by the
weight bound on these letters and the grouped even powers.
Otherwise apply the estimates on the single module $V$
in Subsections~\ref{nil:str:sec}--\ref{nil:gradedaction:sec} or Theorem~\ref{cup:mid:main}
respectively. In the size tests use $q=\lceil\dim(V)/p\rceil$,
and in the layer tests use $q=d$ by Lemma~\ref{cup:mid:width}.
All these arguments test the simultaneous monomial
annihilators on $V$ and use the chosen representatives
only in the final norm count, which is unchanged here.
No injection of a $V_\beta$ or compatibility of the
maps in different degrees is required.
Transfer is nonzero on $M$ by top truncation.
\end{proof}

\subsection{A bound on active characters in the filtered case}\label{cup:sub_3}

Here $V$ is any finite module over $R$.
Keep $L$ as the span of the augmentation variables.
Suppose $J^{P+q}V=0$ for an integer $1\le q<p$,
$t\ge1$, $W=J^t V\ne0$ and $JW=xW$ for a nonzero $x\in L$.
Let $d=\dim W/xW$ and assume $p-t\ge d+1$.
By Lemma~\ref{nil:str:divide} there is a quotient $\rho:W\to W'$
with commuting divided operators $B_y$ linear in $y\in L$,
such that $B_x=1$ and $\rho(yw)=x B_y\rho(w)$.
Use that construction and write $W'_i$ for their
simultaneous generalized eigenspaces with distinct
characters $\chi_i$ normalized by $\chi_i(x)=1$.
Write $\psi:W'\to W$ for the map
$\rho(w)\mapsto x^{p-t}w$. No grading is assumed. For a positive integer $a$ call $i$ active at $a$ when
$\psi(x^{2a}W'_i)\ne0$, and let $r_a$ be the dimension
of the span of the active characters.

\begin{proposition}\label{cup:dec:prop}
For every integer $a\ge1$,
\[
             a r_a\le 16d+16d(1+\lceil\log_2 d\rceil)\log(dq).
\]
In particular the sum of $a r_a$ over dyadic $a$ is
$O(d\log^3(2dq))$.
\end{proposition}

\begin{proof}
Use the single cyclic input and algebra $T$ of
Lemma~\ref{nil:fgr:rank}, with $f:T\to W$ induced by $\psi$.
Thus $\dim T/xT\le d$, $x^qT=0$ and, for every active
component at $a$, $x^{2a} f(T_i)\ne0$.
Write $F_j$ for the $k[x]$-span of words in $B_y$ of
length at most $j$, including the identity. Then
$x^j f(F_j)=0$ for every $j\ge0$, by evaluating on the
chosen input $\rho(x^t v)$ as in that lemma.

\paragraph{An enlarged filtration.}
Set
\[
          D_j=\sum_{i\ge0}x^i F_{j+i}\qquad(j\ge0).
\]
It satisfies $D_jD_l\subseteq D_{j+l}$,
$xD_{j+1}\subseteq D_j$ and $x^j f(D_j)=0$.
The first two properties hold for its images in any
quotient algebra. In such an image every increment
in dimension is at most $d$. Indeed $D_j$ contains
$xD_{j+1}$, and the dimension of the cokernel of $x$
on $D_{j+1}$ equals its kernel dimension, bounded by
the kernel dimension on the ambient quotient. The latter
equals the dimension modulo $x$, at most $d$.

For an integer $b\ge0$ set
\[
       K_b=\{z\in T:x^b f(zT)=0\},\qquad A(b)=T/K_b .
\]
This is a quotient by an ideal. On each local component put
\[
 n_i(b)=\dim A_i(b),\qquad
 m_i(b)=\dim A_i(b)/xA_i(b).
\]
Since $K_{b+1}=(K_b:x)$ we have
$n_i(b+1)=n_i(b)-m_i(b)$. The induced linear map
$g=x^b f$ on $A(b)$ kills $D_b$ and its kernel
contains no nonzero ideal. Here and below we use $D_j$
also for the image filtration.

\paragraph{Growth measured in the quotient.}
Fix $b$ and a nonempty independent set of characters
with nonzero components in $A(b)$ and $m_i(b)\le s$,
where $s\ge1$ and $4s\le b$. Write $A(b)=S\oplus R'$
as the product of the selected and remaining local factors.
Then
\[
                            \dim S\le 2sd.
\]
Indeed projection of $F_{2s}$ onto $S$ is surjective.
Modulo $x$ each selected local factor has dimension at
most $s$ and its maximal ideal has $s$th power zero.
Use linear independence to find, for each factor,
a $B_y$ of residue one there and zero on the others in
$S$. Its $s$th power isolates this factor modulo $x$,
where words of length at most $s-1$ already span it
by stabilization. Nilpotence of $x$ lifts surjectivity.
There is also a $G\in F_{2s}$ vanishing on $S$ and a unit
on every remaining factor. As in Lemma~\ref{nil:fgr:rank},
choose a quadric vanishing on the selected characters
and nonzero at each other character. This is possible
by extending the selected list to a basis and using a
square outside it or a mixed product inside it, then
avoiding finitely many proper linear subspaces. Take
the $s$th power of its evaluation and correct on $S$
by subtracting a lift in $xF_{2s}$.

Now $D_{2s}$ projects injectively to $R'$. For if
$w\in D_{2s}$ is supported on $S$, then
$w A(b)=w F_{2s}\subset D_{4s}\subset D_b$ by surjectivity.
Hence $g$ kills the ideal it generates, giving $w=0$.
Thus multiplication by $G$ embeds $D_{2s}$ in $D_{4s}$
with zero projection to $S$. The latter space projects
onto $S$, so $\dim S\le\dim D_{4s}-\dim D_{2s}\le2sd$.

\paragraph{Summing over the return maps.}
Take $r_a$ independent active characters, with index
set $I$. For every $a\le b\le2a$ and $i\in I$ we have
$n_i(b)>0$. At each $a\le b<2a$, at most
$8d/a$ indices have $m_i(b)>a/8$, by the total width.
For the rest group by $s/2<m_i(b)\le s$ with $s$ a power
of two. Then $4s\le a$ and the preceding estimate yields
\[
                  \sum_{\text{one group}}\frac{n_i(b)}{m_i(b)}
                            \le 4d.
\]
There are at most $1+\lceil\log_2 d\rceil$ groups.
For every $i\in I$,
\[
       \sum_{b=a}^{2a-1}\frac{m_i(b)}{n_i(b)}
       \le \sum_{b=a}^{2a-1}\log\frac{n_i(b)}{n_i(b+1)}
       \le\log(dq).
\]
If $a r_a>16d$, more than half the indices are in the
small groups at every step. Cauchy--Schwarz over all
these pairs $(b,i)$ gives
\[
       (a r_a/2)^2\le
         4ad(1+\lceil\log_2 d\rceil)r_a\log(dq).
\]
This proves the bound. Activity requires $2a<q$,
which proves the dyadic assertion.
\end{proof}

This estimate controls the characters. In the general
filtered case the number of factors reserved for the
nilpotent parts in Subsection~\ref{nil:fc:sec} still matters.

\subsection{An ungraded test on three consecutive layers}\label{cup:sub_4}

Use the setup and generator algebra $A$ of
Theorem~\ref{cup:mix:main}. Put $V_j=J^j V/J^{j+1}V$
and let $L$ be the span of the chosen augmentation
variables. Consider an integer $P/4\le t\le3P/4$ and
an $x\in L$ inducing isomorphisms
\[
               V_t\xrightarrow{x}V_{t+1}\xrightarrow{x}V_{t+2}.
\]
On $V_t$ define $C_y$ by $x C_y v=yv$ in $V_{t+1}$
for $y\in L$. The operators commute since
$x^2 C_y C_z v=yzv$ in $V_{t+2}$. Write
$N_y$ for $C_y$ minus its scalar on each simultaneous
generalized eigenspace. These form a linear family
of commuting nilpotents.

\begin{theorem}\label{cup:niltest}
Suppose transfer is nonzero on $A$. Along any sequence
of such data with $p\to\infty$, put $d=\dim V_t$ and
assume
\[
               d=o\big(p/(\log p)^3\big).
\]
Suppose that on a subspace $H\subseteq L$ of codimension
$c$ every product of $s\ge1$ of the $N_y$ vanishes,
with $cd=o(p)$ and $sd\le P/8$. Then $\dim A\ge 2^h$
eventually. No grading on $V$ is required.
In particular one may use $c=0$ if, whenever $d>0$,
all the simultaneous generalized eigenspaces have
dimension at most $P/(8d)$.
\end{theorem}

\begin{proof}
If the conclusion fails on a subsequence then
$J^P V\ne0$ there by the representative argument of
Theorem~\ref{cup:mix:main}, so $d\ge1$. Work on this
subsequence and ignore finitely many terms.
By Lemma~\ref{cup:mid:width}, $J^{P+d}V=0$.
Take $q=d$ and $W=J^t V$. Since $xV_t=V_{t+1}$,
nilpotence gives $JW=xW$. Now $W/xW=V_t$ and
$P-t\ge d+1$. Apply Lemma~\ref{nil:str:divide} with this $x$.

The surjection $W/xW\to W'/xW'$ intertwines $C_y$
with the reduction of $B_y$. Indeed for $w\in W$ take
$w'\in W$ lifting $C_y(w\bmod xW)$. Then
$yw-xw'\in x^2 W$. In the polynomial lifts of that
lemma the matrix dividing $y$ by $x$ sends a lift of $w$
to one representing $w'$ modulo $xW+\ker(x|_W)$.
The kernel of $\rho$ contains $\ker(x|_W)$, as required.
Hence the same nilpotent product test works modulo $x$
on each component of $W'$, since the generalized
eigenspace decomposition passes to the quotient.

For $a=0$ intersect $H$ with the kernels of all the
characters on $W'$. For positive dyadic $a\le d$ use
only the characters active at $a$. Denote the resulting
subspaces by $H_a$, and their codimensions by $c_a$.
They form an increasing flag. Proposition~\ref{cup:dec:prop}
gives
\[
        c_0\le c+d,\qquad
        \sum_a a c_a\le 2dc+O(d\log^3(2d))=o(p),
\]
where the sum is over positive dyadic $a\le d$.

In a basis adapted to this flag, take a product of
$l\ge P$ variables containing at least $sd$ factors
in $H_a$, requiring $l\ge p+2a$ when $a>0$.
Reserve these factors and use $t$ others to reach $W$,
possible since $t+sd\le P$. Apply the divided operators
and then $\psi_{l-t}$ of Lemma~\ref{nil:str:divide}.
For $a>0$ the latter map kills the inactive components.
On each counted component the reserved operators in
groups of $s$ give $d$ gains of a factor $x$, since
their scalar parts vanish and each group acts by zero
modulo $x$. This suffices since $x^{l-t+d}W=0$.
Thus the product kills $V$.

The simultaneous representatives in Theorem~\ref{cup:mix:main}
and the norm count of Subsection~\ref{nil:fc:sec} now apply.
Explicitly write $e$ for the excess over $hP$ in the
total assigned degree and $w_i$ for the positive part
of the excess over $P$ in slot $i$. Then $0\le w_i\le d$,
and $P+e\le\sum_i w_i$ since there are at most $h-1$
slots. Count slots with $w_i>0$ by $k_0$ and those with
$w_i\ge2a+2$ by $k_a$. A counted slot needs at least
$p-sd$ factors outside $H_a$, including at $a=0$.
Therefore
\[
 \begin{split}
   (p-sd)(P+e)
    &\le (p-sd)(3k_0+4\sum_a a k_a)\\
    &\le (3c_0+4\sum_a a c_a)P+(6+16d)e .
 \end{split}
\]
Both coefficients on the right are $o(p)$, a
contradiction. The final specialization follows by
simultaneous strict triangularity of the nilpotent
parts on each component.
\end{proof}

\subsection{An equivariant projection in cyclic cohomology}\label{cup:pw:alg}

Work over $k=\mathbb F_p$ for an odd prime $p$, and put $P=p-1$.
Let $E=k^h$ act by translations on functions $E\to k$,
with $(g f)(a)=f(a-g)$. For $0\le s\le P$ let $L=L_s$
be the space of polynomial functions of total degree at most $s$.
Use the monomials $m_A$ of multi-degree $A$, $|A|\le s$.
Let $Z$ be cyclic of order $p$ acting by rotation on
$U=L^{\otimes p}$, commuting with the diagonal action of $E$.
Multiplication of functions gives an $E$-map
\[
               \mu: U^Z\longrightarrow L .
\]
Indeed the fixed orbit basis consists of $m_A^{\otimes p}$
and the sums of the nonconstant orbits of tensor monomials.
The first map to $m_A$ and the others to zero.

Use a free resolution $B$ of $k$ over $kZ$ as specified below.
Write $T^j=\operatorname{Hom}_{kZ}(B_j,U)$ for $j\ge0$,
with the differential given by precomposition.
For a free resolution $D$ of $k$ over $kE$ put
$I^j=\operatorname{Hom}_k(D_j,L)$ with diagonal action
and the same differential convention. The augmentation gives
a quasi-isomorphism $L\to I$.

\begin{proposition}\label{cup:pw:split}
There is an $E$-linear cochain map $T\to I$ inducing $\mu$
on $H^0$, for the resolutions below.
\end{proposition}

\paragraph{Resolutions.}
For a cyclic generator $\sigma$ use
\[
         z=\log(\sigma)=\sum_{u=1}^{P}(-1)^{u+1}
                                 (\sigma-1)^u/u .
\]
It generates the augmentation ideal, $z^P$ is the norm,
and $\sigma\mapsto\sigma^c$ carries $z$ to $cz$ for
$c\in k^\times$, by the truncated logarithm identity in
degrees below $p$. Use the rank-one free cyclic resolution with
a chosen basis vector in each degree and differentials $z$
out of odd degrees and $z^P$ out of positive even degrees.
Exactness follows from $kZ=k[z]/(z^p)$.
Take this for $B$ and tensor the analogous resolutions
of the coordinate cyclic groups for $D$. Denote the basis
of $D_r$ by $b_\alpha$, $|\alpha|=r$.
Define the cost vector
\[
            \lambda_i(\alpha)=p\lfloor\alpha_i/2\rfloor
                                      +(\alpha_i\bmod 2).
\]
A term of $\partial b_\alpha$ in position $\alpha-\mathbf e_i$
has coefficient, up to sign, the corresponding power of
$z_i=\log(g_i)$ of exponent
$\lambda_i(\alpha)-\lambda_i(\alpha-\mathbf e_i)$.

The group $k^\times$ acts on $Z$ by the indicated automorphisms,
on $U$ by permuting the slots indexed by $k$ via $a\mapsto ca$,
and on $B_j$ semilinearly by multiplying the generator by
$c^{\lceil j/2\rceil}$. These actions are compatible with
rotation and the differential, since $c^P=1$.
In $T^j=U$ by evaluation they give the slot permutation times
$c^{-\lceil j/2\rceil}$. For $j>0$,
$H^j(T)$ has representatives $m_A^{\otimes p}$ forming a basis,
since the other orbits are free $kZ$-modules.
In particular $k^\times$ acts on $H^j(T)$ by the single character
$c^{-\lceil j/2\rceil}$. Let it act trivially on $D$ and $L$.

\begin{proof}[Proof of Proposition~\ref{cup:pw:split}]
Build the map in degrees $r\ge0$ as invariant components
\[
       f_r\in\operatorname{Hom}_{kE}
               (D_r,\operatorname{Hom}_k(T^r,L)),
       \qquad f_r\,d_T=\partial^* f_{r-1}\quad(r\ge1).
\]
Here the adjoint map $T^r\to I^r$ evaluates $f_r$ on the
$D_r$ input first, and invariance refers to $k^\times$.
On the basis of $D_0$ use for $f_0$ the map sending pure
$m_A^{\otimes p}$ to $m_A$ and every mixed tensor monomial
to zero. It restricts to $\mu$ on $U^Z$, so the map on
$H^0$ has the stated value.

For the induction impose the following bound. For an input
tensor of total multi-degree $H$ (sum over the $p$ slots),
an output monomial $m_Q$ of $f_r(b_\alpha)$ can occur only if
\begin{equation}\label{cup:pw:strong}
                       H-p Q\ \ge\ \lambda(\alpha)
\end{equation}
coordinatewise. It holds at $r=0$. Each $g_i-1$ acting
on $\operatorname{Hom}_k(T^j,L)$ increases the lower bound
in coordinate $i$ by at least one. In fact, in
$g_i f(g_i^{-1}u)-f(u)$ the unchanged term cancels.
The translation either lowers the input degree before
applying $f$, or lowers an output degree afterwards.
The same bound holds for $z_i$. Thus
$\partial^* f_{r-1}$ satisfies \eqref{cup:pw:strong} at $r$.

The right side vanishes on boundaries by the preceding
cochain equations. It must vanish on cycles in order to
factor through $d_T$. At $r=1$ this follows from
$E$-linearity of $\mu$ on $U^Z$. For $1<r<2P$ it follows
from the nontrivial character on $H^{r-1}(T)$.
Whenever it vanishes on cycles we obtain $f_r(b_\alpha)$
on the image of $d_T$ and extend linearly to $T^r$.
This can be done separately at each $H$ since $d_T$
preserves that multi-degree. Average over $k^\times$
to retain invariance, and extend from the free generators
$kE$-linearly. These choices preserve the bound.

For $r\ge2P$ it suffices to check an input $m_A^{\otimes p}$.
Even the weaker bound
\begin{equation}\label{cup:pw:weak}
                         H-Q\ \ge\ \lambda(\alpha)
\end{equation}
would require $pA_i\ge\lambda_i(\alpha)$ for each $i$, hence
$A_i\ge\lceil\alpha_i/2\rceil$. Thus $r\le 2s$.
For $s<P$ this finishes the induction. At $s=P$, $r=2P$,
we must have $|A|=P$ and $\alpha=2A$. The output is constant.

\paragraph{Endpoint correction.}
Still at $r=2P$, correct $f_{r-1}$ by a map vanishing on
boundaries. For each $A$ of total degree $P$ choose one $i$
with $A_i>0$. In position $\beta=2A-\mathbf e_i$ send
$m_A^{\otimes p}$ to a multiple of $m_{P\mathbf e_i}$,
and use zero on the other tensor monomials for this correction.
This kills boundaries since pure tensor positions are trivial
$Z$-summands. It is invariant since $\lceil(r-1)/2\rceil=P$.
It satisfies \eqref{cup:pw:weak}, since
$\lambda(\beta)=pA-P\mathbf e_i$.

On pure inputs the horizontal differential of this correction
acts only on the output. Indeed the coefficient functional
of $m_A^{\otimes p}$ is $E$-invariant since each slot has
degree at most $P=|A|$. The other coordinates act trivially
on $m_{P\mathbf e_i}$, and $z_i^P$ acts by the nonzero
constant $\sum_{a\in k}a^P=-1$. Thus in position $2A$
we can cancel exactly the remaining constant, with the
tensor differential sign absorbed into the multiple.
There is no effect on other positions or pure inputs.
The preceding equation for $f_{r-1}$ remains satisfied.
Continue the induction at $r$ and above with
\eqref{cup:pw:weak}, preserved by the same translation argument.
No further obstruction is possible since $r>2s$ in every
subsequent step.
\end{proof}

\subsection{Powers of classes on a cover}\label{cup:pw:top}

Suppose $X$ is a finite free $E$-CW complex. As in
\cite[Subsection~4.3]{Goel26d}, write $J$ for the augmentation ideal
in $kE$, and $F_s M$ for the subspace of ordinary cohomology
$M=H^*(X;k)$ admitting cocycle representatives killed by
$J^{s+1}$. One may compute this using unnormalized singular
chains $C_*$ over $k$. Indeed the equivariant comparison with
cellular chains is a homotopy equivalence, since both complexes
are bounded below and free. The degenerate subcomplex can also
be removed by the natural normalization equivalence.

\begin{theorem}\label{cup:pw:power}
For $0\le s\le p-1$, if $v\in F_s M$ is homogeneous
of even degree then $v^p\in F_s M$. The same holds after
extension of the prime field.
\end{theorem}

\begin{proof}
Over $k=\mathbb F_p$ a representative $u:C_n\to k$
of $v$ killed by $J^{s+1}$ gives an equivariant cocycle
\[
         w:C_n\longrightarrow L_s,\qquad
         w(c)(a)=u((-a)c).
\]
Indeed a function on $E$ is killed by $J^{s+1}$ exactly
when its polynomial degree is at most $s$. Write the function
uniquely with each exponent at most $P$. Finite differences
lower degree. Conversely, for a top monomial of multi-degree
$A$ the corresponding iterated difference of order $|A|$
gives a nonzero constant, since every $A_i!$ is a unit
and all other terms vanish. The orbit function above is
annihilated since $u$ is. Conversely evaluation at zero
of any equivariant cocycle with values in $L_s$ gives a
cocycle killed by $J^{s+1}$.

Use a $Z$-equivariant higher diagonal
\[
                  \Delta:B_*\otimes C_*\longrightarrow
                                      C_*^{\otimes p},
\]
natural in $X$ and thus $E$-equivariant, with $Z$ acting
trivially on $C_*$ on the left and by signed permutation on
the right. At the chosen generator of $B_0$ take the iterated
Alexander--Whitney diagonal. For existence, induct on total
degree, with the values at $B_0$ already specified. For each
positive $B$-degree take the chosen generator and the identity
simplex of a standard simplex. The prescribed image of the
boundary is a cycle in the tensor chains of that simplex.
It bounds by contractibility, including in degree zero by
the augmentation, since the degree-one differential of $B$
has augmentation zero. Pick a filling, push it along all
singular simplices and extend $kZ$-linearly. This constructs
the required natural map on unnormalized chains.

Apply $w^{\otimes p}$ to this diagonal, viewing $w$ as a chain
map to $L_s$ concentrated in degree $n$. Since $n$ is even,
the $Z$-action there uses the ordinary permutation.
The result is a cocycle of total degree $pn$ in
$\operatorname{Hom}_{kE}(C_*,T^\bullet)$ by the tensor--Hom
adjunction. Here the total differential is given by the
coefficient differential and the chain boundary with sign
$(-1)^j$ in coefficient degree $j$. Apply
Proposition~\ref{cup:pw:split} to get a cocycle with values in $I$.
The map
\[
           \operatorname{Hom}_{kE}(C_*,L_s)\longrightarrow
           \operatorname{Tot}\operatorname{Hom}_{kE}(C_*,I^\bullet)
\]
is a quasi-isomorphism by freeness of each $C_i$ and the
first-quadrant column filtration. Thus the result has a
representative with coefficients in $L_s$.

Forget equivariance and evaluate $I^0$ on $b_0\in D_0$,
using zero on higher terms. This is a cochain retraction
of $L_s\to I$. Evaluating further at $0\in E$ after $f_0$
extracts precisely the coefficient of $1^{\otimes p}$,
the tensor of constant monomials. On the diagonal this
gives the ordinary cup power of $w(-)(0)=u$ by the chosen
degree-zero component of $\Delta$. The representative
with coefficients in $L_s$ therefore gives a representative
of $v^p$ of weight at most $s$. Finally the filtration
commutes with extension of scalars by the finite cellular
model, and powers of sums of even classes are additive
in characteristic $p$.
\end{proof}

\subsection{Counting repeated letters}\label{cup:pw:count}

Return to $k=\overline{\mathbb F}_p$ and assume $X$ connected,
$h\ge1$. For an integer $1\le a\le P$ define
\[
        u(a)=\left\lfloor \frac{P\log_2(a+1)}a\right\rfloor ,
        \qquad
        u_0(a)=\min_{1\le j\le a}
               \left\lfloor\frac{P\lfloor\log_2(j+1)\rfloor}j\right\rfloor .
\]
In particular $u(P)=\lfloor\log_2 p\rfloor$. Also
$u_0(P)\ge\max(1,\lfloor\log_2 p\rfloor-1)$.
Indeed, with $l=\lfloor\log_2 p\rfloor$, if
$\lfloor\log_2(j+1)\rfloor\ge l-1$ the claim follows
from $j\le P$. Otherwise $m=\lfloor\log_2(j+1)\rfloor$
satisfies $1\le m\le l-2$ and
\[
   \frac{j}m\le\frac{2^{m+1}-2}{m}
           \le\frac{2^l-2}{l-1}\le\frac{P}{l-1}.
\]
The middle inequality follows by summing the increasing powers
of two and taking averages. The lower bound one is automatic.

For $u$ as above, allow as even letters all homogeneous
positive even $v\in F_{u(a)}M$ for any $1\le a\le P$,
requiring $v^{a+1}=0$ if $a<P$. Define the list for $u_0$
in the same way. For instance an even square-zero class
of weight $P$ is allowed in either list.

\begin{theorem}\label{cup:pw:concl}
Let $A$ be the unital algebra generated by the list for $u$
together with all odd classes of weight at most $P$. Then
\[
              A\subseteq F_{\lfloor P\log_2\dim A\rfloor} M .
\]
In particular if transfer is nonzero on $A$ then $\dim A\ge2^h$.
This applies if $A=M$.

For the family of odd lifts in Theorem~\ref{cup:mix:main},
replace the positive even generators there by the list for $u_0$.
All conclusions of that theorem and Theorem~\ref{cup:niltest}
hold for the resulting algebra, with transfer tested on it.
\end{theorem}

\begin{proof}
Choose a homogeneous basis of the linear span of the allowed
letters from among those letters, fixing one witness $a$ for
each even basis letter. In the second assertion use the same
choice of odd basis as in Theorem~\ref{cup:mix:main}.
Every even $p$th power lies in the span of the even letters.
Indeed letters with $a<P$ have zero $p$th power and
Theorem~\ref{cup:pw:power} applies to those with $a=P$.
Use the length filtration and lexicographic retention of
\cite[Theorem~4.4]{Goel26d}. The retained monomials form a basis
closed under divisors. An even exponent $j$ is at most its
witness $a$, including $a=P$ by the reduction of $p$th powers.

For the first assertion the combined weight of $j$ repetitions
is at most $j u(a)\le P\log_2(j+1)$, by concavity of the logarithm.
For $b$ odd letters and positive even exponents $j_i$ there
are $2^b\prod_i(j_i+1)$ divisors. The bound follows by
multiplicativity. Nonzero transfer requires weight $hP$,
and transfer on all of $M$ is nonzero as recalled in
\cite[Theorem~4.4]{Goel26d}.

For the second assertion, under a deficit we have
\[
             b+\sum_i\lfloor\log_2(j_i+1)\rfloor\le h-1 .
\]
Use separate slots for all even occurrences in a retained
word detected by transfer. In a surviving term of the diagonal
norm they each receive degree at most $u_0(a)\le P$.
All occurrences of the same letter receive together at most
$P\lfloor\log_2(j_i+1)\rfloor$ by definition.
Thus the sum of the positive excesses over $P$ in the odd
slots is at least $P+e$, where $e$ is the excess of the
total assigned degree over $hP$. This is exactly the inequality
needed in the filtered and graded counts of Subsections~\ref{nil:fc:sec}--\ref{nil:gradedaction:sec}
and Theorem~\ref{cup:niltest}. The restrictions on high odd slots
are unchanged, and the nonlinear terms still use at most $2e$
assigned factors. If all odd weights are at most $P$ the lower
bound on positive excesses itself is impossible.
\end{proof}

\begin{corollary}\label{cup:pw:rigid}
Let $A$ be the algebra for $u$ in Theorem~\ref{cup:pw:concl}.
If transfer is nonzero on $A$ and $\dim A=2^h$, then
$A$ is a tensor product of an exterior algebra on $b$
odd generators and truncated polynomial algebras on
positive even generators $v_i$. Their truncation
exponents are powers $2^{t_i}<p$, with $t_i\ge1$ and
$b+\sum_i t_i=h$. Moreover
\[
                  (2^{t_i}-1)\mid P t_i.
\]
Give each odd generator cost $P$ and each $v_i$ cost
$P t_i/(2^{t_i}-1)$. Then $A\cap F_j M$ is spanned by
the monomials of total cost at most $j$.
For a separate specialization, let $A'$ be generated by
all positive even classes in $F_{\lfloor\log_2 p\rfloor}M$
and all odd classes in $F_PM$. If transfer is nonzero on
$A'$ then $\dim A'\ge2^h$, and equality forces $A'$ to
be exterior on $h$ odd generators with trivial action.
\end{corollary}
\begin{proof}
The argument works also for the smaller list in the
last assertion by assigning every even letter witness
$P$, since its span is still closed under $p$th powers.
Take a retained word detected by transfer. Its weight
is $hP$, so equality holds at every step of the divisor
and weight estimates in Theorem~\ref{cup:pw:concl}. Its
divisors form the entire basis. Each positive even
exponent $j_i$ satisfies $j_i+1=2^{t_i}$ and
$j_i u(a_i)=P t_i$. Strict decrease of
$\log_2(1+x)/x$ on $x>0$ gives $a_i=j_i$, hence
$a_i<P$ since $p$ is odd. Thus the actual truncation
relations hold, and there are no other relations by
the basis count. With only witness $P$ there can be
no even generator.

For the filtration claim, take a term of maximum cost in
a nonzero linear combination and multiply by its complement
in the detected word. Any other term either vanishes by a
truncation or has strictly smaller cost than the selected
term, since a surviving exponent vector must be
coordinatewise at most the selected one. The resulting
product has nonzero transfer. Multiplicativity now
bounds the weight of the linear combination below by
that maximum, and the reverse bound already holds.
In the exterior case $F_{P-1}M$ intersects the algebra
only in constants. The augmentation ideal lowers weight
and preserves degree. It sends each odd generator into
the odd list or zero, hence kills it.
\end{proof}

\section{Steenrod operations on the augmentation filtration}\label{sec:stn}
\subsection{Reduced powers on filtered cohomology}\label{stn:sub_1}
Let $p$ be an odd prime, $k=\mathbb F_p$, $E=(\mathbb Z/p)^h$,
$h\ge1$, and $X$ a finite free $E$-CW complex. Write $P=p-1$,
$N=hP$ and let $J$ be the augmentation ideal of $kE$.
For nonnegative integers $s$, on ordinary cohomology $M=H^*(X;k)$ let $F_sM$ denote
classes admitting cocycle representatives killed by $J^{s+1}$.
Membership in $F_s M$ means weight at most $s$.
The weight of a class is the least such nonnegative index.
Use either cellular or normalized singular cochains, as in
Subsection~\ref{cup:pw:top}.

\begin{theorem}\label{stn:stmt_1}
For integers $0\le s\le P$ and $i\ge0$,
$\mathcal P^i(F_s M)\subseteq F_s M$.
\end{theorem}
\begin{proof}
Use the notation of Subsections~\ref{cup:pw:alg}--\ref{cup:pw:top} for the cyclic
group $Z$, its logarithmic resolution $B$, polynomial
functions $L_s$, their tensor power $U$, the complex
$T^r=\operatorname{Hom}_{kZ}(B_r,U)$ and the resolution
$L_s\to I$. In generator coordinates the differentials
of $T$ alternate between $z=\log(\sigma)$ and its $P$th
power, the norm.

Let $f:T\to I$ be the cochain map constructed in
Proposition~\ref{cup:pw:split}. On the free generator of the
zeroth term of the group resolution of $E$, $f_0$ sends
each pure tensor of a basis monomial to that monomial
and mixed monomial tensors to zero. Thus $f_0$ kills
the norm image, including on all translates of the free
generator since the norm commutes with $E$. In fact
the norm kills pure tensors and mixed orbit sums have
no pure coefficient.
For any even $j\ge0$ we therefore have an $E$-linear
cochain map
\[
        T\longrightarrow I[-j],\qquad
        T^{j+r}\longrightarrow I^r,\quad r\ge0,
\]
given by $f_r$ in generator coordinates and zero below
degree $j$. Two-periodicity checks every equation except
the incoming differential in degree $j$, just treated.

For a class of degree $n$ we may assume $2i\le n$ by
instability. Take $j=(n-2i)P$, which is even, and a
normalized cocycle $u$ representing the class with the
required annihilator. Use its orbit cocycle
$w(c)(a)=u((-a)c)$ with values in $L_s$.
Write $C_*$ for normalized singular chains.
We use the cyclic diagonal of May
\cite[Definitions 1.2 and 7.5, \S8]{May}
on the standard resolution with odd differential
$\sigma-1$ and positive even differential the norm.
Precompose on the resolution factor by the chain
isomorphism from $B$ multiplying the odd generators by
the unit given by the polynomial quotient $z/(\sigma-1)$
with constant term one and fixing
the even generators. Indeed the norm times that unit
is the norm. This gives a natural higher diagonal
$B\otimes C_*\to C_*^{\otimes p}$.

Apply $w^{\otimes p}$ as in Theorem~\ref{cup:pw:power}.
Even when $n$ is odd, a $p$-cycle acts on the degree-$n$
tensor by the ordinary permutation because $p$ is odd.
The resulting total cocycle has degree $pn$.
Apply the shifted projection above and use
\[
 \operatorname{Hom}_{kE}(C_*,L_s)
     \longrightarrow
 \operatorname{Tot}\operatorname{Hom}_{kE}(C_*,I^\bullet),
\]
a quasi-isomorphism by freeness and the first-quadrant
filtration. We obtain a class with coefficients in $L_s$
in degree $pn-j$. Forget equivariance and evaluate on the
zeroth free generator, then at zero in $E$, as in
Theorem~\ref{cup:pw:power}. This extracts the coefficient of
$1^{\otimes p}$ from the component in resolution degree
$j$, so the ordinary class is represented, up to sign, by
$u^{\otimes p}$ applied to May's diagonal on the generator
in degree $j$. The signs from dualizing are constant on
the contributing bidegree. This is $D_j$ up to sign by
\cite[Definition 2.2 and Definition 7.5(3)]{May}.
By \cite[\S5, (2), p.~182, and \S8, pp.~199--200]{May}
the desired reduced power is a nonzero scalar multiple
of this operation. Evaluation of an equivariant cocycle
with coefficients in $L_s$ has weight at most $s$, proving
the assertion.
\end{proof}

\subsection{The Bockstein}\label{stn:sub_2}
Write $\beta$ for the ordinary mod-$p$ Bockstein induced by
the coefficient sequence with middle term $\mathbb Z/p^2$.

\begin{theorem}\label{stn:stmt_2}
For each $0\le s\le N$ the least nonnegative integer $b_s$
such that $\beta(F_s M)\subseteq F_{b_s}M$ for every
finite free $E$-CW complex is
\[
     b_0=0,\qquad
     b_s=\min(N-1,s+P-1)\quad(1\le s<N),\qquad
     b_N=N .
\]
Connected examples suffice for sharpness.
\end{theorem}

\begin{proof}
Choose a group basis $g_i$, variables $x_i=g_i-1$,
and free cellular cochain bases. In each term over $k$,
annihilation by $J^{s+1}$ means membership in $J^{N-s}$,
by taking complementary monomials in
$k[x_1,\ldots,x_h]/(x_1^p,\ldots,x_h^p)$.
Weight zero consists of pullbacks from $X/E$ since
invariant cellular cochains descend. It is preserved by
naturality. For $1\le s<N$ lift a cocycle of this weight
bound to the same monomials over $\mathbb Z/p^2$, all
of degree at least $N-s$. Apply the coboundary over
$\mathbb Z/p^2$, whose entries we also expand in monomials
with exponents at most $P$. This is a basis by the
unitriangular change from the group elements. Reduce by
\[
            x_i^p=-\sum_{j=1}^{P}\binom pj x_i^j .
\]
Each reduction costs at most $P$ in total degree and
introduces a factor $p$, so two reductions give zero.
A term needing a reduction had degree at least $N-s+1$
because a variable from the matrix was needed.
The resulting cochain is divisible by $p$. After dividing
by $p$ and reducing modulo $p$ it has degree at least
$\max(1,N-s+1-P)$ in every monomial, proving the bound.
The last case is automatic.

\paragraph{Cellular models.}
For any integral group ring matrix we can prescribe it as
the cochain differential between degrees $n$ and $n+1$
with $n\ge3$, with no differential entering or leaving
this two-term part. Start with a connected free Cayley
graph for the chosen generators and attach free orbits of
$n$-spheres at its vertices. For each representative of
an $(n+1)$-cell orbit choose the required cellular boundary
by summing maps to the indicated spheres with their
integer degrees, using paths in the graph to change
basepoint. These maps exist by addition in $\pi_n$ and
have the indicated cellular degrees by projection after
collapsing the graph. Extend by translation, choosing the
boundary matrix to be the transpose with group elements
inverted to realize the prescribed cochain matrix.
Use no higher cells. All cochain bases are compatible
with coefficient change.

For $s=N$ take the one-entry matrix $p$ and class of $1$.
Its Bockstein is represented by $1$ with no nonzero
boundaries modulo $p$. For $h=1$ and $1\le s<P$ take
the one-entry matrix $x_1^2$ and cocycle $x_1^{P-1}$.
It has weight one and the Bockstein is $-x_1$ modulo
$(x_1^2)$ by the displayed reduction, of weight $P-1$.

Now let $h\ge2$ and $1\le s\le(h-1)P$. Write
$x=x_1$, $y=x_2$, and take
\[
        d=\begin{pmatrix}x&0\\ y&-x\end{pmatrix}.
\]
Choose $1\le r\le P$ and a monomial $v$ in the remaining
$h-2$ variables of degree $(h-2)P-(s-r)$, possible by
taking $r=\min(s,P)$. All exponents are at most $P$.
Use the cocycle
\[
             u=(x^P y^{P-r}v,\ x^{P-1}y^{P-r+1}v)^t .
\]
Its weight is $s$ and its integral coboundary is
$(x^p y^{P-r}v,0)^t$. The term of lowest degree after
division by $p$ and reduction modulo $p$ is
$(-x y^{P-r}v,0)^t$ in degree $N-s+1-P$.
It cannot be a boundary. Otherwise $xA=-x y^{P-r}v$
would force $A=-y^{P-r}v$ modulo $(x^P)$, while
$yA=xB$ would force $y^{P-r+1}v=0$ modulo $x$,
which is false. Since the differential is homogeneous
of degree one, adding a boundary cannot cancel this part.
The Bockstein therefore has weight $s+P-1$.
At $s=(h-1)P$ this reaches $N-1$, so the same example
works for every larger $s<N$ by inclusion.
\end{proof}

\subsection{Sharpness for the reduced powers and their Bocksteins}\label{stn:sub_3}
\begin{corollary}\label{stn:stmt_3}
For integers $0\le s\le P$ and $i\ge0$ the optimal uniform
output weights on $F_sM$ of $\mathcal P^i$ and
$\beta\mathcal P^i$ are respectively $s$ and $b_s$.
Optimal means the least nonnegative filtration index valid
for all such spaces. Connected examples suffice.
\end{corollary}
\begin{proof}
The upper bounds follow from the preceding estimates.
For the first lower bound use a connected free graph as
above with one free orbit of $n$-spheres attached, $n\ge3$.
Here $H^n$ is a free module of rank one and any monomial
of degree $N-s$ gives a class $u$ of weight exactly $s$.
For the second take the example for $\beta$ (if $s=0$
the nonnegative bound is already optimal).

In either case take the product of the example with
$\mathbb{CP}^{pi}$ with trivial $E$-action. Use the cross product and projective
space calculation of \cite[Theorems 3.15 and 3.19]{ATbook}.
Let $z$ be
the degree-two generator if $i>0$ and interpret $z^0$
as the unit for $i=0$. The external product $u\times z^i$
has weight at most $s$. By the Cartan formula
\cite[Theorem 7.9]{May}, the component of its $i$th reduced
power at $z^{pi}$ is $u\times z^{pi}$, since
$\mathcal P^i(z^i)=z^{pi}$. All other terms have smaller
projective degree. The Bockstein kills each projective
power, which has an integral lift. Thus applying it gives
top component $\beta(u)\times z^{pi}$. Extracting the
top component cannot increase weight, by the equivariant
cellular product decomposition with trivial action on the
second factor. This proves both lower bounds.
\end{proof}

\subsection{A stable subspace from cyclic quotients}\label{stn:sub_4}
For the orbit map $q:X\to Y=X/E$ let $(Y',X)$
be its mapping cylinder pair and $\delta$ the connecting
map. For a nonzero linear character $\ell:E\to k$
put $X_\ell=X/\ker\ell$ and write $(Y'_\ell,X_\ell)$
for the mapping cylinder pair of $X_\ell\to Y$. There are
natural maps of pairs $(Y',X)\to(Y'_\ell,X_\ell)$.
For any basis $\mathcal L$ of the linear characters define
\[
  S_{\mathcal L}=\delta^{-1}\left(
    \sum_{\ell\in\mathcal L}\operatorname{im}
     \big(H^*(Y'_\ell,X_\ell;k)\to H^*(Y',X;k)\big)\right).
\]

\begin{theorem}\label{stn:stmt_4}
The subspace $S_{\mathcal L}$ is stable under every reduced
power and the Bockstein, and
\[
                F_1 M\subseteq S_{\mathcal L}\subseteq F_P M .
\]
Consequently the entire Steenrod module generated by $F_1M$
is in $F_P M$.
\end{theorem}
\begin{proof}
Stability follows by additivity, naturality and compatibility
with the connecting map up to sign
\cite[Theorem 7.9 and \S8]{May}.
To see the first inclusion choose the functions $f_i$
of \cite[Lemma~4.5, proof]{Goel26d} using this character basis.
Each descends to the corresponding $X_\ell$, and the
cochain $e_i$ on $Y$ is the same one for that cyclic
cover. The resulting relative class $\epsilon_i$ therefore
comes from its pair, by taking the extension of the function
there and pulling it back. The expression for $\delta$
in that proof gives the inclusion since all the pair maps
are over $Y$. The same calculation works in degree zero
as well. Indeed the cocycle differences are invariant
and give the coefficients by the identical character
expansion on singular cochains.

For the second inclusion let $u$ be an ordinary cocycle
on $X$ whose connecting class belongs to the sum. Use
singular cochains to represent the corresponding relative
classes on each cyclic pair by cocycles $a_\ell$.
Write $r_\ell:Y'_\ell\to Y$ for the retraction, and
$i_\ell:Y\to Y'_\ell$ for the inclusion.
Choose cochains $b_\ell$ on $Y'_\ell$ with
\[
         a_\ell=r_\ell^*i_\ell^*a_\ell+d b_\ell
\]
in absolute cochains, possible by the deformation retraction.
The sum of the $i_\ell^*a_\ell$ is exact on $Y$ because
the absolute image of $\delta[u]$ is zero. Write that
sum as $d c$. Thus the pulled back sum of the $a_\ell$
is the coboundary of the sum of the pulled back $b_\ell$
and the pullback of $c$ on $Y'$. Restricting this primitive
to $X$ gives a cocycle with the same connecting class as
$u$. By exactness we can add a pullback from $Y$ to recover
$[u]$. Each summand of the resulting representative comes
from $X_\ell$ or $Y$, so is killed by $J^p$ since the
augmentation ideal for a cyclic quotient has $p$th power
zero. This proves the assertion.
\end{proof}

\begin{corollary}\label{stn:stmt_5}
Assume $X$ connected and nonempty. If $M$ is generated
as an algebra by the odd part of $S_{\mathcal L}$ and
positive even classes of weight at most $\lfloor\log_2 p\rfloor$,
then $\dim M\ge2^h$, and equality forces an exterior algebra
on $h$ odd letters with trivial $E$-action. One may replace that
odd part by the odd part of the Steenrod module generated by
classes of weight at most one.
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cup:pw:rigid} with the smaller even list
after extension to the algebraic closure.
The filtration extends by the finite cellular model and
the dimension is unchanged. In the equality case, a basis
of the odd indecomposables can be lifted over the prime
field. The lifts generate by nilpotence of the positive
ideal. Dimension then identifies their exterior algebra
with $M$, and triviality of the $E$-action descends.
\end{proof}

\subsection{A stable filtration from coordinate quotients}\label{stn:cube:sec}
Let $k=\mathbb F_p$, $E=k^h$ and $X$ be a finite free $E$-CW
complex, with cellular cochains $C$ and ordinary cohomology $M$.
Choose linear coordinates on $E$. For $D\subseteq\{1,\ldots,h\}$
let $K_D$ be the subgroup on which the coordinates in $D$ vanish.
Write $C_D\subseteq C$ for the cochain pullback from $X/K_D$.
Given any nonempty family $\mathcal D$ of coordinate subsets, set
\[
   C_{\mathcal D}=\sum_{D\in\mathcal D}C_D,\qquad
   S_{\mathcal D}=\operatorname{im}\big(H^*(C_{\mathcal D})\to M\big).
\]
For fixed coordinates these subspaces increase as we enlarge
the family or enlarge each of its sets.
The sum is taken before cohomology. In particular the individual
summands of a representative need not be cocycles.

\begin{theorem}\label{stn:cube:main}
The space $S_{\mathcal D}$ is stable under all additive stable
mod-$p$ cohomology operations. For $\mathcal D_s$ the family
of all $s$-element subsets with $0\le s\le h$ one has
\[
                 F_sM\subseteq S_{\mathcal D_s}
                                \subseteq F_{s(p-1)}M .
\]
In particular the whole Steenrod module generated by $F_sM$
lies in $F_{\min(s,h)(p-1)}M$ for every integer $s\ge0$.
\end{theorem}

\begin{proof}
The empty space has zero cohomology, so assume $X$ nonempty.
In a cell orbit identify the cells with $E$ by choosing a lift.
A basis of cochains on the orbit consists of the monomial functions
on $E$ with each exponent between $0$ and $p-1$.
The subspace pulled back from $X/K_D$ has basis the monomials
using only coordinates in $D$. Thus intersections of such
subcomplexes are exactly the subcomplexes for the intersections
of their coordinate sets. Since $J^{s+1}$ annihilates exactly
functions of total degree at most $s$ by the finite difference
argument of the proof of Theorem~\ref{cup:pw:power}, each such function
uses at most $s$ coordinates in each monomial. Conversely the
monomials using at most $s$ coordinates have total degree
at most $s(p-1)$. This proves the two inclusions.

We realize the kernel describing $S_{\mathcal D}$ by a map of
spaces after suspension. Number the members $D_1,\ldots,D_m$.
For $I\subseteq\{1,\ldots,m\}$ let
\[
        X_I=X\big/\sum_{i\in I} K_{D_i},\qquad X_\varnothing=X .
\]
This is the quotient indexed by $\bigcap_{i\in I}D_i$.
Construct a based space $Z$ from $X\times[0,1]^m$ by collapsing
all points with at least one coordinate zero to the basepoint.
Over a point of the cube with precisely the coordinates in $I$
equal to one and all others in $(0,1)$, use the fiber $X_I$,
identifying points by the displayed quotient. This gives a
finite CW structure with one nonbasepoint cell for each
cell of $X_I$ crossed with the corresponding open face.
Indeed one lifts its characteristic map from a cell of $X$,
crosses with the closed face, and composes with the quotient.
The boundary maps into lower dimensions by cellularity of the
quotient maps. These maps give the topology since there are
finitely many characteristic disks and the equivalence relation
is closed. Collapsing also the faces with some coordinate one
gives a based map
\[
                    q: Z\longrightarrow\Sigma^m X_+ ,
\]
where the plus denotes a disjoint basepoint.

The reduced cellular cochains of $Z$ have summands
$C^n(X_I;k)$ in total degree $n+m-|I|$. The differential consists
of the cellular coboundary and the alternating pullbacks from
$I$ to $I\setminus\{i\}$, with product orientation signs.
Indeed the face with one further coordinate set equal to one
uses exactly the cellular quotient, while zero faces are
collapsed. For fixed $n$ this horizontal complex, ending at
$C^n(X;k)$, is exact except possibly at its last term, with
last cohomology $C^n/C_{\mathcal D}^n$. To see this, fix one
orbit monomial of support $B$. Its copies are indexed by all
subsets of $\{i:B\subseteq D_i\}$, including the empty subset.
These give the augmented simplex chains, up to signs.
For example ordering the free coordinates increasingly gives
the boundary sign $(-1)^{n+i-1-\#\{l\in I:l<i\}}$
for removal of $i$ from $I$. Rescaling the $I$ summand by
$\prod_{i\in I}(-1)^{n+i-1}$ gives the usual signs.
If the vertex set is empty only the last term occurs.

It follows by the finite filtration by $n$ that projecting
onto the empty-index summand modulo $C_{\mathcal D}$ gives
a quasi-isomorphism to $C/C_{\mathcal D}$ with degrees raised
by $m$, using the unchanged cellular coboundary on that copy.
Under the cellular suspension identification, pullback by $q$
is inclusion into the empty-index summand. Thus its kernel
in degree $n+m$ corresponds to
\[
       \ker\big(M^n\to H^n(C/C_{\mathcal D})\big)=S_{\mathcal D}^n .
\]
Possible suspension signs have no effect on this subspace.
Naturality and stability of cohomology operations prove the claim.
For $s\ge h$ use $F_{h(p-1)}M=M$.
\end{proof}

\section{Quadratic size bounds for graded actions}\label{sec:grd}
\subsection{Preserving an intermediate space}\label{grd:ker:sec}

Let $k$ be algebraically closed, $L$ finite dimensional and
$y\mapsto B_y$ a linear family of commuting endomorphisms
of a finite-dimensional space $S$. Write $\mathcal B_0$
for the unital algebra they generate.

\begin{lemma}\label{grd:ker:linear}
Suppose $\dim S\le D$ and
\[
             S_0\subseteq S_1\subseteq\cdots\subseteq S,
                      \qquad B_y S_j\subseteq S_{j+1}.
\]
If $S_{2a}$ contains no nonzero $\mathcal B_0$-submodule,
$a$ a positive integer, there is a subspace $H\subseteq L$
of codimension at most $5D/a$ for which every product of
$\lfloor D/a\rfloor$ operators from $H$ kills
$\mathcal B_0 S_{\lfloor a/2\rfloor}$.
\end{lemma}
\begin{proof}
Take $\lfloor a/2\rfloor\le j\le a$ with
$\dim S_{j+1}/S_{j-1}\le4D/a$, using $S_{-1}=0$.
This is possible since the sum of these differences is
at most $2D$. Choose $v\in S_j$ maximizing the rank of
\[
         A_v:L\to S_{j+1}/S_{j-1},\qquad
                       y\longmapsto B_yv\bmod S_{j-1}.
\]
For $K=\ker A_v$ and every $w\in S_j$ we have
$A_w K\subseteq\operatorname{im} A_v$. Indeed the pencil
$A_v+zA_w$ has constant rank on a Zariski neighbourhood
of zero. Each $y\in K$ extends to a kernel section $y(z)$
regular at zero by solving on an invertible minor.
The linear term gives $A_w y=-A_v y'(0)$.

Consequently the intermediate space
\[
              U=S_j+\{B_zv:z\in L\}\subseteq S_{j+1}
\]
is preserved by the operators from $K$. They send $S_j$
into $U$ by the pencil argument, and for $y\in K$ we have
$B_y B_zv=B_z B_yv\in S_j$ since $B_yv\in S_{j-1}$.
Each nonzero $w\in U$ generates a $\mathcal B_0$-module
of dimension at least $a$. Indeed words on $w$ up to length
$a-1$ lie in $S_{2a}$, and the spans grow strictly starting
from $kw$ since early stabilization gives a nonzero submodule.

Decompose $U$ into simultaneous generalized eigenspaces
for the operators from $K$. From each nonzero component
choose a nonzero vector. Their $\mathcal B_0$-spans are
in direct sum, since commutation keeps each in the corresponding
generalized eigenspace on $S$. Hence at most $D/a$ characters
occur on $U$. Intersect $K$ with their kernels to obtain
$H$, at total codimension at most $5D/a$.

If $U\ne0$, let $l$ be the maximal length of a product from
$H$ nonzero on $U$, finite by simultaneous strict triangularity
on $U$. Choose such a product and a vector in $U$ with
nonzero resulting image $w\in U$. For $0\le i\le l+1$
write $U_i$ for the span of the products of length $i$
from $H$ on $\mathcal B_0 U$. These submodules decrease
to $U_{l+1}=0$ by commutation. For $0\le i\le l$
the last $l-i$ factors of the chosen product send $U_i$
onto a space containing $\mathcal B_0 w$ and kill $U_{i+1}$.
Therefore
\[
                 D\ge\sum_{i=0}^l\dim(U_i/U_{i+1})
                                      \ge(l+1)a .
\]
The conclusion follows since $S_{\lfloor a/2\rfloor}\subseteq U$,
and is immediate when $U=0$.
\end{proof}

\subsection{A single test for a band of lengths}\label{grd:ker:band}

Use the family of odd lifts of Theorem~\ref{cup:mix:main},
also allowing the enlarged even list of Theorem~\ref{cup:pw:concl}.
We recall the setup. We work over
$k=\overline{\mathbb F}_p$ for an odd prime $p$,
with a connected nonempty finite free $(\mathbb Z/p)^h$-CW
complex $X$, $h\ge1$. Write $E=(\mathbb Z/p)^h$ and
$P=p-1$. Let $J$ be the augmentation ideal of $kE$
and $L$ the span of $g_i-1$ for a fixed basis of $E$.
Let $C$ be the cellular cochain complex and $M=H^*(X;k)$.
A class has weight at most $i$ if represented by a cocycle
killed by $J^{i+1}$. In the bounded derived category of finite
$kE$-modules take the cone $Q$ of a morphism
$\bigoplus_\alpha k[-e_\alpha]\to C$ from a finite sum,
injective on ordinary cohomology with $e_\alpha\ge0$ even.
Use any finite family of morphisms $V_\beta[-n_\beta]\to Q$
with the $n_\beta$ positive and odd. Their ordinary images
are in $M$ since $C\to Q$ induces isomorphisms in odd degrees.
Put $V=\bigoplus_\beta V_\beta$, ignoring shifts.
Let $A$ be the unital algebra generated by these images,
all odd classes of weight at most $P$ and all positive even
classes of weight at most one. One may instead take the
enlarged even list $u_0$ of Theorem~\ref{cup:pw:concl}.

Transfer means cohomological transfer to $X/E$. By
Theorem~\ref{cup:mix:main} it is nonzero on $M$.
For the first positive group in odd degree use the unit
$k\to C$ and the canonical truncation into its cone,
as in \cite[Subsection~5.1]{Goel26d}. Thus generation by the first positive odd cohomology group
implies $A=M$ and nonzero transfer on $A$.
Field extension preserves dimensions and the given grading.

Choose one integer $t$ in the following range and put
\[
  P/4\le t\le3P/4,\qquad
  d=\dim J^tV/J^{t+1}V .
\]
If $0<d<t$ and $P-t\ge d+1$, choose $x\in L$ nonzero
with $JW=xW$ for $W=J^tV$, as in the proof of Theorem~\ref{cup:mid:main}.
Use the quotient $\rho:W\to W'$ with commuting $B_y$
of Lemma~\ref{nil:str:divide}, and the unital algebra $\mathcal B_0$
generated by the $B_y$. Form
\[
   f=\psi_{P-t}:W'\to W,\quad f(\rho(w))=x^{P-t}w,\qquad
   T=W'/\{w': f(\mathcal B_0 w')=0\}.
\]
The denominator is $x$-stable by commutation and $k[x]$-linearity
of $f$. Write $f$ also for the induced map on $T$.
Take $F_j$ to be the $k[x]$-span on $T$ of words of length
at most $j$ in the $B_y$ applied to the image of $\rho(x^tV)$.
These exhaust $T$, and
\begin{equation}\label{grd:ker:budget}
        \dim T/xT\le d,\qquad x^d T=0,\qquad x^{j+1} f(F_j)=0.
\end{equation}
Indeed $T$ is a quotient of $W$. Also $J^{P+d}V=0$
by Lemma~\ref{cup:mid:width}, so $f$ kills $x^d W'$.
For the last assertion, on a word of length $i\le j$ use
Lemma~\ref{nil:str:divide} with index $P-t+j+1$ to obtain
$x^{p+j-i}y_1\cdots y_i v=0$ on the input from $v\in V$.

Let $\ell_i$ be the lengths of the Jordan blocks of $x$ on $T$
and $\ell$ their maximum, using the empty list and $\ell=0$
if $T=0$ or $d=0$. For $d=0$ use the zero module $T$
and zero spaces throughout the length tests. All uses with
$d>0$ assume the two construction inequalities above,
which hold automatically in the indicated finite range
of Theorem~\ref{grd:ker:test} and eventually in the asymptotic ranges. Here and below $R$ denotes a positive integer.

\begin{theorem}\label{grd:ker:test}
Suppose transfer is nonzero on $A$ and $p>100dR$.
If, for some choices above, every $\ell_i\ge \ell-R$,
then $\dim A\ge2^h$. In particular $p>100d$ suffices
when the lengths are all equal or differ by at most one.
\end{theorem}

\paragraph{How the test is used.}
On any strict deficit we have $J^P V\ne0$ by
the proofs of Theorems~\ref{cup:mix:main} and \ref{cup:pw:concl}, hence $d>0$.
The numerical assumptions give $0<d<t$ and $P-t\ge d+1$.
For $l\ge P$ take any $t$ factors of a product of $l$
variables to reach $W$. The remaining product acts there
by applying the corresponding $B_y$ on $T$ to the image
of the vector, then applying $x^{l-P}f$, by
Lemma~\ref{nil:str:divide}. Thus $J^{P+\ell}V=0$ even if
$\ell=0$, so a deficit requires $1\le\ell\le d$.
More generally, if products of $m\le P-t$ operators
from $H\subseteq L$ kill $x^c T$, a product of $l\ge P+c$
variables including $m$ from $H$ kills $V$. Indeed reserve
those factors before selecting the $t$ and commute
$x^{l-P}$ through the divided product.

Suppose $c=0$ and write $r=\operatorname{codim} H$.
By the proofs of Theorems~\ref{cup:mix:main}, \ref{cup:niltest} and \ref{cup:pw:concl} with $q=\ell$
the odd representatives have weight at most $P+\ell$,
and a monomial of degree at least $p$ acting nontrivially
on one of them uses at most $m$ factors from $H$ in
adapted coordinates. In a surviving diagonal norm term
for a retained word detected by transfer, let $e\ge0$
be the total assigned degree minus $hP$ and let $k_0$
count odd slots receiving more than $P$ variables.
Each such slot has excess at most $\ell$.
Thus the divisor bound and nonlinear allowance give
\begin{equation}\label{grd:ker:contr}
           P+e\le \ell k_0,\qquad (p-m)k_0\le rP+2e.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{grd:ker:test}]
We work on a strict deficit as above and construct $H$ with
\[
                       m\le20d,\qquad r\ell\le80Rd.
\]
Since $P-t\ge P/4>20d$ and $p-m>\max(r\ell,2\ell)$,
this contradicts \eqref{grd:ker:contr}.

First suppose $\ell\ge\max(16,4R)$. Use just one power of $x$,
\[
         S=x^{\ell-2R}T,\qquad S_j=x^{\ell-2R}F_j,\qquad
         a=\lfloor(\ell-2R-1)/2\rfloor\ge\ell/8.
\]
We have $\dim S\le2Rd$ by \eqref{grd:ker:budget}. Also $S_{2a}$
is killed by $f$, so contains no nonzero $\mathcal B_0$-submodule.
Since $\mathcal B_0 S_0=S$, Lemma~\ref{grd:ker:linear} yields
a cut of codimension at most $80Rd/\ell$ killing $S$
in at most $16Rd/\ell$ steps.
Every block has length at least $\ell-R$, so
$\ker x^R\subseteq S$. By commutation each such product
lowers the filtration by $\ker x^i$ by at least $R$ steps,
with nonpositive indices interpreted as zero.
Iterate $\lceil\ell/R\rceil\le5\ell/(4R)$ times.
This gives $m\le20d$ as claimed.

If $\ell<\max(16,4R)$, annihilate the characters on
$\ker x$ at cost at most $d$, and apply Theorem~\ref{nil:orb:nil}
with parameter one on that kernel. This kills products
of length four there at further codimension at most $d/2$.
Thus $m=4\ell\le4d$ and $r\ell\le24Rd$ suffice.
\end{proof}

\subsection{Allowing shorter blocks}\label{grd:ker:short}

\begin{theorem}\label{grd:ker:except}
Use Subsection~\ref{grd:ker:band} with transfer nonzero on $A$.
Along any sequence with $p\to\infty$ and
\[
       Rd=o(p),\qquad d\log^3(2d+2)=o(p),\qquad
       \ell\sum_{\ell_i<\ell-R}\ell_i=o(p^2)
\]
we have $\dim A\ge 2^h$ eventually.
\end{theorem}
\begin{proof}
On a subsequence of failures, the small-$\ell$ proof
of Theorem~\ref{grd:ker:test} excludes $\ell<\max(16,4R)$
eventually without any assumption on the shorter lengths.
Keep the single common cut killing $S=x^{\ell-2R}T$
in at most $16Rd/\ell$ steps at cost at most $80Rd/\ell$.

Use index zero with $G_0=T$ and the positive dyadic
integers $a\le\ell$ with $G_a=x^{2a+1}T$.
Write $r_a$ for the rank of the simultaneous characters
on $G_a$. For $a>0$ these are among the active characters
of Proposition~\ref{cup:dec:prop} with $q=d$, since
$x f=\psi_{p-t}$ and a surviving component of $G_a$
cannot be killed by $f$ in its entirety.
Hence
\[
                       r_0+\sum_{a>0} a r_a
                              =O(d\log^3(2d)).
\]
Put $n_0=\#\{i:\ell_i<\ell-R\}$ and
$n_a=\#\{i:2a+1<\ell_i<\ell-R\}$ for $a>0$.
The image of $\ker(x^R|_{G_a})$ in $T/S$ has dimension
at most $R n_a$, since in a block of length at least
$\ell-R$ its last $R$ positions already lie in $S$.

At each index annihilate the corresponding characters
and apply Theorem~\ref{nil:orb:nil} on this image with
$b=\lfloor PR/(128\ell)\rfloor$, which is at least one
eventually and less than $p$. Together with the common cut
this kills $\ker(x^R|_{G_a})$ in at most
$2b+2+16Rd/\ell$ steps. The additional codimension beyond
$r_a$ and the common cut is $O(\ell n_a/p)$.
Iterating at most $5\ell/(4R)$ times kills $G_a$ in at most
\[
                5P/256+5\ell/(2R)+20d\le P/8
\]
steps eventually. Intersect at each index all cuts for
that index and later ones to obtain a flag $H_a$.
Its codimensions $c_a$ satisfy
\[
  c_0+\sum_{a>0}a c_a
    =O\left(Rd+d\log^3(2d)+\frac{\ell}p
                    \sum_{\ell_i<\ell-R}\ell_i\right)=o(p).
\]
Indeed the common cut is paid once with total weight $O(\ell)$,
and the other costs use the dyadic sum, first over indices at
most a given index, then over indices seeing a given block.

Use $m=\lfloor P/8\rfloor$ and the norm count of
Subsection~\ref{grd:ker:band}. As in the proof of Theorem~\ref{cup:niltest},
for $a>0$ let $k_a$ count odd slots with excess at least
$2a+2$. Such slots each use at least $p-m$ factors outside
$H_a$, since products of length at least $P+2a+1$
with $m$ factors in $H_a$ kill $V$. With $k_0$ as in
\eqref{grd:ker:contr}, we obtain
\[
        (p-m)(P+e)\le(p-m)(3k_0+4\sum_{a>0}a k_a)
             \le (3c_0+4\sum_{a>0}a c_a)P+(6+16\ell)e .
\]
This contradicts the two $o(p)$ coefficients on the right.
\end{proof}

\subsection{Iteration with a varying height}\label{grd:ht:sec}

Use Subsection~\ref{grd:ker:band}. We give a different test
allowing arbitrary string lengths. It concerns the
generation of parts of the kernel of $x$.
For positive dyadic $a\le\ell$ write
\[
 G_a=x^{2a+1}T,\qquad
 S_a=\ker(x|_{G_a}),\qquad
 S_{a,j}=S_a\cap x^{2a+1}F_j,\qquad
 U_a=\mathcal B_0 S_{a,\lfloor a/2\rfloor}.
\]
Let $t_a=\dim S_a/U_a$ and let $r'_a$ be the dimension
of the span of the simultaneous characters on $S_a/U_a$,
both zero for a zero quotient. Empty sums are zero.
Use $G_0=T$ for the separate index zero.

\begin{theorem}\label{grd:ht:main}
Suppose transfer is nonzero on $A$. Along sequences with
$p\to\infty$ it suffices for $\dim A\ge2^h$ eventually that
\[
          d\log(2d+2)+
             \sum_{a>0} a\left(r'_a+\sqrt{t_a}\right)=o(p).
\]
Here the sum runs over the specified dyadic indices
and it suffices to have the bound for one choice of
the data in Subsection~\ref{grd:ker:band}. In particular, when
$U_a=S_a$ throughout, $d=o(p/\log p)$ suffices without
a grading or a restriction on the spread of lengths.
\end{theorem}

\begin{proof}
Assume failure along a subsequence. As before,
$1\le\ell\le d=o(p)$ eventually.
For $a>0$ apply Lemma~\ref{grd:ker:linear} to $S_a$ with
its displayed filtration. Indeed $S_{a,2a}$ is killed
by $f$ by \eqref{grd:ker:budget}, so it contains no nonzero
$\mathcal B_0$-submodule. At codimension at most $5d/a$
this kills $U_a$ by products of length $\lfloor d/a\rfloor$.
If $t_a>0$, also annihilate the characters on $S_a/U_a$
and apply Theorem~\ref{nil:orb:nil} there with parameter
$\lceil\sqrt{t_a}\rceil<p$. The remaining operators on
that quotient are commuting nilpotents. These additional
conditions cost at most $r'_a+\sqrt{t_a}$ and require
at most $6\sqrt{t_a}$ additional factors. First taking
the product on the quotient, then on $U_a$, gives a
subspace $K_a$ of codimension $c_a$ on which every
product of $m_a$ operators kills $S_a$, with
\[
       c_a\le 5d/a+r'_a+\sqrt{t_a},\qquad
       m_a\le d/a+6\sqrt{t_a}.
\]
For $a=0$ annihilate the characters on $\ker(x|_T)$
so that $c_0\le d$ and $m_0=d$ suffice by triangularity.
Let $H_a=\bigcap_{b\ge a} K_b$, including zero in the
index set. By the geometric sum and the hypothesis,
\[
   \operatorname{codim}H_0+\sum_{a>0}a\operatorname{codim}H_a
       \le 3\left(c_0+\sum_{a>0}a c_a\right)=o(p).
\]

\paragraph{Choosing a new index after each drop.}
Fix an index $a$. Let $v\ne0$ be in $G_a$, of height
$l=\min\{i:x^i v=0\}$. Its terminal vector $x^{l-1}v$
lies in $\ker x$ and belongs to $S_b$ for every positive
dyadic $b$ satisfying
\[
  2b+1\le l-1\quad(a=0),\qquad
  2b+1\le 2a+l\quad(a>0).
\]
Choose the largest such $b$, or zero if there is none.
In either case $b\ge a$. Since $H_a\subseteq K_b$,
any $m_b$ operators from $H_a$ kill the terminal vector.
They commute with $x$, hence lower the height by at least
one, and preserve $G_a$. At the next step choose $b$
again using the new height.

During this descent zero can be chosen at most three
times. For fixed $b>0$ the chosen heights lie in an
interval of at most $2b$ consecutive integers, because
the right side of the applicable inequality is between
$2b+1$ and $4b$ inclusive. Here the next dyadic index
cannot be missing due to the cutoff at $\ell$, since
for a nonzero vector the right side is at most $\ell-1$.
Thus the total length needed, uniformly for all $a$,
is at most
\[
       3m_0+2\sum_{b>0} b m_b
          =O\left(d\log(2d+2)+\sum_{b>0}b\sqrt{t_b}\right)=o(p).
\]
This argument works on any given sequence of factors.
After the vector vanishes the unused factors do not matter.

For all sufficiently large primes we may therefore reserve
$m=\lfloor P/8\rfloor$ factors from $H_a$ to kill $G_a$.
The last norm count of Subsection~\ref{grd:ker:short} now applies
with the codimensions of this flag, since both their weighted
sum and $\ell$ are $o(p)$. This contradicts failure.
\end{proof}

\subsection{Block multiplicities}\label{grd:path:sec}

Continue with Subsection~\ref{grd:ker:band}. For each integer
$l\ge1$ put $n_l=\#\{i:\ell_i=l\}$.
In particular $\sum_l n_l\le d$.
Use dyadic integers $a=1,2,4,\ldots$ up to $\ell$
and the bands of lengths
\[
           I_a=\{2a+2,\ldots,4a+1\},\qquad I_0=\{1,2,3\}.
\]
Maxima over empty sets are zero.

\paragraph{The spaces for individual lengths.}
Use the quotient
\[
     P_l=\ker(x^l|_T)\big/
             \big(\ker(x^{l-1}|_T)+x\ker(x^{l+1}|_T)\big).
\]
It has dimension $n_l$ with basis the initial vectors of
the blocks of length exactly $l$. The $B_y$ act on it.
In a Jordan basis with initial vectors $e_i$ consider the
state $(j,\ell_i-j)$ of $x^j e_i$ for $0\le j<\ell_i$.
Group all basis vectors of a given state.
For any operator commuting with $x$ the depth $j$ can only
increase weakly in its nonzero matrix entries, and the height
$\ell_i-j$ can only decrease weakly. This follows by preservation
of $\operatorname{im}x^j$ and $\ker x^{\ell_i-j}$.
On a fixed state $(j,l-j)$ the diagonal block is the induced
operator on $P_l$, since multiplication by $x^j$ carries
the initial vectors of length $l$ to this state and preserves
their constant matrix coefficients.

\begin{lemma}\label{grd:path:count}
Put $G_0=T$, $G_a=x^{2a+1}T$ for $a>0$.
Suppose $H_a\subseteq L$ form an increasing flag and each
product of $m_b\ge1$ operators from $H_b$ acts as zero
on $P_l$ for $l\in I_b$.
Then for every index $a$ the products from $H_a$ of length
\[
                           6m_0+10\sum_{b>0} b m_b
\]
kill $G_a$.
\end{lemma}
\begin{proof}
Expand by matrix blocks through successive states.
Starting in $G_a$ allows only lengths in bands $I_b$ with
$b\ge a$, since for $a>0$ the initial depth is at least
$2a+1$ and never decreases. Every visit to a fixed state
of length in $I_b$ is consecutive. In a nonzero block term
there are fewer than $m_b$ consecutive factors staying at
that state since $H_a\subseteq H_b$. Including the possible
exit uses at most $m_b$ factors.
For $b>0$ all the states in $I_b$ have depth between zero
and $4b$ and height between one and $4b+1$. Thus there are
at most $8b+1\le10b$ distinct states visited in this band,
even if other lengths intervene, since depth minus height
increases strictly on every change of state. Similarly there
are at most five in $I_0$. The final state has no exit,
so every nonzero term has length strictly below the bound.
\end{proof}

\subsection{Testing the two ends of each block}\label{grd:end:sec}

Use $T^*$ for the vector space dual, with the transposes
of $x$ and $B_y$, written $x^*$ and $B_y^*$.
Define $V_j^*$ in $T^*$ to be the $k[x^*]$-span of the
words of length at most $j$ in $B_y^*$ on $f^*W^*$.
Here this notation denotes a subspace, not a dual radical layer.
The $V_j^*$ exhaust $T^*$ by the quotient defining $T$.
For $l\ge1$ write
\[
      Q_l(T)=T/(xT+\ker x^{l-1}).
\]
Then $P_l$ of Subsection~\ref{grd:path:sec} embeds into $Q_l(T)$,
as is seen in a Jordan basis. Use $P_l(T^*)$ for the
analogous space on $T^*$. The perfect pairing on these two
multiplicity spaces is
\[
           \langle [v],[w]\rangle_l=w(x^{l-1}v),
           \qquad v\in\ker x^l,\quad w\in\ker(x^*)^l.
\]
Indeed in each block the dual Jordan basis runs in reverse
order, and only blocks of exact length $l$ contribute.
The operators induced by $B_y$ and $B_y^*$ are adjoint.

For $l\in I_a$ with $a>0$, put
\[
   D_l=P_l\cap\operatorname{im}(F_a\to Q_l(T)),\qquad
   E_l=P_l(T^*)\cap\operatorname{im}(V_a^*\to Q_l(T^*)).
\]
Write $q_l$ for the rank of $\langle-,-\rangle_l$ on
$D_l\times E_l$. We have
\begin{equation}\label{grd:end:leak}
      q_l\le\min\left(n_l,\ \sum_{m\ge l+2}(m-l-1)n_m\right).
\end{equation}
In particular the two longest possible lengths $\ell,\ell-1$
have zero rank whenever in these bands.

To see this, take linear lifts of $D_l$ and $E_l$ into
$F_a$ and $V_a^*$ respectively. For any lifted $v,w$,
$w(x^{l-1}v)=0$ by \eqref{grd:ker:budget}, since $l-1\ge2a+1$
and the combined word length is at most $2a$. Shorter
blocks contribute zero, and length $l$ contributes exactly
the displayed perfect pairing restricted to the two subspaces.
In every longer block both lifts have zero initial coefficient
since the classes in $Q_l$ come from $P_l$.
Thus on a block of length $m>l$ they are divisible by $x$
and $x^*$ respectively, so that its contribution has rank
at most $\operatorname{rank}(x^{l+1})=m-l-1$ on that block.
Summing proves \eqref{grd:end:leak}.

\begin{theorem}\label{grd:end:main}
Assume transfer is nonzero on $A$ and $p\to\infty$.
Put $q_a^{\max}=\max_{l\in I_a} q_l$ for positive dyadic $a$.
Each of the following suffices for $\dim A\ge2^h$ eventually,
for some choices of the data in Subsection~\ref{grd:ker:band}.
\begin{enumerate}
\item $d\log^3(2d+2)+\sum_{a>0}a q_a^{\max}=o(p)$.
\item $d\log(2d+2)+\sum_{a>0}a\sum_{l\in I_a} q_l=o(p)$.
\end{enumerate}
In particular in the first test it suffices to assume
$d=o(p/\log^3p)$ and $\ell\max_{l\le\ell-2} n_l=o(p)$.
In the second test if all the restricted pairings vanish
then $d=o(p/\log p)$ suffices.
\end{theorem}

\begin{proof}
Assume failure along a subsequence, so $1\le\ell\le d=o(p)$.
At index $a=0$ or $1$ kill the characters on $T$ at cost at
most $d$, so that $m_a=d$ suffices on the multiplicity spaces
by simultaneous strict triangularity.
Fix $a\ge2$ among the remaining dyadic indices.

\paragraph{Two observation filtrations.}
Use Lemma~\ref{grd:ker:linear} with parameter $a/2$ on
\[
    S=\ker x\cap x^{2a+1}T,\qquad
    S_j=S\cap (V_{a-j}^*)^\perp\quad(0\le j\le a)
\]
with later spaces $S$. These satisfy $B_y S_j\subseteq S_{j+1}$.
Moreover $S_a$ contains no nonzero $\mathcal B_0$-submodule,
since $V_0^*$ generates $T^*$ under the transposed operators.
Thus at codimension at most $10d/a$ every product of
$m=\lfloor2d/a\rfloor$ operators kills at least $S_0$.
Apply the same argument on the dual, with $F_{a-j}$ in
place of $V_{a-j}^*$, and intersect the two cuts to get $K$.

For every product $Y$ of $m$ operators from $K$ we obtain
\[
       Y T\subset F_a+xT+\ker x^{2a+1},\qquad
       Y^* T^*\subset V_a^*+x^* T^*+\ker(x^*)^{2a+1}
\]
by taking annihilators of the two spaces $S_0$.
In particular for $l\in I_a$ the induced maps on multiplicity
spaces have images in $D_l$ and $E_l$ respectively.
Write $D'_l,E'_l$ for the sums of these images over all such
products. They are invariant under all the indicated operators
by commutation. The quotient
\[
               R_l=D'_l/(D'_l\cap (E'_l)^\perp)
\]
has dimension at most $q_l$. Also $(E'_l)^\perp$ is killed
by all such products on $P_l$, by adjointness.

\paragraph{Finishing on the quotients.}
In the first test annihilate the characters on $G_a$.
They include those on each $R_l$ in the band, since
$P_l$ is a subquotient of $G_a$ by the state of depth $l-1$.
The cost summed with weights $a$ is $O(d\log^3(2d))$,
by Proposition~\ref{cup:dec:prop} as in Subsection~\ref{grd:ker:short}.
For the second test instead annihilate just the characters
on the $R_l$ in the band, costing at most $\sum_{l\in I_a} q_l$.
For either choice intersect the resulting cut with $K$.
On the $R_l$, products of $q_a^{\max}$ factors vanish
by simultaneous strict triangularity. Thus
$m_a=2m+q_a^{\max}$ factors suffice on all $P_l$ in
the band, first reaching $D'_l$, then $(E'_l)^\perp$,
then zero.

Intersect each cut with all later cuts to form the flag
$H_a$. Its weighted codimension sum, including the zero
index with weight one, is $o(p)$ in either test by the
dyadic sum and the hypotheses. Lemma~\ref{grd:path:count}
now kills $G_a$ using at most
\[
                     O\left(d\log(2d)+\sum_{b>0} b q_b^{\max}\right)
                     =o(p)
\]
factors for every index. The norm contradiction of
Subsection~\ref{grd:ker:short} applies. The specializations follow
from \eqref{grd:end:leak} and $\sum_{a>0}a\le2\ell$.
\end{proof}

\subsection{A quadratic size bound for graded actions}\label{grd:sub_7}

\begin{lemma}\label{grd:cg:rank}
Over an algebraically closed field let $y\mapsto C_y$
be a commuting linear family indexed by a finite-dimensional
space $L$ on a space $D$ of dimension $n$. Suppose $D$
is generated from a subspace $F_0$ by the unital algebra
of these operators. Write $F_j$ for the span of words of
length at most $j$ on $F_0$. Call a simultaneous character
active at $a$ if its entire generalized eigenspace is
\emph{not} contained in $F_a$. For each positive dyadic integer $a\ge4$, let $r_a$ denote the rank
of these active characters in $L^*$. Then
\[
                        \sum_{a=4,8,16,\ldots} a r_a\le36n .
\]
\end{lemma}

\begin{proof}
Fix such an $a$ and put $\Delta_a=\dim F_a-\dim F_{a/4-1}$.
Choose $a/4\le j\le a/2$ with
$\dim F_{j+1}/F_{j-1}\le 8\Delta_a/a$ by averaging,
since each single increment is counted at most twice.
As in the pencil argument of Lemma~\ref{grd:ker:linear},
choose $v\in F_j$ maximizing the rank of
$y\mapsto C_y v\bmod F_{j-1}$ and let $K$ be the kernel.
Then
\[
       \operatorname{codim}K\le8\Delta_a/a,\qquad
       U=F_j+\{C_y v:y\in L\}\subseteq F_{j+1}
\]
is invariant under the operators from $K$.
Only the maximal-rank argument and commutation are used here.

Decompose $D$ by the simultaneous characters restricted to
$K$, grouping all equal restrictions. The space $U$ splits
according to these groups, since it is invariant and the
projections are polynomials in the restricted operators.
For example choose one member separating the finitely many
distinct restricted characters and use polynomial projections
onto its generalized eigenspaces. The spaces $M_i$ spanned
by words of length at most $i$ from all of $L$ on $U$
therefore also split, by commutation. Their union is $D$ and
\[
                         F_{j+i}\subseteq M_i\subseteq F_{j+i+1}.
\]
On any group containing an active character at $a$, the
projection of $M_i$ grows strictly in each of the first $a/4$
steps. Otherwise it stabilizes forever, since it grows by
the same operators at each step. Yet $M_{a/4}\subseteq F_a$
and the group is not contained in $F_a$.
The dimension increase over those steps is at most $\Delta_a$,
so there are at most $4\Delta_a/a$ such groups.
Restriction to $K$ loses rank at most $\operatorname{codim}K$,
giving $a r_a\le12\Delta_a$. Each single dimension increment
occurs in at most three of the intervals $[a/4,a]$.
Summing proves the claim.
\end{proof}

\begin{theorem}\label{grd:cg:main}
Use the family, layer $t$, width $d$ and algebra $A$ of
Subsection~\ref{grd:ker:band} with transfer nonzero on $A$.
Assume $V$ has an auxiliary nonnegative grading generated
in degree zero, with the chosen augmentation variables
acting in degree one. Then $\dim A\ge2^h$ if
\[
                   p>78d,\qquad\text{in particular if}\qquad
                   \dim V\le p(p-1)/160
\]
where for the size test one may choose the layer.
No condition on the Jordan lengths is needed.
\end{theorem}

\begin{proof}
The interval $[P/4,3P/4]$ contains at least $P/2$ integers,
so the size test gives a layer of dimension at most $p/80$.
Assume a deficit with $p>78d$. Then $J^P V\ne0$, so
$1\le d$ and $P\ge78d$. We have $J^{P+d}V=0$ by
Lemma~\ref{cup:mid:width}. On the graded pieces
$V_i=J^iV/J^{i+1}V$, a general $x\in L$ gives surjections
from $V_{t-1}$ onward by the proof of Theorem~\ref{cup:mid:main}.
Between $t$ and $\lfloor7P/8\rfloor$ there are more than
$2d$ positive layers and at most $d-1$ drops. Thus for some
$j\ge t$ there are three successive layers $V_j,V_{j+1},V_{j+2}$
of equal dimension $n\le d$ in that interval.

Take $D=V_j$ and $xC_y v=yv$ in $V_{j+1}$.
As in Subsection~\ref{nil:gradedaction:sec}, these operators commute, by
injectivity of $x^2$ on $D$. For $F_0=x^j V_0$ one has
$F_i=x^{j-i}L^i V_0$ for $0\le i\le j$, by replacing
one $x$ at a time, so $F_j=D$. In particular
\[
                    x^{l-j} F_i=0\qquad(l\ge p+i,\ i\le j).
\]
Here we use $x^p=0$ and identify the module with its
radical graded module by the given grading.

For $a=4,8,\ldots$ up to $d$ use $H_a\subset L$
annihilating all characters active at $a$ in
Lemma~\ref{grd:cg:rank}, meaning the intersection of their
kernels. Use $H_0$ annihilating all the characters,
so $r_0=\operatorname{codim} H_0\le n$.
These subspaces form an increasing flag.
Any word in the variables of degree $l\ge P$ containing
at least $d$ factors in $H_a$ kills $V$, requiring also
$l\ge p+a$ for $a>0$. Indeed start in $V_0$, reserve
those factors and use $j$ others to reach $D$,
possible since $j+d\le P$. The rest acts by the corresponding
$C$ operators followed by $x^{l-j}$, by commuting past
each accumulated $x$. On the counted components the $d$
reserved factors act by zero by simultaneous strict
triangularity. For $a>0$ all remaining components lie
in $F_a$, killed by $x^{l-j}$ since $a\le d\le j$.
Generation and commutation suffice on the entire module.

Use one adapted basis for the simultaneous representatives
as in the proofs of Theorems~\ref{cup:mix:main}, \ref{cup:niltest} and \ref{cup:pw:concl}.
In a surviving diagonal norm term let $w_i$ denote the
positive part of the excess over $P$ in each odd slot.
Thus $w_i\le d$ and $P+e\le\sum_i w_i$, with $e$ the
total assigned degree minus $hP$.
Count the positive $w_i$ by $k_0$, and those at least
$a+2$ by $k_a$. The latter slots receive degree at least
$p+a+1$. Each counted slot, also for $a=0$, uses at least
$p-d$ factors outside $H_a$ after the primitive step.
Hence $(p-d)k_a\le r_a P+2e$, including at zero.
For $w_i\ge6$ the largest indicated dyadic $a\le w_i-2$
satisfies $w_i\le2a+1$. Therefore
\[
 \begin{split}
 (p-d)(P+e)&\le(p-d)\left(5k_0+2\sum_{a>0} a k_a\right)\\
           &\le 77dP+(10+8d)e ,
 \end{split}
\]
by Lemma~\ref{grd:cg:rank} and $\sum_{a>0} a\le2d$.
This contradicts $p>78d$.
\end{proof}

\section{Observation filtrations and radical-layer width}\label{sec:obs}
\subsection{Summing the lengths of nilpotent products}\label{obs:tele:sec}

Let $S$ be a space of dimension at most $d$ over an algebraically
closed field, and let $y\mapsto B_y$ be a linear family of commuting
endomorphisms indexed by a finite-dimensional space $L$.
Assume a decreasing filtration of vector spaces
\[
      S=Z_0\supseteq Z_1\supseteq\cdots,\qquad
                   B_y Z_j\subseteq Z_{j-1}\quad(j\ge1)
\]
with no nonzero common invariant subspace in $Z_1$.
Write $\mathcal B_0$ for the unital algebra of the operators.

\begin{theorem}\label{obs:tele:lemma}
For dyadic integers $a=1,2,4,\ldots$ there is an increasing
flag $H_a\subseteq L$ of codimensions $c_a$ and there are
nonnegative integers $m_a$ such that every product of $m_a$
operators from $H_a$ kills $\mathcal B_0 Z_{2a}$, with
\[
                    \sum_a a c_a\le24d,\qquad
                    \sum_a a m_a\le12d .
\]
An empty product denotes the identity. Neither bound requires
a restriction on characteristic.
\end{theorem}
\begin{proof}
A nonzero vector of $Z_j$ for $j\ge1$ generates at least
$j$ independent vectors by words of lengths at most $j-1$.
Indeed these word spans lie in $Z_1$ and grow strictly from
the initial line, since stabilization would give a nonzero
invariant subspace. In particular $Z_j=0$ for $j>d$.
Put
\[
                \Delta_a=\dim Z_{\lceil a/2\rceil}-\dim Z_{4a}.
\]
Each increment $\dim Z_i/Z_{i+1}$ for $i\ge1$ occurs only
when $i/4<a\le2i$, at most three times. Thus
$\sum_a\Delta_a\le3d$.

\paragraph{Constructing the flag.}
Proceed in decreasing order of $a$, starting with $H_a=L$,
$U_a=0$ and $m_a=0$ for $a>d$. We construct intermediate
spaces
\[
                   Z_{2a}\subseteq U_a\subseteq Z_a
\]
on which the operators from $H_a$ act nilpotently and
define $m_a$ as the least length killing $U_a$.
By commutation this length works on $\mathcal B_0 U_a$ too.

Take $a+1\le j\le2a$ with
$\dim Z_{j-1}/Z_{j+1}\le2\Delta_a/a$ by averaging.
Use the pencil argument of Lemma~\ref{grd:ker:linear} on $H_{2a}$.
Choose $v\in Z_j$ maximizing the rank of
\[
           A_v:H_{2a}\to Z_{j-1}/Z_{j+1},\quad
                           y\longmapsto B_yv\bmod Z_{j+1}.
\]
Set $K=\ker A_v$. For $w\in Z_j$ one has
$A_w K\subseteq\operatorname{im} A_v$ by extending a kernel
vector on the constant-rank pencil $A_v+z A_w$ near zero
and taking the linear term.
Consequently
\[
             U_a=Z_j+\{B_yv:y\in H_{2a}\}\subseteq Z_{j-1}
\]
is invariant under the operators from $K$. They send $Z_j$
into $U_a$ and send each $B_yv$ into $Z_j$ by commutation,
since they send $v$ into $Z_{j+1}$.

Decompose $U_a$ by the characters on $K$ and choose one
nonzero vector in each component with nonzero character.
From each vector take at least $\lfloor a/2\rfloor+1$
independent images by words of length at most $\lfloor a/2\rfloor$
from all of $L$. They lie in $Z_{\lceil a/2\rceil}$ and remain
in their respective simultaneous generalized eigenspaces
on $S$, by commutation. They are independent together even
modulo $Z_{4a}$, since $Z_{4a}\subseteq U_{2a}$ and $K$
acts there with only zero character on $U_{2a}$.
There are therefore at most $2\Delta_a/a$ nonzero characters.
Intersect $K$ with their kernels to obtain $H_a$, so
\[
                      a(c_a-c_{2a})\le4\Delta_a.
\]
Simultaneous strict triangularity on $U_a$ gives $m_a\le d$.

\paragraph{Counting the prefixes.}
We claim
\[
                       a(m_a-m_{2a})\le2\Delta_a .
\]
Suppose $m_a>m_{2a}$ and choose a product
$Y_{m_a-1}\cdots Y_1$ from $H_a$ nonzero on some $w_0\in U_a$.
Write $w_i=Y_i\cdots Y_1w_0$ and $w=w_{m_a-1}\in U_a$.
Fix $\lfloor a/2\rfloor+1$ words $C_j$ of lengths at most
$\lfloor a/2\rfloor$ from all of $L$ with the $C_j w$ independent.
We assert the vectors
\[
                  C_j w_i,\qquad 0\le i<m_a-m_{2a},
\]
are independent modulo $Z_{4a}$.
In a nontrivial relation take the smallest $i$ with a
nonzero coefficient, and apply the suffix
$Y_{m_a-1}\cdots Y_{i+1}$. Its length is at least $m_{2a}$,
so it kills $Z_{4a}\subseteq U_{2a}$ since $H_a\subseteq H_{2a}$.
The terms of larger prefix index vanish because they now
have at least $m_a$ operators from $H_a$ applied to $w_0$,
after commuting the $C_j$ to the left.
This leaves a nontrivial relation among the $C_jw$,
a contradiction. All counted vectors belong to
$Z_{\lceil a/2\rceil}$ by invariance of $U_a$ under $H_a$.
This proves the claim.

Finally for either sequence $s_a=c_a,m_a$ we have
$\sum_a a(s_a-s_{2a})\ge\frac12\sum_a a s_a$
by shifting the index. Summation proves both estimates.
\end{proof}

\subsection{Data for the transfer estimates}\label{obs:data}
Let $p$ be an odd prime, $P=p-1$, $h\ge1$,
$E=(\mathbb Z/p)^h$, and $X$ a connected nonempty finite free
$E$-CW complex. Use $k=\overline{\mathbb F}_p$,
the augmentation ideal $J$ of $kE$ and the span $L$ of the
variables $g_i-1$ for a group basis.
We recall the notation of Subsection~\ref{grd:ker:band}.
In the cohomology-generation specialization, take $V$ to be the
first nonzero positive cohomology group of $X$ over $k$,
assumed to occur in odd degree. If $V$ generates cohomology,
one can use the whole cohomology algebra for $A$ in all tests.

More generally take the family of Theorem~\ref{cup:mix:main}.
For the cellular cochains $C_X$ over $k$ take a morphism
$\bigoplus_\alpha k[-e_\alpha]\to C_X$ in the bounded
derived category of finite $kE$-modules, injective on
ordinary cohomology, with finitely many summands and
$e_\alpha$ nonnegative and even. Use finitely many maps
$V_\beta[-n_\beta]$ to its cone from shifted finite
$kE$-modules, with $n_\beta>0$ odd. Their ordinary images
are in cohomology of $X$ by injectivity above. Write
$V=\bigoplus_\beta V_\beta$ ignoring shifts. Take $A$ to
be the unital algebra generated by those images, the odd
classes of weight at most $P$ and the positive even classes
of weight at most one, or use instead the enlarged even list
$u_0$ of Theorem~\ref{cup:pw:concl}. Weight at most $i$ means
a cocycle representative killed by $J^{i+1}$.
Transfer means cohomological transfer to $X/E$.
It is nonzero on the entire algebra of cohomology by
the proof of Theorem~\ref{cup:mix:main}. The first positive specialization
uses the unit and the truncation into its cone as in
Subsection~\ref{grd:ker:band}. Scalar extension preserves the total
Betti number.

In all the topological tests choose an integer $t$ with
$P/4\le t\le3P/4$ and put $d=\dim J^t V/J^{t+1}V$.
This $d$ now bounds the dimensions in the applications
of Theorem~\ref{obs:tele:lemma}.
When $d>0$ the tests use $d<t$ and $P-t\ge d+1$,
automatic under the stated finite bounds or eventually
in the asymptotic ranges. As in Subsection~\ref{grd:ker:band} take
$W=J^t V$, $0\ne x\in L$ with $JW=xW$ and the shortened
quotient $\rho:W\to W'$ of Lemma~\ref{nil:str:divide} with
divided operators $B_y$ linear in $y$, commuting with
one another and with $x$, and satisfying
$\rho(yw)=x B_y\rho(w)$.
Write $\mathcal B_0$ for the unital algebra they generate.
Let $f:W'\to W$ take $\rho(w)$ to $x^{P-t}w$.
We use
\[
                    T=W'/\{v:f(\mathcal B_0 v)=0\}
\]
and the induced map $f$ on $T$.
Let $\ell_i$ be the lengths of the Jordan blocks of $x$
on $T$, with maximum $\ell$. For $d=0$ take $T=0$.
Spread means maximum minus minimum. Use $\ell=0$
and zero spread for the empty list.
We have $\dim T/xT\le d$ and $\ell\le d$.
If transfer is nonzero on $A$ and $\dim A<2^h$, then
$1\le\ell\le d$ by Subsection~\ref{grd:ker:band}.

\subsection{An observation test for arbitrary lengths}\label{obs:tele:height}
Use the setup of Subsection~\ref{grd:ker:band}, including the algebra
$A$, the layer dimension $d$ and the quotient $T$. Thus
$x$ is the chosen variable, $f:T\to W$ is the observation map,
and no nonzero $\mathcal B_0$-submodule of $T$ lies in $\ker f$.
For $j\ge0$ use the word filtrations of Subsections~\ref{grd:ker:band} and \ref{grd:end:sec}.
Thus $F_j$ is the $k[x]$-span of words of length at most $j$
in the $B_y$ on the image of $\rho(x^t V)$ in $T$.
Similarly $V_j^*$ is the $k[x^*]$-span of words of length at most
$j$ in the transposes $B_y^*$ on $f^* W^*$ in $T^*$.
Set $V_{-1}^*=0$. On $S=\ker x$ take
\[
       Z_j=S\cap(V_{j-1}^*)^\perp,\qquad
       G_a=x^{2a+1}T,\qquad S_a=S\cap G_a
\]
for $j\ge0$ and positive dyadic $a\le\ell$, where $\ell$
is the maximum block length. Also take $G_0=T$.

\begin{theorem}\label{obs:tele:heightthm}
Assume transfer is nonzero on $A$, $p>252d$ and, for some
choices in that construction, at each positive dyadic $a\le\ell$
\begin{equation}\label{obs:tele:gen}
                    S_a\subseteq\mathcal B_0 Z_a .
\end{equation}
Then $\dim A\ge2^h$. In particular this applies under the
generation hypothesis $t_a=0$ throughout in Theorem~\ref{grd:ht:main}.
No grading or bound on the spread of lengths is required.
\end{theorem}
\begin{proof}
Indeed, for $v\in S_a\cap x^{2a+1}F_{\lfloor a/2\rfloor}$
and $w\in V_{a-1}^*$ we have $w(v)=0$ by
Subsection~\ref{grd:ker:band}, equation~\eqref{grd:ker:budget}, since
$\lfloor a/2\rfloor+(a-1)+1\le2a+1$.
Thus the subspace required to generate $S_a$ there
is contained in $Z_a$, proving the implication.

Assume a deficit. Then $1\le\ell\le d$ and
$P=p-1\ge252d$. We have $\dim S=\dim T/xT\le d$,
and $B_y Z_j\subseteq Z_{j-1}$ for $j\ge1$.
Since $V_0^*$ contains $f^*W^*$, no nonzero common invariant
subspace lies in $Z_1$. Apply Theorem~\ref{obs:tele:lemma}.
For $a\ge2$ take $K_a=H_{a/2}$ and $M_a=m_{a/2}$.
Each product of $M_a$ operators from $K_a$ kills $S_a$
by \eqref{obs:tele:gen}. At $a=0,1$ take $K_0=K_1$
the intersection of $H_1$ with the kernels of all
characters on $S$, and $M_0=M_1=d$ by strict triangularity.
These subspaces form a flag. With $C_a=\operatorname{codim}K_a$,
\[
              C_0=C_1\le d+ c_1,\qquad
              \sum_{a\ge2} a C_a\le 2\sum_{b\ge1} b c_b\le48d .
\]

As in the proof of Theorem~\ref{grd:ht:main}, products from $K_a$
kill $G_a$ in length at most
\[
            3M_0+2\sum_{b>0} bM_b\le 3d+2(d+24d)=53d .
\]
Indeed a nonzero vector in $G_a$ of height $l$ has terminal
vector in every $S_b$ with $2b+1\le 2a+l$ for $a>0$,
or $2b+1\le l-1$ for $a=0$. Choose the greatest such $b$,
using zero if none exists. Then $b\ge a$, so $M_b$
factors suffice to lower the height. Each positive $b$
is used for at most $2b$ heights, and zero for at most three.
A zero required length at a positive index would mean
$S_b=0$, impossible for this choice.

Use the final norm count of Subsection~\ref{grd:ker:short} with $53d$
reserved factors, possible since $P-t\ge P/4\ge53d$.
It gives, for a nonnegative excess $e$,
\[
       (p-53d)(P+e)
          \le (3C_0+4\sum_{a>0}a C_a)P+(6+16\ell)e .
\]
Keeping the endpoint in the last summation of
Theorem~\ref{obs:tele:lemma} gives
\[
        c_1+\sum_{b\ge1} b c_b
        =2\sum_{b\ge1} b (c_b-c_{2b})\le24d.
\]
Hence the coefficient of $P$ on the right is at most
$7(d+c_1)+8(24d-c_1)\le199d$. The other coefficient
is at most $22d$, contradicting $p-53d>199d$.
\end{proof}

\subsection{A finite bound using both observation filtrations}\label{obs:tele:dual}

Keep the notation of Subsection~\ref{obs:tele:height} and
Subsections~\ref{grd:path:sec}--\ref{grd:end:sec}. For the band
$I_a=\{2a+2,\ldots,4a+1\}$, write $q_l$ for the
restricted pairing ranks of Subsection~\ref{grd:end:sec}.
Specifically, $P_l$ is $\ker x^l/(\ker x^{l-1}+x\ker x^{l+1})$
inside $T/(xT+\ker x^{l-1})$. Use its analogue on $T^*$.
Restrict the perfect pairing $([v],[w])\mapsto w(x^{l-1}v)$
to the intersections $D_l,E_l$ of these multiplicity spaces
with the respective images of $F_a,V_a^*$ in the indicated
quotients. Its rank is $q_l$. Put
\[
                  Q=\sum_{a\ge2}a\sum_{l\in I_a}q_l
\]
over dyadic indices up to $\ell$.

\begin{theorem}\label{obs:tele:dualbound}
If transfer is nonzero on $A$ then $\dim A\ge2^h$
provided $p>907d+18Q$ for some choices as above.
In particular, $p>907d$ suffices if all the indicated
pairings vanish. No generation of the kernels is assumed.
\end{theorem}
\begin{proof}
Assume a deficit, so $1\le\ell\le d$.
Use Theorem~\ref{obs:tele:lemma} on $S=\ker x$ as before,
and also on $\ker x^*$ with filtration
$\ker x^*\cap F_{j-1}^\perp$, using $F_{-1}=0$.
For the latter, $F_0$ generates $T$ under $\mathcal B_0$,
so no nonzero common invariant subspace is contained in its
annihilator. Denote the two flags and lengths by
$H_b^\pm,m_b^\pm$ respectively, with the plus sign on $S$.
Write $c_b$ for the sum of the two codimensions.
As in Subsection~\ref{obs:tele:height},
\[
            c_1+\sum_b b c_b\le48d,\qquad
            \sum_b b(m_b^++m_b^-)\le24d .
\]

\paragraph{The action on each exact length.}
For $a\ge2$ take $K_a=H_{a/2}^+\cap H_{a/2}^-$.
For products $Y,Z$ from $K_a$ of lengths $m_{a/2}^-$
and $m_{a/2}^+$ respectively, taking annihilators gives
\[
            Y T\subseteq F_{a-1}+xT,\qquad
            Z^*T^*\subseteq V_{a-1}^*+x^*T^*.
\]
Thus on the multiplicity spaces $P_l$ and $P_l(T^*)$ for
$l\in I_a$ their respective images lie in the spaces $D_l,E_l$
of Subsection~\ref{grd:end:sec}. Indeed the induced actions on the
multiplicity spaces agree with restriction on the quotients
by $xT+\ker x^{l-1}$ and its transposed counterpart.

Take $D'_l,E'_l$ to be the sums of these respective images
over the indicated products. They are invariant under all the
corresponding operators by commutation. On
$R_l=D'_l/(D'_l\cap(E'_l)^\perp)$ the dimension is at most $q_l$.
At the cost of $e_a\le\sum_{l\in I_a}q_l$ further conditions
on $K_a$ annihilate the characters on the $R_l$ in that band.
Then products of $\max_{l\in I_a}q_l$ factors vanish on all
these quotients by strict triangularity. Also $(E'_l)^\perp$
is killed by every $Z$ by adjointness. Thus
\[
             M_a=1+m_{a/2}^-+m_{a/2}^+
                              +\max_{l\in I_a}q_l
\]
factors suffice on all $P_l$ of the band. The extra one
ensures a positive length even on empty bands.

\paragraph{A flag and the total number of factors.}
Intersect each refined subspace with all later ones, obtaining
an increasing flag. At indices zero and one use the intersection
of $H_1^+\cap H_1^-$ with all the additional character cuts
and with the kernels of all characters on $T$. The latter cost
at most $d$ since every nonzero simultaneous component has
nonzero $x$-kernel. Thus $M_0=M_1=d$ suffice at those indices.
Write $C_a$ for the resulting codimensions.
The contribution of any $e_b$ to the weighted sum below
is at most $(3+4(2b-1))e_b\le8b e_b$ by geometric summation.
Consequently
\[
 \begin{split}
     3C_0+4\sum_{a>0}a C_a
       &\le7(d+c_1)+8\sum_b b c_b+8Q\le391d+8Q,\\
     6M_0+10\sum_{a>0} a M_a
       &\le6d+10(d+2\ell+48d+Q)\le516d+10Q .
 \end{split}
\]
By Lemma~\ref{grd:path:count} products of $M=516d+10Q$ factors
from the flag at index $a$ kill $G_a$.

\paragraph{Using all the factors.}
Here $M\le P$ suffices. In fact, for $l\ge P$ and variables
$y_1,\ldots,y_l$ the full product on $v\in V$ is
\[
      x^{l-P} f\big(B_{y_1}\cdots B_{y_l}\rho(x^t v)\big),
\]
using the image in $T$. To see this, first reach $W$ with
$t$ factors and use Lemma~\ref{nil:str:divide} on the rest. In the
generation argument of that lemma,
$\rho(y_1\cdots y_t v)=B_{y_1}\cdots B_{y_t}\rho(x^t v)$
by replacing one variable at a time, proving the identity.
Every one of the $l$ factors can therefore contribute to the
required $M$. Commuting $x^{l-P}$ through the operators proves
the required annihilator for $l\ge P$ at index zero and
$l\ge P+2a+1$ at positive index $a$.

The norm count of Subsection~\ref{grd:ker:short} now gives
\[
           (p-M)(P+e)\le(391d+8Q)P+(6+16\ell)e
\]
for a nonnegative excess $e$. Since $p-M>391d+8Q$
and $6+16\ell\le22d$, this is impossible.
\end{proof}

\subsection{The action on the restricted pairing}\label{obs:res:sec}

Use Subsection~\ref{obs:tele:dual}, still with $a\ge2$ dyadic
and $l\in I_a$. Let $U_l$ be the largest submodule for
the divided operators contained in $D_l$, and $W_l$
the corresponding largest submodule for their transposes
contained in $E_l$. These exist by taking sums.
Using the perfect pairing on the multiplicity spaces put
\[
       N_l=U_l/(U_l\cap W_l^\perp),\qquad
       N(a)=\bigoplus_{l\in I_a} N_l,\qquad n(a)=\dim N(a).
\]
These quotients carry the given action by adjointness, and
$n(a)\le\sum_{l\in I_a}q_l$. Let $h(a)$ be the dimension
of the span of the simultaneous characters on $N(a)$ in
$L^*$ and let $e(a)$ be the dimension of the image of $L$
acting on $N(a)$. For the zero module both are zero. Put
\[
       Q'=\sum_{a\ge2}a\min\big\{18n(a),
                   10+8e(a),\ 8h(a)+68\sqrt{n(a)}\big\},
\]
with the same range as $Q$.

\begin{theorem}\label{obs:res:test}
If transfer is nonzero on $A$ and $p>907d+Q'$ for
some choices as above, then $\dim A\ge 2^h$.
\end{theorem}
\begin{proof}
On a deficit we have $1\le\ell\le d$.
In Theorem~\ref{obs:tele:dualbound}, $D'_l\subseteq U_l$
and $E'_l\subseteq W_l$. Thus $R_l$ is a subquotient
of $N_l$. Indeed the image of $D'_l$ in $N_l$ maps
onto $R_l$ since $W_l^\perp\subseteq(E'_l)^\perp$.
For each $a$ choose a cut in $L$ of codimension $c$
such that every product of $m$ operators from this cut
kills $N(a)$. For $n(a)>0$ we have three options.
\begin{enumerate}
\item Kill all the characters at cost at most $n(a)$,
then take $m=n(a)$ by simultaneous strict triangularity.
\item Kill the entire linear image, with $c=e(a)$ and $m=1$.
\item Kill the characters at cost $h(a)$, then use
Theorem~\ref{nil:orb:nil} with parameter $\lceil\sqrt{n(a)}\rceil$.
This parameter is less than $p$ since $n(a)\le d$.
The total codimension is at most $h(a)+\sqrt{n(a)}$ and
$m\le6\sqrt{n(a)}$.
\end{enumerate}
For $n(a)=0$ take $c=m=0$.
Use these cuts in place of the extra character cuts in
Theorem~\ref{obs:tele:dualbound}. Writing $c(a),m(a)$ for
the choices, the same summation gives respective bounds
\[
        391d+8\sum_a a c(a),\qquad 516d+10\sum_a a m(a)
\]
for the coefficient of $P$ and the number of reserved factors.
Choosing the minimizing option in each band makes the
sum of these bounds at most $907d+Q'$. In particular the
reserved length is at most $P$. The other coefficient,
$6+16\ell$, is at most $22d$ and so is less than $p$
minus the reserved length as well. The same norm
contradiction proves the theorem.
\end{proof}

For instance, for a constant $c\ge0$, if $e(a)\le c$ in every band, then
$p>(927+16c)d$ suffices since $\sum_a a\le2\ell\le2d$.
This uses the operator images on the indicated subquotients,
without a bound on the individual pairing ranks.

\subsection{Removing several powers of the return variable}\label{obs:sub_6}

Use the data of Subsection~\ref{grd:ker:band}. Thus $P=p-1$,
$d$ is a single middle layer dimension, $\ell$ the maximum
Jordan length of $x$ on $T$, and $F_i$ the input filtration.
As before write $V_i^*$ for the observation spaces of
Subsection~\ref{grd:end:sec}. The two families are spanned over
$k[x]$ and $k[x^*]$ by words of length at most $i$ in the
divided operators and their transposes, starting from
$\rho(x^tV)$ and $f^*W^*$ respectively.
Recall $\ell\le d$ and the vanishing
\begin{equation}\label{obs:peel:pair}
            w(x^l C v)=0\quad
            (v\in F_i,\ w\in V_j^*,\ l\ge i+j+q+1)
\end{equation}
for all nonnegative indices and every word $C$ of length $q$, since
$x^{i+j+q+1} f(F_{i+j+q})=0$.

\begin{lemma}\label{obs:peel:step}
Fix an integer $1\le b\le d$ and put $s=2b-\lfloor b/2\rfloor$.
There is a subspace $H\subseteq L$ of codimension at most
$10d/b$ with the following property. Write $m=\lfloor d/b\rfloor$.
If $C$ is any word of length $q$ with $x^{l+1}C=0$ on $T$ and
$l\ge2s+q+1$, then for all products $Y,Z$ of $m$ operators from
$H$ we have
\[
                              x^l Z C Y=0 .
\]
\end{lemma}
\begin{proof}
Use both observation filtrations as in
the proof of Theorem~\ref{grd:end:main}, this time on the entire kernels.
On $S=\ker x$ take $S_j=S\cap(V_{2b-j}^*)^\perp$ for
$0\le j\le2b$, and $S_j=S$ thereafter. Every $B_y$ raises
the index by at most one. No nonzero submodule for the
$B_y$ lies in $S_{2b}$ because the words on $V_0^*$ exhaust
$T^*$. Apply Lemma~\ref{grd:ker:linear} with parameter $b$ and
dimension bound $d$. It kills $S_{\lfloor b/2\rfloor}$ at codimension at most $5d/b$ with
products of $m$ operators. Repeat on $\ker x^*$ using
$F_{2b-j}$ and intersect the two cuts. Taking annihilators
gives
\[
           Y T\subseteq F_s+xT,\qquad
           Z^*T^*\subseteq V_s^*+x^* T^* .
\]
Pair a vector from the first space with a functional from
the second through $x^l C$. The two error terms disappear
separately by $x^{l+1}C=0$ and commutation. The other
pairing is zero by \eqref{obs:peel:pair}. This proves the lemma.
\end{proof}

\begin{theorem}\label{obs:peel:main}
Assume transfer is nonzero on the algebra $A$ of
Subsection~\ref{grd:ker:band}, with $p>100d$. Then $\dim A\ge2^h$
if, for some choices in that construction, the spread of the
Jordan lengths of $x$ on $T$ is at most
\[
                         \max(1,\ell^2/(52d)).
\]
Use zero spread and omit the fraction for $d=0$.
No auxiliary grading is assumed.
\end{theorem}
\begin{proof}
A deficit forces $1\le\ell\le d$ as in Subsection~\ref{grd:ker:band}.
If the spread is at most one, use Theorem~\ref{grd:ker:test}.
Otherwise let $R$ be the spread, so
$2\le R\le\ell^2/(52d)\le\ell/52$.
Take $b=\lceil\ell/6\rceil$. Lemma~\ref{obs:peel:step} gives
a common subspace of codimension $r\le60d/\ell$,
with $5\le m\le6d/\ell$. Indeed $\ell\ge104$ and
$b\le\ell/6+1\le\ell/5\le d/5$.

We claim every product of $2mi$ operators from this
subspace kills $x^{\ell-i}T$ for $0\le i\le2R$.
At zero use $x^\ell=0$. For step $i\ge1$ use the lemma
with $l=\ell-i$ and the middle $q=2m(i-1)$ factors.
The inductive hypothesis gives $x^{l+1}C=0$. Since
$2s\le 3b+1$, we have
\[
     2s+q+1\le\ell/2+5+4mR-2m\le\ell/2+24\ell/52
                   \le\ell-2R.
\]
This proves the claim.

The last $R$ positions of each block lie in $x^{\ell-2R}T$
because all lengths are at least $\ell-R$. Hence $4mR$
operators kill $\ker x^R$. By commutation each such group
lowers the kernel filtration by $R$ steps, so
\[
           M=4mR\lceil\ell/R\rceil
                 \le24d(1+R/\ell)\le25d
\]
operators kill $T$. As $P\ge100d$ we have $M\le P/4\le P-t$ and
$p-M>\max(r\ell,2\ell)$. The single-cut norm estimate
of Subsection~\ref{grd:ker:band} gives
$(p-M)(P+e)\le\ell(rP+2e)$ for a nonnegative excess $e$,
a contradiction.
\end{proof}

\subsection{Shorter exceptions and terminal vectors}\label{obs:sub_7}

Use the data of Subsection~\ref{obs:sub_6}, now reusing $S$ for a subspace of $T$. For $d>0$ put
\[
      R=\max(1,\lfloor\ell^2/(52d)\rfloor),\qquad
      D_*=\max(0,\ell-R-1),\qquad S=x^{D_*}T .
\]
For $d=0$ take $R=1$, $D_*=0$ and $S=T=0$. Take the index set consisting of
zero and the powers of two $a=1,2,4,\ldots$ up to $\ell$.
Set $\delta_0=0$ and $\delta_a=2a+1$ for positive indices.
Write
\[
   G_a=x^{\delta_a}T,\qquad
   Q_a=(S+\ker(x|_{G_a}))/S,\qquad
   n_a=\dim Q_a=\#\{i:\delta_a<\ell_i<\ell-R\}.
\]
Indeed the last position of a block is in $S$ precisely
when its length is at least $\ell-R$, with all positions
understood to lie in $S$ if $D_*=0$. Let $r_a$ be the rank
of the simultaneous characters on $Q_a$ in $L^*$,
zero when $Q_a=0$, and put
\[
                  B=\sum_{a>0} a(r_a+\sqrt{n_a}).
\]

\begin{theorem}\label{obs:err:main}
Suppose transfer is nonzero on $A$. Then $\dim A\ge2^h$
if $p>600(d+B)$ for some choices in the construction.
In particular the conclusion holds eventually along sequences
with $p\to\infty$ and
\[
          d\log^3(2d+2)=o(p),\qquad
          \sum_{a>0}a\sqrt{n_a}=o(p).
\]
For the second condition it suffices that
$\ell\sum_{\ell_i<\ell-R}\ell_i=o(p^2)$.
\end{theorem}
\begin{proof}
Assume a deficit, so $1\le\ell\le d$.
If $\ell<104$, annihilate the characters on $\ker x$
and apply Theorem~\ref{nil:orb:nil} with parameter one there.
As in the proof of Theorem~\ref{grd:ker:test}, this costs codimension
at most $3d/2$ and kills $T$ in $4\ell$ steps.
Since $4\ell\le P-t$ and $p-4\ell>\max(3d\ell/2,2\ell)$,
the single-cut norm inequality is impossible.

Now suppose $\ell\ge104$, so $R\le\ell/52$.
We use a common subspace $K$ of codimension at most $60d/\ell$
on which $M\le24Rd/\ell$ factors suffice to kill
$x^{\ell-2R}T$. When $R\ge2$ this was proved in
Theorem~\ref{obs:peel:main} before using the minimum length.
When $R=1$ use Lemma~\ref{grd:ker:linear} on $x^{\ell-2}T$ with
filtration $x^{\ell-2}F_j$, dimension bound $2d$ and
parameter $\lfloor(\ell-3)/2\rfloor\ge\ell/3$.
The filtration space of index $2\lfloor(\ell-3)/2\rfloor$ is killed by $f$ and the initial
space generates, as in the proof of Theorem~\ref{grd:ker:test}.

For each index $b$ choose a subspace $K_b$ of codimension at
most $r_b+\sqrt{n_b}$ where products of $m_b\le6\sqrt{n_b}$
operators kill $Q_b$. Indeed annihilate the characters,
then apply Theorem~\ref{nil:orb:nil} with parameter
$\lceil\sqrt{n_b}\rceil<p$. For a zero quotient take
$K_b=L$ and $m_b=0$. Set
$H_a=K\cap\bigcap_{b\ge a}K_b$ and $c_a=\operatorname{codim} H_a$.
The geometric sum gives
\[
   3c_0+4\sum_{a>0} a c_a
   \le (3+8\ell)60d/\ell+6d+11 B\le500d+11B.
\]

\paragraph{A group of at most $R$ steps.}
Fix $a$ and take an arbitrary sequence of factors from $H_a$.
If $\delta_a\ge\ell-2R$, the common cut suffices on $G_a$.
Otherwise begin with a vector $v\in G_a$ killed by $x^l$,
starting at $l=\ell-\delta_a$. For $i=1,\ldots,\min(l,R)$
choose the largest index $b$ with
\[
                     \delta_b\le\min(\delta_a+l-i,\ell-2R).
\]
Thus $b\ge a$. Write $v_i$ for the successive vectors obtained
by using $m_b$ factors at step $i$, with $v_0=v$.
We claim
\[
                      x^{l-i}v_i\in x^{\ell-R-i}T .
\]
For $w=x^{l-i}v_{i-1}$ we have $w\in G_b$. By induction
$xw\in x^{\ell-R-i+1}T$, with $xw=0$ for $i=1$.
Thus $w=w'+w''$ with $w''\in x^{\ell-R-i}T\subseteq G_b$
and $w'\in\ker(x|_{G_b})$. The chosen product sends $w'$
into $S=x^{\ell-R-1}T$ and preserves $x^{\ell-R-i}T$.
Commutation gives the claim, even when the product is empty.
At the end use $M$ further factors, killing all remaining
errors in $x^{\ell-2R}T$. The vector is now killed by
$x^{l-\min(l,R)}$. Repeat with this smaller exponent.

\paragraph{Total cost.}
There are at most $\lceil\ell/R\rceil$ groups, so all common
products together use at most $25d$ factors. The exponent
$l-i$ visits each integer in $[0,\ell-\delta_a-1]$ exactly
once over the groups. The index zero is used at most three
times. Except for the largest index allowed by the cap
$\ell-2R$, a positive $b$ occurs at most $2b$ times.
For the largest one, $\ell-2R\le4b$, hence $\ell\le5b$.
Consequently a uniform bound on the total number of factors is
\[
             25d+3m_0+5\sum_{b>0} b m_b
                         \le43d+30B .
\]
Since $P>600(d+B)-1$ and $d\ge1$, products of
$m=\lfloor P/8\rfloor\le P-t$ factors from $H_a$ kill $G_a$
for every $a$.
By the final norm count in Subsection~\ref{grd:ker:short},
\[
       (p-m)(P+e)\le(500d+11B)P+(6+16\ell)e
\]
for some $e\ge0$. But $p-m>525(d+B)$, a contradiction.

Finally each $Q_a$ is a subquotient of $G_a$, so
$\sum_{a>0} a r_a=O(d\log^3(2d+2))$ by
Proposition~\ref{cup:dec:prop} as in Subsection~\ref{grd:ker:short}.
Cauchy--Schwarz gives
\[
 \left(\sum_{a>0}a\sqrt{n_a}\right)^2
       \le 2\ell\sum_{a>0}a n_a
       \le 2\ell\sum_{\ell_i<\ell-R}\ell_i ,
\]
by summing the dyadic indices for each shorter block.
\end{proof}

\subsection{A limitation of the two kernel criteria}\label{obs:bad:sec}

This is a module example concerning the auxiliary tests of
Subsections~\ref{grd:ht:sec}--\ref{grd:end:sec} and Subsection~\ref{obs:tele:height}.
It makes no assertion of realization as ordinary cohomology
of a finite free space.

Take a dyadic integer $a\ge2$ and integers
\[
      2a+2\le l\le4a+1,\qquad 1\le r<a,\qquad u\ge1.
\]
Put $\ell=l+2u$, $D=2\ell+r$, $P=p-1$ with $p$ an odd prime
and $P\ge4(D+r+1)$. Take $k=\overline{\mathbb F}_p$,
$R=k[X,Y,Z]/(X^p,Y^p,Z^p)$ with the variables given by
the three group generators minus one, and $J=(X,Y,Z)$.
Use any middle layer $P/4\le t\le3P/4$.

\begin{proposition}\label{obs:bad:main}
There is a cyclic module $V$ with $d=\dim J^t V/J^{t+1}V=D+r$.
For this fixed group basis, every admissible dividing form
$x\in\operatorname{span}_k\{X,Y,Z\}$ and every choice of
the shortened quotient in Subsection~\ref{grd:ker:band} yield a
quotient $T$ with $D$ blocks of
length $\ell$ and $r$ of length $l$. Its restricted pairing
has full rank $q_l=r$.
For the notation of Subsection~\ref{obs:tele:height},
\[
             \dim S_a/(S_a\cap\mathcal B_0 Z_a)\ge r .
\]
In particular the generation hypothesis in Theorem~\ref{grd:ht:main}
also fails.
\end{proposition}

\paragraph{Construction.}
Introduce the auxiliary commutative algebra
\[
   B=k[\xi,z,y]\big/(\xi^\ell,z^D,\xi^l y,z^r y,
                                    y^2+\xi^{2u}z^{2\ell}).
\]
As a module over $B_0=k[\xi,z]/(\xi^\ell,z^D)$ this is
\[
                        B_0\oplus y\big(B_0/(\xi^l,z^r)B_0\big)
\]
where the second summand denotes a copy of $B_0/(\xi^l,z^r)$.
Indeed multiplication with the prescribed $y^2$ is well
defined on this direct sum since $\xi^{2u}z^{2\ell}$
annihilates $(\xi^l,z^r)$, and gives an associative algebra
with the displayed presentation. Write $\sigma$ for extraction
of the coefficient of $\xi^{\ell-1}z^{D-1}$ in the first
summand. Its multiplication pairing is perfect, by the two
complementary monomial pairings on these summands with the
second taken with negative sign. Set
\[
                      \eta=y+\xi^u z^\ell .
\]
Then $\eta^2=0$ since $z^\ell y=0$. Define a linear functional
$\lambda$ on the polynomial ring by the following formula
for any monomial $M$ of total degree $j$:
\[
   \lambda(M)=
   \begin{cases}
        \sigma\big(\xi^{j-P} M(1,\eta,z)\big)&j\ge P,\\
        0&j<P .
   \end{cases}
\]
Only two monomials have nonzero value, both with value one:
\[
              X^{P-\ell-r}Z^{D-1},\qquad
              X^{P-u-r-1}Y Z^{\ell+r-1}.
\]
In particular this defines a functional on $R$. Use
\[
             V=R/\{w:\lambda(wR)=0\},
\]
writing $1$ for its cyclic generator.

\begin{proof}[Proof of Proposition~\ref{obs:bad:main}]
We have $Y^2 V=Z^D V=YZ^{\ell+r} V=0$ from the two monomials. Also
\[
                    X^{\ell-u-1}Y Z^r=Z^{\ell+r}
                    \quad\text{in } V ,
\]
since each side has the same pairing against every monomial
under $\lambda$. For $r\le j<\ell+r$ we have
$t-1-j\ge\ell$ since $t\ge D$.
Thus $X^{t-1-j} YZ^j$ reduces to zero modulo $J^{t+1}V$
by raising degree by $u$.
This proves the upper bound $d\le D+r$ on that layer.
Put $W=J^t V$ and $x=\alpha X+cY+eZ$.
If $\alpha\ne0$ then $JW=xW$, by substituting for $X$
in monomials of degree at least $t+1$ modulo $xW$.
Indeed the remainder in $Y,Z$ alone vanishes.
If $\alpha=0$ the vector $X^{t+1}$ is not in $xW$:
test against $X^{P-\ell-r-t-1} Z^{D-1}$ under $\lambda$.
Thus the admissible forms are precisely those with
$\alpha\ne0$. Also $W\ne0$, so $0<d<t$ and $P-t\ge d+1$.

\paragraph{Identification of the divided quotient.}
With the setup of Subsection~\ref{grd:ker:band} put
$w_0=\rho(x^t 1)$, taking its image in $T$.
It generates $T$ over the algebra of $x$ and the divided
operators $B_X,B_Y,B_Z$, since $V$ is cyclic and
$\rho(Mw)=x^j M(B_X,B_Y,B_Z)\rho(w)$ for a monomial $M$
of degree $j$ and $w\in W$. Also $B_Y^2 w_0=B_Z^D w_0=0$
by the generation calculation of Lemma~\ref{nil:str:divide} with
$t\ge D$, replacing the corresponding copies of $x$ in $x^t 1$.
Thus $T$ is cyclic over $k[x,B_Y,B_Z]$, as $B_x=1$.

Put $U=\alpha+c\eta+ez\in B^\times$. The replacements
\[
                x\mapsto \xi U,\qquad
                B_Y\mapsto\eta/U,\qquad B_Z\mapsto z/U
\]
define a surjective evaluation from the polynomial algebra
in three formal variables to $B$. Indeed $1/U$ is obtained
by the linear relation for $U$ and its inverse is a polynomial
in $1/U$ since $B$ is finite dimensional. One then recovers
$\xi,\eta,z$ and $y$. Denote evaluation of a polynomial $A$
by $\widetilde A$. We claim
\begin{equation}\label{obs:bad:pair}
           \lambda(f(A w_0))=\sigma(U^P\widetilde A).
\end{equation}
On $A=x^s B_Y^i B_Z^j$ we may suppose $i\le1$, $j<D$ by
the relations on both sides. As $i+j\le P-t$, the left side is
\[
          \lambda(x^{P+s-i-j}Y^i Z^j)
             =\sigma(\xi^s U^{P+s-i-j}\eta^i z^j)
\]
by the divided product formula and homogeneity in the definition
of $\lambda$. This proves \eqref{obs:bad:pair}.

Its right side gives a perfect multiplication pairing on $B$
since $U$ is a unit. Therefore $A w_0=0$ implies $\widetilde A=0$
by testing all polynomial multiples. Conversely if $\widetilde A=0$
then $\lambda(f(C A w_0))=0$ for every polynomial $C$.
For each polynomial $C'$ in the divided operators, the vector
$f(C'A w_0)\in V$ pairs to zero under $\lambda$ after arbitrary
multiplication by $X,Y,Z$ and their monomials. Indeed on $W$
these multiplications after $f$ can be moved before $f$ as
$x B_X,x B_Y,x B_Z$, respectively, by Lemma~\ref{nil:str:divide}:
for example $f(x B_Y w')=Y f(w')$ by the formula for
$\psi_{P-t}$ and $k[x]$-linearity. Hence $f(C'A w_0)=0$
by the definition of $V$, and $A w_0=0$ by the definition
of $T$. This identifies $T$ with $B$ taking $w_0$ to $1$.
The block lengths are as asserted since $x$ acts by $\xi U$.
Also $D+r=\dim T/xT\le d$, proving equality.

\paragraph{The pairing on the shorter blocks.}
For $0\le i<r$, $B_Y B_Z^i w_0$ lies in $F_a$.
Its image modulo $xT$ is $y z^i/(\alpha+ez)^{i+1}$,
since $y^2=0$ there. These vectors span the entire space
of initial positions of length $l$, by triangularity.
Their images in $Q_l(T)$ therefore fill $P_l$ from
Subsections~\ref{grd:path:sec}--\ref{grd:end:sec}.

On the dual side use the functionals
$\lambda f B_Y B_Z^j$ for $0\le j<r$, lying in $V_a^*$.
They kill the terminal vectors $\xi^{\ell-1}z^i$ of the
longer blocks since $\xi^{\ell-1}\eta=0$. Thus they have
zero initial coefficient on the longer dual blocks and
give classes in $P_l(T^*)$ under projection to $Q_l(T^*)$.
Their values on $x^{l-1}y z^i$ for $0\le i<r$ are
\[
 \sigma\left(-\xi^{\ell-1} z^{2\ell+i+j} U^{P+l-2-j}\right).
\]
These vanish for $i+j>r-1$ and are nonzero for $i+j=r-1$.
This proves $q_l=r$. The shorter terminal vectors together
with the longer ones span $\ker x$ since $U$ is a unit
with nonzero constant term. All the functionals just used
lie even in $V_{a-1}^*$ since $r<a$. Hence $Z_a$ lies in
the span of the longer terminal vectors, namely $x^{\ell-1}T$,
which is preserved by $\mathcal B_0$. All the shorter
terminal vectors belong to $S_a$ by $l-1\ge2a+1$.
This proves the remaining inequality.
\end{proof}

For example $l=2a+2$, $r=a-1$ and $u=a$ give
$\ell=4a+2$, $d=10a+2$ and $a q_l=a(a-1)$.
Thus $a q_l$ can be quadratic in $d$.
Here the shorter multiplicity space is filled on both
sides, so $N_l=P_l$. All other $N_j$ are zero by the
vanishing of the longest pairing and the absence of
other lengths. On $P_l$ the operator $B_Y$ vanishes:
modulo $\xi$ the shorter initial positions are represented
by $y z^i$ with $0\le i<r$, and $y^2=0$ there.
Consequently the image of $L$ on $N(a)$ is spanned by
the induced $B_X$ and $B_Z$. Hence $e(a)\le2$ and
$Q'\le26a$, in contrast to
$Q\ge a(a-1)$. These are comparisons of the numerical
inputs of Theorems~\ref{obs:tele:dualbound} and~\ref{obs:res:test}
on modules only.

\section{Generic matrix coefficients on radical layers}\label{sec:mat}
\subsection{Normalization on annihilator quotients}\label{mat:sub_1}

Let $k$ be an infinite field of odd characteristic $p$,
$R=k[(\mathbb Z/p)^h]$, $h\ge1$, $J$ the augmentation ideal
and $L$ the span of the chosen augmentation variables $g_i-1$.
Write $P=p-1$. For a finite $R$-module $V$ put
\[
 T_j(V)=J^j V\big/\big(J^j V\cap(0:_V J^{P-j})\big)
                    \quad(0\le j\le P).
\]
In particular $T_P=J^P V$. Besides the internal $R$-action
on $T_j$ we have maps for $0\le j<P$
\[
      E_j(y):T_j\to T_{j+1},\qquad [v]\mapsto[yv]\quad(y\in J).
\]
They are well defined by the annihilator exponents. They
commute across two steps and $E_j(L)T_j$ spans $T_{j+1}$.
There is a natural map $T_{j+1}\to T_j$ by inclusion of
representatives, whose composite after $E_j(y)$ is internal
multiplication by $y$. It need not be injective.

\begin{theorem}\label{mat:ef:normalize}
Fix $1\le t<P$, put $q=P-t$, $T=T_t$ and suppose
\[
                    \tau=\dim T/JT\le\min(t,q).
\]
For general $x\in L$ both $E_{t-1}(x)$ and $E_t(x)$
are isomorphisms. Internally $JT=xT$. The operators
$B_y=E_t(x)^{-1}E_t(y)$, $y\in J$, are commuting
$R$-endomorphisms with $B_x=1$ and $y=xB_y$ on $T$.
Write $u(v)=[x^t v]$ and $f([w])=x^q w\in J^P V$.
With $\mathcal B_0$ the unital algebra generated by the
$B_y$ for $y\in L$, we have
\[
 \mathcal B_0 u(V)=T,\quad
 \{w\in T:f(\mathcal B_0 w)=0\}=0,\quad
 x^\tau T=0,\quad J^{P+\tau}V=0 .
\]
For $N\ge P$ and $y_i\in L$ we have
\begin{equation}\label{mat:ef:all}
      y_1\cdots y_N v=x^{N-P} f(B_{y_1}\cdots B_{y_N}u(v)).
\end{equation}
\end{theorem}

\begin{proof}
If $T=0$ then $J^P V=0$ and all $T_j=0$.
Otherwise on the quotients $T_j/JT_j$ the maps induced by
the $E_j$ give a graded module generated in degree zero.
Use the general linear form argument of \cite[Theorem~5.7, proof]{Goel26d} in degree $t$. This argument uses only generation
in degree zero, commutation, $t<p$, and the dimension bound
at that degree. For clarity, if a maximal-rank $x$ fails to
surject, take a nonzero functional annihilating its image,
and choose $y,v$ with nonzero evaluation on $y^t v$ by
polarization. Deform the functional to annihilate the image
of $x+zy$ by solving on a maximal minor, regularly at zero.
Its values on $x^i y^{t-i}v$ have distinct orders $i$
at zero, forcing at least $t+1$ dimensions.
Thus the induced map onto the top of $T_t$ is surjective.
This propagates to every later map by generation and
commutation, and nilpotence of $J$ lifts surjectivity
to the modules. In particular $E_t(x)$ is onto.
Composing with the natural map back gives $JT=xT$,
since the image of that natural map is $JT$.
As $\ker x$ on $T$ contains the socle and has dimension
$\tau$, we obtain $\dim(0:_T J)\le\tau$.

Use the vector space dual with the transposed $R$-action.
There are natural perfect pairings
\[
                  T_j(V)\times T_{P-j}(V^*)\to k
\]
by evaluation. Indeed the annihilator of $J^jV$ in $V^*$
is $(0:_{V^*}J^j)$, with the analogous assertion on the
other side. The $E_j(y)$ have adjoints $E_{P-j-1}(y)$.
The top of $T_q(V^*)$ therefore has dimension at most
$\tau\le q$. Apply the same surjectivity argument there.
The two nonempty open sets for $x$ intersect since $k$
is infinite. This gives injectivity of $E_t(x)$ and
$E_{t-1}(x)$ as well as the preceding surjections.

Put $X=E_t(x)$ and $X_-=E_{t-1}(x)$. We have
$E_t(y)=XB_y$, $E_{t-1}(y)=B_y X_-$ by the two-step
commutation. Comparison of $E_t(y)E_{t-1}(z)$ in both
orders proves commutation of all $B_y$. Projection back
to $T$ gives $y=xB_y$ internally. For $w\in J^t V$ and a
lift $w'$ of $B_y[w]$ we have
$yw-xw'\in(0:_V J^{q-1})$. Consequently for $i\le q$
\begin{equation}\label{mat:ef:return}
     f(B_{y_1}\cdots B_{y_i}[w])=x^{q-i}y_1\cdots y_i w ,
\end{equation}
by successive replacement. At $i=q$ this proves the
assertion about the kernel of $f$.

For $i\le t$, applying $B_{y_1}\cdots B_{y_i}$ to $u(v)$
gives the class of $x^{t-i}y_1\cdots y_i v$, by replacing
one $x$ at a time using $E_t(x)$ injective. This proves
generation. Combining these replacements with
\eqref{mat:ef:return} gives \eqref{mat:ef:all} at $N=P$.
The other cases follow by $R$-linearity and $y=xB_y$
on $T$.

Let $F_i$ be the $k[x]$-span of words of length at most
$i$ on $u(V)$. For all $i\ge0$ we have
$x^{i+1} f(F_i)=0$. Indeed for a word of length $j\le i$
one can move $j$ of those $x$ factors through $f$ and
replace them by $y$ on $T$. This gives
$x^{P+i+1-j} y_1\cdots y_j v=0$.
Since $T/xT$ has dimension $\tau$ and is generated by
the initial space under these operators, words of length
at most $\tau-1$ span modulo $x$ by successive growth.
Thus $F_{\tau-1}=T$ by nilpotence. We get $f(x^\tau T)=0$,
so $x^\tau T=0$ by the kernel assertion. Now
\eqref{mat:ef:all} gives $J^{P+\tau}V=0$.
\end{proof}

\subsection{The two finite estimates}\label{mat:sub_2}
Apply the construction over the algebraic closure of the prime
field, with $V$ the direct sum of the input modules of
Theorem~\ref{cup:mix:main}. Use its generator algebra $A$, also
allowing the extended list $u_0$ of Theorem~\ref{cup:pw:concl}.
Thus $X$ is a connected nonempty finite free
$(\mathbb Z/p)^h$-CW complex at an odd prime with $h\ge1$.
Weight at most $i$ means that a representative cocycle
is killed by $J^{i+1}$. More explicitly, take the cone
of a map from a finite direct sum of trivial modules in
nonnegative even degrees to the finite free cellular cochains,
injective on ordinary cohomology. Use finitely many derived
maps to this cone from finite $R$-modules each placed in a
positive odd degree. Take $V$ to be their direct sum ignoring
shifts. Under the canonical identification of the odd
cohomology of the cone with that of $X$, the unital algebra
$A$ is generated by the ordinary images, all odd classes
of weight at most $P$, and all positive even classes of
weight at most one (or the enlarged even list cited above).
Transfer is cohomological transfer to the orbit space.
It is nonzero on the whole cohomology algebra by
the proof of Theorem~\ref{cup:mix:main}. If the first positive cohomology group is in odd degree
one may take that group as $V$ as explained there.

\begin{theorem}\label{mat:ef:appl}
Assume transfer is nonzero on $A$. For a single integer
$1\le t<P$ write
\[
  \tau=\dim\frac{J^t V}
     {J^{t+1}V+\big(J^t V\cap (0:_V J^{P-t})\big)} .
\]
Suppose $\tau\le\min(t,P-t)$. Then $\dim A\ge 2^h$ if
$p>116\tau^{3/2}$. If the input module is generated in
degree zero in an auxiliary nonnegative grading with the
chosen variables acting in degree one, $p>78\tau$ suffices.
No size condition on $J^tV/J^{t+1}V$ is imposed.
\end{theorem}
\begin{proof}
Suppose $\dim A<2^h$. Then $J^P V\ne0$ by
the proofs of Theorems~\ref{cup:mix:main} and \ref{cup:pw:concl}, so $\tau\ge1$.
By Theorem~\ref{mat:ef:normalize}, $J^{P+\tau}V=0$.
Use the simultaneous representatives and norm count from
those same proofs, with the exponent allowance $\tau$.
The argument only needs monomial annihilators of $V$
in one adapted basis. In a surviving summand of the norm
write $e$ for the excess above $hP$ in total assigned
degree, and $w_i$ for the positive part of the excess above
$P$ in each odd slot. We have $e\ge0$,
$w_i\le\tau$ and $P+e\le\sum_i w_i$.

\paragraph{Arbitrary action.}
Use the proof of Lemma~\ref{nil:fgr:rank} with $T$ in place of
the shortened module, input $u(V)$, return map $xf$, and
both its dimension and length parameters $d,q$ set to $\tau$.
Here the notation $q$ in that lemma is unrelated to $P-t$.
The needed hypotheses hold: $\dim T/xT=\tau$, $x^\tau T=0$,
and $\mathcal B_0 u(V)=T$. For a single cyclic input in
$u(V)$, the word span through length $i$ is killed by
$x^i(xf)$, by the calculation on $F_i$ above. These are
all the properties of the construction used in that proof.
Thus the ranks $r_a$ of the characters on components with
$x^{2a+1} f$ nonzero satisfy
$\sum_a a r_a\le24\tau\sqrt{\tau}$ over positive dyadic
indices by Subsection~\ref{nil:fc:sec}.

Set $D=2\lceil\sqrt{\tau}\rceil+2$. Use
Theorem~\ref{nil:orb:nil} on the simultaneous nilpotent parts
on $T/xT$ with parameter $\lceil\sqrt{\tau}\rceil$.
At codimension at most $\sqrt{\tau}$ all products of $D$
of those parts vanish. Intersect with the kernels of the
characters at $a$, and at index zero use all characters.
The resulting increasing flag has codimensions $c_a$
satisfying $c_0\le2\tau$ and
$\sum_{0<a\le\tau}a c_a\le26\tau^{3/2}$ over dyadic indices.
By \eqref{mat:ef:all} a product of length $N\ge P$ with
at least $D\tau$ factors in the indicated subspace kills
$V$, requiring $N\ge p+2a$ for $a>0$.
Indeed $x^{N-P}f$ kills every uncounted component.
On each counted component every $D$ chosen factors give
an extra factor $x$ and $x^\tau T=0$. All $N$ factors
are available, even if $t$ is near $P$.
After passing to representatives, the positive $w_i$
are counted at zero and those at least $2a+2$ at $a$.
As in Subsection~\ref{nil:fc:sec}, each counted slot uses at least
$p-D\tau$ factors outside the indicated subspace.
Charging three at zero and $4a$ at each positive index,
with the same bound $2e$ on nonlinear contributions, gives
\[
       (p-D\tau)(P+e)\le110\tau^{3/2}P+(6+16\tau)e .
\]
This contradicts $p>116\tau^{3/2}$ since
$D\tau\le6\tau^{3/2}$.

\paragraph{Graded action.}
Use the actual degree-$t$ space of $T$, of dimension $\tau$
since $T$ is generated in degree $t$. Each $B_y$ for $y\in L$
preserves it since $E_t(x)$ and $E_t(y)$ have degree one.
It is generated under these operators by $u(V_0)$, by
homogeneity in the replacement argument.
Use Lemma~\ref{grd:cg:rank} on this space. For dyadic
$4\le a\le\tau$ annihilate the characters of the components
not contained in the words through length $a$ on $u(V_0)$,
and at zero annihilate all characters. Their ranks satisfy
$r_0\le\tau$, $\sum a r_a\le36\tau$.
Now a product of degree $N\ge P$ with $\tau$ factors
from the cut at zero kills $V_0$ by strict triangularity
and \eqref{mat:ef:all}. For the cut at $a>0$ use $N\ge p+a$,
since the remaining components are killed by $x^{a+1}f$.
The conclusions extend to $V$ by generation.
The same count as in Theorem~\ref{grd:cg:main}, with thresholds
$w_i>0$ and $w_i\ge a+2$, gives
\[
      (p-\tau)(P+e)\le77\tau P+(10+8\tau)e .
\]
This is impossible for $p>78\tau$.
\end{proof}

\paragraph{A gap even on cyclic modules.}
Kill every monomial of degree at least $P$ except $x_1^P$
in the truncated polynomial ring. The remaining monomials
form a down-set, so this is a cyclic quotient. For
$1\le t<P$ the layer width is $\binom{h+t-1}{t}$,
whereas $\tau=1$ since only $x_1^t$ can contribute
to degree $P$. The module is graded. This illustrates the
size comparison only, with no topological realization assumed.

\subsection{One matrix coefficient}\label{mat:gen:sec}

Continue with the finite estimates of Theorem~\ref{mat:ef:appl}.
Choose a basis $e_1,\ldots,e_n$ of the entire input module $V$
and dual basis $e_1^*,\ldots,e_n^*$.
Use $2n$ algebraically independent variables and write
\[
     K=k(z_1,\ldots,z_n,w_1,\ldots,w_n),\quad
     v=\sum_i z_i e_i,\quad \varphi=\sum_i w_i e_i^*,\quad
     \lambda(r)=\varphi(rv)\quad (r\in R_K=K\otimes_k R).
\]
Denote by $K_s$ a separable closure of $K$.
Use the same notation for scalar extensions of the objects.
A word is a product of elements of $L$, in any order.

\begin{lemma}\label{mat:gen:diff}
Suppose a flag of subspaces $H$ of $L_{K_s}$ has attached
tests $(N,D)$ for nonnegative integers $N,D$, saying that $\lambda$ vanishes on all words of
length at least $N$ having at least $D$ factors in the
indicated subspace, with other factors arbitrary in $L_{K_s}$.
Then a flag over $k$ with the same dimensions satisfies
all the corresponding tests $(N,D+2)$ for vanishing as
operators on $V$. A test of vanishing on \emph{all} words
of a given length passes unchanged.
\end{lemma}
\begin{proof}
Each partial derivative extends to $K_s$. Indeed on each
finite separable extension differentiate the minimal polynomial
of a generator and divide by its nonzero formal derivative
with the appropriate sign. Uniqueness gives compatibility.

Take a word $M$ with at least $D+1$ indicated factors.
In the identity $\varphi(Mv)=0$ differentiate in $z_i$.
The terms from differentiating a factor of $M$ vanish
separately because that factor remains in $L_{K_s}$ and
the other factors still meet the test. This gives
$\varphi(M e_i)=0$ for every such word.
Apply the same argument in $w_j$ to this new identity
for words with at least $D+2$ indicated factors.
We obtain $e_j^*(M e_i)=0$ for all $i,j$.
For an unrestricted test it suffices to take words in
the original variables over $k$ and compare coefficients
of $w_j z_i$ in the original identity.

Choose an adapted basis of the flag over $K_s$. The tests
are polynomial equations over $k$ on the entries of this
basis, since it suffices by multilinearity to test basis
words, and words longer than $hP$ are zero. Include an
inverse for the determinant by one extra equation.
The system has a solution over $K_s$, so it has a solution
over the algebraically closed field $k$ by the weak
Nullstellensatz. To recall this last step, quotient the
coordinate ring of the equations by a maximal ideal. The resulting
field is a finitely generated $k$-algebra. Choose a maximal
algebraically independent sublist of a finite generating list.
By clearing denominators in monic equations for the remaining
generators the field is integral over the polynomial ring on the
sublist with one nonzero polynomial inverted. Such a base ring
must be a field, by applying integrality to inverses. A nonempty
sublist is impossible, since over the infinite $k$ there is a
linear polynomial in one variable not dividing the inverted
polynomial. Thus the field is $k$ by algebraic closedness.
The corresponding basis and flag work
simultaneously.
\end{proof}

\paragraph{Why the cuts can be chosen over $K_s$.}
In the proof of Theorem~\ref{mat:ef:appl} applied to a module
over $K$ of effective width $0<\tau<p$, the subspaces for
the product tests, before taking cochain representatives,
can be chosen over $K_s$.
Indeed Theorem~\ref{mat:ef:normalize} works over $K$ itself.
Every simultaneous character needed in either proof occurs
on a space of dimension at most $\tau$. For the filtered
test, each nonzero generalized eigenspace in $T$
survives modulo $xT$ since $x$ is nilpotent and preserves
that decomposition. For the graded test one uses only
the degree-$t$ space, with the grading defined over $K$.
All roots of the characteristic polynomials on these small
spaces belong to $K_s$: each irreducible factor has degree
less than $p$, hence is separable. Decomposing for a basis
of the commuting operators therefore works over $K_s$,
also on all of $T$ in the filtered case.
The rank estimates can be checked after extension to an
algebraic closure since they use dimensions of linear images,
spans and word spaces. The extra cut for commuting nilpotents
in Theorem~\ref{nil:orb:nil} uses only an infinite field of
characteristic larger than its integer parameter.
Thus all cuts used for the two flags are available over
$K_s$ before differentiation.

\subsection{Two ranks of a matrix of products}\label{mat:gen:mat}

Use the grading on $R_K$ giving every chosen augmentation
variable degree one. Write $R_{K,t}$ for the homogeneous part
of degree $t$. No grading on $V$ is assumed.
For subspaces $U,W$ of $R_K$ write $r(U,W)$ for the rank
over $K$ of the bilinear form $(c,b)\mapsto\lambda(cb)$
on $U\times W$. For a single integer $1\le t<P$ put
$q=P-t$ and
\[
  \alpha=r(R_{K,t},J^q),\qquad
  \beta=r(J^t,J^q)-r(J^{t+1},J^q).
\]
Both are determined by a single matrix with entries linear
in each of the two lists of variables. In particular
$0\le\beta\le\alpha$ by $J^t=R_{K,t}+J^{t+1}$.

Let $I$ be the largest ideal in the kernel of $\lambda$,
namely $I=\{c:\lambda(c R_K)=0\}$. Let $I^{\rm gr}$
be the sum of the homogeneous pieces $I\cap R_{K,j}$.
This is the largest homogeneous ideal in that kernel,
since multiplying a homogeneous element of $I$ by any
homogeneous element gives another such element.

Use the same definitions over $k$ for a specialized functional.
The two cyclic quotients will be $R_K/I$ and $R_K/I^{\rm gr}$.

\begin{theorem}\label{mat:gen:main}
Keep the topological setting, the input module $V$ and the
algebra $A$ of Theorem~\ref{mat:ef:appl}. Suppose transfer is
nonzero on $A$. Then $\dim A\ge2^h$ if either
\[
 \begin{array}{ll}
   \alpha\le\min(t,q) &\text{and}\quad p>78\alpha+2,\\
   \beta \le\min(t,q) &\text{and}\quad p>116\beta^{3/2}+2 .
 \end{array}
\]
In particular both tests apply to generation by the first
positive group in odd degree, with arbitrary action on it. The generic matrix-coefficient ranks $\alpha$ and $\beta$
are unchanged by extending the prime field before adjoining
the indeterminates, by the minor criterion.
\end{theorem}
\begin{proof}
For the cyclic module $R_K/I$ the effective width of
Theorem~\ref{mat:ef:appl} equals $\beta$.
Indeed the map $c\mapsto\lambda(c\,\cdot\,)|_{J^q}$ on $J^t$
has kernel the elements with $cJ^q\subseteq I$, because
$J^q$ is an ideal. Thus its image identifies with
$T_t(R_K/I)$, and the image of $J^{t+1}$ with the radical
of this module.

For $R_K/I^{\rm gr}$ the effective width is $\alpha$.
Here the top of $T_t$ is precisely its degree-$t$ part
by homogeneity and generation. For $c\in R_{K,t}$ the
condition $\lambda(cJ^q)=0$ is equivalent to
$cJ^q\subseteq I^{\rm gr}$: the preceding argument gives
containment in $I$, and we may take homogeneous generators
as a vector space basis of $J^q$. This proves the identity
of widths.

Suppose a deficit holds. If either width is zero then
$\lambda(J^P)=0$ by the corresponding quotient and
Theorem~\ref{mat:ef:normalize}. This implies $J^P V=0$ by
Lemma~\ref{mat:gen:diff}, already a contradiction.
Otherwise use the indicated cyclic quotient with width
$\tau=\alpha$ or $\tau=\beta$, respectively.
Theorem~\ref{mat:ef:normalize} on that quotient gives vanishing
of $\lambda$ on $J^{P+\tau}$, so $J^{P+\tau}V=0$.
Apply only the word estimates in the proof of
Theorem~\ref{mat:ef:appl} to this quotient. They are algebraic
statements about a finite module and do not require any
cochain map from the quotient. In particular every
annihilation test gives the same vanishing test on $\lambda$.
Use Subsection~\ref{mat:gen:sec} to transfer the whole flag to $V$.

For the graded quotient the tests concern length at least
$P$ at zero and $p+a$ at positive dyadic $a\ge4$.
They now require $\tau+2$ factors from the indicated
subspace instead of $\tau$. In the ungraded quotient case
the lengths are $P$ and $p+2a$ for dyadic $a\ge1$, and the
factor threshold becomes $D\tau+2$ where
$D=2\lceil\sqrt\tau\rceil+2$.
The codimensions, length cutoffs and weight allowance are
unchanged. Consequently the same simultaneous representatives
on the original cochain complex and the same norm count as in
Theorem~\ref{mat:ef:appl} give, respectively,
\[
 \begin{aligned}
       (p-\tau-2)(P+e)&\le77\tau P+(10+8\tau)e,\\
       (p-D\tau-2)(P+e)&\le110\tau^{3/2}P+(6+16\tau)e,
 \end{aligned}
\]
using only the line for the chosen quotient, with $e\ge0$.
Since $D\tau\le6\tau^{3/2}$ each line contradicts its stated
hypothesis.
\end{proof}

\paragraph{Multiplicity of an input summand.}
For instance take $h\ge2$ and let $V$ be a direct sum of
$N\ge1$ copies of $B=k[X,Y]/(X^p,Y^s)$, where
$1\le s\le\min(t,q)$ and any further variables act trivially.
The effective width of $V$ is $Ns$, since the $s$
degree-$t$ monomials on each copy pair perfectly against
their complements in $X^P Y^{s-1}$, all of degree at
least $q$. But $\alpha=\beta=s$.
Indeed the generic coefficient factors through $B_K$ and
is nonzero on its one-dimensional socle, since the socle
monomial acts nontrivially. The resulting multiplication
pairing on $B_K$ is perfect: every nonzero ideal meets the
socle by nilpotence of the radical. Thus both cyclic quotients
above equal $B_K$. This comparison of widths requires no
realization assumption on $V$.

\subsection{Consequences for individual cyclic modules}\label{mat:gen:orbits}

Continue with Theorem~\ref{mat:gen:main}. Write $V^*$ for the
vector space dual with transposed $R$-action. Let $U\subseteq V$
and $W\subseteq V^*$ be any subspaces with $RU=V$ and $RW=V^*$.
Take generic $v\in U$ and $\varphi\in W$ independently, using
coordinates in bases of the two subspaces. Define
$\lambda,I,I^{\rm gr}$ as in Subsections~\ref{mat:gen:sec} and~\ref{mat:gen:mat} over the
corresponding rational function field $K$. Put
\[
      b=\left\lceil\left(\frac{p-2}{116}\right)^{2/3}\right\rceil,
              \qquad c=\left\lceil\frac{p-2}{78}\right\rceil .
\]

\begin{theorem}\label{mat:gen:large}
Theorem~\ref{mat:gen:main} holds with the two generic inputs
restricted to $U,W$. If transfer is nonzero on $A$ and
$\dim A<2^h$, then
\[
           \dim_K R_K/I\ \ge\ b(p+1-b),\qquad
           \dim_K R_K/I^{\rm gr}\ \ge\ c(p+1-c).
\]
Both estimates hold simultaneously for a pair over $k$.
In particular $V$ has a cyclic subquotient of dimension at
least $b(p+1-b)$ with one-dimensional socle.

Still assuming nonzero transfer on $A$ and $\dim A<2^h$,
suppose in addition that $V$ has a nonnegative auxiliary grading
generated in degree zero with the chosen augmentation variables
of degree one. Choosing $U=V_0$ afresh then gives a cyclic
submodule $Rv$ with $v\in V_0$ and $\dim Rv\ge c(p+1-c)$.
Without this grading the second estimate concerns the quotient
by the homogeneous ideal.
\end{theorem}

\begin{proof}
Differentiating in the coordinates of $U,W$ as in
Lemma~\ref{mat:gen:diff} gives vanishing of $\psi(Mu)$ for all
$u\in U$, $\psi\in W$ and words $M$ meeting the transferred
test. The same holds for unrestricted tests in all lengths
above a cutoff, by coefficient comparison. Appending any
additional factors preserves these tests. Thus
$\psi(rMs u)=0$ for all $r,s\in R$ by linearity.
The generation assumptions give $MV=0$. The same flag
specialization and rank proofs apply.

Suppose a deficit holds with nonzero transfer.
Then $J^P V\ne0$, so $\lambda(J^P)\ne0$ by the preceding
argument. For $1\le t<P$ write $\alpha_t,\beta_t$ for the
two ranks of Subsection~\ref{mat:gen:mat}. By Theorem~\ref{mat:gen:main}
\[
          \beta_t\ge\min(t+1,p-t,b),\qquad
          \alpha_t\ge\min(t+1,p-t,c).
\]
Indeed each width either exceeds $\min(t,P-t)$ or must
fail its prime inequality. Each width is bounded above by
the full radical layer dimension at $t$ of its respective
quotient. At $t=0,P$ both full layers have dimension at least
one by $\lambda(J^P)\ne0$ and nilpotence. For either
$u=b$ or $u=c$ we have $1\le u\le(p+1)/2$, so
\[
                \sum_{t=0}^{p-1}\min(t+1,p-t,u)=u(p+1-u).
\]
This proves the dimension bounds.

For specialization the first dimension is the rank of
$\lambda(rs)$ on $R_K\times R_K$, and the second is the
sum over all $j$ of the ranks with first input restricted
to $R_{K,j}$. Preserve these finitely many ranks by keeping
one maximal nonzero minor of each positive rank nonzero,
possible over the infinite field $k$. Write $I$ and
$I^{\rm gr}$ also for the ideals computed at this pair.
The quotient $R/I$ is a quotient of $Rv$ since
$\operatorname{ann}_R(v)\subseteq I$. Its multiplication
pairing under $\lambda$ is perfect by definition, so its
socle is the orthogonal complement of its radical and
has dimension one. Finally in the graded case take $U=V_0$.
Then $\operatorname{ann}_R(v)$ is homogeneous and lies even
in $I^{\rm gr}$. Hence $Rv$ surjects onto $R/I^{\rm gr}$,
as required.
\end{proof}

\subsection{A quotient and its changes of coordinates}\label{mat:int:base}

We return to the original module and assume the full layer
hypotheses in the next two sections only. Use $k=\overline{\mathbb F}_p$ at an odd prime $p$, put $P=p-1$
and let $V$ be any finite module over $R=kE$ for
$E=(\mathbb Z/p)^h$, $h\ge1$. Let $J$ be the augmentation
ideal. Write $L$ for the span of the $g_i-1$ for a chosen
group basis. Take an integer $t$ with $1\le t<P$,
$W=J^tV\ne0$, $q=P-t$ and
\[
             d=\dim W/JW,\qquad q\ge d+1 .
\]
Suppose $x\in L$ is nonzero with $xW=JW$.

Recall the construction of Lemma~\ref{nil:str:divide} and
Subsection~\ref{grd:ker:band}. On a shortened quotient $\rho:W\to W'$
one has divided operators $B_s$ for $s\in L$, linear
in $s$ and commuting with one another and $x$. Write
$\mathcal B_0$ for their unital algebra. On $W'$ take
$f(\rho(w))=x^q w$ and form
\[
                   T=W'/\{v:f(\mathcal B_0v)=0\}.
\]
The denominator is $x$-stable and the induced $f:T\to W$
has no nonzero $\mathcal B_0$-submodule in its kernel.
Use $\pi$ for the resulting map from $W$ onto $T$.
We include $T=0$, where statements about its operators
and flags are vacuous.

\begin{theorem}\label{mat:int:quot}
The map $\pi$ identifies $T$ with the intrinsic $R$-module
\[
                   W/(0:_W J^{P-t}).
\]
On this quotient $B_s$ extends uniquely to all $s\in J$
by the formula
\begin{equation}\label{mat:int:div}
             B_s\pi(w)=\pi(v),\qquad xv=sw,\quad v\in W .
\end{equation}
It is $R$-linear in $s$, with $B_x=1$.
If another group basis and form $x'$ satisfy $x'W=JW$,
write $U=B_{x'}$. Then $U$ is invertible and on the
common quotient the new operators and map are
\[
                    B'_s=U^{-1}B_s,\qquad f'=f U^q.
\]
In particular all such choices and all shortenings in
Lemma~\ref{nil:str:divide} give the same block lengths.
\end{theorem}

\begin{proof}
By the divided product identity in Lemma~\ref{nil:str:divide},
$f B_{s_1}\cdots B_{s_j}\rho(w)=x^{q-j}s_1\cdots s_jw$
for $s_i\in L$, $0\le j\le q$. Thus $\pi(w)=0$ implies
$J^q w=0$. For the converse put $v=\rho(w)$ and let
$D=k[x]\mathcal B_0 v\subseteq W'$. Its dimension modulo
$x$ is at most $d$, since $\dim\ker(x|_D)\le\dim\ker(x|_{W'})$
and $W'$ is a quotient of $W$. Modulo $xD$ the words up to
length $d-1$ on $v$ span by successive growth from one
generator. By nilpotence of $x$ they therefore span $D$
over $k[x]$. If $J^q w=0$, the identity kills these
generators under $f$ and hence $f(D)=0$. This proves the
description. The quotient is $R$-linear since
$\rho(sw)=xB_s\rho(w)$ for $s\in L$ and the denominator
is stable under these products.

For $s\in L$, the polynomial presentation used in the proof
of Lemma~\ref{nil:str:divide} represents multiplication by $s$ on $W$
by $X C_s$ with $X$ acting by $x$. On a lift of $w$ the
matrix $C_s$ thus gives a solution $v$ of $xv=sw$ before
passing to the shortened quotient, with $\pi(v)=B_s\pi(w)$.
All such solutions have the same image since $\ker(x|_W)$
is killed by $\rho$. For $s\in J$, write it as an
$R$-linear combination of members of $L$ and take the
same combination of solutions. Its image depends only on
$s$ and $\pi(w)$ by the preceding argument, proving
\eqref{mat:int:div} and $R$-linearity. All these operators
commute since the $R$-action on $T$ is generated by the
$xB_s$ for $s\in L$.

For arbitrary $w\in W$ choose $v\in W$ with $x'v=xw$.
Then $U\pi(v)=\pi(w)$ by \eqref{mat:int:div}, so $U$ is
invertible. If $x'v=sw$, we have $B'_s\pi(w)=\pi(v)$
and $U\pi(v)=B_s\pi(w)$. This gives the first formula.
For every $s\in J$, $f B_s\pi(w)=x^{q-1}sw$ by
\eqref{mat:int:div}. Repeating the division on $W$ gives
$f U^q\pi(w)=(x')^q w$, proving the second formula.
Since $x'=xU$ on $T$, all powers of the two forms
have the same kernels and images.
\end{proof}

\paragraph{The two word filtrations.}
Use $F_i,V_i^*$ from Subsections~\ref{grd:ker:band} and \ref{grd:end:sec}, namely
the $k[x]$-span of the words up to length $i$ on
$\pi(x^t V)$, and the corresponding $k[x^*]$-span on
$f^*W^*$ using transposes. Both starting spaces are
$R$-stable, with transposed action on the dual, since
$\pi$ and $f$ are $R$-linear. As all operators commute
with $R$, the filtrations are also $R$-stable. Thus one
can take the words in $B_s$ for all $s\in J$ by
$R$-linearity. One may take exactly $i$ factors since
$B_x=1$.

\begin{corollary}\label{mat:int:words}
With the choices of Theorem~\ref{mat:int:quot},
\[
                 F'_i=U^{t-i}F_i,\qquad
                 (V'_i)^*=(U^*)^{q-i} V_i^* .
\]
\end{corollary}
\begin{proof}
For $0\le j<t$ and $v\in V$ the two vectors
$w=(x')^j x^{t-j}v$ and $w'=(x')^{j+1}x^{t-j-1}v$
in $W$ satisfy $xw'=x'w$. Hence $U\pi(w)=\pi(w')$.
Iterating gives $\pi((x')^t V)=U^t\pi(x^t V)$.
The formulas now follow from the transformation of $f$
and of words of length exactly $i$.
\end{proof}

\begin{proposition}\label{mat:int:layers}
For any integer $\delta\ge1$ let $t'=t+\delta$ be another index satisfying the hypotheses
at the start of this section, with $W_2=J^{t'}V$ and
$d_2=\dim W_2/JW_2$. Then $x^{\delta}$ induces an isomorphism
$T_t\to T_{t'}$ for this same $x$, intertwining division,
the $R$-action and the two word filtrations. Under inclusion
$W_2\subseteq W$ it identifies the maps $f$.
\end{proposition}
\begin{proof}
Since $xW=JW$, we have $x^{\delta}W=W_2$, $xW_2=JW_2$ and
$d_2\le d$. Multiplication by $x^{\delta}$ takes $(0:_W J^q)$
into $(0:_{W_2}J^{q-\delta})$ and gives a surjection of the
indicated quotients. It intertwines all the $B_s$ by
multiplying $xv=sw$ by $x^{\delta}$ in \eqref{mat:int:div}.
The composite with the later $f$ and inclusion is the
earlier $f$, since $x^{q-\delta}x^{\delta}=x^q$.
Thus the kernel of the surjection is invariant and lies
in the kernel of the earlier $f$, so it is zero.
The input spaces agree since $x^{\delta} x^t V=x^{t'}V$.
Restriction of functionals from $W$ to $W_2$ is surjective,
proving agreement also of the transposed starting spaces
under the dual isomorphism.
\end{proof}

In particular if $d<P/4$ at one middle index $P/4\le t\le3P/4$,
the comparison works through every later middle index with
$J^{t'}V\ne0$, since $P-t'\ge\lceil P/4\rceil\ge d+1$.
If a later $J^{t'}V$ vanishes, $J^PV=0$ so the original
quotient was already zero.

\subsection{What the tests depend on}\label{mat:int:tests}

Use Subsections~\ref{obs:tele:height}--\ref{obs:res:sec} with the choices of
Subsection~\ref{mat:int:base}. Let $S=\ker x$ on $T$,
$S_a=S\cap x^{2a+1}T$ and, for positive indices, let
\[
          Z_j=S\cap(V_{j-1}^*)^\perp,\qquad
          S_{a,j}=S_a\cap x^{2a+1}F_j .
\]
Use $S_{a,0}$ also at index $j=0$. Here $a$ runs over positive
powers of two starting at $1$ and at most $\ell$, the largest Jordan length on $T$,
with an empty list when $T=0$.
For each integer $l\ge1$, on the multiplicity space
\[
          P_l=\ker x^l/(\ker x^{l-1}+x\ker x^{l+1})
                    \subseteq T/(xT+\ker x^{l-1})
\]
and the analogous space on $T^*$, use the pairing
$([v],[w])\mapsto w(x^{l-1}v)$.
For $l\in I_a=\{2a+2,\ldots,4a+1\}$ put
$D_l=P_l\cap\operatorname{im}F_a$ in this ambient quotient,
and use $E_l$ for its counterpart from $V_a^*$ in the dual
construction. Here $E_l$ denotes a space, distinct from the
transition maps of Subsection~\ref{mat:sub_1}. Take the largest subspaces $U_l,W_l$
of $D_l,E_l$ invariant under the divided operators and their
transposes, respectively, and put
$N_l=U_l/(U_l\cap W_l^\perp)$. Use $n(a),e(a),h(a)$
of Subsection~\ref{obs:res:sec} for the dimension of
$N(a)=\bigoplus_{l\in I_a}N_l$, the dimension of the image
of the linear family on it, and the rank of its characters.

\begin{theorem}\label{mat:int:invar}
The following data are independent of the group basis,
admissible dividing form and shortening choices, and agree
across the indices in Proposition~\ref{mat:int:layers}:
\begin{enumerate}
\item The subspaces $\mathcal B_0 Z_j$ and
$\mathcal B_0 S_{a,j}$ of $S$, hence the generation
conditions of Theorem~\ref{obs:tele:heightthm} and Theorem~\ref{grd:ht:main}.
\item The subspaces $U_l,W_l$, the quotient spaces $N_l$
and the three numbers $n(a),e(a),h(a)$. In particular the
quantity $Q'$ in Subsection~\ref{obs:res:sec} is unchanged.
\end{enumerate}
Here comparisons across layers use multiplication by the
chosen $x$ to the power of the difference in indices, followed
if necessary by a change of dividing form on the later layer.
The dimension $d$ of the original radical layer can change across indices, but
is fixed at any one index.
\end{theorem}

\begin{proof}
It suffices by Proposition~\ref{mat:int:layers} to handle the
change from $x$ to $x'$ at a fixed layer. Recall $U=B_{x'}$.
On $S$, on every $P_l$ and on their counterparts for the
transpose, the action of $J$ vanishes. Thus the map
$s\mapsto B_s$ there factors through $J/J^2$ by
$R$-linearity. In particular the parameters from any group
basis give this same linear family before changing the
dividing form. On these spaces $U$ belongs to the old
unital algebra of divided operators, and its inverse does
too by finite dimensionality. Since $B'_s=U^{-1}B_s$
and $B'_x=U^{-1}$, the two unital algebras agree there.
For the dual spaces use transposes throughout.

All powers of $x,x'$ have the same kernels and images, so
$S,S_a$ are unchanged. By Corollary~\ref{mat:int:words} the
corresponding primed spaces satisfy
\[
            Z'_j=U^{j-1-q}Z_j,\qquad
            S'_{a,j}=U^{2a+1+t-j} S_{a,j}.
\]
Taking the submodules generated by either space eliminates
the displayed unit factors, proving the first assertion.

The multiplicity spaces and their ambient quotients are
unchanged as vector spaces. Hence
\[
                D'_l=U^{t-a}D_l,\qquad
                E'_l=(U^*)^{q-a}E_l ,
\]
where primes here mean the second choice of data.
The unit preserves every invariant subspace in $P_l$ in
both directions, and likewise for its transpose. Thus the
largest invariant subspaces are identical. The new pairing
has an extra $U^{l-1}$ on the first input, equivalently
$(U^*)^{l-1}$ on the second. Since the latter preserves
$W_l$ in both directions, $W_l^\perp$ is unchanged.
This identifies $N_l$ and proves invariance of $n(a)$.

On $N(a)$ the common parameter space is $J/J^2$. The image
of the new family is obtained from that of the old by left
multiplication by $U^{-1}$, preserving $e(a)$. On a joint
generalized eigenspace with character $\chi$ the new character
is $\chi/\chi(x')$, where $\chi(x')\ne0$ by invertibility.
These are nonzero scalar rescalings of the original forms
and preserve their span, as claimed.
\end{proof}

The statement concerns the pairing after taking the largest
invariant subspaces. For the pairing on $D_l\times E_l$
itself the transformation formulas give the old pairing
with $U^{P+l-1-2a}$ applied to the first input. When both
multiplicity spaces are filled, the rank is consequently
full for every choice. In particular the module example
of Subsection~\ref{obs:bad:sec} has the same full shorter rank and
failure of generation even if the group basis changes.

\section{First coefficient ranks and nilpotency length}\label{sec:fcr}
\subsection{The first rank and the last degree}\label{fcr:two:plane}
Let $p$ be an odd prime, $P=p-1$, $k=\overline{\mathbb F}_p$,
$E=(\mathbb Z/p)^h$, $R=kE$ and $J$ the augmentation ideal.
Use the grading in the variables $g_i-1$ corresponding to
a group basis, with $L=R_1$. Let $V$ be a finite $R$-module.
Use the generic vector $v$ of $V$ and independent generic
functional $\varphi$ of Subsection~\ref{mat:gen:sec}, with rational
function field $K$ and $\lambda(c)=\varphi(cv)$. Use the
whole spaces for these choices. Write $\beta_1$ for
\[
    \operatorname{rank}(J,J^{P-1})
                  -\operatorname{rank}(J^2,J^{P-1})
\]
using the pairing $\lambda(cb)$ over $K$. Call this drop the first coefficient rank.
Thus the image
of
\[
                I=\{c\in J_K:\lambda(cJ_K^{P-1})=0\}
\]
in $J_K/J_K^2=L_K$ has codimension $\beta_1$.
For $V\ne0$, write $n$ for its last nonzero radical
degree, the largest $j$ with $J^jV\ne0$.

\begin{lemma}\label{fcr:two:fixed}
Suppose $\beta_1\le2$ and the largest $n$ with $J^n V\ne0$
satisfies $n>P+1$. Then $\beta_1=2$ and the image of $I$
in $L_K$ is defined over $k$.
\end{lemma}
\begin{proof}
For any $k$-valued choices of vector and functional,
write $F$ for the resulting restriction of the coefficient
to $R_n$. Consider
\[
     D_F:L\to R_{n-1}^*,\qquad D_F(y)(b)=F(yb).
\]
Its generic rank is at most two: the image of $I$ in $L_K$
is in the kernel, since $J^{n+1}V=0$ and $n-1\ge P-1$.
Thus all specializations have rank at most two by the minors.

Put $H_F=\ker D_F$. The form $F$ factors through degree $n$
of $R/(H_F)$ where $(H_F)$ denotes the generated ideal.
A quotient by linear forms is again a truncated polynomial ring
on the remaining variables, by an invertible linear change
of variables in characteristic $p$. If $F\ne0$,
$\operatorname{rank} D_F=2$ since one variable cannot
support degree $n>P$.
The images of $D_F$ and $D_G$ for two such nonzero forms
with different kernels have zero intersection.
Indeed a functional in the intersection factors through
degree $n-1$ of $R/(H_F+H_G)$, which vanishes since the
quotient has at most one variable and $n-1>P$.
Hence $D_{F+G}$ would have kernel $H_F\cap H_G$ and rank
at least three.

Consequently all nonzero forms obtained by varying just
one input have the same kernel, since sums then remain
in the family. For two pairs giving nonzero forms, choose
a common vector giving a nonzero form with each of the two
functionals. This is possible by avoiding two proper linear
subspaces. Varying one input at a time now proves that
all nonzero forms have a single kernel $H$.
There is a nonzero form since $J^n V\ne0$ and $J^{n+1}V=0$.
The generic kernel is $H_K$ by polynomial identity and rank,
and the image of $I$ is all of $H_K$ by codimension.
\end{proof}

Call elements of $J$ whose images form a basis of $J/J^2$
augmentation coordinates. They identify
$R$ with the same truncated polynomial algebra, since they
generate by the radical filtration, their $p$th powers
vanish, and the dimensions agree.

\begin{lemma}\label{fcr:two:exponents}
Suppose $\beta_1\le2$, and $n\ge P$ is the last nonzero
radical degree of $V$. There is a choice of augmentation coordinates
with at most two distinguished variables, called the first
variables. If a monomial of degree $j\ge P$ acts nontrivially
on $V$, the number $b$ of its factors outside those variables
satisfies
\[
                 b\le2,\qquad
                 b\le n-j\quad\text{if }n>P+1 .
\]
\end{lemma}
\begin{proof}
Over $K$ lift a basis of the image of $I$ to elements of $I$
and complete it by $\beta_1$ first variables. If $n>P+1$
use Lemma~\ref{fcr:two:fixed} to choose all linear parts over $k$.
For a monomial $M$ as above with $b\ge1$ we have
$\varphi(Mv)=0$ since any of the $b$ indicated factors
belongs to $I$.

As in Lemma~\ref{mat:gen:diff}, differentiate once in a vector
coordinate and once in a functional coordinate. More
explicitly, if $v=\sum z_i e_i$, $\varphi=\sum w_i e_i^*$,
denote the derivatives in $z_i,w_l$ by $\partial,\delta$.
Then
\[
    0=e_l^*(M e_i)+e_l^*((\partial M)v)
                      +\varphi((\delta M)e_i)+\varphi((\delta\partial M)v).
\]
When $b\ge2$, the two identities
$\varphi((\partial M)v)=\varphi((\delta M)v)=0$
hold since each first derivative term retains a factor
of $I$ and the other $j-1$ factors still belong to $J_K$.
Differentiating these identities in $w_l,z_i$ respectively
and substituting gives
\[
                         e_l^*(M e_i)=\varphi((\delta\partial M)v).
\]
For $b\ge3$ every mixed derivative term still contains
a factor of $I$, proving the general assertion.

If $n>P+1$, every derivative of a coordinate lies in $J_K^2$
by the fixed linear part. For $j=n$ all terms in the first
displayed identity involving a differentiated coordinate
therefore kill $V_K$, giving vanishing when $b\ge1$.
For $j=n-1$ and $b\ge2$ use the second displayed identity.
A mixed derivative hitting two distinct occurrences has
order at least $n+1$, while one hitting the same occurrence
twice retains a factor of $I$. Thus the right hand side
is zero in both cases. These two endpoint bounds together
with $b\le2$ prove the claim over $K$.

Finally all the resulting operator vanishings are polynomial
conditions over $k$ on the coordinate coefficients, as is
invertibility of the linear change after adjoining a determinant
inverse. Specialization works simultaneously by
the proof of Lemma~\ref{mat:gen:diff}.
\end{proof}

\subsection{A test using two directions}\label{fcr:two:norm}

Work with a connected nonempty finite free $E$-CW complex
$X$ at an odd prime and $h\ge1$. Take ordinary cohomology
$M=H^*(X;k)$, finite free cellular cochains $C$ of $X$
and cohomological transfer to $X/E$. A class has weight
at most $j$ if it has a cocycle representative killed
by $J^{j+1}$. As in Theorem~\ref{mat:ef:appl}, work in the
bounded derived category of finite $R$-modules.
Let $Q_U$ be the cone of a morphism $U\to C$ inducing
an injection on ordinary cohomology, where $U$ is a
finite sum of trivial modules in nonnegative even degrees.
Take finitely many maps $V_\gamma[-d_\gamma]\to Q_U$
from finite modules in positive odd degrees. Use
$V=\bigoplus_\gamma V_\gamma$, ignoring shifts.
In odd degrees $M\to H^*(Q_U)$ is an isomorphism.

Let $A$ be generated as a unital algebra by the ordinary
images of these maps, the odd classes of weight at most
$P$ and the positive even classes of weight at most one.
One may instead use the enlarged even list of
Theorem~\ref{cup:pw:concl}, there denoted by $u_0$.
If $V$ is the first positive group of $M$, in odd degree,
use $U=k$ mapping by the unit and the canonical truncation
into its cone as in \cite[Theorem~5.1, proof]{Goel26d}.
Generation by that group gives $A=M$. Transfer on $M$
is nonzero by the top-degree argument recalled in
Subsection~\ref{fcr:toptwo:sec}. Extension from the prime field
preserves the Betti numbers, generation and the generic
ranks, the latter by minors.

\begin{theorem}\label{fcr:two:main}
Suppose $p\ge11$, transfer is nonzero on $A$ and
\[
                         \beta_1\le2,\qquad J^{2p-3}V=0 .
\]
Then $\dim A\ge2^h$. In particular generation by the first
positive cohomology group in odd degree suffices under these
two tests on that group. No bound on its dimension is required.
\end{theorem}

\begin{proof}
Assume a deficit. Then $J^P V\ne0$ by the proofs of Theorems~\ref{cup:mix:main} and \ref{cup:pw:concl}. Write $n$ for the last nonzero radical
degree, so $P\le n\le2P-2$. Use the coordinates of
Lemma~\ref{fcr:two:exponents}, placing the first variables
before all others. Their images in $J/J^2$ are a basis
when all coordinates are taken together. Therefore the
truncated polynomial presentation, the tensor of cyclic
injective resolutions and the complementary monomial
description of annihilators in \cite[Subsections~5.1--5.2]{Goel26d}
are available in these coordinates. The diagonal action
need not preserve that presentation degree by degree.
Only its linear part will be prescribed below.

\paragraph{Counting the other variables in a single slot.}
We claim that each lifted odd generator has a representative
with the following property. If a monomial of degree $P+w$,
$w>0$, acts nontrivially on it, and $b$ of its factors are
outside the first variables, then
\begin{equation}\label{fcr:two:key}
                                w+b<P .
\end{equation}
Use the model of the proof of Theorem~\ref{cup:mix:main} and the
primitive calculation of \cite[Lemma~5.3, proof]{Goel26d}.
The vector from $V$ itself satisfies the assertion by
Lemma~\ref{fcr:two:exponents}. In fact for $n\le P+1$ it has
$w+b\le3$, and for $n>P+1$ it has $w+b\le n-P$.

For each nonzero connecting entry the resolution index
is positive and even. Its cocycle $z$ inherits all monomial
annihilators of the input vector. Each monomial term of $z$
has a complementary exponent vector relative to
$(P,\ldots,P)$. Its total $j$ is at most $n$.
If $j\ge P$ and $b_0$ of the complementary factors are
outside the first variables, then
\[
              b_0\le2,\qquad
              b_0\le n-j\quad\text{when }n>P+1.
\]
Indeed multiplying by that complement gives a nonzero
socle coefficient in the given entry, with no other term
contributing to that coefficient.

In the linear Koszul contraction the primitive of such
a term gains one complementary factor. To recall why
this suffices, work from high weights down. The part of
largest positive weight is a cycle for the linear differential,
and its Koszul projection is zero at weights strictly
between $0$ and $2P$ since the index is even. Subtract
the full differential of the linear primitive. Every norm
error has weight at most $n+1-P\le P-1$.
Thus the terms of a primitive of weight above $P$ arise
only by adding one factor to original complements with
$j\ge P$. All later steps on weights below $P$ and the final
socle primitives cost at most $P$.

If the added factor is among the first variables,
the new excess plus the number of other factors is
$j+1-P+b_0$. This is at most $n+1-P\le P-1$ when
$n>P+1$, and at most $4$ otherwise.
If the added factor is outside the first variables,
the contraction uses the Koszul cohomology projection on
every earlier coordinate, in particular on all first variables.
In each such variable the complementary exponent is then
zero or $P$ by the one-variable projection in
\cite[Theorem~5.1, proof]{Goel26d}. Therefore $j-b_0$ is a multiple
of $P$. It is positive since $j\ge P$ and $b_0\le2$,
and less than $2P$, so it equals $P$. In this case the new
excess plus the number of other factors is
\[
                         (b_0+1)+(b_0+1)\le6<P.
\]
A monomial acting nontrivially on a primitive must divide
one of its complementary monomials, so it too satisfies
\eqref{fcr:two:key} in degrees above $P$. This proves the claim
for the paired representative in the model, and it passes
to the cochains by the $R$-linear cochain map. Odd classes
already of weight at most $P$ satisfy it vacuously.

\paragraph{The diagonal norm.}
Use a retained word detected by transfer and a nonzero
term in the diagonal norm on the representatives as in
\cite[Theorem~5.7, proof]{Goel26d} and the proof of Theorem~\ref{cup:pw:concl}.
Use separate even occurrences for the enlarged list.
Write $e$ for the excess of the total assigned degree over
$hP$. The product of the $P$th powers of the coordinates
is a nonzero multiple of the norm, since it generates
the socle. Each diagonal coordinate is the sum of the
same coordinate on the separate slots modulo terms of
total degree at least two, by reduction modulo the square
of the total augmentation ideal. Thus $e\ge0$ and the
nonlinear choices together use at most $2e$ assigned factors.

Only odd slots can have degree above $P$. Write $P+w_i$
for those degrees and $b_i$ for the corresponding numbers
of other factors. By the divisor count of
the proof of Theorem~\ref{cup:pw:concl} one has
$W=\sum_i w_i\ge P+e$. In particular there is at least one
such slot. Linear choices assign at most $2P$ first variables
over all slots. Consequently
\[
          \sum_i(P+w_i-b_i)\le2P+2e\le2W .
\]
But \eqref{fcr:two:key} gives $P+w_i-b_i>2w_i$ in every
one of these slots, a contradiction.
\end{proof}

\subsection{Choosing the lifts separately}\label{fcr:two:seven}

\begin{lemma}\label{fcr:two:one}
Suppose $\beta_1\le2$ and the last degree $n$ with
$J^n V\ne0$ satisfies $n>P+1$. There is a fixed ordered
basis of $J/J^2$ and a spanning set of vectors $u$ in $V$
with the following property. For each such $u$ one can
choose augmentation coordinates lifting this same basis
so that if a monomial of degree $j\ge P$ acts nontrivially
on $u$, it uses at most $\min(1,n-j)$ factors outside the
first two coordinates.
\end{lemma}
\begin{proof}
Start as in Lemma~\ref{fcr:two:exponents} over the rational
function field $K$, using Lemma~\ref{fcr:two:fixed} to fix
the linear parts over $k$. Keep the generic vector $v$
and vary only the functional. If a word $M$ has at least
one outside factor, then $\varphi(Mv)=0$. Differentiating
in the coordinate $w_l$ of $\varphi$ gives
\[
               e_l^*(Mv)=-\varphi((\partial_{w_l}M)v).
\]
If the word has at least two outside factors, every term
on the right retains one factor in $I$, together with
at least $P-1$ other augmentation factors. Thus the
right hand side vanishes. It also vanishes when $j=n$,
since each differentiated coordinate belongs to $J_K^2$.
Consequently $Mv=0$ in both cases.

All choices of the lifts have coefficients rational in the
parameters. Avoiding their finitely many denominator zeros
gives a nonempty open set of pairs over $k$, on which the
same vanishings hold and the fixed linear parts persist.
The vector projections span $V$, since that open set is
not contained in the inverse image of any proper linear
subspace. Choose one pair for each of a spanning set
of vectors. This proves the lemma.
\end{proof}

\begin{theorem}\label{fcr:two:sevenmain}
The conclusion of Theorem~\ref{fcr:two:main} holds for
$p\ge7$ with the same transfer and module assumptions.
\end{theorem}
\begin{proof}
Assume a deficit and retain the notation of that proof.
For $n\le P+1$ use its common coordinates. If the added
factor is outside the first variables, $j-b_0=P$ and
$j\le P+1$ now give $b_0\le1$. Thus the excess plus the
number of outside factors is at most four, as it is also
when the added factor is a first variable. Since $P\ge6$,
the strict inequality \eqref{fcr:two:key} follows.

For $n>P+1$, project the spanning set from
Lemma~\ref{fcr:two:one} onto each input summand. Its projections
span that summand and each projected vector inherits the
annihilators in its own chosen coordinates by module linearity.
Choose the homogeneous odd basis from their ordinary images
together with the odd classes of weight at most $P$.
No requirement that the generic vectors themselves be
homogeneous is needed. Apply the primitive calculation
separately to each selected lift. It only uses annihilators
of that vector, since the connecting map is linear over $R$.
Now $b_0\le\min(1,n-j)$ for every term with $j\ge P$.
Adding a first factor gives excess plus outside count
at most $n+1-P\le P-1$. Adding an outside factor forces
$j-b_0=P$ as before, and gives at most $2(b_0+1)\le4$.
The norm errors still have weight at most $P-1$ before
contraction. This proves \eqref{fcr:two:key} slot by slot.

Finally take one set of coordinates on the acting algebra
with the prescribed linear parts, allowing each tensor
slot to use its own lift of that basis. In the tensor
product algebra modulo the square of its total augmentation
ideal, the diagonal of each acting coordinate is still the
sum of the corresponding coordinates of the slots. Indeed
the linear parts agree, and any change of lift is in
the square of the corresponding ideal. Thus only the
nonlinear terms change. Their total cost is still bounded
by $2e$ in the same norm expansion, and the two first
coordinates supply at most $2P$ linear factors.
The contradiction of Theorem~\ref{fcr:two:main} follows.
\end{proof}

\subsection{The last degree six at the prime five}\label{fcr:two:five}

\begin{theorem}\label{fcr:two:fivehigh}
The conclusion of Theorem~\ref{fcr:two:main} holds at $p=5$
if $\beta_1\le2$ and the last nonzero radical degree is $n=6$,
under the same transfer hypothesis.
\end{theorem}

\begin{proof}
Write $P=4$. Choose the fixed linear parts of
Lemma~\ref{fcr:two:fixed}, denoting by $x,y$ the first two
variables, which we take linear. The remaining variables
have linear parts in the common kernel in that lemma.
Every degree-six word with an outside factor kills $V$.
Indeed it pairs to zero against all vectors and functionals
by the fixed kernel, and higher terms act as zero.

\paragraph{A divisibility from the generic coefficient.}
For $v\in V$ and $\varphi\in V^*$ encode the degree-six
coefficient on the first two variables by the binary quadratic
\[
 F_{v,\varphi}(S,T)=
     \sum_{i=0}^2 \varphi(x^{4-i}y^{2+i}v) S^{2-i}T^i .
\]
For an outside coordinate $h$ define a quartic
\[
 G_{v,\varphi,h}(S,T)=
     \sum_{i=0}^4 \varphi(h x^{4-i}y^i v) S^{4-i}T^i .
\]
Changing $h$ by $a y^2+bxy+c x^2$ changes the quartic
by $(aS^2+bST+cT^2)F_{v,\varphi}$, by $x^5=y^5=0$.
Other terms in $J^2$ with an outside linear factor,
and all higher corrections, contribute zero by the
degree-six vanishing. For generic inputs the lift of the
linear part of $h$ to $I$ in Lemma~\ref{fcr:two:exponents}
has zero quartic. Thus the quartic for the linear part
is divisible by $F_{v,\varphi}$ over the rational function
field of the inputs.

Fix a general $v$, so $F_{v,\varphi}$ is not identically
zero as $\varphi$ varies. Specialize the rational lifts
of Lemma~\ref{fcr:two:one} for that $v$ at a general functional.
We distinguish two cases according to the dimension of
the span of the quadratics as $\varphi$ varies, taking
$v$ on the open set of maximal such dimension.
All generic restrictions below concern nonempty open sets,
since one may exclude the vanishing of any required nonzero
coefficient of the denominator polynomials.

If the span has dimension at least two, the quotient of
the quartic of each outside linear part by $F_{v,\varphi}$
is independent of $\varphi$. In fact, as a polynomial
in $S,T$ over the polynomial ring in the coordinates
of $\varphi$, the quadratic is primitive. Its coefficients
include two independent linear forms. By Gauss's lemma
the quotient is polynomial, and the two input polynomials
are linear in $\varphi$, proving the assertion by homogeneity
(the zero quartic is immediate). The active quadratic
correction in each rational lift is therefore already
constant in $\varphi$. After specialization the lifted
quartic vanishes for \emph{all} functionals.

If the span has dimension one, take a nonzero generator
$F_v$ of that line. Every quartic of an outside linear
part is divisible by $F_v$ for all functionals, by linearity
and generic divisibility. The same holds for any fixed
nonlinear lift by the change formula.

In the latter case, either $F_v$ is generically nonsquare,
or there is a single fixed square line for all nonzero
$F_{v,\varphi}$. Indeed if the quadratic is generically
a square its discriminant vanishes identically on all pairs.
Any linear subspace of binary quadratics consisting of
squares and zero has dimension at most one, since the sum
of two independent squares is nonsquare in characteristic
five. Vary one input at a time, using the common-vector
argument of Lemma~\ref{fcr:two:fixed}, to obtain the fixed line.
In this case choose the first two variables from the start
so this line is spanned by $S^2$. This choice is possible
because the encoding is the perfect multiplication pairing
between degrees six and two in $k[x,y]/(x^5,y^5)$,
with $S,T$ corresponding to $y,x$ respectively and the
coefficient taken at $x^4y^4$. A basis change acts on
degree two by substitution up to a common nonzero scalar
from the socle line.

The choices of $v$ still span $V$, so their projections
can be used as in Theorem~\ref{fcr:two:sevenmain}. For each
projected input we retain both the monomial bounds of
Lemma~\ref{fcr:two:one} and the quartic conclusion for the
chosen lifts. Indeed a functional on the summand extends
by its projection to the original module. In the line
case the common divisor for that input is the one for
the unprojected vector.

\paragraph{What equality would require.}
In the proof of Theorem~\ref{fcr:two:sevenmain}, for $n=6$
every positive excess $w$ and outside count $b$ satisfy
$w+b\le4$. The only possible equality comes from a primitive
obtained by adding an outside factor to a weight-five term
with one outside complementary factor. In fact adding a first
factor gives at most $n+1-P=3$, and an outside addition gives
$2(b_0+1)$ with $b_0\le1$. Equality requires $w=b=2$ and
the acting monomial must be the entire complement.
The tensor Koszul contraction projects on both first
variables before adding the outside factor. Its input thus
has either all four first complementary factors in $x$
and exterior index one in $x$ and zero in $y$, or all four
in $y$ with the opposite exterior indices.

\paragraph{The two endpoint coefficients.}
Let $z$ be a connecting cocycle for one chosen vector.
Fix a Koszul summand and any common exterior index set
in the remaining variables. Denote by $z_x,z_y$ the entries
with that index set and exterior part $x$ or $y$ respectively,
using the order $x,y$ first. For one outside coordinate $h$
write $g_{x,i}$ for the socle coefficient of
$h x^{4-i}y^i z_x$, and $g_{y,i}$ for the analogous coefficient
using $z_y$, $0\le i\le4$. In these formulas take the socle
coefficient with respect to the chosen augmentation coordinates.
The quartics $G_x,G_y$ with these coefficients are among
the quartics just tested, since the connecting map is
$R$-linear and taking one entry's socle coefficient is a
linear functional on the input module.

In the equation for $z$ at the exterior position containing
both $x,y$ with that remaining index set, multiply by
$h x^{3-i} y^i$, $0\le i\le3$, and take the socle coefficient.
All norm contributions vanish since $4+4>6$.
Every other linear contribution besides $x z_y-y z_x$
vanishes by the presence of two outside factors in degree
five, by Lemma~\ref{fcr:two:one}. Thus
$g_{x,i+1}=g_{y,i}$, and
\[
                    S G_x-T G_y=g_{x,0} S^5-g_{y,4} T^5 .
\]
If the quartics vanish so do both endpoints.
Otherwise the left side is divisible by $F_v$, while
a nonzero right side is a fifth power of a linear form.
This is impossible for nonsquare $F_v$. For the fixed square
$S^2$ it forces $g_{y,4}=0$. In every case, therefore, an
equality monomial can use only $x$ among the first variables,
with the same choice of $x$ for all slots.

\paragraph{Contradiction.}
Under a deficit the final norm count in
Theorem~\ref{fcr:two:main} would require equality in every high
slot. But then only four linear factors, from $x$, can
contribute first variables to such slots. The nonlinear
allowance remains $2e$ even with separate lifts. Hence
$2W\le4+2e$ in the notation of that proof, contradicting
$W\ge4+e$.
\end{proof}

\subsection{Derivatives of the moving subspace}\label{fcr:more:sec}

\begin{theorem}\label{fcr:more:rank}
Use the algebra $A$ and the module $V$ of Subsection~\ref{fcr:two:norm}.
Let $p\ge5$, and suppose transfer is nonzero on $A$. If
\[
     d=\beta_1\ge2,\qquad J^{P+r}V=0,\qquad
     (d-1)r\le P-2
\]
for an integer $r\ge1$, with the additional restriction
$r\le2$ when $d=2$, then $\dim A\ge2^h$.
\end{theorem}

\begin{proof}
Assume a deficit, so $J^P V\ne0$. Take the least such $r$,
so that $n=P+r-1$ is the last nonzero degree. In particular
$r<P$. Use the generic coordinates from the proof
of Lemma~\ref{fcr:two:exponents}, now with $d$ first variables.
The proof of the bound of two outside factors is unchanged
for arbitrary $d$. We refine that bound for $j=n$.

\paragraph{A second subspace.}
Over $K$ let $H\subseteq L_K$ be the image of $I$.
Choose outside coordinates $h_a$ in $I$ lifting a basis
of $H$. Write $D\subseteq L_K/H$ for the span of the
linear parts, modulo $H$, of the derivatives $\partial h_a$
for all $a$ and all single partial derivatives in either
list of parameters. Put $m=\dim D$ and choose the first
$d$ coordinates so that the first $m$ lift a basis of $D$.
Call these $m$ coordinates marked.

The top coefficient gives a symmetric $n$-linear form
$F$ on $L_K/H$ by evaluating $\lambda$ on products.
Indeed a factor in $I$ kills the evaluation, and terms
in $J_K^{n+1}$ are zero on $V_K$.
Each generator $u$ of $D$ from a single derivative satisfies
\[
                        F(u,u,-,\ldots,-)=0 .
\]
To check this, write $M=h_a^2 B$ with $B$ any fixed word
of length $n-2$ in the original variables. Both
$\lambda(M)=0$ and $\lambda(\partial M)=0$ since each
term retains an outside factor. Write $\lambda'$ for the
derivative of the functional on the algebra with its argument
held fixed. It has zero derivative in the same parameter
because the generic coefficient is separately linear.
Differentiating the first identity gives $\lambda'(M)=0$,
and differentiating this gives $\lambda'(\partial M)=0$.
Now differentiate the second identity to get
$0=\lambda(\partial^2 M)=2\lambda((\partial h_a)^2 B)$.
The characteristic is odd. This proves the assertion.

Choose the basis of $D$ from these single derivatives.
By multilinearity $F$ vanishes with more than $m$ arguments
in $D$, since some basis element must occur twice.
Consider a word of length $n$ with two outside factors.
By the mixed derivative identity of Lemma~\ref{fcr:two:exponents},
each matrix entry of its action is computed by applying
$\lambda$ after a mixed derivative. Only terms differentiating
the two outside occurrences separately can contribute.
Both new linear parts belong to $D$ modulo $H$.
Thus a nonzero action with two outside factors requires
\begin{equation}\label{fcr:more:marked}
                  \text{at most }m-2\text{ marked factors.}
\end{equation}
In particular it requires $m\ge2$. As before, specialize the
coordinates with all these monomial vanishings simultaneously
over $k$, keeping the indicated ordering and counts.

\paragraph{The available factors.}
Use the contraction and diagonal calculation of
Theorem~\ref{fcr:two:main}, with all $d$ first coordinates
before the others. Norm errors have weight at most
$n+1-P=r<P$. In a slot of positive excess $w$, write $b$
for its outside count. Then $1\le w\le r$.
A vector term or an addition of a first factor gives
$b\le2$. An outside addition requires $j-b_0=P$ as before,
so the whole complement after that addition has excess
and outside count both equal to $b_0+1\le\min(3,r)$.
In particular $b\le3$ and $b=3$ requires $r\ge3$, $w\le3$.

For $b\le2$ we have
\[
                      P+w-b\ \ge\ d w
\]
with equality only if $b=2$, $w=r$ and $(d-1)r=P-2$.
For $b=3$ we have $d\ge3$ by the restriction on $r$
at $d=2$. In that case $P\ge3d-1$ by the hypothesis and
$P\ne3d-1$ since $p$ is prime and $d\ge3$.
Hence $P\ge3d$, which gives the same inequality, with
equality possible only for $w=3$, $P=3d$. In this case
$r=3$, since $4(d-1)>3d-2$ for $d\ge3$.

Summing over the slots of positive excess gives
\[
 d(P+e)\le dW\le \sum_i(P+w_i-b_i)\le dP+2e.
\]
Thus equality holds throughout and $e=0$ if $d>2$.
Every such slot has $w=r$, so its monomial is an entire
primitive complement of degree $n+1$. If the added factor is first,
then $b=2$ and there
were two outside factors in degree $n$. The same initial
count holds if $b=3$ and the addition was outside. Thus
\eqref{fcr:more:marked} bounds the number of marked factors
in either of these slots by $m-1$.

\paragraph{An outside addition with $b=2$.}
This remaining case requires $w=r=2$, hence $P=2d\ge4$.
Before the addition there was one outside factor in degree
$P+1$, with all $P$ remaining factors in a single first
coordinate by the Koszul projection. If that coordinate
is marked, its square already kills the top scalar form
in any product of length $n$. The word formed by its $P$th power times the outside
factor acts as zero on $V_K$.
Indeed the scalar vanishes on this word and all its first
and mixed derivatives with the functional held fixed:
at least two copies of the marked factor remain in each term.
Differentiate the first-derivative vanishings in the other
input and use the full mixed derivative formula from
Lemma~\ref{fcr:two:exponents}. This proves operator vanishing.

If $m=0$, the linear parts of all first derivatives
of the outside coordinates are in $H$, and hence so
are the linear parts of all their mixed derivatives.
For the latter assertion write each first derivative
modulo $J_K^2$ as a linear combination of the outside
coordinates and differentiate the combination.
Thus any word of length $n$ containing an outside factor
has the same scalar vanishings on the word and its first
and mixed derivatives, giving operator vanishing again.
These extra vanishings can all be imposed in the same
specialization as \eqref{fcr:more:marked}.

Consequently all equality slots require $m>0$ and use
at most $m-1$ marked factors each. If $d=2$, then $m\le1$ since otherwise every argument
of $F$ lies in $D$ and $n\ge4$ would force $F=0$.
Thus all high slots use only one of the first two
coordinates. We obtain $2W\le P+2e<2W$ as in the proof
of Theorem~\ref{fcr:two:fivehigh}. For $d>2$ we have $e=0$, so all
$dP$ first factors in the diagonal are linear and assigned
to these slots, including $mP$ marked factors. But the
$P/r$ slots can take at most $(P/r)(m-1)<mP$ of them.
This contradiction proves the theorem.
\end{proof}

\subsection{The next threshold for several directions}\label{fcr:odd:sec}

\begin{theorem}\label{fcr:odd:main}
In Theorem~\ref{fcr:more:rank}, for $d\ge3$ and $r\ge2$ one may replace
$(d-1)r\le P-2$ by $(d-1)r\le P-1$.
\end{theorem}
\begin{proof}
It remains to consider $(d-1)r=P-1$ with $J^{P+r-1}V\ne0$.
Thus $d$ is even, $d\ge4$, and $r$ is odd, $r\ge3$.
Use the same coordinates and assume a deficit. Let $k_0$
count the slots of positive excess $w_i$, and let $b_i$
count their outside factors. We have
\[
 P+e\le W=\sum_i w_i\le k_0r,\qquad
         k_0 P+W-\sum_i b_i\le dP+2e,\qquad e\ge0 .
\]
As in Theorem~\ref{fcr:more:rank} we have $b_i\le3$,
with $b_i=3$ possible only for $w_i\le3$.
Therefore $k_0\ge d$ and
\[
                   k_0(P-3-r)\le(d-2)P .
\]
For $k_0\ge d+1$ this gives $3P\le(d+1)(r+3)$,
or $(2d-4)r\le3d$. This forces $d=4$, $r=3$, $P=10$
and $k_0=5$, with equality in all these bounds.

Suppose first $k_0=d$ and put $\Delta=dr-W$.
Then $0\le e\le r-1-\Delta$ and
\[
               \sum_i b_i\ge W-2e\ge(d-2)r+2+\Delta .
\]
If $r\ge5$, each $b_i\le2+(r-w_i)$, so the left side
is at most $2d+\Delta$, a contradiction.

\paragraph{Marked factors when $r=3$.}
Here $P=3d-2\ge10$. In the construction of the marked
coordinates of Theorem~\ref{fcr:more:rank}, take them to be
the actual derivatives $\partial h_a$ selected to give the
basis of $D$ modulo $J_K^2$ and $H$. This is a permissible
choice of lifts. The same second differentiation of $h_a^2 B$
shows that
\[
              \lambda\big((\partial h_a)^2 B\big)=0
                             \qquad (B\in J_K^{P-2}).
\]
Indeed one may use any fixed word of length at least $P-2$
for $B$, then extend by linearity over $K$.
Consequently any word $M$ of length at least $P$ with
more than $m+2$ marked factors kills $V_K$.
The scalar evaluations of the word and of each first and
mixed derivative of the word vanish, since more than $m$
marked occurrences remain. Differentiating those identities
with the full mixed derivative formula as in
Theorem~\ref{fcr:more:rank} gives operator vanishing.
Impose these conditions too at specialization.
Hence every high slot uses at most $m+3$ marked factors
after the primitive step.

For $b_i=3$ the initial complement had two outside factors
and its $P$ other factors in a single first variable.
Indeed an outside addition is necessary and the Koszul
projection leaves first exponents zero or $P$.
Thus the original degree was $P+2=n$.
By \eqref{fcr:more:marked}, $m\ge2$ is necessary and
there are at most $m-2<P$ marked factors, since $m\le d$.
So that first variable is unmarked, and the slot uses
no marked factors, even on passing to a divisor.

The exceptional possibility $k_0=5,d=4$ above has every
$b_i=3$. Hence $m\ge2$, and the high slots use no marked
factors. But equality in the counting bounds requires
all $dP$ first linear factors in those slots, a contradiction.

Return to $k_0=d$ and put $B_*=\sum_i(3-b_i)$.
The inequalities give
\[
             0\le\Delta\le2,\qquad B_*\le4-\Delta .
\]
If $m\le1$, every slot with $w_i=3$ has $b_i\le1$.
Indeed $b_i=3$ is excluded and $b_i=2$ would require
a first addition to two outside factors at the top degree,
impossible by \eqref{fcr:more:marked}. Hence
$B_*\ge2(d-\Delta)>4-\Delta$.

Finally suppose $m\ge2$. Write $M_*$ for the number of
marked factors in all high slots. Only the slots with
$b_i<3$ can contribute, giving $M_*\le(m+3)B_*$.
The unmarked first variables give the bound
\[
         dP+B_*-\Delta-M_*\le(d-m)P+2e .
\]
Thus
\[
           mP\le M_*+4-\Delta-B_*
                  \le(m+3)(4-\Delta).
\]
Since $P\ge10$ this is impossible unless $P=10,m=2$,
$\Delta=0$ and all inequalities are equalities. In
particular $B_*=4$ and $M_*=(m+3)B_*$, so four slots
have $b_i=2$ and $w_i=3$. On each, \eqref{fcr:more:marked}
before the first addition permits at most $m-1$ marked
factors afterwards, a final contradiction.
\end{proof}

\subsection{The prime three}\label{fcr:three:sec}

\begin{theorem}\label{fcr:three:rank}
Let $p=3$ and suppose transfer is nonzero on the algebra
$A$ of Subsection~\ref{fcr:two:norm}. If $\beta_1\le1$, then
$\dim A\ge2^h$. The same conclusion holds if $J^3V=0$
and either of the following conditions holds.
\begin{enumerate}
\item There is a hyperplane $H\subset L$ with $H^2V=0$.
\item $\beta_1\le2$ and $\dim J^2V\le1$.
\end{enumerate}
Here $H^2V$ denotes the span of the products of two
elements of $H$ applied to $V$.
\end{theorem}
\begin{proof}
Assume a deficit, so $J^2V\ne0$. If $\beta_1\le1$,
the last degree satisfies $n\le2$, since its nonzero
generic coefficient factors through a truncated algebra
on at most one variable as in Lemma~\ref{fcr:two:fixed}.
Whenever $J^3V=0$, the rank $\beta_1$ is just the generic
rank of the symmetric bilinear form
\[
               Q_{v,\varphi}(s,t)=\varphi(stv)
                          \quad(s,t\in L).
\]
The same upper bound on rank holds for all pairs.
If this bound is one, all nonzero forms have the same
kernel. Indeed two rank-one symmetric forms on different
lines in $L^*$ have a sum of rank two. Vary one input
at a time as in Lemma~\ref{fcr:two:fixed}. Taking $H$ to be
the common kernel gives condition (1).

Under (1) take just one first variable, completing a
basis of $H$. Each high slot of the norm count has
degree three and comes from adding one factor to a
complement of degree two in a connecting cocycle.
The linear projection still vanishes in weight two
at the positive even resolution index. Norm errors
have weight at most one. Before the addition there
is at most one outside factor since $H^2V=0$.
If the added factor is outside, the first complementary
exponent is zero or two by projection and so must be
two. Thus in either case a high slot uses at least two
first factors. With the notation of Theorem~\ref{fcr:two:main}
we obtain
\[
                     2(2+e)\le2W\le2+2e ,
\]
which is impossible.

Now assume (2) and $\beta_1=2$. All $Q_{v,\varphi}$ belong
to a single linear family consisting of forms of rank at
most two. Indeed choose a functional nonzero on the line
$J^2V$ and vary the vector alone.

\paragraph{The linear family.}
Choose one rank-two member $Q$. Over $k$ take coordinates
$x,y$ on a complement of $H_0=\ker Q$ such that
$Q(x,x)=Q(y,y)=0$ and $Q(x,y)=1$. Such a choice exists
by factoring the nondegenerate binary quadratic into
two distinct linear factors. For any other member $B$
and $h'\in H_0$, the determinant on $x,y,h'$ of $Q+zB$
vanishes identically. Its linear coefficient gives
$B(h',h')=0$, so $B$ vanishes on $H_0\times H_0$.
Its quadratic coefficient now gives
$2 B(x,h')B(y,h')=0$. These are polynomial identities
in $B,h'$, so after interchanging $x,y$ we may assume
$B(y,h')$ identically zero.
If $B(x,h')$ is not identically zero, the cubic
coefficient $-B(y,y)B(x,h')^2$ forces $B(y,y)$
identically zero. Then $H=ky+H_0$ gives (1).
Otherwise every member has $H_0$ in its kernel.

\paragraph{The common plane.}
Use $x,y$ first and a basis of $H_0$ last.
Every degree-two product using an outside variable
kills $V$. As in the proof of Theorem~\ref{fcr:two:sevenmain},
choose generators by projecting general vectors to input
summands, here taking vectors $v$ giving a form of rank
two for the fixed functional. Such vectors span $V$.
For each chosen projection and its connecting cocycle $z$,
the socle coefficient of $st$ times any entry of $z$ is
a scalar multiple of the same rank-two form $Q_v(s,t)$
for that unprojected $v$. Indeed the projection and
connecting map are $R$-linear, and the resulting functional
on $J^2 V$ is a multiple of the fixed one.

An outside addition by the contraction requires exterior
part exactly $x$ or exactly $y$ among the first two
variables, with complement respectively $x^2$ or $y^2$.
Fix all other positions in the Koszul summand and denote
the two entries by $z_x,z_y$. Write $a_x,a_y$ for their
scalar multipliers of $Q_v$. In the cocycle equation at
the position containing both first variables, multiply
by $t\in\langle x,y\rangle$ and take the socle coefficient.
Norm terms vanish by $J^3V=0$, and outside linear terms
vanish by the common kernel. Thus $xz_y-yz_x$ gives
\[
                       a_y Q_v(x,t)-a_x Q_v(y,t)=0 .
\]
Nondegeneracy gives $a_x=a_y=0$, excluding both outside
additions. All high slots therefore use three first
factors, giving $3(2+e)\le3W\le4+2e$, a contradiction.
\end{proof}

\begin{corollary}\label{fcr:all:rank}
Use Subsection~\ref{fcr:two:norm}, assume transfer is nonzero
on $A$, and put $d=\beta_1$. Then $\dim A\ge2^h$ if
$d\le1$, at every odd prime. For $p\ge5$ the same conclusion
holds if $J^{P+r}V=0$ for some integer $r\ge1$ and one
of the following conditions holds.
\begin{enumerate}
\item $d=2$ and $r\le P-1$.
\item $d\ge3$ and $(d-1)r\le P-2$.
\item $d\ge3$, $r\ge2$ and $(d-1)r\le P-1$.
\end{enumerate}
In particular these tests give the Betti bound when the
first positive group is in odd degree and generates
ordinary cohomology, with $V$ that group.
\end{corollary}
\begin{proof}
At three use Theorem~\ref{fcr:three:rank}. Let $p\ge5$ and
assume a deficit, so that $n\ge P$. For $d\le1$ the top
coefficient factors through at most one variable as in
Lemma~\ref{fcr:two:fixed}, so $n=P$. In the count of
Theorem~\ref{fcr:two:main}, each high slot has $w=1$.
Adding a first factor gives $b\le2$ and an outside
addition requires $j-b_0=P$, hence $b_0=0$ since $j=P$.
Thus $w+b\le3<P$, a contradiction by the same norm count.

For $d=2$ use $P+r\le 2p-3$ and
Theorem~\ref{fcr:two:sevenmain} when $p\ge7$.
At five, $n\le6$. Apply Theorem~\ref{fcr:two:fivehigh} for
$n=6$ and Theorem~\ref{fcr:more:rank} with $r=n-P+1$ for
$n\le5$. For $d\ge3$ use Theorems~\ref{fcr:more:rank}
and~\ref{fcr:odd:main}. The generation assertion follows
by the specialization of Subsection~\ref{fcr:two:norm}.
\end{proof}

\subsection{The next degree and the classifying image}\label{fcr:toptwo:sec}

Here we treat the next possible last degree $n=2P-1$.
Let $Y=X/E$, and let $\theta:H^*(BE;k)\to H^*(Y;k)$
be induced by the classifying map. Write $C$ for the free
cellular cochains of $X$. Use the family of odd lifts of
Theorem~\ref{cup:mix:main}, with the following restriction on the
algebra. Take the unital subalgebra $A$ generated just by
the ordinary images of the given maps
$V_\gamma[-d_\gamma]\to Q_U$, $d_\gamma>0$ odd,
where $Q_U$ is the cone of $U\to C$ for a sum $U$ of trivial
even shifts mapping injectively on ordinary cohomology.
Here word length counts only the listed odd images. As before
$V=\bigoplus_\gamma V_\gamma$ ignoring shifts.
Let $\mathcal E$ be the ideal of $H^*(BE;k)$ generated
by its degree-one part.

\begin{theorem}\label{fcr:toptwo:main}
Let $p\ge5$, $\beta_1\le2$ and $n=2P-1$.
If $\dim A<2^h$, then transfer on $A$ vanishes on all words
of length different from $h-1$, and
\[
                  \operatorname{tr}(A)\subseteq
                \theta(\mathcal E^{h-1}) H^*(Y;k).
\]
When $U=k$ maps by the unit, the stronger containment
$\operatorname{tr}(A)\subseteq\theta(\mathcal E^{h-1})$
holds.

In particular suppose the first positive cohomology group
$V=H^m(X;k)$ occurs in odd degree and generates the whole
cohomology algebra. If $\dim M<2^h$, the last occupied cohomological degree of
both $X$ and $Y$ is $D=(h-1)m$, and the whole group
$H^D(Y;k)$ is an image of the exterior-degree $h-1$ part
of $H^D(BE;k)$.
\end{theorem}

\begin{proof}
Here $h\ge2$ because $n>P$. Choose a homogeneous basis of
the generator space from the projections in Lemma~\ref{fcr:two:one},
as in Theorem~\ref{fcr:two:sevenmain}. This lemma applies
since $n>P+1$. Every nonzero word of length $s$ on this
basis gives $2^s$ independent divisors, by multiplying a
putative relation by the complement of a shortest term
and using odd squares zero. Hence $s\le h-1$. The empty
word has zero transfer.

\paragraph{All inequalities must be equalities.}
For each letter use the paired cocycle from
the proof of Theorem~\ref{cup:mix:main} in the model consisting of the
shifted input and the shifted injective resolutions of the
summands of $U$. Use the same linear parts and possibly
different lifts in different slots. There are two first
variables by Lemma~\ref{fcr:two:fixed}. In a slot receiving a
nontrivially acting monomial of degree $P+w$ with $w>0$,
let $b$ be the number of factors outside the first two.
Then
\begin{equation}\label{fcr:toptwo:cost}
                        w+b\le P.
\end{equation}
Indeed on the input itself $w+b\le n-P=P-1$ by
Lemma~\ref{fcr:two:one}. In a connecting entry of complementary
degree $j\ge P$ we have $b_0\le\min(1,n-j)$.
Adding a first factor in the linear contraction gives
$j+1-P+b_0\le P$. For an outside addition the earlier
projections again force $j-b_0=P$, since $P\le j<2P$
and $b_0\le1$. Thus the bound is $2(b_0+1)\le4\le P$.
Here the largest possible weight drops from $2P-1$
to at most $P$ after the first norm error. An error
of weight exactly $P$ must be treated as well.

In fact the error of weight $P$ comes only from adding
a first factor to a term of weight $2P-1$ with no outside
factors, then applying a norm. Its complement is made
of first variables only. The index is even, so at this
weight the linear Koszul projection still vanishes.
Its primitive has weight $P+1$ with at most one outside
factor and satisfies \eqref{fcr:toptwo:cost}. All subsequent
norm errors have weight less than $P$. This proves the
bound on all primitive terms, hence on every monomial
acting nontrivially on them by divisibility of complements.

Take the diagonal norm acting on the tensor of the paired
cocycles for a nonempty word. In any nonzero term let
$e$ be the excess total degree above $hP$ and let $W$
be the sum of the positive excesses $w_i$ above $P$
in the individual slots. As in Theorem~\ref{fcr:two:main},
\[
         W\ge(h-s)P+e\ge P+e,\qquad
         2W\le\sum_{w_i>0}(P+w_i-b_i)\le2P+2e.
\]
Thus $s=h-1$ and all inequalities are equalities.
Every high slot has $w_i+b_i=P$. Every other slot
receives degree exactly $P$, all in outside variables,
since all $2P$ first linear factors and all factors from
nonlinear choices are used as first variables in high slots.

\paragraph{Invariant cocycles in the bottom resolutions.}
In a high slot the assigned monomial kills the input
component by the strict bound for that component.
In every other slot it does so since it uses $P$ outside
variables. In either case the output on the paired cocycle
is killed by $J$. In a high slot applying any further
coordinate would violate \eqref{fcr:toptwo:cost}. In a remaining
slot it would give positive excess with already $P$ outside
factors, also impossible. Thus the output of each slot
lies entirely in the socles of the shifted resolutions
of the summands of $U$.

The transfer of the product is computed by first taking
this diagonal norm and then applying the maps to $C$
and the cup product. Indeed the maps and product can be
represented by equivariant cochain maps with bounded
injective target as in \cite[Subsection~4.1]{Goel26d}, and the norm
on the free target computes transfer. Each surviving term
is now a tensor of invariant cocycles. For a summand
$k[-e_\alpha]$ of $U$ the corresponding output in slot
$\gamma$ represents a class of
$H^{d_\gamma-e_\alpha}(BE;k)$ via the injective resolution.
This degree is odd and, if present, positive. Under the map
to $C$ the invariant cocycle therefore gives the product
of its classifying image with the equivariant class
representing that summand of $U\to C$. To see the product
description directly, the map from a trivial shift into
the resolution represents a morphism to $k[-e_\alpha]$
in the derived category. Composition with the given bottom
map into $C$ is the action of $\operatorname{Ext}^*_R(k,k)$
on $\operatorname{Ext}^*_R(k,C)=H^*(Y;k)$.
Equivalently, tensor the two morphisms over $k$ and use
the unit and cup product on $C$. This also identifies
the product of all the invariant cocycles with their
product in $H^*(Y;k)$.

Recall that $H^*(BE;k)$ is exterior on $h$ generators of
degree one tensored with a polynomial ring on $h$ generators
of degree two. Indeed for one cyclic factor the resolution
is two-periodic, and the identity shift by two represents
a degree-two class inducing isomorphisms by multiplication,
since the differential vanishes after applying
$\operatorname{Hom}(-,k)$. Graded commutativity gives
the square-zero odd generator and the field K\"unneth
formula gives the result.
Every odd class of $H^*(BE;k)$ has a degree-one exterior
factor in each term. The asserted inclusions follow,
since for the unit the additional bottom class is $1$.

\paragraph{The top degree.}
In the first positive specialization use $U=k$ and the
truncation map as in Subsection~\ref{grd:ker:band}.
Transfer is onto in the last occupied degree $D$,
which is the same for $X$ and $Y$. Indeed in the bounded
free model above $D$ split off contractible pieces from
the top, using surjectivity onto the last term at each
step. In the truncated model reduction to coinvariants
at $D$ gives the quotient onto the coinvariants of
$H^D(X;k)$ by right exactness. They are nonzero by
nilpotence of $J$ and identify with $H^D(Y;k)$ via
the norm on free terms.
Thus $D=(h-1)m$. In exterior degree at least $h-1$,
only $h-1$ has the parity of $D$, proving the last claim.
\end{proof}

\begin{corollary}\label{fcr:toptwo:num}
Under the hypotheses of the first positive specialization
of Theorem~\ref{fcr:toptwo:main}, the rank bound follows if
\[
                         p(p-1)\ge2^{h-2}+h-1 .
\]
\end{corollary}
\begin{proof}
On a deficit there is a nonzero word on $h-1$ odd letters.
Its divisors contribute $2^{h-2}$ odd classes and include
just $h-1$ classes in the first positive degree.
Moreover $\dim V\ge p(p-1)$ by \cite[Lemma~5.5]{Goel26d},
since $J^{2P-1}V\ne0$ and the least integer of digit sum
at least $2P-1$ is $p(p-1)-1$. Hence the odd Betti sum
is at least $2^{h-2}+\dim V-(h-1)\ge2^{h-1}$.
Under a deficit the Euler characteristic must vanish since
it is divisible by $p^h$ and has absolute value below $2^h$.
This is impossible.
\end{proof}

\paragraph{The shorter length can occur.}
For any $p\ge5$ and $h\ge2$ take the connected Cayley graph $\Gamma$
on $(\mathbb Z/p)^2$ with one oriented edge from each
vertex to its translate by each of the two standard
generators. Take $X$ to be its product with $h-2$ circles,
using the translations of the first two factors of $E$
on the graph and the remaining cyclic factors acting by
independent rotations on the circles. This is a connected
finite free $E$-CW complex and its cohomology is generated
in degree one. In this example $V=H^1(X;k)$ satisfies
$\beta_1=2$, $J^{2P}V=0$ and $J^{2P-1}V\ne0$.

Indeed the graph cohomology in degree one is the cokernel
of
\[
               B\to B^2,\qquad 1\mapsto(x,y),
                  \qquad B=k[x,y]/(x^p,y^p),
\]
in augmentation coordinates, absorbing the group-ring
units from inversion into the edge bases. Both socle
coordinates are boundaries, by using $x^{P-1}y^P$
and $x^P y^{P-1}$ in the source. But $(x^P y^{P-1},0)$
is not a boundary since an element killed by $y$ is
divisible by $y^P$. All other actions on $V$ are trivial
apart from these two variables. Hence $\beta_1\le2$
and equality follows from Lemma~\ref{fcr:two:fixed} for $p\ge5$.

The quotient is the product of a bouquet of two circles
with $h-2$ circles. Its top degree is $h-1$ with dimension
two. Transfer in that degree is onto. In particular a word
of length $h-1$ is detected, and every such nonzero word
uses strictly fewer than $h$ generators. In fact both
top basis classes of the quotient are products of
classifying degree-one classes, by the standard covering
characters on the graph and on the circles.
The total Betti number is $(p^2+2)2^{h-2}$ by Euler
characteristic of the graph and the product formula.
Thus the example attains the limiting transfer length
and classifying-image condition while satisfying the
rank bound.

\subsection{Comparing the two coefficient ranks}\label{fcr:compare:sec}

Use the notation $\alpha_t,\beta_t$ of Subsections~\ref{mat:gen:mat}--\ref{mat:gen:orbits},
with $k=\overline{\mathbb F}_p$, $p$ odd, $P=p-1$ and
$1\le t<P$. The following examples concern only the tests on
finite modules. For clarity, the $\alpha$ test asks for
$\alpha_t\le\min(t,P-t)$ and $p>78\alpha_t+2$, and the
$\beta$ test asks for $\beta_t\le\min(t,P-t)$ and
$p>116\beta_t^{3/2}+2$, each for some $t$.
Here $\beta_t$ is the rank drop for $J^t\times J^{P-t}$
upon restricting the rows to $J^{t+1}$, and $\alpha_t$
is the rank with rows restricted to the homogeneous
part $R_t$. No topological realization is asserted.

For a cyclic quotient $B$ of $R=k[(\mathbb Z/p)^h]$ with
one-dimensional socle, a generic coefficient gives a functional
on $B$ nonzero on its socle, as in Subsection~\ref{mat:gen:mat}.
The multiplication pairing is then perfect since every nonzero
ideal meets the socle. Write
\[
               T_t=B_{\ge t}/(B_{\ge t}\cap(0:_B J^{P-t})),
               \qquad B_{\ge i}=J^i B .
\]
Here $\alpha_t$ is the dimension of the image in $T_t$ of
degree-$t$ forms in the chosen variables, since an element
pairs to zero with $J^{P-t}$ exactly when it annihilates
that ideal. On the other hand $\beta_t=\dim T_t/JT_t$.
For any input module, $\beta_t$ is independent of the group
basis since both ranks defining it use only powers of $J$.

\begin{proposition}\label{fcr:compare:change}
Let $s$ be an integer with $2\le s$ and $3s\le P$.
Use $h=3$ with generators $g_1,g_2,g_3$ and the cyclic module
\[
       B=k[X,Y]/(X^p,Y^s),\qquad
       g_1-1=X,\quad g_2-1=Y,\quad g_3-1=0
\]
where the indicated operators act by multiplication.
In the given basis $\alpha_t=\beta_t=\min(t+1,s)$.
In the group basis $g_1,g_2,g_1^2g_3$ one has
\[
              \alpha_t=s^2\qquad(2s-2\le t\le P-s).
\]
For all sufficiently large primes with $s=\lceil p^{2/3}\rceil$,
the first basis passes the $\alpha$ test for some $t$, while
the second fails it for every $t$. The $\beta$ test fails for
every $t$ in both bases.
\end{proposition}
\begin{proof}
The socle basis is $X^P Y^{s-1}$. By complementary monomials,
$T_t$ has basis the monomials $X^iY^j$ with $i\le P$, $j<s$
and $t\le i+j\le t+s-1$. Indeed those of higher degree annihilate
$J^{P-t}$ and on the indicated monomials the complementary
coefficients test independence. The first basis assertion follows.

In the second basis the third variable acts by $2X+X^2$.
Subtracting twice the first variable does not change the span
of degree-$t$ products. Thus that span projects to the monomials
\[
                 X^{t-j+r}Y^j,\qquad
       0\le j,r<s,\quad j+r\le t,\quad t-j+r\le P.
\]
In the stated range every pair occurs and the exponents
distinguish the pairs. For $s-1\le t\le P-s$ there are at
least $s(s+1)/2$ pairs by taking $j+r\le s-1$.

For the displayed choice of $s$, eventually $p>78s+2$
and $3s\le P$, so the first basis passes at $t=s$.
If $t<s$ or $P-t<s$ then $\beta_t>\min(t,P-t)$,
which rules out both tests since $\alpha_t\ge\beta_t$.
Otherwise $\beta_t=s$ fails the prime inequality
$p>116s^{3/2}+2$ and the second basis has
$\alpha_t\ge s(s+1)/2$, also too large.
\end{proof}

\begin{proposition}\label{fcr:compare:other}
Conversely, there are cyclic modules where the $\beta$ test
succeeds and the $\alpha$ test fails at every index for
every group basis. For $s=\lfloor\sqrt p\rfloor\ge2$ take $h=2$ with
the two augmentation variables acting by $X,Y$ on
\[
                   B=k[X,Y]/(X^p,Y^s-X^{s+1}).
\]
Then for every group basis
\[
      \beta_t=\min(t+1,s)\quad(1\le t<P),\qquad
                    \alpha_t=\min(t+1,s^2)\quad(t\le P-s).
\]
The assertion about the two tests holds for all sufficiently
large primes.
\end{proposition}
\begin{proof}
Writing $p=ms+b$ with $0\le b<s$ gives $m\ge s>b$.
Thus $Y^p=X^{m(s+1)}Y^b=0$, as required.
The monomials $X^iY^j$ with $0\le i\le P$ and $0\le j<s$
form a basis by the monic relation. Reduction can only
raise total degree. Hence $J^t B$ is the span of these basis
monomials of degree at least $t$. The socle is spanned by
$X^P Y^{s-1}$: annihilation by $X$ requires $i=P$ and then
annihilation by $Y$ leaves only the last term.
The same complementary pairing as before applies. A product
with a reduction of the $Y$ exponent cannot contribute to
the socle coefficient, since the unreduced exponent is at
most $2s-2$ on a product of two basis monomials.
So $T_t$ again has the degree window $[t,t+s-1]$ and
$\beta_t=\min(t+1,s)$.

Now write $0\le j\le t$ as $j=us+v$, $0\le v<s$.
The image of $X^{t-j}Y^j$ is $X^{t-v+u}Y^v$.
For $t\le P-s$ the surviving terms are exactly those with
$u<s$, since then $t-v+u\le P$ and the total degree is $t+u$.
They are distinct, giving the formula for $\alpha_t$
in the displayed basis.

For any other group basis the linear terms of the new
augmentation variables form an invertible change of basis.
By linear recombination, without changing the span of
degree-$t$ products, write the resulting elements as
$X'=X+f$ and $Y'=Y+g$ with $f,g\in J^2 B$.
Give $X,Y$ auxiliary degrees $s,s+1$ respectively.
The relations are homogeneous for these degrees, and
$T_t$ inherits that grading by its monomial description.
Since $2s>s+1$, the product $(X')^{t-j}(Y')^j$ starts
with $X^{t-j}Y^j$ in auxiliary degree $st+j$ whenever
that term survives in $T_t$. These distinct initial
degrees prove the same lower bound. The upper bound is
$\min(t+1,s^2)$ since there are only $t+1$ products and
the degree window has at most $s$ basis monomials in
each of its $s$ total degrees.

For $t>P-s$ the inequality $\beta_t>P-t$ already rules
out both tests. For $t<s$ one has $\beta_t=t+1$.
On $s\le t\le P-s$, either $\alpha_t=t+1$ or
$\alpha_t=s^2$ and $p\le78s^2+2$.
Meanwhile $\beta_s=s$ and $p>116s^{3/2}+2$ eventually.
\end{proof}

\section{Top multiplication and intermediate cyclic transfer}\label{sec:top}
\subsection{One last cyclic transfer}\label{top:last:sec}

Let $p$ be an odd prime, $P=p-1$, $k=\overline{\mathbb F}_p$,
$E=(\mathbb Z/p)^h$, $h\ge1$, $R=kE$ and $J$ its augmentation
ideal. Consider a connected nonempty finite free $E$-CW complex
$X$. Take the input $V=\bigoplus_\gamma V_\gamma$ and algebra
$A$ of Subsection~\ref{fcr:two:norm}, including the optional even list
of Theorem~\ref{cup:pw:concl}. Thus the inputs occur in positive
odd degrees $d_\gamma$ and map to the cone of even trivial
shifts mapping to the cochains injectively on cohomology.
The unital algebra is generated by their ordinary images,
all odd classes of weight at most $P$ and the positive even
classes of weight at most one, with the option to use
the larger even list $u_0$ of Theorem~\ref{cup:pw:concl} instead. Weight at most $a$ means that a cocycle
representative is killed by $J^{a+1}$.

For an index-$p$ subgroup $H\le E$ write $J_H$ for the
augmentation ideal of $kH$. Choose $g$ generating a
complement and put $x=g-1$.

Write $S=J_H^P V$. When $J_H S=0$ this is a module for
$E/H$. Write $a_i$ for the lengths of its Jordan blocks
under $x$, with repetitions. An empty list has sum zero.

\begin{theorem}\label{top:last:criterion}
Suppose transfer on $A$ is nonzero. If some index-$p$
subgroup $H$ and complementary generator $g$ satisfy
\[
          S\subseteq x(0:_V J_H),\qquad
          \sum_i \left\lfloor\frac{(a_i+1)^2}{4}\right\rfloor<P ,
\]
then $\dim A\ge2^h$. The first condition implies $J_H S=0$.
There is no further hypothesis on the length of $V$.
In particular $J_H^P V=0$ is sufficient on its own.
\end{theorem}

\begin{proof}
Take $x$ first and use the augmentation coordinates
$y_2,\ldots,y_h$ from a group basis of $H$.
For each input fix the model and a cochain map to cellular
cochains as in the proof of Theorem~\ref{cup:mix:main}. The model
consists of $V_\gamma[-d_\gamma]$ and the shifted injective
resolutions of the trivial bottom modules, with connecting
entries
\[
        z:V_\gamma\longrightarrow I^{d_\gamma+1-e}
\]
for even shifts $e$. Only positive even resolution indices
occur in nonzero entries. The maps are $R$-linear into
cocycles. Use the cyclic tensor resolution and its Koszul
contraction as in \cite[Lemma~5.3, proof]{Goel26d} in the order
just chosen. We write $S_\gamma=J_H^P V_\gamma$. The inclusion in the
theorem holds separately on each summand by projection.

\paragraph{Weight relative to $H$.}
For entries of the tensor resolution count only the
complementary exponents of the $y_i$, ignoring $x$.
Thus weight at most $j$ means annihilation by $J_H^{j+1}$.
Write $d_x$ for the cyclic differential in $x$,
and $d_\ell,d_N$ for the signed linear and norm parts in
the $H$ variables. They have weight drops $0,1,P$,
respectively. The $x$ coordinate comes first.

For $s\in S_\gamma$ write $s=xu$ with $J_Hu=0$.
Then $z(u)$ is in the $H$-socle and $d_x z(u)=0$.
In each even $x$ position its coefficient is killed by
$x$. In each odd $x$ position it is killed by $x^P$,
hence divisible by $x$ in $k[x]/(x^p)$.
It follows that $z(s)=xz(u)$ is supported on odd
$x$ positions and is divisible there by $x^2$.

For $v\in V_\gamma$ the $H$-weight of $z(v)$ is at most
$P$ since $J_H^{P+1}V=0$. In weight $P$ the coefficient
of each complementary monomial $B$ of degree $P$ in
the $y_i$, with the $x$ coefficient kept whole, is read
off from $z(Bv)$ by removing the common $H$-socle factor.
It is therefore in odd $x$ positions and divisible by $x^2$.
Divide those coefficients by $x$ and lower the $x$ index
by one to obtain a cochain of weight $P$ whose $d_x$
is exactly the weight-$P$ part. Subtract its full
differential. The residual cocycle $z'$ has weight at most
$P-1$.

Apply the tensor Koszul homotopy $K$ in the $H$ variables
of \cite[Theorem~5.1, proof]{Goel26d}, with the total sign from
the $x$ index. It raises weight by at most one, anticommutes
with $d_x$, and satisfies
\[
                    d_\ell K+K d_\ell=1-\Pi .
\]
Here $\Pi$ projects to weight a multiple of $P$, since
in each $y_i$ it retains complementary exponent zero or $P$.
Since $d_N z'=0$, we have
\[
          z'-(d_x+d_\ell+d_N)Kz'=\Pi z'-d_N Kz' .
\]
Both terms on the right are in the $H$-socle. This
residual is a cocycle there, so its differential is
just $d_x$. At each positive $x$ position it has an
$H$-socle primitive by exactness in the $x$ resolution.
In position zero it is in the full socle. Its total
resolution degree is positive, so one can divide by the
incoming differential in a positive $H$ index, with
the appropriate sign. Every other outgoing coefficient
kills the result and this costs at most $P$.
Thus we obtain a full primitive of $z(v)$ of $H$-weight
at most $P$. Pairing with $v$ gives a representative of
the same weight bound in the model, and hence in cochains.

\paragraph{The possible saturated outputs.}
In the $H$-invariant subcomplex of the model, the cohomology
of its bottom resolutions is represented by fully invariant
cocycles. Indeed the differential there is just $d_x$,
so only position zero survives, with full socle coefficients.
A cocycle projecting to $s\in S_\gamma$ is therefore
determined up to boundaries and fully invariant cocycles
by $s$ alone.

For each Jordan chain in $S_\gamma$ of length $a$ let
$s$ denote a vector starting the chain, so $x^a s=0$.
Choose an $H$-invariant paired representative $t$ over $s$
by dividing each $z(s)$ by $x$ in the preceding even
$x$ position, with the sign required for the pairing.
These are $H$-socle terms so there is no $H$ differential.
The coefficients of $z(s)$ are killed by $x^a$ and
are divisible by $x^{p-a}$. Division can therefore be
chosen to give $x^{a+1}t=0$. The cocycles
$t,xt,\ldots,x^{a-1}t$ lift the entire chain.
They have odd degree and $x^a t$ is fully invariant.

\paragraph{The two transfers.}
Use the equivariant cochain comparison with singular cochains
as in \cite[Subsection~4.3]{Goel26d}. It preserves all the identities
above. Invariants under any subgroup compute the cochains
of the corresponding quotient by the lifting of singular
simplices. The cochain norm is the transfer and the two
successive transfers compose to the full one.

Assume $\dim A<2^h$. Choose the retained word with nonzero
transfer as in the proof of Theorem~\ref{cup:pw:concl}, with separate
even occurrences. The empty word has zero transfer.
For each odd letter the cost is $P$, and the cost of each
even occurrence is its indicated weight bound $a\le P$.
The total cost is at most $(h-1)P$ by the divisor count,
including the integer bound for the repeated even letters.
Each representative is killed by one more than its cost
in $J_H$, by the preceding argument for the lifted letters
and by the full weight bounds for the others.

First apply the norm of $H$ to this product. Its expression
as $\prod_{i=2}^h y_i^P$ has total degree $(h-1)P$.
The diagonal cannot lower this degree. Thus every surviving
term is linear in each assignment, with all slots receiving
their entire costs. The result is a sum of products of
$H$-invariant cocycles $t$, each a monomial of the assigned
degree on one representative. Every slot other than a lifted
letter is already $E$-invariant after this operation.
For a lifted letter the result is the image of
an $H$-invariant cocycle in its model projecting to
$Bv\in S_\gamma$. Its class on $X/H$ is thus a sum of
classes represented by fully invariant cocycles and
by the chain lifts just constructed.

\paragraph{The cyclic cost of one chain.}
Expand the products using these representatives in
$H^*(X/H;k)$. By graded commutativity, within one chain
there are at most $a$ distinct factors $x^j t$ with
$0\le j<a$ in any nonzero product. Let their number be
$l$. The numerical assumption implies each $a<P$, since
$\lfloor(a+1)^2/4\rfloor\ge a$. Thus $l!$ is invertible.
Regroup these odd factors and use the alternating cup
product divided by $l!$, a cocycle representing the same
class by graded commutativity. At the cochain level this
defines an equivariant linear map on the $l$th exterior
power of the span of $t,xt,\ldots,x^a t$.

On this exterior power $x=g-1$ increases the sum of the
indices by at least one, since $g$ acts by $1+x$ and the
unchanged term cancels. The least possible sum is
$l(l-1)/2$ and the largest is $la-l(l-1)/2$.
Consequently the resulting representative is killed by
$x^{1+l(a+1-l)}$. Its cost $l(a+1-l)$ is at most
$\lfloor(a+1)^2/4\rfloor$. This argument also works
if some lifts are dependent after mapping to cochains,
by first using the abstract chain of length $a+1$.

Multiplying over the chains and including the fully
invariant cocycles gives representatives killed by $x^P$
since the sum of the costs is less than $P$.
Here each application of the diagonal $g-1$ adds at least
one $x$ to some factor. But $x^P$ is the norm for $E/H$.
The second transfer vanishes on this entire sum, contradicting
the choice of the word.
\end{proof}

\begin{corollary}\label{top:last:line}
Suppose $V$ is defined over $\mathbb F_p$ and
$\dim J^P V\le1$. If transfer is nonzero on $A$ then
$\dim A\ge2^h$. In particular the total Betti bound
holds when the first positive group is in odd degree,
generates ordinary cohomology and satisfies this dimension
condition, with no restriction on the first coefficient rank.
\end{corollary}
\begin{proof}
The case $J^P V=0$ is immediate from
Theorem~\ref{top:last:criterion}. Otherwise $J^P V$ is a
line, killed by $J$ by nilpotence. Over the prime field
choose $u\in J^{P-1}V$ with $Ju\ne0$.
The map $a\mapsto(a-1)u$ on $E$ is then a nonzero
homomorphism to the additive group of the prime-field
line since $J^2u=0$. Use its kernel for $H$ and take
$g$ outside $H$. After scalar extension $xu$ spans
$J^P V$, proving the hypotheses. In the specialization
the first group descends to the prime field and transfer
is nonzero in the top degree by the proof of Theorem~\ref{fcr:toptwo:main}.
\end{proof}

\subsection{A common kernel at the first rank one below the prime}\label{top:move:sec}

Use the algebra $A$, module $V$, field $k$, rational function
field $K$, linear variables $L$ and first rank $d=\beta_1$
of Subsections~\ref{fcr:two:plane}--\ref{fcr:two:norm}. Write $P=p-1$.
Here $L$ is the span of the variables $g_i-1$ for a group
basis, identified with $J/J^2$. The independent coordinates
of $v\in V$ and $\varphi\in V^*$ give the rational function
field $K$ over $k$. On $J_K\times J_K^{P-1}$ use the
pairing $(a,b)\mapsto\varphi(abv)$ and let $d$ be its rank
minus its rank after restricting the first argument to $J_K^2$.
Write $n$ for the largest $j$ with $J^j V\ne0$ when $V\ne0$.
All generic ranks and dimensions for modules defined over
the prime field are unchanged by extending scalars, by minors.
\begin{theorem}\label{top:move:main}
Suppose $p\ge5$, $J^{P+1}V=0$, $d=P$ and transfer is nonzero
on $A$. If $\dim A<2^h$, there is a subspace $H_0\subset L$
of codimension $P$ with
\[
                         H_0 J^{P-1} V=0 .
\]
Equivalently, the kernel in $L_K$ of the generic top coefficient
is defined over $k$.
\end{theorem}

\begin{proof}
Write $F$ for the symmetric $P$-linear form given by the generic
coefficient $\varphi(c v)$ on products of $P$ linear variables.
Since $J^{P+1}V=0$, its kernel $H$ in one argument has
codimension $d=P$. In expressions such as $F(uv)$ we leave
the other arguments arbitrary and suppress them. For a
coordinate derivative in either parameter list use a prime
on vectors, and write $F'$ for the derivative with arguments
held fixed. In particular $F''=0$ for this derivative.
As in Subsection~\ref{fcr:more:sec} take a basis of $H$ as outside
coordinates. Use
\[
     D=\operatorname{span}_K\{u'\bmod H:u\in H,\ 
                        \text{all coordinate derivatives}\},
                  \qquad m=\dim D.
\]
Choose linear lifts $s_1,\ldots,s_m$ of a basis of $D$ from
actual derivatives of outside coordinates and call them marked.
Complete the basis using $P-m$ unmarked coordinates.
If $m=0$, every derivative preserves $H$, so any degree-$P$
word containing an outside factor and its first and mixed
derivatives are killed by $F$. Here and below mixed means
once in each parameter list. These vanishings imply the word
acts as zero on $V_K$ by the proof of Lemma~\ref{fcr:two:exponents}. Indeed
differentiate the scalar identity twice and eliminate the
terms involving one derivative of the form by differentiating
the separate first-derivative vanishings. Specialization of
the basis then gives $H_0$ as asserted. Conversely, such a
subspace gives the generic kernel by dimension. We assume
$m>0$ for the rest of the proof.

\paragraph{Derivative identities.}
For $u\in H$, differentiating $F(u)=0$ gives
$F'(u)=-F(u')$, $2F'(u')=-F(u'')$. Evaluating the first
at $u'$ and the second at $u$ gives $F((u')^2)=0$.
In particular $F(s^2)=0$ for each marked $s$.
For any $s$ with this last property we have
\begin{equation}\label{top:move:id}
       F(u'ss')=0,\qquad F(s(s')^2)=0,\qquad
       F(u'u'')=0 .
\end{equation}
Indeed $F'(s^2)=-2F(ss')$. Evaluate this at $u'$ and
use $2F'(u')=-F(u'')$ to get the first identity.
Differentiating again gives
$4F'(ss')+2F((s')^2)+2F(ss'')=0$.
Evaluate at $s$ and substitute for $F'(s^2)$ to obtain
$-6F(s(s')^2)=0$. Finally evaluate $2F'(u')=-F(u'')$
at $u'$ and compare with $F'((u')^2)=-2F(u'u'')$.
The scalars $2$, $3$ and $6$ are invertible since $p\ge5$.

Put $T=s_1\cdots s_m$. We claim, whenever the length permits,
\begin{equation}\label{top:move:full}
                  F(Ts_i')=0,\qquad F(T\partial\delta u)=0
                      \quad(u\in H).
\end{equation}
Fix the coordinate derivative denoted by a prime. If some $u'$ modulo $H$ has
a nonzero component along $s_j$ with $j\ne i$, multiply
$u's_i s_i'$ by all marks other than $s_i,s_j$ and use
\eqref{top:move:id}. All components except the one along $s_j$
vanish by a repeated mark. If all $u'$ lie in $H+K s_i$
and the image is nonzero, write $s_i=c u'+w$ with $w\in H$.
Then $s_i'$ equals $c u''$ modulo $H+K s_i$, and
$F(s_i s_i')=0$ by \eqref{top:move:id}. If all $u'$ lie in $H$,
commute the prime derivative with the coordinate derivative
used to construct $s_i$. This puts $s_i'$ in the inverse
image of $D$, which also suffices. This proves the first
identity in \eqref{top:move:full}. Write $\delta u$ as a combination
of marks and outside coordinates, then differentiate by
$\partial$ and apply the first identity to prove the second.

\paragraph{Counts before contraction.}
A word of length $P$ acting nontrivially on $V_K$ has at
most two outside factors by the proof of Lemma~\ref{fcr:two:exponents}.
If $b$ is their number, the number $a$ of marked factors
satisfies
\begin{equation}\label{top:move:count}
        a\le m+1\ (b=0),\qquad a\le m-1\ (b=1),\qquad
        a\le m-2\ (b=2).
\end{equation}
To see this, test the word and its first and mixed derivatives
with $F$. More than $m$ unchanged marks give zero, and a
nonzero product with $m$ marks must use each once.
For $b=0$ and $a\ge m+2$, only differentiating two marks
could suffice, leaving at least $m$ marks and one differentiated
mark, excluded by \eqref{top:move:full}. For $b=1$ and $a\ge m$,
one derivative must hit the outside factor, giving a mark
modulo $H$ by linear expansion. Differentiating a mark
as well leaves at least $m$ marks after expansion, plus
the differentiated mark. Differentiating the outside factor
twice is excluded by the other identity of \eqref{top:move:full}.
For $b=2$, both outside factors must be differentiated, giving
two further marks. In all cases the claimed operator
vanishing follows by the same mixed derivative argument.

\paragraph{The last unmarked coordinate.}
We also need $m<P$ and vanishing on $V_K$ of all words
of $P$ marks. Let $t$ be the greatest number of marks
in a nonzero evaluation of $F$ on the basis. We claim
\[
                          t\ge3\ \Longrightarrow\ m\ge t+2 .
\]
Two marks of that evaluation come from derivatives in the
same parameter list. Fix all remaining arguments to obtain
a symmetric bilinear form $Q$ on $D$. The other $t-2$ marks
of the evaluation belong to its kernel, since each of their
squares kills $F$. Write $B(a,u)$ for the class modulo $H$
of the derivative of $u\in H$ in direction $a$ in that list.
This is bilinear over $K$. We have $Q(B(a,u),B(a,u))=0$
for all $a,u$, by applying the square argument to constant
directions and then using polynomial identity over the
infinite constant field. Thus the images with either argument
fixed are totally isotropic. The two selected marks
$B(a,u),B(b,w)$ pair nontrivially. Expanding at $(a+b,u+w)$
shows that $B(a,w),B(b,u)$ pair to the opposite nonzero
scalar. The two pairs are orthogonal by the fixed-argument
property. This gives rank at least four as claimed.

If $m=P$ then $t=P$ since $F$ is nonzero, a contradiction.
For $m\le P-2$ the operator assertion follows from
\eqref{top:move:count}. For $m=P-1$ it suffices to have
$t<P-2$, since then even two derivatives cannot remove
enough marks. By the preceding claim the only remaining case
is $P=4$, $m=3$, $t=2$.

Here let $x$ be the only unmarked variable and let
$G$ be the nonzero bilinear form $F(-,-,x,x)$ on $D$.
If $s$ is a mark outside its kernel, the identity
$F(s(s')^2)=0$ forces $s'$ to have zero $x$ component.
Indeed insert a further mark $r$ with $G(s,r)\ne0$.
Terms with fewer than two copies of $x$ vanish.
For a mark $w$ in the kernel of $G$, choose such an $s$.
Now $F((s+w)^2)=0$ since $F(sw)=0$ both on $x,x$ and
on any other pair of basis elements. Applying the same
argument to $s+w$ proves that $w'$ too has zero $x$
component. Thus neither two first derivatives on distinct
marks nor one mixed derivative on a single mark can supply
two copies of $x$. This proves the operator assertion
in the last case as well.

\paragraph{Order in the contraction.}
Specialize the coordinates preserving all the indicated
operator vanishings and the basis, as in Lemma~\ref{fcr:two:exponents}.
Order them with the unmarked coordinates first, then the
marks, then the outside coordinates. Use the representatives
of the proof of Theorem~\ref{fcr:two:main}. Every slot receiving degree
above $P$ in the diagonal norm has degree $P+1$. Its monomial
is an entire primitive complement obtained by adding one
factor to an initial complement of degree $P$ acting
nontrivially on the input. Indeed the input component has
weight at most $P$, and the norm errors have weight at most
one before the next contraction.

Write $b$ for the outside count in such a high slot.
We show that $b\le2$ and that the number of unmarked factors
is at least
\[
                    P-m+\mathbf 1_{\{b>0\}} .
\]
For an unmarked addition this follows from \eqref{top:move:count}
by subtraction. For any later addition the preceding projections
force the initial number of unmarked factors to be zero or
$P$. The former is impossible. Indeed with no unmarked factor
and at least one outside factor, \eqref{top:move:count} gives
total length at most $m<P$, and the word of all marks has
just been excluded. Hence the slot has $P$ unmarked factors
and at most one outside factor, as required since $m>0$.

\paragraph{The diagonal norm.}
Under a deficit take a retained word detected by transfer.
Let $k_0$ be the number of high slots, $c$ the number of
these with $b>0$, and $e$ the total degree above $hP$ in a
surviving term of the diagonal norm. As in
the proof of Theorem~\ref{cup:pw:concl}, $k_0\ge P+e$. Linear terms
use at most $P$ copies of each coordinate and nonlinear
choices contribute at most $2e$ factors in total.
Counting first the unmarked variables and then all
$P$ variables that are not outside gives
\[
     k_0(P-m)+c\le P(P-m)+2e,\qquad
     k_0(P+1)-2c\le P^2+2e .
\]
The first implies $c\le e$ since $m<P$. The second implies
$2c\ge P+(P-1)e>2e$. This contradiction excludes $m>0$
and proves the theorem.
\end{proof}

\subsection{The action in the highest occupied degree}\label{top:smalltop:sec}

Give a finite exterior algebra on an $R$-module $V$ the
grading by word length and the diagonal $E$-action. Use
$J$ for the augmentation ideal of $R=kE$ as before.

\begin{lemma}\label{top:smalltop:alg}
Let $M$ be a graded equivariant quotient algebra with
$\dim M<2^{s+1}$, $s\ge1$. Let $B$ be its length-$s$
component. Suppose that $B$ has nonzero image in the
quotient by the ideal generated by $JV$. Then
\[
                   J^2 B=0,\qquad \dim B\le s+1 .
\]
If $\dim B\ge3$, all length-$s$ words using at least two
letters from $JV$ vanish.
\end{lemma}
\begin{proof}
Filter $M$ decreasingly by the images of products with
letters in $J^{a_i} V$ and $\sum a_i\ge a$, calling the
result $G_a M$. This finite filtration is multiplicative,
preserves length, and $JG_a M\subseteq G_{a+1}M$ by the
diagonal action. The associated graded algebra is a
quotient of the exterior algebra on $\bigoplus J^aV/J^{a+1}V$.
In a basis of letters respecting these orders retain, in
each length and order, the lexicographically first independent
monomials. Their supports are closed under subsets, since
an expression in earlier monomials can be multiplied by
the complementary letters, with repeated letters giving zero.

Three distinct retained $s$-sets must have union of size
$s+1$. In fact if two meet in at most $s-2$ elements,
the three families of subsets have combined size at least
\[
                  3\cdot2^s-2^{s-2}-2\cdot 2^{s-1}
                     +2^{s-2}=2^{s+1}.
\]
Here one must account for the actual triple intersection.
More precisely, if two or more of the pairwise intersections
have size at most $s-2$, the pairwise subtractions alone
are at most $2^s$. If exactly one pair has such intersection,
the third set differs by one element from each of the pair,
so their intersection has size $s-2$ and lies in the third.
The displayed count applies in this case. If all pairs
meet in $s-1$ elements and the union exceeds $s+1$, the
three sets consist of the same $s-1$ elements and three
distinct additions, again giving $2^{s+1}$ subsets.

Thus when there are at least three retained $s$-sets,
all lie in one $(s+1)$-set by fixing two of them. This
bounds $\dim B$. At least one retained $s$-set has order
zero by hypothesis, so that common $(s+1)$-set contains
at most one letter of positive order. Hence $G_a B/G_{a+1}B$
is nonzero at at most two indices. The same conclusion
holds if $\dim B\le2$. Since $J$ strictly raises filtration
and it is finite, $J^2 B=0$. Indeed after the first action
the result lies in the last nonzero level or is already
zero, even if several intermediate indices are empty.

For the last assertion use the same argument with the
two-step filtration $V\supset JV\supset0$ on the letters.
Now the positive order counts occurrences of $JV$.
The same common set argument leaves no monomial of
length $s$ and order at least two, proving the vanishing.
\end{proof}

\begin{theorem}\label{top:smalltop:main}
Suppose $p\ge5$ and $X$ is a connected nonempty finite
free $E$-CW complex whose first positive ordinary cohomology
group $V=H^m(X;k)$ is in odd degree and generates
$M=H^*(X;k)$. Let $n$ and $d$ be the last radical degree
and first coefficient rank of $V$ as in Subsection~\ref{fcr:two:plane}.
Assume either
\[
                    n=d=P,\qquad\text{or}\qquad
                    n=2P-1,\ d\le2 .
\]
If $\dim M<2^h$, the highest occupied degree of $X$ and
$Y=X/E$ is $D=(h-1)m$. The group $H^D(Y;k)$ is an image
of the exterior-degree $h-1$ part of $H^D(BE;k)$ under
the classifying map. Moreover
\[
             J^2 H^D(X;k)=0,\qquad \dim H^D(X;k)\le h .
\]
Pullback from $Y$ to every nontrivial intermediate cover
$X/K\to Y$ vanishes in degree $D$.
\end{theorem}

\begin{proof}
Under a deficit each nonzero product of $s$ letters has
$s\le h-1$, since its $2^s$ divisors are independent by
multiplication by complements. We claim that transfer
vanishes on products of fewer than $h-1$ letters and on
all products using a letter in $JV$. Transfer of the unit
is zero. Use the paired representatives and the diagonal
norm on the individual slots from the proof of Theorem~\ref{fcr:toptwo:main}.
For a letter in $JV$, expand it into images of letters by
elements of $J$ and apply these directly on their cocycles.
Let $l$ be the degree of the resulting extra monomial in
that slot, so $l\ge1$ in this test and $l=0$ in the test
of length alone. Let $e$ be the excess above $hP$ from the
diagonal norm alone. In a nonzero term the sum $W$ of
the positive excesses above $P$ in the individual slots,
including the extra monomial, satisfies
\[
                          W\ge(h-s)P+e+l .
\]
In the second case, the proof of Theorem~\ref{fcr:toptwo:main} gives
at least $2W$ first factors in those slots. Thus
$2W\le2P+2e+l$, requiring $s=h-1$ and $l=0$.
The classifying assertion in that case is already
Theorem~\ref{fcr:toptwo:main}.

In the first case use Theorem~\ref{top:move:main} and choose
the $P$ first variables on a complement to $H_0$, followed
by a basis of $H_0$. Each high slot has degree $P+1$,
from a linear contraction on a complement of degree $P$
containing only first factors. Thus each such slot uses
at least $P$ first factors. This gives
\[
                        PW\le P^2+2e+l ,
\]
requiring $s=h-1$, $l=e=0$ and $W=P$.
All $P^2$ first factors are used in the high slots.
Every high slot was obtained by an outside addition,
so its $P$ first factors are copies of a single variable
by the preceding Koszul projections. All remaining slots
receive exactly $P$ outside factors. The resulting cocycles
therefore have zero input component. In each slot one more
factor kills the output, since a high slot is maximal and
$P$ outside factors cannot occur in a high slot. Thus all
outputs are invariant cocycles in the bottom resolution.
As in the proof of Theorem~\ref{fcr:toptwo:main}, their product is an
image of a product of $h-1$ odd classifying classes.

Transfer in the highest degree is the quotient onto
coinvariants, by truncating the free model from the top
as in the proof of Theorem~\ref{fcr:toptwo:main}. In particular it is
onto and nonzero, so the length assertion fixes the highest
degree at $D$. Only exterior degree $h-1$ is possible in
the indicated product by parity. The length-$s$ component
for $s=h-1$ survives modulo the ideal generated by $JV$
since transfer vanishes on that ideal. Apply
Lemma~\ref{top:smalltop:alg}. Finally pullback on top-degree
coinvariants from $E$ to $K$ is induced by the sum of
coset representatives. Take these representatives in a
complement of $K$ in $E$. Its norm belongs to $J^P$
when $K$ is proper and kills the top group, as asserted.
\end{proof}

\subsection{Products with the penultimate group}\label{top:dual:sec}

\begin{lemma}\label{top:dual:van}
In the notation of Lemma~\ref{top:smalltop:alg}, assume in
addition that every length-$s$ product with a letter in
$JV$ belongs to $JB$. Write $W$ for the length-$(s-1)$
component. Then
\[
                        (J^4 V) W=0.
\]
If $\dim B\ne2$ then already $(J^2 V)W=0$.
Either $JB=0$ or $B$ is cyclic.
\end{lemma}

\begin{proof}
Set $V_1=JV$. Filter by the number of $V_1$ letters as
at the end of Lemma~\ref{top:smalltop:alg}. In length $s$
the positive part is exactly $JB$ by the assumption and
the diagonal action. If $JB\ne0$ and $\dim B\ge3$, the
common $(s+1)$-set has one positive letter. Hence there
is just one retained $s$-set of order zero. For $\dim B=2$
the same conclusion is immediate when $JB\ne0$. Thus
$B/JB$ is one-dimensional in either case, giving cyclicity.

If $JB=0$ we are done. If every product with two $V_1$
letters is zero in length $s$, act by $g-1$ on a product
with one such letter. This gives zero since $J^2B=0$.
All terms acting on any other letter vanish as well.
Thus $(J^2 V)W=0$. This proves the claim except possibly
when $\dim B=2$ and some product with two $V_1$ letters
is nonzero.

\paragraph{Two alternating forms.}
In this case identify $B^*$ with its image in
$\Lambda^s V^*$ under the dual of multiplication.
Take a basis $\tau,\beta$ where $\tau$ vanishes on $JB$.
Thus $\tau$ vanishes on words with any $V_1$ letter and
$g\beta=\beta+c_g\tau$, with $c_g\ne0$ for some $g$.
Let $t\ge2$ be the largest number of $V_1$ letters in
an evaluation of $\beta$ with nonzero result. The retained
$s$-sets in the associated graded for the above filtration
are a set $S$ of order zero and a set $T$ of order $t$.
The two families of divisors already contain
\[
                 2^{s+1}-2^{|S\cap T|}
                    \ \ge\ 2^{s+1}-2^{s-t}
\]
members in their union.

Suppose $t\ge3$. Any further retained $(s-1)$-set not
contained in $S$ or $T$ would supply at least $2^{s-3}$
new divisors by requiring one letter outside $S$ and
one outside $T$, possibly the same letter. This would
reach $2^{s+1}$. Thus $\dim W\le2s$.

All contractions $\iota_v\tau,\iota_v\beta$ belong to
the image of $W^*$ in $\Lambda^{s-1}V^*$. The contractions
of $\beta$ by the $s$ letters of $T$, lifted to $V$ using
actual $V_1$ letters in the positive positions, are
independent modulo forms vanishing on all tuples with an
$V_1$ letter. Indeed evaluation on the respective complements
in $T$ gives a diagonal matrix with nonzero diagonal and
all these complements still contain a $V_1$ letter.
The contractions of $\tau$ lie in that vanishing space
and span at least $s$ dimensions since $\tau\ne0$.
Thus they span exactly $s$ dimensions, and $\tau$ is a
volume form on $U=V/\ker(\iota_{(-)}\tau)$ of dimension $s$.

Let $C$ be the subspace of $v$ for which $\iota_v\beta$
is a contraction of $\tau$. Then $\dim V/C=s$ by the
same comparison. The image of $V_1$ in $V/C$ has
dimension at least $t$ by the $t$ indicated contractions.
Since $V_1$ projects to zero in $U$, the image of $C$ in
$U$ has dimension at least $t$ as well.
For $v\in C$ write $\iota_v\beta=\iota_{a(v)}\tau$
with $a(v)\in U$ and denote the projection of $v$ by
$\bar v$. Contracting again gives
$\bar v\wedge a(v)=0$ in $\Lambda^2 U$.
Thus $a(v)=c\bar v$ on $C$ for a single scalar $c$.
Indeed add vectors with independent projections to see
that their scalars agree, and add a vector with zero
projection to each of two such vectors to see that its
image under $a$ is zero.

Consequently $\beta-c\tau$ is a volume form on $V/C$.
Every translate is also a volume form on an $s$-dimensional
quotient. But for $c_g\ne0$ the translate
$\beta-c\tau+c_g\tau$ has contraction kernel precisely
$C\cap\ker(V\to U)$, of codimension at least $s+t$.
Indeed the contraction spaces of $\beta-c\tau$ and $\tau$
are disjoint, since a contraction of the former in that
of the latter has to come from $C$ and is therefore zero.
This contradiction excludes $t\ge3$.

\paragraph{Exactly two radical letters.}
Let $t=2$. Fix a tuple $Z$ of $s-2$ letters. The alternating
form $Q(u,w)=\beta(u,w,Z)$ on $V_1$ is $E$-invariant.
Indeed the change of $\beta$ under translation vanishes
on tuples with a $V_1$ letter, and changing any letter of
$Z$ by a member of $V_1$ gives three such letters.

If $Q$ has rank at least four, choose four letters in
$V_1$ giving independent rows. The products of one of these
letters and any subset of $Z$ are independent in order one,
modulo products with at least two $V_1$ letters. To check
this, take one length at a time. Multiply a relation by
the complement of the chosen subset in $Z$ and test by
multiplying by another $V_1$ letter and applying $\beta$.
The other subsets give a repeated odd letter, and order
at least two gives at least three $V_1$ letters in the
test. The four independent rows give the assertion.
This contributes $4\cdot2^{s-2}$ dimensions in order one
in addition to $2^s$ in order zero from the divisors of $S$,
a contradiction.

Thus $V_1/\ker Q$ is an $E$-module of dimension at most
two, killed by $J^2$ by nilpotence. Since $Z$ was arbitrary,
all length-$s$ products with a $J^3 V$ letter and a $JV$
letter vanish, as both $\tau$ and $\beta$ annihilate them.
Acting by $g-1$ on a length-$s$ product with a $J^3V$
letter now proves $(J^4 V)W=0$ as above.
\end{proof}

\subsection{The dual connecting class}\label{top:dual:class}

Until Theorem~\ref{top:dual:end}, assume the setting and deficit
of Theorem~\ref{top:smalltop:main}, with $D=sm$, $s=h-1$,
$B=H^D(X;k)$ and $W=H^{D-m}(X;k)$. Let $C$ denote the
ordinary cellular cochain complex as a bounded complex of
free $R$-modules with multiplication in the derived category.
The connecting morphism of the truncation to the first
two occupied degrees is given, after shifting, by
\[
                   z:V\longrightarrow k[m+1].
\]
Let $T=B^*$, with the contragredient action. Denote by
$z^\vee_{\rm top}:W^*\to T[m+1]$ the corresponding
connecting morphism for the shifted dual
$C^\vee[-D]$. Take the sign convention induced by the
two truncation triangles.

\begin{lemma}\label{top:dual:identity}
Write $\mu:V\otimes T\to W^*$ for
$\mu(v,\lambda)(w)=\lambda(vw)$. In the bounded derived
category of $R$-modules we have, up to a common sign,
\[
            z\otimes 1_T=z^\vee_{\rm top}\circ\mu .
\]
In particular the restriction of $z$ to $J^4 V$, tensored
with $1_T$, is zero. If $\dim B\ne2$ the same holds with
$J^2 V$.
\end{lemma}
\begin{proof}
The canonical map $C\to B[-D]$ exists by top truncation.
Multiply, project to this shift and evaluate against $T$.
By adjunction this gives
\[
                    C\otimes T\longrightarrow C^\vee[-D]
\]
inducing the identity on $T$ in degree zero by the unit
and $\mu$ in degree $m$ up to the shift sign. Tensor
products are over the field with diagonal action, so tensoring
with $T$ preserves the truncation triangle. Naturality gives
the identity. Transfer in degree $D$ has kernel $JB$ and
annihilates the products with a $JV$ letter by the proof
of Theorem~\ref{top:smalltop:main}. Thus Lemma~\ref{top:dual:van}
applies and gives the assertions on restrictions.
\end{proof}

\begin{lemma}\label{top:dual:ext}
For $a\in J^n V$ the class $z(a)\in H^{m+1}(BE;k)$
obtained by composing with $1\mapsto a$ has zero components
of exterior degrees zero and two.
\end{lemma}
\begin{proof}
We have $n\ge P\ge4$, so $Ja=0$ and
$z(a)\otimes 1_T=0$ by Lemma~\ref{top:dual:identity}.
Under the tensor and Hom adjunction this is the class
in $H^{m+1}(E,\operatorname{End}_k T)$ induced by the
map $1\mapsto 1_T$ with conjugation action on the target.
If $p\nmid\dim B$, the trace splits this map after division
by $\dim B$, proving even $z(a)=0$.

Use the tensor of cyclic resolutions in coordinates from
a group basis. The cochains computing group cohomology
have one entry for each multi-index, with differential
given by signed $g_i-1$ on increasing an even index and
$(g_i-1)^P$ on increasing an odd index. With trivial
coefficients the differential is zero, and the number of
odd indices gives the exterior degree by the cyclic tensor
basis. Indeed the odd generator has degree one and the
even generator is represented by the period-two shift on
each factor. With coefficients in $\operatorname{End}_k T$
the norm entries are still zero, since $J^2T=J^2T^*=0$
implies $J^3\operatorname{End}_k T=0$ by the diagonal
action. Thus boundaries have no component with all indices
even, and at positions with just two odd indices $i,j$ a
boundary belongs to
\[
       (g_i-1)\operatorname{End}_k T+(g_j-1)\operatorname{End}_k T .
\]

If $p\mid\dim B$, the restriction of $T$ to the subgroup
generated by $g_i,g_j$ has a trivial direct summand.
Indeed $B$ is either trivial as a representation or cyclic
with radical dimension $\dim B-1\ge4$. In the cyclic case
the cyclic generator together with its two differences
spans a submodule for this subgroup. A complement to those
differences inside $JB$ splits off and is trivial. Dualize
to get the assertion for $T$. Projection to a scalar entry
of that summand kills the displayed sum and sends $1_T$
to one. Applying this to the scalar coefficients of $z(a)$
times $1_T$, which constitute a boundary, proves both
vanishings.
\end{proof}

\begin{theorem}\label{top:dual:end}
Suppose $p\ge5$, $X$ is a connected nonempty finite free
$(\mathbb Z/p)^h$-CW complex, and the first positive
ordinary mod-$p$ cohomology group $V$ occurs in odd degree
and generates the cohomology algebra. If
\[
                          J^{P+1} V=0,\qquad d\le P ,
\]
then the total mod-$p$ Betti number is at least $2^h$.
\end{theorem}
\begin{proof}
The case $d<P$ follows from Corollary~\ref{fcr:all:rank}.
If $d=P$ the last degree is $n=P$. Assume a deficit.
Use the first case of Theorem~\ref{top:smalltop:main}.
The common kernel $H_0$ is the entire kernel of the
map $L\to\operatorname{Hom}_k(R_{P-1}\otimes V,V)$
given by multiplication, where $R_{P-1}$ denotes homogeneous
degree $P-1$. Indeed this kernel is contained in $H$
after scalar extension, and equality follows by dimension.
Since $V$ descends to the prime field, $H_0$ is defined
over the prime field. Choose a group basis adapted to this
kernel modulo $J^2$. Changing the lifts has no effect on
degree-$P$ products since $J^{P+1}V=0$.

In the paired model the connecting cocycle represents
$z$ of Lemma~\ref{top:dual:identity}. For each high slot the
initial complement is a monomial $B_0$ of degree $P$.
Its coefficient in a resolution position is the socle
coefficient of the connecting cocycle at $a=B_0v$ for
the letter $v$. This is precisely the coefficient of
$z(a)$ in that position since the injective resolution
has zero differential on the socles. By Lemma~\ref{top:dual:ext}
and parity, only positions with at least four odd indices
can contribute. A linear contraction lowers one odd index
to even, leaving at least three odd indices. Consequently
the high slot yields a classifying class of exterior degree
at least three. Each of the $h-1$ slots yields at least
one exterior factor, and there is at least one high slot.
The total exterior degree is at least $h+1$, so the product
is zero. This contradicts nonzero transfer in degree $D$.
\end{proof}

\subsection{Two exterior indices in the connecting map}\label{top:end:sec}

Let $p\ge5$, $P=p-1$, $k=\overline{\mathbb F}_p$,
$E=(\mathbb Z/p)^h$, $R=kE$ and $J$ its augmentation ideal.
Use the diagonal action on tensor products.
Call a linear combination of
\[
      \log(g_i)=\sum_{r=1}^{P}(-1)^{r-1}(g_i-1)^r/r
\]
for a group basis a logarithmic variable.

\begin{lemma}\label{top:end:two}
Let $U$ be an $R$-module and $T\ne0$ a finite $R$-module
with $J^2T=0$ and $\dim JT\le1$. Let
$f\in\operatorname{Ext}^{m+1}_R(U,k)$ with $m$ positive odd.
Suppose $f\otimes 1_T=0$ in
$\operatorname{Ext}^{m+1}_R(U\otimes T,T)$.
Choose any augmentation coordinates and use the tensor
injective resolution $I$ of $k$ in them. Represent $f$ by
an $R$-linear cocycle $z:U\to I^{m+1}$.
In a position $\alpha$ with exactly two odd indices,
let $a,b$ be the corresponding coordinates.
Suppose $s\in U$ satisfies either
\begin{enumerate}
\item $Js=0$, or
\item $J^2s=0$, $\dim Js\le1$, $as=bs=0$, and $a$
is a logarithmic variable.
\end{enumerate}
Then the socle coefficient of $z(s)$ in position $\alpha$
is zero.
\end{lemma}
\begin{proof}
Take the free resolution $D$ dual to $I$, with contragredient
action. Obtain the entries by applying the group-ring
involution $\iota:g\mapsto g^{-1}$ to the indicated variables
or their $P$th powers, up to tensor signs. More explicitly use these entries
on free generators so that on $I^j=\operatorname{Hom}_k(D_j,k)$
the differential has the original entries. On each copy of
$R$ identify an element $c$ with the functional on $R$
taking $r$ to the coefficient of the socle monomial in
$\iota(r)c$. This is equivariant and perfect by complementary
monomials. Evaluation on the free generator extracts exactly
the socle coefficient.

By tensor-Hom adjunction the scalar cochain on $D\otimes U$
is evaluation of $z$ on the $D$ input. This complex resolves
$U$, since tensoring over the field preserves exactness
and a free factor makes the diagonal module free. Tensoring
the cochain with $1_T$ represents the specified product
on $D\otimes U\otimes T$. Thus the cochain on $D$ with
values in $\operatorname{Hom}_k(U\otimes T,T)$, with
conjugation action, is a coboundary. Its value on the free
generator in position $\alpha$, evaluated at $s\otimes t$,
is the scalar under test times $t$.

For a coboundary the same value lies modulo $JT$ in the
sum of evaluations of the preceding cochains on
$a(s\otimes t)$, $b(s\otimes t)$ and
$c^P(s\otimes t)$ for the other coordinates $c$.
Indeed modulo $JT$ the action on the target is trivial,
so acting by $\iota(a)$ on the Hom space precomposes
with $a$, and likewise for the other entries. The $P$th
powers act by zero since $J^3(s\otimes t)=0$ by the
diagonal estimate.

If $p$ does not divide $\dim T$, take the trace in $T$
first. The trace on endomorphisms is invariant and sends
the identity to $\dim T$, so $f=0$. Applying the same
coboundary argument with $T=k$ gives the claim since $a,b$
kill $s$. Otherwise $\dim T/JT\ge p-1\ge4$.

In case (1), imposing $at=bt=0$ costs at most two linear
conditions on $T/JT$. Choose such $t$ nonzero modulo $JT$.
In case (2) the logarithmic variable acts on
$Rs\otimes T$ by $a\otimes1+1\otimes a$.
Indeed in the two augmentation ideals modulo their squares,
the logarithm of $(1+u)(1+v)$ is $u+v$, since $u^2=v^2=0$
and terms of degree at least three vanish.
Hence $at=0$ suffices for the first entry. For the second,
the diagonal of $b$ has the two linear-slot contributions
$b\otimes1+1\otimes b$ and a sum in $J\otimes J$.
The latter on $s\otimes t$ is in $Js\otimes JT$,
of dimension at most one. Killing it and $bt$ costs at most
two more conditions. All conditions are on $T/JT$ by
$J^2T=0$. Again there is such a $t$ nonzero modulo $JT$.
The coboundary thus evaluates to zero modulo $JT$ in both
cases. This proves the desired vanishing.
\end{proof}

\begin{proposition}\label{top:end:app}
Use a connected nonempty finite free $E$-CW complex $X$
whose first positive cohomology group $V$ is in odd degree
$m$ and generates ordinary cohomology. Suppose $p\ge5$, $\beta_1\le2$ and
$n=2P-1$. Write
$f_V\in\operatorname{Ext}^{m+1}_R(V,k)$ for the connecting
class of the first positive group $V=H^m(X;k)$.
If $f_V|_{J^4V}\otimes 1_T=0$ for a module $T$ as in
Lemma~\ref{top:end:two}, then $\dim H^*(X;k)\ge2^h$.
\end{proposition}
\begin{proof}
Assume a deficit. Use the proof of Theorem~\ref{fcr:toptwo:main}
with the first two variables $x,y$ logarithmic in every
slot. In Lemma~\ref{fcr:two:one} these fixed choices preserve
the proof, which needs only prescribed independent linear
parts and derivatives of the first variables equal to zero.
The other variables may have higher corrections depending
on the slot. Write $v$ for the chosen vector of one slot.

Consider a surviving tensor summand of the norm for a
detected word. There are $h-1$ slots, all yielding socle
entries in the bottom resolutions. At least one slot is
high. As in the cited proof let $P+w$ be the assigned degree
in a high slot and $b$ the outside count, so $w+b=P$.
Its monomial is a full primitive complement, since removing
a factor would decrease $w+b$. The error at weight $P$
from the first norm step contributes under the linear
contraction of the residual only terms of weight $P+1$
with at most one outside factor, giving strict inequality.
Thus equality comes from contracting an original complement
$B$ of degree $j\ge P$. Its coefficient before contraction
is the socle coefficient of $z(Bv)$ in the corresponding
position of the connecting cocycle.

\begin{enumerate}
\item For a first addition, the outside count before the
addition is $b\le1$ and $j=2P-1-b$. Thus $s=Bv$ is killed
by $J$, either by the last degree or by the outside factor
in degree $2P-1$ after one more multiplication.
\item For an outside addition the first exponents before
the addition are $P,0$ or $0,P$ by the ordered projections.
With $b_0\le1$ outside factors then, equality requires
$P=2(b_0+1)$, so $p=5$ and $b_0=1$. Interchanging $x,y$
if necessary, $s=Bv=x^P c v$ for an outside coordinate $c$.
We have $xs=0$. Every outside coordinate kills $s$ by
Lemma~\ref{fcr:two:one}, since there would be two outside factors.
Also $J^2s=0$ by the top degree with an outside factor.
Hence $Js$ is spanned by $ys$. The exterior position
before contraction includes $x$ by projection and the
outside coordinate used in the contraction.
\end{enumerate}

In either case $s\in J^4V$. For the output of the contraction
to have just one odd index, its input must have exactly
two odd indices. The coefficient is zero by
Lemma~\ref{top:end:two} in both cases, taking $a=x$ in the
second. Thus each high output has exterior degree at least
three. This assertion is intrinsic even for nonlinear
coordinates. The dual tensor resolution corresponds to
an algebra isomorphism from a truncated polynomial algebra
in the chosen generators. Its classes in positions with
$l$ odd indices are products with $l$ degree-one factors
by the one-variable resolution and tensor product.
The induced isomorphism of Ext algebras preserves the
ideal generated by degree one and all its powers.

Now every other slot has odd degree, thus exterior degree
at least one. The product of the $h-1$ invariant outputs
has exterior degree at least $h+1$ and vanishes already in
$H^*(BE;k)$. Its classifying image therefore gives zero
transfer, contradicting detection.
\end{proof}

\begin{corollary}\label{top:end:all}
Let $p\ge5$, $h\ge1$, and let $X$ be a connected nonempty
finite free $(\mathbb Z/p)^h$-CW complex. Suppose its first
positive mod-$p$ cohomology group $V$ is in odd degree
and generates ordinary mod-$p$ cohomology. With $d$ as in
Subsection~\ref{top:move:sec}, either condition
\[
      (d\le P,\ J^{P+1}V=0)
                 \qquad\text{or}\qquad
      (d\le2,\ J^{2P}V=0)
\]
implies that the total mod-$p$ Betti number is at least $2^h$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{top:dual:end} in the first case.
For the second, Corollary~\ref{fcr:all:rank} gives the conclusion
if $J^{2P-1}V=0$. Otherwise $n=2P-1$.
Assume a deficit and apply Theorem~\ref{top:smalltop:main}.
The contragredient dual $T$ of the nonzero top group $B$
is killed by $J^2$. By Lemma~\ref{top:dual:van}, $B$ is trivial
or cyclic, so $\dim JT\le1$. Indeed in the nontrivial cyclic
case every element of $JT$ vanishes on $JB$, of codimension
one. Lemma~\ref{top:dual:identity} gives the restriction required
by Proposition~\ref{top:end:app}, contradicting the deficit.
\end{proof}

\part{Superlinear rank ranges and the action on top cohomology}

\section{The Carlsson rank bound below twice the prime}\label{sec:lt2p}
\subsection{The part of the first group detected by multiplication}\label{lt2p:sub_1}

Let $E=(\mathbb Z/p)^h$, $p$ odd, $k=\overline{\mathbb F}_p$
and $J$ the augmentation ideal in $R=kE$. Let $M$ be a graded
equivariant quotient of $\Lambda V$ on a finite $R$-module $V$
with diagonal action. Grade by word length. Write $B=M_s$,
$W=M_{s-1}$ and suppose
\[
     s\ge2,\qquad B\ne0,\qquad \dim M<2^{s+1}.
\]
The quotient detected by multiplication is
\[
             U=V/\{v:vW=0\}.
\]
For an integer $L\ge0$ assume that all products of $s$ letters
in $J^{a_i}V$ with $\sum a_i>L$ belong to $JB$.
Define $\sigma(A)=\sum_{i\ge1}\dim J^i A$ for a finite module.

\begin{theorem}\label{lt2p:support:main}
If $\dim B\le2$, then $J^{2L+4}U=0$.
If $\dim B\ge3$, then $\dim U=s+1$ and $B^*$ embeds in
$U$ as a module. For every nonzero invariant $u$ in this
copy of $B^*$ we have $\sigma(U/ku)\le L$.
\end{theorem}

\paragraph{Three or more top products.}
Choose an ordered basis of $V$ and retain the lexicographically
first independent monomials in each length. They are closed
under divisors by multiplying earlier expressions by the
complement. As in the proof of Lemma~\ref{top:smalltop:alg}, when there
are at least three retained $s$-sets they all lie in a
single $(s+1)$-set. Indeed, if three have larger union
then their subsets number at least $2^{s+1}$ by
inclusion-exclusion. For three $s$-sets missing distinct
letters of an $(s+1)$-set, their divisors include all but
$2^{s-2}$ subsets of that set. A retained $(s-1)$-set
using any new letter would contribute at least $2^{s-2}$
additional divisors using it. Hence if $A$ is the span
of the common $(s+1)$-set, $\Lambda^{s-1}A$ maps onto $W$.

Fix a volume form $\omega$ on $A$. Identify $\Lambda^s A^*$
with $A$ by contraction into $\omega$. The inclusion
$B^*\subseteq\Lambda^s V^*$ restricts injectively to
$\Lambda^s A^*$, giving a subspace $T_0\subseteq A$.
Write $\tau_i$ for the form corresponding to $i\in T_0$.
For each $v\in V$, the alternating form on $A^{s-1}$
obtained by inserting $v$ into $\tau_i$ vanishes if one
argument is $i$. Indeed the product of $v$ and the other
$s-2$ arguments belongs to $W$, hence is a sum of products
from $A$, and $\tau_i$ kills $i$ on these. Under the
identification by $\omega$ this says that the linear map
\[
        T_0\longrightarrow\Lambda^2 A,\qquad
             i\longmapsto (\iota_v\tau_i)|_A
\]
takes $i$ into $i\wedge A$. Such a map has the form
$i\mapsto i\wedge a$ for a single $a\in A$. To see this,
write the images of basis vectors $i_j$ as $i_j\wedge a_j$.
Applying the property to $i_j+i_l$ gives
$a_j-a_l\in\langle i_j,i_l\rangle$. In a completed basis
each coordinate of $a_j$ outside position $j$ therefore
has a common value whenever specified. These values give $a$.
Use the convention $\iota_{i\wedge a}=\iota_a\iota_i$.

It follows that $(v-a)W=0$ since products from $A$ span
$W$. No nonzero vector of $A$ kills $W$, by intersecting
the distinct kernel lines of the $\tau_i|_A$. Thus $U$
has dimension $s+1$. The multiplication embeds $B^*$
in $\Lambda^s U^*\simeq U$ equivariantly, since the
determinant action of the $p$-group is trivial.
For each nonzero invariant $u$ in that image the resulting
functional kills $JB$ and is a volume form on $U/ku$.
Take a basis of this quotient adapted to its radical
filtration and lift each basis letter to the same radical
power of $V$. Their product has nonzero evaluation and
their orders sum to $\sigma(U/ku)$, giving the bound.

\paragraph{At most two top products.}
Suppose $\dim B\le2$. Put $K=J^{L+1}V$, so $KW\subseteq JB$.
If $KW=0$ there is nothing left to prove. Otherwise $\dim B=2$.
As in the proof of Lemma~\ref{top:dual:van} use the two alternating
forms $\tau,\beta\in\Lambda^s V^*$ from $B^*$ with $\tau$
vanishing on $JB$ and $g\beta=\beta+c_g\tau$, where
$c_g\ne0$ for some $g$. We first show that $\tau$ is
a volume form on a quotient of dimension $s$.

Filter $M$ by the number of $K$ letters. The part of order
zero is $M/(K)$, where $(K)$ is the ideal generated by $K$.
A nonzero top word using a $K$ letter gives at least
$2^{s-1}$ independent divisors in $(K)$, using that letter.
If $\tau$ is not a volume form on an $s$-dimensional quotient,
order zero already contributes at least $2^s+2^{s-1}$
dimensions, as follows. In $V/K$ take an $s$-plane $A$ on
which $\tau$ is nonzero. Choose a complement $C$ killed by
all contractions with $s-1$ letters from $A$, by subtracting
the uniquely determined vectors in $A$. Let $r\ge2$ be the
least number of $C$ letters occurring in a nonzero evaluation
with at least one such letter. Such an evaluation exists
unless $\tau$ factors through $A$. Write it as the product
of $r$ letters of $C$ and $s-r$ letters of $A$.
In addition to the $2^s$ divisors from a volume basis of
$A$, take every subproduct of this evaluation using a nonempty
proper subset of its $C$ letters. These are independent
modulo products from $A$. In a relation of fixed length,
test a term using a maximal number of $C$ letters by its
complement and $\tau$. Terms with fewer such letters vanish
by minimality of $r$, and other terms with the same number
give a repeated letter. This adds
$(2^r-2)2^{s-r}\ge2^{s-1}$, proving the claim.

We may now enlarge $K$ to the contraction kernel of $\tau$.
It is stable, and $KW=JB$ still holds. Put $A=V/K$.
The same adapted basis test gives $\sigma(A)\le L$.
Let $t$ be the largest number of $K$ letters occurring in
a nonzero evaluation of $\beta$. We have $t\le2$ by the
two-form argument of the proof of Lemma~\ref{top:dual:van}. For clarity,
that argument applies to this $K$ as follows. The filtration
by $K$ occurrences gives retained $s$-sets of orders zero
and $t$. For $t\ge3$ their divisors leave no room for a
further retained $(s-1)$-set outside their subsets, since
it would add at least $2^{s-3}$ divisors. Hence $\dim W\le2s$.
The contractions of $\beta$ on the second set are independent
modulo the contractions of $\tau$ by testing on complementary
tuples still containing a $K$ letter. Thus
\[
       C=\{v:\iota_v\beta\text{ is a contraction of }\tau\}
\]
has codimension $s$ and projects onto at least $t$ dimensions
in $A$, since $K$ maps to at least $t$ dimensions in $V/C$.
Writing $\iota_v\beta=\iota_{a(v)}\tau$ for $v\in C$, a second
contraction shows $a(v)$ proportional to the projection of
$v$ whenever that projection is nonzero. Linearity and two
independent projections make $a$ one scalar $c$ times projection
on all of $C$. Thus $\beta-c\tau$ has contraction kernel $C$
and its contractions are disjoint from those of $\tau$.
Translating by $g$ with $c_g\ne0$ reduces the kernel to
$C\cap K$, impossible.

\paragraph{The common quotient for two letters.}
Put
\[
        N=\{w\in K:\ \beta(w,K,V,\ldots,V)=0\}.
\]
If $t=1$ then $N=K$. For $t=2$ we prove $\dim K/N=2$.
For a tuple $Z$ of $s-2$ letters in $A$, define
$Q_Z(v,w)=\beta(v,w,Z)$ on $K$ using any lifts. This is
well-defined since three $K$ letters give zero.
Every nonzero $Q_Z$ has rank two. Indeed on choosing two
letters with nonzero pairing, their product times all
subsets of $Z$ gives $2^{s-2}$ independent products of order
two, by complementary evaluation. Four independent rows
would likewise give $4\cdot2^{s-2}$ independent products
in order one modulo order two, using one such row and
a subset of $Z$ and testing with another $K$ letter.
Order zero alone gives $2^s$.

If the kernels differ, there are two nonzero forms with
different kernels whose tuples differ in just one place.
Indeed between any two nonzero tuples insert a common
general tuple and change one place at a time. All intermediate
forms can be required nonzero by intersecting finitely many
nonempty open sets. Write the resulting adjacent tuples as
$Z=(Z_0,x)$ and $Z'=(Z_0,y)$. Take $w\in\ker Q_Z$ and
$u\in K$ with $\beta(w,u,Z_0,y)\ne0$.
Choose two letters $v_1,v_2$ paired nontrivially by $Q_Z$.
In order one use the following three families.
\begin{enumerate}
\item Each $v_i$ times all subsets of $Z$.
\item $w$ times all subsets of $Z_0$.
\item $u$ times $y$ and all subsets of $Z_0$.
\end{enumerate}
These families are independent modulo order two. In each
length test first the third family by $w$ and complements in
$Z_0$. The first family gives zero by $w\in\ker Q_Z$ or
repetition, and the second repeats $w$. After eliminating
the third family test the first by $v_i$ and complements
in $Z$. The second family gives zero by $w\in\ker Q_Z$
or repetition. Finally test the second by $u,y$ and
complements in $Z_0$. All tests kill order two since they
use one further $K$ letter. This gives $3\cdot2^{s-2}$
in order one, which together with orders zero and two
is impossible. Thus every nonzero $Q_Z$ has the same kernel,
proving the assertion about $N$.

In particular $J^2K\subseteq N$ since $K/N$ is a module of
dimension at most two. The map $w\mapsto\iota_w\beta$ on
$N$ takes values in $\Lambda^{s-1} A^*\simeq A$ and
is equivariant since $\tau$ kills $K$. It is killed on
$J^{L+1}N$ by $\sigma(A)\le L$. Since $K$ contains
$J^{L+1}V$, this proves $(J^{2L+4}V)W=0$ and completes
the proof of Theorem~\ref{lt2p:support:main}.

\subsection{Contracting one letter of high order}\label{lt2p:deep:sect}

Use the assumptions of Theorem~\ref{lt2p:support:main} with
$s\ge3$. No upper bound on $L$ is needed.
\begin{lemma}\label{lt2p:deep:count}
Let $b,c$ be integers with $0\le b\le c$, $2b>L$.
If $(J^c V)M_{s-1}$ is not contained in $JB$, then
either $c-b+1\le2$ or
\[
                    (c-b)(c-b+1)/2\le L-b .
\]
\end{lemma}
\begin{proof}
Choose an invariant functional $\tau$ on $B$ detecting
a product with a $J^c V$ letter and put $H=J^b V$.
By the hypothesis on $L$, $\tau$ kills products using
two $H$ letters. The contractions $\iota_y\tau$ for $y\in H$
are therefore alternating $(s-1)$-forms on $V/H$.

Form a graded quotient $A$ of $\Lambda(V/H)$ in which
the kernel in length $i$ consists of all elements pairing
to zero with every complementary product in length
$s-1-i$ under all these forms. Use zero quotient above
length $s-1$. The kernels form a stable ideal by associativity
and invariance. The quotient $M/(H)$ maps onto $A$, where
$(H)$ denotes the generated ideal in $M$. Moreover
\[
                              2\dim A\le\dim M.
\]
Indeed the pairing of $M_i/(H)_i$ with $(H)_{s-i}$ under
$\tau$ has rank $\dim A_i$ by definition. Summing bounds
the total dimension of $A$ by each of $\dim M/(H)$ and
$\dim(H)$.

The map $H\to A_{s-1}^*$ by contraction is onto by
construction. By the choice of $\tau$, the image of some
$y\in H$ generates a submodule on which $J^{c-b}$ is
nonzero. Thus $\dim A_{s-1}\ge c-b+1$ by nilpotence.
Suppose $c-b+1\ge3$. As $\dim A<2^s$, the first part of
the proof of Theorem~\ref{lt2p:support:main} in length $s-1$
gives an effective quotient $Q$ of $V/H$ of dimension $s$
and an equivariant inclusion $A_{s-1}^*\subseteq Q$ by
contraction into a volume form. This part uses no order
bound.

Let $u$ be the image of $y$ in $Q$ and let $d$ be the
largest integer with $u\in J^dQ$. Then $J^{d+c-b}Q\ne0$.
The contraction $\iota_y\tau$ gives a volume form on $Q/ku$.
This line need not be stable. Filter $Q/ku$ by the images
of $J^iQ$. An adapted basis lifts to letters of $V$ with
orders summing to $\sigma(Q)-d$, since projection drops
one dimension in each of the positive levels through $d$.
Adjoining $y$ gives a word detected by $\tau$. Hence
\[
 L-b\ \ge\ \sigma(Q)-d
       \ \ge\ \frac{(d+c-b)(d+c-b+1)}2-d
       \ \ge\ \frac{(c-b)(c-b+1)}2 ,
\]
as required.
\end{proof}

\begin{corollary}\label{lt2p:deep:p}
Suppose $p\ge13$, $L\le p$ and $s\ge3$. Then $J^P U=0$
in Theorem~\ref{lt2p:support:main}, for $P=p-1$. In addition, when
$\dim B\ge3$, $J^{a+2}U=0$ for the largest integer $a$ with
$a(a+1)/2\le p$.
\end{corollary}
\begin{proof}
Take $b=P/2+1$, $c=P$ in Lemma~\ref{lt2p:deep:count}.
We have $2b>p$ and $\binom{P/2}{2}>p-b=P/2$.
Thus $(J^P V)M_{s-1}\subseteq JB$.
If $a$ is maximal with $a(a+1)/2\le p$, then $2a+4\le P$.
Indeed $P\ge12$ handles $a\le4$, and $a(a+1)/2-1\ge2a+4$
for $a\ge5$.
For any module $A$ with $\sigma(A)\le L$ one has
$J^{a+1}A=0$. Otherwise strict descent until zero gives
$\sigma(A)\ge(a+1)(a+2)/2$. Apply this to $U/ku$ in
Theorem~\ref{lt2p:support:main} when $\dim B\ge3$.
For $\dim B\le2$, take $K=J^P V$. We just proved $KW\subseteq JB$. If $KW\ne0$, the
proof of Theorem~\ref{lt2p:support:main} gives an invariant
volume form on $A=V/K'$ with $\sigma(A)\le L$, where
$K'$ is its contraction kernel in $V$ and contains $K$.
It also gives $N\subseteq K'$ with $J^2K'\subseteq N$
and an equivariant map from $N$ to $A$ whose kernel
annihilates $W$. Hence $J^{a+1}V\subseteq K'$ and
$J^{a+1}N$ annihilates $W$. It follows that $J^{2a+4}U=0$,
contrary to $KW\ne0$.
\end{proof}

\subsection{Two or more letters from the kernel}\label{lt2p:ideal:sec}

Use the graded exterior quotient $M$ on $V$ as in
Theorem~\ref{lt2p:support:main}. Let $K\subseteq V$ be any
submodule and let $I=(K)$ be its ideal in $M$, with
$I_j=I\cap M_j$. This notation for $I$ is local to the
ideal argument. Put $P=p-1$.

\begin{lemma}\label{lt2p:ideal:many}
Suppose $2\le L\le P$, $\dim I<2^L$, and
$J^{P-2}V\subseteq K$. If some nonzero word of length
$L$ uses at least two letters of $K$, then
\[
                   \dim I_L=1,\qquad (J^P V)M_{L-1}=0 .
\]
\end{lemma}

\begin{proof}
Let $t\ge2$ be the largest number of $K$ letters in
a nonzero length-$L$ word. Filter $M$ decreasingly by
the number of $K$ letters. In the associated graded algebra
use the letters of bases of $K$ and $V/K$, of orders one
and zero respectively. Retain the lexicographically first
independent monomials in each length and order. Their
supports are closed under subsets as in
Theorem~\ref{lt2p:support:main}. The retained sets with positive
order in length $j$ number exactly $\dim I_j$.

\paragraph{The last two lengths.}
Fix a retained $L$-set $S$ of order $t$. Its divisors
of positive order already contribute $2^L-2^{L-t}$.
Any other retained $L$-set of positive order would contain
a letter outside $S$. By requiring this letter and a
$K$ letter, possibly the same one, we would add at least
$2^{L-2}$ new divisors of positive order. This proves
$\dim I_L=1$. When $t\ge3$, the same argument in length
$L-1$ excludes any retained set of positive order not
contained in $S$, since it would add at least $2^{L-3}$.
Hence in that case $\dim I_{L-1}=L$.

\paragraph{The annihilator inside the kernel.}
Put $C_0=\{c\in K:cI_{L-1}=0\}$. We claim
$C_0M_{L-1}=0$. If a product of $c\in C_0$ with $L-1$
other letters is nonzero, its divisors using $c$ give
$2^{L-1}$ independent vectors in $(c)$ by complementary
multiplication. Lift $S$ to ordinary letters with its
$t$ positive positions in $K$. The product is nonzero
since its associated class is nonzero. Its divisors using
at least one and fewer than $t$ of the $K$ letters are
independent modulo $(c)$. Indeed in each length multiply
a relation by the complement of the term under test.
Every other term repeats an odd letter, and the complement
contains a $K$ letter so the product with $(c)$ in the
tested length is zero by the definition of $C_0$.
This adds $(2^t-2)2^{L-t}\ge2^{L-1}$ independent vectors
in $I$, a contradiction.

For $t\ge3$ use the equivariant multiplication map
\[
                    V\longrightarrow
                \operatorname{Hom}_k(I_{L-1},I_L).
\]
Its target has dimension $L$ and is killed by $J^L$
by nilpotence. Since $J^P V\subseteq K$ and $P\ge L$,
we get $J^P V\subseteq C_0$ and the claim suffices.

\paragraph{Two kernel letters.}
Let $t=2$. We show $\dim K/C_0=2$ by the common quotient
argument of Theorem~\ref{lt2p:support:main}. Identify $I_L$
with $k$ as a vector space. Each tuple $Z$ of $L-2$
letters of $V/K$ gives an alternating form
$Q_Z(v,w)=vwZ$ on $K$, independent of the lifts because
three $K$ letters give zero. Their kernels intersect in
$C_0$. The dimension counts of that argument use only the
positive orders, as we detail here.

For a nonzero $Q_Z$ two letters paired nontrivially
give $2^{L-2}$ independent divisors of order two by taking
both letters and an arbitrary subset of $Z$. If there were
four independent rows, their letters times all subsets
of $Z$ would give $4\cdot2^{L-2}$ independent divisors
in order one modulo order two, by testing with complementary
subsets and one further $K$ letter. Thus every nonzero
form has rank two.

If two kernels differ, choose nonzero forms with different
kernels on adjacent tuples $Z=(Z_0,x)$ and $Z'=(Z_0,y)$.
This is possible by interpolating one position at a time
through a common general tuple, as in
Theorem~\ref{lt2p:support:main}. The case $L=2$ has only one
tuple and needs no interpolation. Choose $w\in\ker Q_Z$
and $u\in K$ with $Q_{Z'}(w,u)\ne0$, and $v_1,v_2$
paired nontrivially by $Q_Z$. In order one modulo order
two use the families
\[
   v_i Z_A\ (i=1,2),\qquad
   w (Z_0)_B,\qquad
   uy (Z_0)_B ,
\]
where subscripts run over all subsets of the indicated
tuple. In each length, test the last family by $w$ times
complements in $Z_0$. The first gives zero by the kernel
condition or repetition, and the middle repeats $w$.
Test the first family next by $v_i$ times complements in
$Z$, killing the middle by the kernel condition or
repetition. Finally test the middle by $uy$ times complements
in $Z_0$. These tests all kill order two and prove
independence. Hence orders one and two together contribute
at least $3\cdot2^{L-2}+2^{L-2}=2^L$ dimensions in $I$,
impossible. Thus the nonzero forms have one common kernel
of codimension two. We get $J^2K\subseteq C_0$ and therefore
$J^P V\subseteq C_0$ by the hypothesis on $J^{P-2}V$.
\end{proof}

\subsection{One letter from the kernel}\label{lt2p:ideal:one}

Keep the field $k$, the exterior quotient $M$ on $V$, the
submodule $K$ and the ideal $I=(K)$ of Subsection~\ref{lt2p:ideal:sec}.
Write $U=V/K$. Here we take $M_1=V$.

\begin{lemma}\label{lt2p:one:bound}
Let $L\ge1$, $\dim I<2^L$, and suppose $I_L\ne0$ but
all products of length $L$ with two or more $K$ letters vanish.
Write $b=\dim I_L$. Then
\[
 b\le L,\qquad \dim K\le 2^{L-b}.
\]
If $J^c U=0$ with $c\ge2$ then
\[
                       (J^{2c}V)M_{L-1}=0 .
\]
\end{lemma}
\begin{proof}
Put $n=L-1$ and $D=I_L$. For $L=1$ a
nonzero $K$ of dimension below two is a trivial line
and the conclusions follow directly from $J^cV\subseteq K$.
For $L\ge2$ consider the multilinear alternating family
\[
       Q(Z): K\to D,\qquad k_0\mapsto k_0 Z ,
                    \qquad Z\in U^n .
\]
The product uses any lifts, since two kernel letters
give zero. The images span $D$. Every $Q(Z)$ has rank
at most one. Indeed two letters of $K$ with independent
outputs give two families of independent products in $I$
by multiplying each by all subsets of $Z$. In a relation
at a fixed length, multiply by the complement of a chosen
subset. All other subsets repeat an odd letter and the two
outputs are independent. This would give $2^{n+1}$
dimensions.

Either the nonzero maps all have the same image line or
they all have the same kernel hyperplane. To see this,
varying a single input gives a linear space of rank at
most one matrices. Two nonzero members with distinct
images and kernels would have rank-two sum. Moreover,
if two members have different images, every nonzero
member has their common kernel by comparison with one
of them. If one single-input variation changes the image
line, then for a general pair of tuples differing just
in this position the two lines are distinct, by nonvanishing
of a minor of the juxtaposed matrices. Alternation gives
the same property for each position. The kernels therefore
agree along every step between two general tuples obtained
by replacing one argument at a time. Thus the kernel is
fixed on a dense open set, hence everywhere that $Q$ is
nonzero by polynomial identity. If there is no such
variation, the same replacement argument fixes the
image line.

\paragraph{Counting the ideal.}
For $b=1$ the bounds follow from the $2^{L-1}$ independent
divisors containing one chosen $K$ letter, all but one
of which are in lengths at least two. For $b>1$ the common
kernel is fixed. Choose $k_0$ outside it. Then all of $D$
is spanned by products using $k_0$, and $J K$ is in that
kernel by equivariance and the trivial action on a line.
The cyclic graded space $k_0 M$ is, after shifting lengths
down by one, an exterior quotient on $V$ via the quotient
by the annihilator of $k_0$. It has dimension below $2^L$
and dimension $b$ at length $n$. Thus $b\le n+1=L$
by the retained sets argument of Theorem~\ref{lt2p:support:main}
(for $n=1$ use $1+b<4$).
When $b\ge3$ all retained $n$-sets lie in a common
$L$-set. Their subsets number $2^L-2^{L-b}$ since the
excluded subsets contain all $b$ omitted letters.
For $b=2$ the same lower bound follows by inclusion-exclusion.
The degree-one part of $k_0M$ is just $k k_0$.
Adding the other $\dim K-1$ dimensions of $K$ proves
the stated bound. The common kernel case also gives
$(J^{c+1}V)M_n=0$ since $J^c V\subseteq K$.

\paragraph{One output line.}
For $b=1$ identify $D$ with the trivial module $k$.
The image $F$ of $K\to\Lambda^n U^*$ given by multiplication
is a submodule. Use the graded quotient $Q$ of $\Lambda U$
by the common annihilator of these forms under contraction.
For $0\le i\le n$, this means taking the quotient of
$\Lambda^i U$ by the elements which pair to zero with all
of $F$ after inserting $n-i$ arbitrary further arguments.
Higher lengths are zero. These kernels form a stable ideal.
In particular $Q_n=F^*$.

We have $\dim Q_i\le\dim I_{L-i}$ by the product pairing.
Indeed the elements tested against the $i$ inputs lift to
products of one $K$ letter and $n-i$ other letters in
$I_{L-i}$. They span that space and the resulting functionals
on $\Lambda^i U$ are well defined since a second $K$ letter
gives zero. Thus $\dim Q<2^L$.
If $\dim F\le2$ then $J^2 F=0$. Otherwise $n\ge2$,
and the first paragraph argument for three or more top
products in Theorem~\ref{lt2p:support:main} applies to $Q$.
It uses no radical order bound for this conclusion.
It embeds $Q_n^*=F$ equivariantly into a quotient of $U$,
so $J^cF=0$ in either case. Since $J^c V\subseteq K$,
the last assertion follows.
\end{proof}

\subsection{Transfer and radical order}\label{lt2p:transfer:sec}

In the topological applications $X$ is a connected nonempty
finite free $E$-CW complex, $h\ge1$, and $V=H^m(X;k)$ is
its first positive group, in odd degree $m$, generating
ordinary cohomology. Put $M_i=H^{im}(X;k)$, grading $M$
by length $i$. Thus $M$ is an equivariant quotient of the
exterior algebra on $V$. Let $J^pV=0$.
Use the first truncation of the cellular cochains $C$
and its connecting class $f:V\to k[m+1]$ in the bounded
derived category of $R$-modules. Use the notation $z$
for a cocycle $V\to I^{m+1}$ representing $f$, with $I$
the cyclic tensor injective resolution of $k$ from
\cite[Subsection~5.1]{Goel26d}. Here $I$ refers to the resolution
only in the cochain arguments.

\begin{lemma}\label{lt2p:transfer:cost}
Suppose $\dim M<2^h$, and let $s$ be the largest occupied
length. Then $s\le h-1$, transfer from $X$ to $X/E$ on
$M_s$ is the quotient onto nonzero coinvariants, and a product
of $s$ letters from $J^{a_i}V$ with nonzero transfer satisfies
\[
                         \sum_i a_i\le sp-hP .
\]
\end{lemma}
\begin{proof}
The $2^s$ divisors of a nonzero product are independent
by testing relations in each length with complementary
monomials. Transfer on the top is the coinvariant map
by splitting off contractible terms above the last degree
in the bounded free cochain model and using right exactness
there, as in the proof of Theorem~\ref{fcr:toptwo:main}.

A cocycle has weight at most $b$ if killed by $J^{b+1}$.
In the first truncation model a letter $v$ is paired
with a signed primitive of $z(v)$, mapped to $C$.
The representative has weight at most $p$ by
\cite[Lemma~5.3]{Goel26d}, since $p\le2P$. Thus a letter of
$J^{a_i}V$ has a representative of weight at most $p-a_i$
by applying the corresponding operators and summing.
Products have weight at most the sum by the diagonal
estimate. Transfer requires weight at least $hP$ because
the norm on cochains is the product of the $P$th powers
of the augmentation variables. This gives the claim.
\end{proof}

\subsection{A line of connecting values}\label{lt2p:image:sec}

Use the first positive odd generation hypothesis and $J^pV=0$.
Write $f:V\to k[m+1]$ for the connecting class of the first
truncation and $z$ for the corresponding cocycle as in
Subsection~\ref{lt2p:transfer:sec}.

\begin{lemma}\label{lt2p:image:line}
If the linear map
\[
                   J^P V\longrightarrow H^{m+1}(BE;k),
                            \qquad a\longmapsto f(a)
\]
has rank at most one, then $\dim M\ge2^h$.
\end{lemma}
\begin{proof}
Use a group basis and the tensor injective resolution.
All values of $z$ on $J^P V$ are socle entries, which
represent the classes $f(a)$ without boundaries.
If they all vanish, every letter has weight at most $P$
by the primitive calculation of \cite[Theorem~5.1, proof]{Goel26d}
paired with the input of weight at most $P$. The diagonal
estimate then excludes transfer on any word shorter than $h$, giving the result.

Suppose the image is a line. The first truncation and
the connecting class descend to the prime field, so both
the line of classes and the map to it are defined over
the prime field. Choose $u\in J^{P-1}V$ over that field
with $g\mapsto f((g-1)u)$ nonzero. This is an additive
character into the prime-field line since $J^2u=0$.
Write $H$ for its kernel. Use a new group basis with first
variable $x=g-1$ for $g\notin H$, followed by variables
$y_i$ of $H$. In this resolution again all $z(a)$ on the
last layer are multiples of $z(xu)$, and $y_i z(u)=0$.
The cocycle equation at $u$ has zero norm terms since
$J^2u=0$. Consequently $xz(u)$ has zero coefficient
at every position with even $x$ index, since the outgoing
linear $x$ entries from those positions have distinct targets.

Order the contraction with $x$ first. A weight-$p$ term
of the primitive comes only from a weight-$P$ term of
$z(v)$. If the original complement $B$ of degree $P$
uses only $y_i$, the term is read at the socle of $z(Bv)$.
It has odd $x$ index and full coefficient exponent $P$
in $x$, so the contraction adds $x$ to the complement.
In particular every weight-$p$ complement uses $x$.
Moreover the complement $xB$ can arise only in this manner,
since adding a $y_i$ to a complement with $x$ exponent one
is excluded by the preceding projection in $x$.

Apply the diagonal norm to a word of length $s\le h-1$,
as holds under a deficit. On a slot receiving degree $p$ at
least one of the assignments must therefore be $x$.
One can use the two transfers as in Theorem~\ref{top:last:criterion}.
Explicitly, first apply the norm of $H$. The bound on
$H$-weight is $P$ in each slot, so a surviving term
requires $s=h-1$ and each slot receives a monomial $B$
of degree $P$ in the $y_i$. The resulting cocycles are
$H$-invariant and killed by $x^2$. Applying $x$ to each
reads the fixed signed lowering of the $x$ index on
$z(Bv)$, followed by the fixed map to cochains, by the
unique source of $xB$ above. Thus their images under $x$
span at most one dimension. Modulo fully invariant cocycles
there is at most one odd letter among these cocycles.
In cohomology of $X/H$ its square is zero. Every remaining
product is therefore represented by a cocycle killed by
$x^2$, so the final norm $x^P$ gives zero transfer.
Here the cochains and comparisons may be taken as in
the proof of Theorem~\ref{top:last:criterion}. This contradicts detection.
\end{proof}

\subsection{Changing the degree used for the trace}\label{lt2p:change:sec}

Let $C$ be the ordinary cellular cochains of a connected
nonempty finite free $E$-CW complex $X$ with cohomology
generated by its first positive group $V$ in odd degree
$m$. Use $M_i=H^{im}(X;k)$, and let
$f_i:M_i\to M_{i-1}[m+1]$ be the connecting morphism
between these two degrees, obtained by truncating to them
and shifting. Write $f=f_1$ and $\mu_i:V\otimes M_{i-1}
\to M_i$ for multiplication.

\begin{lemma}\label{lt2p:change:class}
For every $i\ge1$, up to shift signs,
\[
 f_{i+1}\mu_{i+1}
       =\pm(f\otimes1_{M_i})\ \pm\
         \mu_i(1_V\otimes f_i)
\]
as morphisms $V\otimes M_i\to M_i[m+1]$ over $kE$.
If $a\in V^E$ kills $M_i$ and $M_{i-1}$ by multiplication
and $p\nmid\dim M_i$, then $f(a)=0$.
\end{lemma}
\begin{proof}
Use multiplication on
$\tau_{\le m}C\otimes\tau_{\le im}C$ with target
$\tau_{\le(i+1)m}C$. The product factors through this
truncation by the upper bound on the source. The two upper
cohomology positions of the source, at degrees $(i+1)m$
and $im$, are
\[
             V\otimes M_i,\qquad
        (k\otimes M_i)\oplus(V\otimes M_{i-1})
\]
by the field K\"unneth formula with diagonal action.
Project the second tensor factor to $M_i[-im]$.
Naturality of the two-position connecting morphism
identifies its first component with $f\otimes1_{M_i}$.
Projection of the first factor to $V[-m]$ gives
$1_V\otimes f_i$ for the other component, up to sign.
Indeed tensoring with a module over the field is exact.
Now apply naturality to the product. On the lower position
it is the unit action and $\mu_i$, proving the formula.

Precompose with $a\otimes1_{M_i}$. Both terms using
multiplication by $a$ vanish, giving $f(a)\otimes1_{M_i}=0$.
Under adjunction this is induced by the map
$1\mapsto1_{M_i}$ into the endomorphism module with
conjugation action. The trace splits it after division
by $\dim M_i$, proving the assertion.
\end{proof}

\begin{theorem}\label{lt2p:change:main}
Let $p\ge13$ be prime and $1\le h<2p$.
Suppose the first positive mod-$p$ cohomology group $V$
of a connected nonempty finite free $(\mathbb Z/p)^h$-CW
complex is in odd degree and generates the ordinary
cohomology algebra. If $J^p V=0$, then the total mod-$p$
Betti number is at least $2^h$.
\end{theorem}
\begin{proof}
Extend the field to $k$ and suppose a deficit.
By Lemma~\ref{lt2p:transfer:cost}, $s\le h-1$ and
$sp\ge hP$. Since $h<2p$, we have $s=h-1$ and $h\ge p$.
Put $L=h-p=sp-hP$. The order hypothesis of
Theorem~\ref{lt2p:support:main} follows from the same lemma.
Thus $(J^P V)M_{s-1}=0$ by Corollary~\ref{lt2p:deep:p}.
Since $J^P V$ kills $M_s$ as well, Lemma~\ref{lt2p:change:class}
at $i=s$ would give $f(v)=0$ on all of $J^P V$ if
$p\nmid\dim M_s$, contradicting Lemma~\ref{lt2p:image:line}.
By Theorem~\ref{lt2p:support:main}, $\dim M_s\le s+1=h<2p$,
so $B=M_s$ has dimension $p$. By Theorem~\ref{lt2p:support:main}, for
\[
 K=\{v\in V:vM_{s-1}=0\},\qquad U=V/K,
\]
we have $\dim U=h$, with $T=B^*$ embedded in
$\Lambda^{h-1} U^*\simeq U$ by top multiplication and
a choice of volume form. For the largest integer $a$
with $a(a+1)/2\le p$, Corollary~\ref{lt2p:deep:p} gives
$J^c U=0$ for $c=a+2$, with $2c\le P$.
In particular $J^{P-2}V\subseteq K$.

\paragraph{How much fits in the ideal.}
Put $I=(K)$. A relation in $\Lambda^i U$ mapping to
zero in $M/I$ has zero product in top length with every
further $s-i$ letters, since $I_s=0$. Hence its wedge
with every vector of $T$ is zero, by the perfect volume
pairing. It is therefore divisible by the exterior product
of a basis of $T$, as one sees by completing that basis.
This holds also for $i=h$, where divisibility is automatic.
It follows that
\[
          \dim(M/I)\ge2^h-2^{h-p},\qquad \dim I<2^L,
          \qquad (M/I)_i=\Lambda^i U\quad(0\le i<p).
\]
In particular $I_{L+1}=0$, since a nonzero product of
length $L+1$ using a $K$ letter has $2^L$ independent
divisors using that letter. If $I_L=0$ then
$(J^P V)M_{L-1}=0$ for $L\ge1$. Otherwise $L\ge1$ and
the same conclusion follows by Lemma~\ref{lt2p:ideal:many}
or Lemma~\ref{lt2p:one:bound}. In all cases $(J^P V)M_L=0$.

\paragraph{An invertible dimension.}
We may suppose $J^P V\ne0$, since otherwise the weight
bound in \cite[Theorem~5.1]{Goel26d} gives the Betti conclusion
by \cite[Corollary~5.2]{Goel26d}. Thus $L\ne0$, as otherwise
$I=0$ and $V=U$. Write $b=\dim I_L$. We have
\[
          \dim M_L=\binom{p+L}{L}+b\equiv 1+b\pmod p
\]
by $(1+t)^{p+L}=(1+t^p)(1+t)^L$ in characteristic $p$.
The two ideal lemmas give $b\le L\le p-1$. If $b=p-1$
then $b=L$, and the one-letter lemma applies since
$b>1$. It gives $\dim K\le1$, contradicting $J^P V\ne0$
because $J^c V\subseteq K$ and $c+1\le P$.
Thus the displayed dimension is invertible in $k$.

Lemma~\ref{lt2p:change:class} applied at $i=L$ gives
$f(v)=0$ on $J^P V$, which consists of invariant vectors.
In the minimal resolution model each connecting entry
on these vectors is in the socle and represents its
cohomology class there, so all these entries vanish.
Thus $J^P$ kills every value of the connecting cocycle.
Its primitive for each letter can be taken with weight
at most $P$ by \cite[Theorem~5.1, proof]{Goel26d}. The input
itself has weight at most $P$ by $J^{P+1}V=0$.
This rules out transfer in top length $s=h-1$ by the
diagonal estimate, a contradiction.
\end{proof}

\subsection{The longer possibility in rank twice the prime}\label{lt2p:twice:sec}

\begin{theorem}\label{lt2p:twice:long}
In the setting of Theorem~\ref{lt2p:change:main}, replace $h<2p$
by $h=2p$. If the total Betti number is below $2^h$, then
the highest occupied length is $h-2$.
\end{theorem}
\begin{proof}
Suppose a deficit. As before the highest occupied length
$s$ satisfies $s\le h-1$ by divisors and $sp\ge hP$ by
transfer. Thus $s=h-2$ or $h-1$. Assume $s=h-1$.
The total input radical order of any detected product
is at most $sp-hP=p$. Apply Corollary~\ref{lt2p:deep:p}
with $L=p$. It gives $(J^P V)M_{s-1}=0$.

We may suppose $J^P V\ne0$ by \cite[Corollary~5.2]{Goel26d}.
As in the proof of Theorem~\ref{lt2p:change:main}, the trace at
the top would give $f(v)=0$ on all $v\in J^P V$ if
$p\nmid\dim B$ for $B=M_s$. This is impossible by
Lemma~\ref{lt2p:image:line}. Now $\dim B\le h=2p$ by
Theorem~\ref{lt2p:support:main}. Equality would give all
$h$ retained $(h-1)$-sets on a common $h$-set. Their
divisors alone would give $2^h-1$ classes, leaving
no room for any further degree-one letters. Thus
$V=U$ since $\dim U=h$, contradicting $J^P V\ne0$.
It follows that $\dim B=p$.

Put $K=\ker(V\to U)$, $I=(K)$, $T=B^*\subset U$.
By the proof of Theorem~\ref{lt2p:change:main}, every exterior
relation on $U$ in $M/I$ is divisible by the product of
a basis of $T$. Thus $\dim I<2^p$, $I_{p+1}=0$, and
there is at most one relation in length $p$.
With $b=\dim I_p$ and $\epsilon=0$ or $1$ we have
\[
               \dim M_p=\binom{2p}{p}-\epsilon+b
                            \equiv 2-\epsilon+b\pmod p .
\]
For the largest $a$ with $a(a+1)/2\le p$ put $c=a+2$.
As in Corollary~\ref{lt2p:deep:p}, $J^c V\subseteq K$ and
$2c\le P$. If $b\ge p-2$, Lemma~\ref{lt2p:one:bound} applies:
indeed a product with two kernel letters would give $b=1$
by the retained-set count in Lemma~\ref{lt2p:ideal:many},
which uses only $\dim I<2^L$ and works at $L=p$.
Consequently $\dim K\le2^{p-b}\le4$. Then $J^{c+4}V=0$,
contrary to $J^P V\ne0$ since $c+4\le P$. Hence
$b\le p-3$ and $\dim M_p$ is invertible in $k$.

We claim the map
\[
         J^P V\longrightarrow\operatorname{Hom}_k(M_{p-1},I_p)
\]
given by multiplication has rank at most one. For $I_p=0$
this is immediate. If at most one kernel letter occurs in
a nonzero length-$p$ product, use Lemma~\ref{lt2p:one:bound}
and $2c\le P$ to get rank zero. For a maximum of two
kernel letters, the last paragraph of Lemma~\ref{lt2p:ideal:many}
still applies since $J^{P-2}V\subseteq K$, giving rank zero
again. For a maximum of at least three, that proof gives
$\dim I_{p-1}=p$, $b=1$, and the kernel of multiplication
on $I_{p-1}$ inside $K$ already kills $M_{p-1}$. Thus it
suffices to bound the rank on $I_{p-1}$. The target
$\operatorname{Hom}_k(I_{p-1},I_p)$ of multiplication from
$V$ has dimension $p$, so its $P$th radical power has
dimension at most one by nilpotence. This proves the claim.

Finally $J^P V$ kills $M_p$ since $I_{p+1}=0$. Applying
Lemma~\ref{lt2p:change:class} at $i=p$ to the kernel in the
claim, we find that $f$ has rank at most one on $J^P V$.
Lemma~\ref{lt2p:image:line} gives the contradiction.
\end{proof}

\section{Degree-one generation at twice the prime}\label{sec:eq2p}
\subsection{Two characters in the degree-one case}\label{eq2p:pairplane:sec}

Let $p\ge13$ be prime, $P=p-1$, $h=2p$, $s=h-2=2P$,
$E=(\mathbb Z/p)^h$, $R=kE$, $k=\overline{\mathbb F}_p$
and $J$ the augmentation ideal. Write
$F=H^1(BE;k)$ and fix a volume functional
$\Omega:\Lambda^h F\to k$ over the prime field.
Let $X$ be a connected nonempty finite free $E$-CW complex
whose ordinary cohomology $M$ is generated by
$V=H^1(X;k)$. Put $Y=X/E$ and write $\theta$ for the
classifying map on cohomology. Assume $J^p V=0$.
For $a\in J^P V$ write $f(a)\in H^2(BE;k)$ for its first
connecting class as in Subsection~\ref{lt2p:transfer:sec}.

\begin{theorem}\label{eq2p:pairplane:main}
If $\dim M<2^h$, then $X$ and $Y$ have highest occupied
degree $s$ and $\dim H^s(Y;k)=1$. There are independent
prime-field characters $e_1,e_2\in F$ such that after
identifying $H^s(Y;k)$ with $k$,
\[
              \theta(\xi)=\Omega(e_1\wedge e_2\wedge\xi)
                            \quad(\xi\in\Lambda^s F).
\]
In particular $H^s(X;k)$ is cyclic as an $R$-module.
Put $A=\langle e_1,e_2\rangle$ and
$Q=\ker e_1\cap\ker e_2$ in $E$.
All $f(a)$ lie in $A\wedge F$, and the composite
\[
                J_Q^P V\xrightarrow{f} A\wedge F
                     \longrightarrow (A\wedge F)/\Lambda^2 A
\]
has rank at least $s$. Here $J_Q$ is the augmentation
ideal of $kQ$.
\end{theorem}
\begin{proof}
The highest degree is $s$ by Theorem~\ref{lt2p:twice:long} and Lemma~\ref{lt2p:transfer:cost}.
Choose any group basis and let the associated variables be
$x_i=g_i-1$, with dual characters $e_i$.
In the paired model from Subsections~\ref{lt2p:transfer:sec}--\ref{lt2p:image:sec} let
$z:V\to I^2$ be the first connecting cocycle in the tensor
injective resolution. A coefficient with complementary
monomial $B$ of degree $P$ is read at the socle by
multiplying by $B$, hence is the corresponding coefficient
of $f(Bv)$ for the input $v$. Here complementary exponents
are those needed to reach $(P,\ldots,P)$.
These entries have no polynomial component. Indeed the
weight-$P$ part is closed for the linear Koszul differential
by the weight-$(P-1)$ equation. In exterior degree zero it
is therefore killed by all variables and has to vanish.
In exterior degree two write $G_{ij}(a)$ for the alternating
coefficients of $f(a)$. For $u\in J^{P-1}V$ the same
linear equation yields
\begin{equation}\label{eq2p:pairplane:cycle}
       G_{jk}(x_i u)-G_{ik}(x_j u)+G_{ij}(x_k u)=0 .
\end{equation}
Indeed the norm terms kill $z(u)$ since $J^2u=0$.
The products of $P$ variables span $J^P$ modulo $J^{P+1}$,
so this describes all classes in question.

\paragraph{Equality in the transfer count.}
Since $sp=hP$, every surviving summand of the diagonal
norm on a length-$s$ product uses exactly $p$ factors in
each slot, and only linear assignments of the $P$ copies
of each variable. As in the proof of Theorem~\ref{fcr:toptwo:main} each
slot is therefore a socle entry in the bottom resolution.
Here it comes from a single linear contraction of a weight-$P$
term of $z(v)$, as the norm errors have weight at most one.
This operation adds one complementary factor in one of the
two exterior positions and leaves the other as a degree-one
classifying character. The product of the resulting
characters maps by $\theta$ to the contribution in the
quotient. Transfer is onto in the highest degree, so
$\theta(\Lambda^s F)=H^s(Y;k)\ne0$.

No proper prime-field subspace of $F$ supports all the
two-forms $f(a)$. Otherwise use a basis adapted to it,
and take an index $i$ outside it. Equation
\eqref{eq2p:pairplane:cycle} makes $G_{jk}(x_i u)=0$ for all
$j,k$, since all entries with index $i$ vanish. Thus neither
an original complementary factor nor the added one can use
$x_i$. The norm requires $P$ copies of it, a contradiction.

\paragraph{The image of the dual classifying map.}
Use $\Omega$ to identify the dual of $\Lambda^s F$ with
$\Lambda^2 F$. Write $D\subseteq\Lambda^2 F$ for the
image of $H^s(Y;k)^*$ under this identification.
For every $\eta\in D$ we have
\[
                          \eta\wedge f(a)=0 .
\]
Indeed $\theta(f(a))=0$ by the first truncation triangle,
and we can multiply by any $s-2$ further characters and
use the perfect exterior pairing.

Each nonzero prime-field $\eta\in D$ has rank two.
To see this, write it as a sum of $r$ disjoint basis
pairs. If $r\ge2$, a two-form killed by wedging with
$\eta$ uses only these $2r$ basis characters. For a
coefficient involving a character outside them choose
a disjoint pair and read the corresponding four-set.
For $r\ge3$ the same test kills every coefficient except
those of the pairs themselves. Their coefficients sum
to zero on every two pairs and thus vanish in odd
characteristic. For $r=2$ the support has dimension at
most four, already impossible by the preceding paragraph.

If $D$ has two independent prime-field members, their
planes intersect in a line since their sum also has rank
two. Choose coordinates in which they are $e_1\wedge e_2$
and $e_1\wedge e_3$. Then
\[
              f(a)\in e_1\wedge F+k(e_2\wedge e_3).
\]
Use $x_1$ first in the contraction. A surviving slot
with no $x_1$ cannot come from an exterior position
containing $e_1$. Indeed with zero complementary $x_1$
exponent the contraction in that position must add $x_1$.
Thus its only possible original position is the pair
$2,3$. By \eqref{eq2p:pairplane:cycle} applied with $i\ge4$
its original complement can use only $x_2,x_3$, and
so can the added factor. There are at least $s-P=P$
slots with no $x_1$, requiring at least $Pp>2P$ copies
of $x_2,x_3$ together. This is impossible. Since $D$ is
defined over the prime field we conclude it is a line,
spanned after basis change by $e_1\wedge e_2$.
The classifying assertion follows, and cyclicity follows
by the top coinvariant description and Nakayama's lemma.

\paragraph{The rank of the two rows.}
Write $F=A\oplus C$ using the remaining characters. For
$a\in J_Q^P V$ write
\[
             f(a)=e_1\wedge \xi(a)+e_2\wedge \psi(a)
                          \pmod{\Lambda^2 A},
                  \qquad \xi(a),\psi(a)\in C .
\]
Use $x_1,x_2$ first in the contraction. Every slot
uses at least one of these variables since each original
position contains one of their indices. Thus every slot
uses exactly one, as $s=2P$. The added variable must be
that one. Indeed adding a later variable would require
the earlier complementary exponents both to be zero or
$P$, whereas their sum would be one. Thus all remaining
$P$ factors of the slot form a monomial $B$ in the $Q$
variables. The contraction reads $\xi(Bv)$ or $\psi(Bv)$
up to sign upon projection to $C$. More precisely, for a
fixed assignment of the norm variables one sums the
contributions of all resolution positions in each slot
before multiplying the outputs. The assertion then follows
from the signed contraction on positions $1,j$ and $2,j$
with $j>2$. Projection to $C$ does not affect detection
because wedging with $e_1\wedge e_2$ kills the discarded
components. Some assignment therefore gives $s$ independent
outputs in $C$.

Let $\xi_0,\psi_0$ be the images of $\xi,\psi$, so $\xi_0+\psi_0=C$.
Put $r_\xi=\dim \xi_0$, $r_\psi=\dim \psi_0$ and
$D_0=\operatorname{im}(\xi,\psi)$ of dimension $d$.
Write $\xi_1=\xi(\ker \psi)$, $\psi_1=\psi(\ker \xi)$.
If a $Q$ variable annihilates $\xi_0$ under the natural
pairing, then any monomial $B$ containing it gives
$\xi(Bv)=0$. This follows from \eqref{eq2p:pairplane:cycle}
with the first index $1$ and the two others in $Q$,
which interchanges the variable with the evaluation
argument of $\xi$. The same holds for $\psi_0$.
Choose the remaining group basis so $\xi_0,\psi_0$ are coordinate
spaces, possible since the two images are defined over the
prime field. Repeat the norm argument in this basis.

Unless all $P$ factors of $B$ correspond to characters in
$\xi_0\cap \psi_0$, at least one of the two rows vanishes,
so the output belongs to $\xi_1+\psi_1$. At most
$r_\xi+r_\psi-s$ slots can use just this intersection, by
the $P$ available copies per variable. The $s$ independent
outputs therefore give
\[
  s\le r_\xi+r_\psi-s+\dim \xi_1+\dim \psi_1
     =r_\xi+r_\psi-s+(d-r_\psi)+(d-r_\xi)=2d-s .
\]
This proves $d\ge s$.
\end{proof}

\subsection{The action of the common kernel}\label{eq2p:sub_2}

Use the hypotheses and the deficit in Theorem~\ref{eq2p:pairplane:main}.
Let $B=H^s(X;k)$ and $B'=B/J_Q B$.
\begin{theorem}\label{eq2p:inter:main}
We have
\[
                  J^{10}B'=0,\qquad 0\ne J_QB\subseteq J^2 B .
\]
In particular $B$ is a cyclic module already on restriction
to any rank-two complement of $Q$.
\end{theorem}
\begin{proof}
Put the two variables outside $Q$ first as in
Theorem~\ref{eq2p:pairplane:main}. Every weight-$p$ complement
in a representative of a letter uses one of the two
variables, since every exterior pair at weight $P$
includes one of the two indices. More explicitly, if
the initial complement uses neither variable, the first
of these two indices occurring in the exterior pair must
supply the contraction. Thus every letter has a cocycle
representative killed by $J_Q^{P+1}$ and by $J^{P+2}$.
Letters in $J_Q V$ or $J^2 V$ therefore have representatives
killed by $J_Q^P$, by applying the operators and summing.
In transfer to $X/Q$ the norm requires order $sP$ in
$J_Q$. It follows that
\[
                  (J_Q V+J^2V)M_{s-1}\subseteq J_Q B,
              \qquad M_i=H^i(X;k),
\]
since the top transfer is the projection to coinvariants.

\paragraph{The number of orders.}
Quotient $M$ by the subspace $J_Q B$ in the top degree,
a stable ideal. In the resulting top group $B'$ filter
by the number of letters from $JV$, using the same
filtration in the other degrees. On $B'$ the action of
$J$ strictly increases this filtration. In fact, on
expanding a difference on a word, every term hitting an
already marked letter vanishes by the $J^2V$ containment,
and any other term hits at least one new letter.

If $J^{10}B'\ne0$, there must be at least eleven occupied
filtration indices in $B'$, even if levels are skipped.
Retain monomials in the associated graded algebra as in
Subsection~\ref{lt2p:sub_1}. Choosing every other occupied index
gives six retained $s$-sets $S_1,\ldots,S_6$ in order
of increasing index. Since the number of marked letters
differs by at least $2(j-i)$ for $j>i$, we have
$|S_i\cap S_j|\le s-2(j-i)$. The union of their divisors
has size at least
\[
             2^s\left(6-\sum_{d=1}^5(6-d)4^{-d}\right)
                        \ge 2^s(6-5/3)>2^h .
\]
This contradicts the deficit and proves $J^{10}B'=0$.

\paragraph{The action is nonzero.}
Suppose $J_Q B=0$. For $a\in J_Q^P V$ multiplication
by $a$ kills $M_{s-1}$ and $M_s$. Thus
\[
                     f(a)\otimes 1_B=0
\]
by the connecting identity of Lemma~\ref{lt2p:change:class} at
$i=s$. Choose a pair of group generators, one in $Q$
and the other in its complement, on which $f(a)$ has
nonzero exterior coefficient for some $a$. Such a pair
exists by the two-row rank bound. Restricted to their
subgroup $B$ splits into Jordan blocks for just the
complementary generator, since $Q$ acts trivially.
All these blocks have length at most ten, less than $p$.
Restrict the displayed identity, include and project one
block, and take the trace as in Lemma~\ref{lt2p:change:class}.
The block has invertible dimension in $k$, so the
restriction of $f(a)$ is zero. This contradicts its
nonzero exterior coefficient.

\paragraph{The linear terms of the action.}
Use the cellular cochains $C$ of $X$, splitting off
contractible free summands above degree $s$. Then
$H^s(C/J^2 C)=B/J^2 B$ by right exactness.
Consider the connecting map
\[
 \partial:H^{s-1}(C/JC)\longrightarrow
       (J/J^2)\otimes H^s(C/JC)
\]
for the reduction modulo $J^2$. Its image maps to zero
by multiplication into $B/J^2B$. The identification of
$C/JC$ with the cochains of $Y$ is by summing lifts,
before splitting contractible terms. Identifying $J/J^2$
with $E\otimes_{\mathbb F_p}k$, the component of $\partial$
at any character $e_i$ is cup product with $\theta(e_i)$
up to a common sign. Indeed pushing out the coefficient
sequence by $e_i$ gives the two-dimensional local system
whose transport along $g$ sends a lift of the quotient
basis vector to itself plus $e_i(g)$ times the subobject
basis vector, up to inversion of the action. Its connecting
map sends the unit to the covering character with that
sign. The formula on other classes follows by multiplying
the lifted unit cochain by an ordinary cocycle and using
the cup differential.

Take the $s-1$ characters from $e_3,\ldots,e_h$ omitting
just $e_j$, for each $3\le j\le h$. On their product the
only nonzero component of $\partial$ is the $j$th by
Theorem~\ref{eq2p:pairplane:main}. It follows that each variable
of $Q$ kills $B$ modulo $J^2B$, using $\dim B/JB=1$.
Finally if $D$ is a complement of $Q$, we have
$JB=J_D B+J^2 B$, hence $JB=J_D B$ by nilpotence.
This gives cyclicity over $kD$ since $B/JB$ is a line.
\end{proof}

\subsection{Freeness over the two complementary generators}\label{eq2p:freetop:sec}

Continue under the deficit and all assumptions of
Theorem~\ref{eq2p:pairplane:main}. Fix a rank-two complement $D$
of $Q$. Take generators $g_1,g_2$ of $D$ and
$g_3,\ldots,g_h$ of $Q$, dual to a basis of characters
as in Theorem~\ref{eq2p:pairplane:main}. Rescale the volume
identification as necessary. Write $x=g_1-1$, $y=g_2-1$
and $q_i=g_i-1$ for $i\ge3$, and write
\[
            S=kD=k[x,y]/(x^p,y^p),\qquad
            B=H^s(X;k),\qquad W=H^{s-1}(X;k).
\]
\begin{theorem}\label{eq2p:freetop:main}
As an $S$-module $B$ is free of rank one.
\end{theorem}
\begin{proof}
By Theorem~\ref{eq2p:inter:main}, $B$ is cyclic over $S$
and $JB=(x,y)B$. Identify $B=S/I$ by choosing a cyclic
generator. Every $q_i$ acts on $B$ by multiplication by
some $F_i\in(x,y)^2 S$, since its action is $S$-linear
and its image lies in $J^2B$. In $R=kE$ put
\[
          q_i'=q_i-F_i(x,y),\qquad
          N'=\prod_{i=3}^h(q_i')^P .
\]
The variables $x,y,q_i'$ give truncated polynomial coordinates
by the triangular change, with all $q_i'$ killing $B$.

\paragraph{A partial norm on cochains.}
We first prove
\begin{equation}\label{eq2p:freetop:pair}
                    (J_Q^P V)W\subseteq x^P y^P B .
\end{equation}
We use $N'$ only as a group algebra operator.
There is no need for the new variables to come from a
subgroup. Take a product of $s$ letters with one in $J_Q^P V$.
Use the representatives of Theorem~\ref{eq2p:inter:main},
killed individually by $J_Q^{P+1}$ and by $J^{p+1}$.
For the distinguished letter first write it as a sum
of products of $P$ of the $q_i$ applied to vectors of $V$.
This is possible by absorbing any additional factors
into the vectors. Apply those $P$ factors directly to the
corresponding representatives.

Apply the diagonal $N'$ to the tensor of these cocycles.
Count the $P$ additional operations on the distinguished
slot as well. The diagonal of $q_i'$ is the sum of the
copies of $q_i$ in the different slots modulo terms of
total degree at least two in the original variables.
For a monomial choice let $e$ be the excess above $sP$
of the degree assigned by $N'$ alone. At most $e$ choices
are nonlinear, so at least $sP-e+P$ assigned factors are
$Q$ variables. Since each slot takes at most $P$ such
factors, $e\ge P$. On the other hand
\[
                       sP+e+P\le sp=sP+2P .
\]
Thus $e=P$ and each slot receives exactly $p$ factors
in every nonzero term. One more augmentation factor in
any slot kills that term. Consequently the image under
the equivariant cup product and the equivariant cochain
comparison, followed by projection to the free model
truncated above $s$, lies in the full socle.
Here we may use the equivariant maps of
the proof of Theorem~\ref{fcr:toptwo:main} and the top cancellation
of the proof of Lemma~\ref{lt2p:transfer:cost}.

For a representative $c$ of the original product in the
last term $C^s$ of this free model we therefore have
$N'c$ in the socle, taking $c$ to be the image just
described before applying $N'$. In a free module this says
\[
          c\in x^P y^P C^s+\sum_{i=3}^h q_i'C^s .
\]
Indeed in the new coordinates multiplication by $N'$
kills exactly the terms with a positive $q_i'$ exponent
and reads the other coefficients without cancellation.
Project to $B$ to get \eqref{eq2p:freetop:pair}.

\paragraph{Equations on endomorphisms.}
Suppose $I\ne0$. Every nonzero ideal of $S$ contains its
socle, by taking the last nonzero radical power on the ideal.
Thus $x^P y^P B=0$. Each $a\in J_Q^P V$ kills $W$ by
\eqref{eq2p:freetop:pair} and kills $B$ by degree. Also $Ja=0$
since $J^pV=0$. By the identity in Lemma~\ref{lt2p:change:class}
at the highest length,
\[
                 f(a)\otimes1_B=0 .
\]
Under adjunction this is the class in
$H^2(E;\operatorname{End}_k B)$ induced by $1\mapsto1_B$,
using the conjugation action. Write
$f(a)=\sum_{i<j}\omega_{ij} e_i\wedge e_j$ and
$\omega_{ji}=-\omega_{ij}$. Set $D_i(H)=g_i H g_i^{-1}-H$.
In the cyclic tensor resolution the entries at two distinct
odd indices of a degree-two coboundary give equations
\begin{equation}\label{eq2p:freetop:comm}
              D_i H_j-D_j H_i=\omega_{ij}1_B
\end{equation}
for some $H_i\in\operatorname{End}_k B$. Indeed the
incoming differentials to these positions are precisely
the two signed linear terms. The odd factors are the
degree-one cyclic generators, in group basis order.
No vanishing assumption on the norm entries is needed.

Use $L_b,R_b$ for left and right composition by
multiplication by $b$ on $B=S/I$. These operators on the
endomorphism space generate a commutative algebra and
\[
       D_i=(L_{g_i}-R_{g_i})R_{g_i^{-1}} .
\]
Here the group elements act by their images in $S/I$.
For every $j\ge3$ we can write
\[
                    D_j=A_{j1}D_1+A_{j2}D_2
\]
where both coefficients are in the ideal generated by
$L_x,L_y,R_x,R_y$ in this commutative algebra.
Indeed take the difference of $F_j$ in the left and
right variables, telescope in $x,y$ and use that each
monomial has degree at least two. The remaining factors
$R_{g_i}^{\pm1}$ are units.

For $K_j=H_j-A_{j1}H_1-A_{j2}H_2$ it follows from
\eqref{eq2p:freetop:comm} that, for $i=1,2$,
\[
       D_i K_j=\omega_{ij}1_B-\sum_{b=1}^2\omega_{ib}A_{jb}(1_B).
\]
The sum on the right acts by multiplication by an element
of $(x,y)B$. Right composition by $g_i$ now shows that
$[m_x,K_j]$ and $[m_y,K_j]$, where
$m_x,m_y$ denote multiplication on $B$ itself,
are multiplications with constant terms $\omega_{1j}$
and $\omega_{2j}$ respectively.

\paragraph{Two independent constant terms.}
The pairs $(\omega_{1j},\omega_{2j})$ for varying $a,j$
span $k^2$. Otherwise there is a nonzero prime-field
combination of the two rows vanishing identically, since
the row maps descend to the prime field. Take the corresponding
direction of $D$ as first generator and complete it to a
basis of $D$. Repeat the last norm argument in the proof
of Theorem~\ref{eq2p:pairplane:main}. Each of the $s$ slots
receives exactly one of the two first variables and the
other $P$ factors are from $Q$. The $P$ slots assigned
the first variable all have zero output modulo
$\langle e_1,e_2\rangle$, contradicting detection.

For each resulting $K_j$, the commutator with multiplication
by an arbitrary polynomial $r$ in $x,y$ is multiplication
by
\[
                 b_1\,\partial_x r+b_2\,\partial_y r
                         \quad\text{in }S/I ,
\]
where $b_1,b_2$ are the two multipliers just obtained.
This follows by the commutator product rule, and the
partial derivatives are well defined on $S$ in
characteristic $p$. For $r\in I$ the commutator is zero.
Two pairs of multipliers have invertible constant matrix
and hence invertible matrix over $S/I$. Thus
$\partial_x I,\partial_y I\subseteq I$.
This is impossible for a nonzero proper ideal of $S$:
differentiate a nonzero polynomial of least total degree
among nonzero members, using representatives of individual
degrees below $p$. A nonconstant monomial gives a nonzero
partial derivative of smaller total degree.
This proves the theorem.
\end{proof}

\subsection{Many retained products in the highest degree}\label{eq2p:large:sec}

Let $M$ be an equivariant graded quotient of $\Lambda V$
for a finite $R$-module $V$, graded by length.
Write $B=M_s$ and suppose $s\ge24$.
\begin{lemma}\label{eq2p:large:main}
Suppose
\[
      \dim M<4\cdot2^s,\qquad \dim B\ge6s,\qquad
                    B\ne (JV)M_{s-1}.
\]
Then $J^{17} B=0$.
\end{lemma}
\begin{proof}
Filter by the number of letters from $JV$ and retain
monomials in each length and order of the associated
graded algebra as in Subsection~\ref{lt2p:sub_1}.
The family $\mathcal F$ of retained $s$-sets has size
$\dim B$ and includes a set of order zero. Every divisor
of a retained set is retained. Call the basis letters
from $JV$ marked.

\paragraph{The subset comparison.}
For completeness we recall why the initial segment
in colexicographic order minimizes the number of subsets
in every size, in the form of the Kruskal--Katona theorem
stated in \cite[p.~1685]{Keevash}. In this order the larger
of two different sets of the same size contains the largest
element of their symmetric difference.
Every lower shadow of an initial segment is initial, by
grouping the sets according to their largest element and
inducting on the ground set. More explicitly, below a
partially filled last group all sets on the smaller ground
set occur, and subsets containing the last element are
obtained from the shorter segment by adjoining it.

Induct on the size of the ground set, with the empty
family and the cases of sets of size zero or one immediate.
For a fixed element replace both sections, avoiding and
containing it, by initial segments on the remaining ground
set of their respective sizes, after deleting the fixed
element in the second section. By induction no subset
count increases. Indeed subsets containing the fixed element
use only the second section. Those avoiding it form the
union of the two families of subsets, which after replacement
are nested at each size. Repeat until stable, which terminates
since every change decreases the sum of the colex positions.

If a missing set precedes a present set in a stable family,
they must be complements, or some section would contradict
stability. Thus the first missing set and last present set
are consecutive, and the ground set has size $2r$ for
sets of size $r$. They are respectively the last $r$-set
avoiding $2r$ and the first containing it. For $r\ge2$
every proper subset of the former is contained in an earlier
$r$-set, by replacing a missing element with a smaller one.
Swapping the two sets therefore does not increase the
subset counts, proving the comparison.

\paragraph{Two estimates for subsets.}
For $r\ge6$ the family of all subsets of $r$-sets,
including the empty set, has size greater than
\[
          \tfrac72\,2^r \ \text{for at least }3r+1
          \text{ distinct sets},\qquad
          \tfrac94\,2^r \ \text{for at least }r+2
          \text{ distinct sets}.
\]
Use the comparison just proved.
The first $r+1$ sets give all proper subsets of $[r+1]$.
The next $r$ sets add $r+2$ to each $(r-1)$-subset of
$[r]$. The next $r-1$ sets add $r+2,r+1$ to each
$(r-2)$-subset of $[r-1]$. One further set also uses $r$
alongside $r+1,r+2$. Thus for $3r+1$ sets the count is
\[
          (2^{r+1}-1)+(2^r-1)+(2^{r-1}-1)+2^{r-3}.
\]
For $r+2$ sets it is $2^{r+1}-1+2^{r-1}$.
Both give the asserted strict bounds.

\paragraph{At most two marked letters.}
Fix a letter used anywhere in $\mathcal F$.
If at least $3s+1$ sets avoid it, their divisors number
more than $\tfrac72\,2^s$, and a set using it has $2^{s-1}$
further divisors containing it. Thus at least
$6s-3s\ge3(s-1)+1$ sets use this letter. Removing it
and using the first estimate again gives more than
$\tfrac72\,2^{s-1}$ divisors containing it after restoration.
Therefore at most $s+1$ sets avoid the letter, by the
second estimate in length $s$.

If three different marked letters occur in the family,
at least $6s-3(s+1)\ge3(s-3)+1$ sets contain all three.
After removing the three, count the divisors of the
remaining sets and then restore any nonempty subset of
the three. This gives more than $7\cdot\tfrac72\,2^{s-3}$
divisors of positive order. Adding $2^s$ divisors of
order zero from the given order-zero set exceeds $4\cdot2^s$.
Consequently the only possible orders in $B$ are zero,
one and two.

\paragraph{The action on the three levels.}
The order-zero quotient is trivial as a representation
since its letters belong to $V/JV$. For $k_0=1,2$ fix
a product $Z$ of $s-k_0$ order-zero letters.
In the associated graded algebra let $D_Z$ be the image
of multiplication by $Z$ from $\Lambda^{k_0}(JV)$.
This is a submodule since the order-zero letters are
invariant. Lift a basis of $D_Z$ to $\Lambda^{k_0}(JV)$
and multiply the lifts by all subsets of the letters of
$Z$. These products are independent. Indeed in a relation
of fixed length, multiplication by the complement of a
given subset kills the other subsets and leaves a relation
among the chosen basis vectors. These products all have
positive order, so
\[
        2^s+(\dim D_Z)2^{s-k_0}\le\dim M<4\cdot2^s.
\]
It follows that $\dim D_Z\le5$ for $k_0=1$ and
$\dim D_Z\le11$ for $k_0=2$. By nilpotence, $J^5$
and $J^{11}$ respectively kill the entire levels since
the images as $Z$ varies span them. Thus
$J^{1+5+11}B=0$.
\end{proof}

\begin{corollary}\label{eq2p:large:free}
In the setting and deficit of Theorem~\ref{eq2p:pairplane:main},
$B=H^s(X;k)$ cannot be free on a rank-two subgroup.
\end{corollary}
\begin{proof}
Nonzero transfer in degree $s$ kills every product using
a $JV$ letter since $sp=hP$, by Lemma~\ref{lt2p:transfer:cost}.
If $B$ were free on such a subgroup we would have
$\dim B\ge p^2\ge6s$ for $s=2p-2$ and $p\ge13$.
Thus Lemma~\ref{eq2p:large:main} gives $J^{17}B=0$. But the
norm of that subgroup belongs to $J^{2P}$ and acts
nontrivially on every nonzero free module, a contradiction.
\end{proof}

\begin{theorem}\label{eq2p:result:main}
Suppose $p\ge13$ is prime and $1\le h\le2p$. Let $X$
be a connected nonempty finite free $(\mathbb Z/p)^h$-CW
complex whose ordinary mod-$p$ cohomology is generated by
its degree-one part $V$. If $J^pV=0$ for the augmentation
ideal of the acting group, then its total mod-$p$ Betti
number is at least $2^h$.
\end{theorem}
\begin{proof}
The degree-one group is nonzero, since otherwise the Euler
characteristic would be one, whereas freeness makes it
divisible by $p^h$. For $h<2p$ apply Theorem~\ref{lt2p:change:main}.
At $h=2p$ a deficit would contradict Theorem~\ref{eq2p:freetop:main}
and Corollary~\ref{eq2p:large:free}.
\end{proof}

\section{Lifting across the gap beyond twice the prime}\label{sec:gt2p}
\subsection{Bounding a sequence of weights}\label{gt2p:range:sec}

\begin{lemma}\label{gt2p:range:count}
Let $s$ be a nonnegative integer. Over any field let $M$
be a quotient of an exterior algebra on finitely many
letters, graded by length and by nonnegative integer weights of the
letters. Assume $\dim M<4\cdot 2^s$. Suppose the weights
occurring in length $s$ form a nonempty set with minimum
at most $L$ and successive distinct values differing by at
most $L+1$, where $L\ge0$ is an integer. Then their maximum is at most
$21L+10$. In particular if they start at zero and are
consecutive, the maximum is at most ten.
\end{lemma}

\begin{proof}
In each bidegree keep the lexicographically first independent
monomials, considering the letters in a fixed order.
Every divisor of a retained monomial is retained, since
an earlier dependence for a divisor could be multiplied by
its complement to give an earlier dependence for the monomial.
Take one retained $s$-set at each occurring weight in increasing
order. Call the letters outside the first set marked. The total
weight of all unmarked letters is at most $L$.

Starting with zero, record the successive strict maxima of the
weight in marked letters alone. The gaps in this record are
at most $D=2L+1$. Indeed the preceding set in the original
list has full weight at most the previous record plus $L$.
It suffices to show that the final record is at most $10D$.
Suppose it is larger. Use the records up to and including
the first one above $10D$, with marked parts
$A_0=\varnothing,A_1,\ldots,A_N$. Thus $N\ge11$.

\paragraph{Counting by the last group.}
Whenever a record uses previously unseen marked letters,
put all of them in one new group. Number these groups in
order of appearance. If $T$ is the total weight of the
letters in earlier groups, the next new group has weight
at most $T+D$ by the gap bound. Consequently $g$ groups
have total weight at most $(2^g-1)D$, so $g\ge4$.

Assign each $A_i$ with $i>0$ to the last group it meets.
Write $t_j$ for the number of letters in group $j$ and $n_j$
for the number of records assigned to it. Count divisors
of the corresponding $s$-sets whose last marked group
is $j$, in units of $2^s$. These counts are disjoint across
groups. The initial set already contributes one unit
of divisors without marked letters.

The first assigned record at $j$ contributes at least
$1-2^{-t_j}$ units. For the $k$th assigned record, $k\ge2$,
force one letter of group $j$ and a marked letter missing from
each of the $k-1$ earlier assigned records. These choices
exist by strict increase of marked weight. Some choices
may coincide. If this record has $a$ marked letters,
the new contribution is at least $2^{-\min(k,a)}$.
Indeed all remaining letters of its $s$-set may be used
freely, and none of these divisors has been counted earlier
for this group. Thus the total charged to group $j$ is
at least
\[
       \tfrac12+\left(\tfrac12-2^{-t_j}\right)
                 +\left(\tfrac12-2^{-n_j}\right).
\]
The sum over the groups is strictly less than three.
In particular $g\le5$.

\paragraph{Five groups.}
There are at least six records beyond the first ones.
For a fixed number of these extra records the sum of the
last parentheses is smallest when they are concentrated
in one group, because each successive increment halves.
Thus this sum is at least $1/2-2^{-7}$.
Any $t_j\ge2$ would add at least $1/4$, which is impossible.
Two groups with extra records would already add at least
$1/4$ each, also impossible. In the single group with
$n_j\ge7$, every marked part has size at most five.
The sixth and seventh records therefore cost at least
$1/32$ each, bringing that group's contribution to
at least $\sum_{k=1}^5 2^{-k}+2/32>1$.
This excludes five groups.

\paragraph{Four groups.}
There are at least seven extra records.
If just one group $j$ has extra records, the first $j$
positive records introduce the first $j$ groups in succession.
Their letters have total weight at most $j(j+1)D/2$,
since the $i$th record has weight at most $iD$.
Every record assigned to these $j$ groups
has weight at most this total. At most $4-j$ further
records can exceed this total, giving a final weight
at most $(j(j+1)/2+4-j)D\le10D$, a contradiction.

Suppose at least two groups have extra records.
Then the last parentheses sum to at least
$1/4+(1/2-2^{-7})$. Hence either all $t_j=1$ or
exactly one $t_j=2$ and the others equal one.
In the latter case the sum of the last parentheses
must be less than $3/4$. There can be only two groups
with extra records, and one has just one extra record,
since $2(1/2-2^{-3})=3/4$.
The other has $n_j\ge7$. The five-letter estimate on its
sixth and seventh records just proved makes its
increment above $1/2$ greater than $1/2$, even before
crediting the extra $1/4$ for the two-letter group.
This is impossible.

Finally let all four groups be singletons.
In a group with $n_j\ge2$ the first record gives $1/2$
and the second adds at least $1/4$. Each subsequent
record adds at least $1/8$ except possibly one adding
at least $1/16$, since just one marked part can use all
four letters. Thus this group contributes at least
\[
                   \tfrac12+(n_j-1)/8+1/16 .
\]
There are at least seven extra records in all and at
least two groups with extras. The total is therefore
at least $4/2+7/8+2/16=3$, a contradiction.
\end{proof}

\subsection{Lifting a short action across a gap}\label{gt2p:lift:sec}

For the analogous expansion for a single Jordan block
of size two at order $p\ge5$ see Khare and Larsen
\cite[Proposition 2.9, proof]{KL}. We include the
short argument for arbitrary block decompositions.

\begin{lemma}\label{gt2p:lift:short}
Let $p$ be prime and let $g$ act with $g^p=1$ on a finite free $\mathbb Z/p^2$-module.
The Jordan blocks of $g-1$ after reduction modulo $p$ have
sizes in $\{1,p-1,p\}$.
\end{lemma}
\begin{proof}
The reduced operator has $p$th power zero. Lift a Jordan
basis to a basis of the free module and write
$g-1=N+pY$ with $N$ the same matrix of zeros and ones
over $\mathbb Z/p^2$. In particular $N^p=0$ already
over this ring. Expand $g^p-1=0$, divide by $p$ and reduce
modulo $p$. This gives
\[
       0= N + \sum_{j=2}^{p-1}\frac{\binom pj}{p} N^j
                     +\sum_{i=0}^{p-1} N^i Y N^{p-1-i} .
\]
The quotients of binomial coefficients are integers.
Consider the diagonal submatrix for a block of size $d$
with $2\le d\le p-2$. Order the basis vectors of this block
so that $N$ sends the first to the second and increases
the index by one until it gives zero. Only the diagonal
submatrix of $Y$ on this block matters for the displayed
products on the block. In every nonzero entry of the last
sum the total index increase is at least
$(p-1)-(d-1)=p-d\ge2$. Thus the entry sending the first
vector to the second comes only from $N$, a contradiction.
\end{proof}

\begin{theorem}\label{gt2p:away:main}
Let $p\ge13$ be prime, $h=2p+L$ and $L$ an integer
with $0\le L\le (p-13)/21$. Let $X$ be a connected nonempty
finite free $(\mathbb Z/p)^h$-CW complex whose first
positive ordinary mod-$p$ cohomology group $V$ occurs in
odd degree $m>1$ and generates the ordinary mod-$p$ cohomology
algebra. Write $J$ for the augmentation ideal of the mod-$p$
group algebra. If $J^pV=0$, then the total mod-$p$ Betti number is
at least $2^h$.
\end{theorem}
\begin{proof}
Write $P=p-1$, $M_i=H^{im}(X;\mathbb F_p)$ and $B=M_s$
for the highest occupied group. Assume a deficit.
By Lemma~\ref{lt2p:transfer:cost}, $s\le h-1$ and $sp\ge hP$.
Since $h<3p$, we have $s=h-1$ or $s=h-2$.

Now put $b_0=\dim_{\mathbb F_p}B$ and
$\widetilde B=H^{sm}(X;\mathbb Z/p^2)$.
The adjacent mod-$p$ groups in degrees $sm-1,sm+1$ vanish
by generation and $m>1$. Thus the coefficient sequence gives
an equivariant exact sequence
\[
                       0\longrightarrow B
         \xrightarrow{i}\widetilde B\xrightarrow{\rho}B
                         \longrightarrow0 ,
           \qquad i\rho=p\,1_{\widetilde B}.
\]
It follows that $\widetilde B/p\widetilde B=B$ and
$\widetilde B$ has order $p^{2b_0}$. Lifting a basis of
$B$ gives generators by Nakayama, and the order then shows
they form a free basis over $\mathbb Z/p^2$.
Since $L\le p/8$, the estimates below can use this looser bound.
By Lemma~\ref{gt2p:lift:short}, it suffices
to show $J^{p-2}B=0$ to obtain $JB=0$. We show in each
case that $JB=0$ and $(J^P V)M_{s-1}=0$.

\paragraph{The longer length.}
Let $s=h-1$. The total input radical order allowed by a
nonzero top transfer is at most $sp-hP=p+L=:q$.
Work over the algebraic closure $k$ for Subsection~\ref{lt2p:sub_1}.
This preserves dimensions and radical powers, so all
vanishings descend. Here $\dim M<2^{s+1}$ for $M=\bigoplus_i M_i$,
and products of total order above $q$ land in $JB$ since
top transfer is the projection to coinvariants by
Lemma~\ref{lt2p:transfer:cost}.
If $\dim B\le2$ the length bound is immediate.
Otherwise $B^*$ embeds into the quotient $U$ of $V$ by
the annihilator of $M_{s-1}$ and $\sigma(U/ku)\le q$ for
an invariant line $ku$ in that image by Theorem~\ref{lt2p:support:main}.
Here $\sigma$ sums the dimensions of all positive radical
powers. Since
\[
                (p-3)(p-2)/2>9p/8\ge q ,
\]
strict descent of the radical filtration gives
$J^{p-3}(U/ku)=0$. Thus $J^{p-2}B^*=0$ and the same holds
on $B$ since inversion preserves the augmentation ideal.
Consequently $JB=0$.

In Lemma~\ref{lt2p:deep:count} set $b=\lfloor q/2\rfloor+1$,
$c=P$. Then $2b>q$ and
\[
           c-b\ge 7p/16-2\ge p/4,\qquad
           (c-b)(c-b+1)/2>9p/16\ge q-b .
\]
For the strict inequality use $c-b\ge p/4$ and
$(p/4)(p/4+1)/2>9p/16$ for $p>14$.
At $p=13$ one has $q\le14$ and $c-b\ge4$, also sufficient.
Thus $(J^P V)M_{s-1}\subseteq JB=0$.

\paragraph{The shorter length.}
Let $s=h-2$ and filter $M=\bigoplus M_j$ by total input
radical order. In each length take the span of products of
letters from $J^{b_i} V$ with $\sum b_i$ at least the
filtration index. Write $G_i B$ for this filtration on $B$. For every $i\ge0$,
\[
                       G_{i+L} B\subseteq J^i B
                              \subseteq G_i B.
\]
Indeed the representatives of letters have weight at
most $p$ as in the proof of Lemma~\ref{lt2p:transfer:cost}, meaning that
$J^{p+1}$ kills them. Applying the operators separately
and multiplying gives weight at most $sp-(i+L)=hP-i$
for products of order at least $i+L$. In a free module
this places the representative in $J^i$ times that module.
In fact the group algebra is a truncated polynomial ring
on $h$ variables with individual exponents bounded by $P$.
A nonzero coefficient of degree less than $i$ is detected
by its complementary monomial of degree greater than
$hP-i$. For $i>hP$ the weight estimate already means zero.
After cancellation of contractible terms above the highest
degree in the free cochain model, the last free term
surjects onto $B$. Equivariant projection to this model
and passage to the quotient give the first inclusion.
Expanding the diagonal action gives the other.

Let $a$ be the last nonzero radical index of $B$.
For each $0\le i\le a$ there is an occupied filtration
index in $[i,i+L]$. Otherwise $G_i B=G_{i+L+1}B$, which
would give $J^i B=J^{i+1}B$. Also $G_{a+L+1}B=0$.
Thus the occupied indices start at most at $L$ and have
successive gaps at most $L+1$. Indeed, after an occupied
index $j<a$ use $i=j+1$, and all indices above $a$
are at most $a+L$.

The associated graded algebra is a quotient of the exterior
algebra on $\operatorname{gr}_J V$. Indeed each graded piece
is spanned by the indicated products, and increasing
the order of one input increases the total order.
The deficit gives $\dim M<4\cdot2^s$. Thus
Lemma~\ref{gt2p:range:count} bounds the last occupied weight
by $21L+10\le p-3$. This gives $G_{p-2}B=0$, hence $J^{p-2}B=0$.
This forces $JB=0$ by the lift. Also $G_P B=0$ implies
$(J^P V)M_{s-1}=0$.

\paragraph{Conclusion.}
Write $f$ for the first connecting morphism of the
cochains as in Subsection~\ref{lt2p:transfer:sec}. Every $a'\in J^P V$ is invariant, kills $M_{s-1}$ and
kills $M_s$. The adjacent identity of Lemma~\ref{lt2p:change:class}
gives $f(a')\otimes1_B=0$. Split a trivial line off $B$
to conclude $f(a')=0$ for all such inputs, contradicting
Lemma~\ref{lt2p:image:line}.
\end{proof}

\begin{corollary}\label{gt2p:stmt_4}
Suppose $p\ge13$ is prime, $h\ge1$, and $X$ is a
connected nonempty finite free $(\mathbb Z/p)^h$-CW
complex. Suppose its first positive mod-$p$ cohomology
group $V$ lies in odd degree $m$, generates the ordinary
mod-$p$ cohomology algebra and satisfies $J^pV=0$ for
the augmentation ideal $J$. Then the total mod-$p$ Betti
number is at least $2^h$ if $h\le2p$ or if $m>1$ and
$h\le 2p+\lfloor(p-13)/21\rfloor$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{lt2p:change:main} below $2p$,
Theorem~\ref{eq2p:result:main} for $m=1$ at $2p$, and
Theorem~\ref{gt2p:away:main} in the remaining cases.
\end{proof}

\section{The last Bockstein in degree-one generation}\label{sec:bck}
\subsection{The joint image of two commuting operators}\label{bck:pair:sec}

Let $A,B$ be commuting nilpotent endomorphisms of a
finite-dimensional space $T$ over a field, with $T\ne0$. Put
\[
 N=\dim T,\qquad W=AT+BT,\quad j=\dim W,\qquad
 Z=AW+BW,\quad l=\dim Z.
\]

\begin{theorem}\label{bck:pair:bound}
If $41N>95j$ then $T$ has a common direct summand
for $A,B$ of odd dimension at most nine.
\end{theorem}

\begin{proof}
Let $C=\ker A\cap\ker B$. A vector of $C$ outside $W$
splits off a trivial line by a functional vanishing on $W$.
Assume $C\subseteq W$. Write $r=j-\dim C$,
$M=\max(\dim AW,\dim BW)$ and $G=T/C$.
Then $M\ge\max(r/2,l/2)$ by the two maps on $W$.
Use the same letters $A,B$ for the maps from $G$ to $W$.

\paragraph{Strings and functionals.}
For $i\ge0$ let $S_i$ be the space of strings
$v_0,\ldots,v_i\in G$ satisfying
\[
 Av_0=Bv_i=0,\qquad Av_a=Bv_{a-1}=w_a\quad(1\le a\le i).
\]
Thus $S_0=0$. Put $s_i=\dim S_i$, $s_{-1}=0$. Counting
equations gives
\begin{equation}\label{bck:pair:low}
 s_n\ge(n+1)(N-j+r)-(n+2)j .
\end{equation}
For $i\ge1$ let $D_i$ consist of lists
$\phi_1,\ldots,\phi_i\in W^*$ with
$\phi_a A=\phi_{a+1}B$ for $1\le a<i$.
Pair $S_i$ with $D_i$ by $\phi_1(w_1)$.
All $\phi_a(w_a)$ equal this value, and $\phi_a(w_b)=0$
when $a\ne b$, by moving both indices together until
one reaches a zero endpoint.

The rank of this pairing is
\[
                       d_i=s_i-2s_{i-1}+s_{i-2}.
\]
Indeed the left kernel consists of sums of strings of
length one less padded by zero at either end. Both copies
lie in the kernel by the endpoint evaluations, and their
intersection has dimension $s_{i-2}$. Conversely, for $i>1$,
if $(w_1,0,\ldots,0)$ annihilates $D_i$, the transpose
of its defining system gives $z_1,\ldots,z_{i-1}\in G$
with $Az_1=w_1$, $Az_{a+1}=Bz_a$ and $Bz_{i-1}=0$.
Subtract the string $(v_0,z_1,\ldots,z_{i-1},0)$,
leaving a string starting in zero. For $i=1$ the
assertion follows from injectivity of $(A,B)$ on $G$.

\paragraph{When a pair splits.}
For a string require $w_a\in C$ for all $a$.
For a list require $\phi_a(Z)=0$ for all $a$. A pair
meeting both conditions and having pairing one yields a
direct summand of dimension $2i+1$.
Indeed choose lifts of the $v_a$ in $T$. The functionals
\[
         \phi_1 B,\quad \phi_1 A,\quad\ldots,\quad\phi_i A
\]
are dual to these lifts and vanish on $W$. In particular
the lifts are independent modulo $W$. Extend the $\phi_a$
to $T$ by zero on the lifts. Use these two lists as the
coefficients of projection onto the lifts and the $w_a$
respectively. The projection is the identity on their
span and commutes with both operators by the defining
equations and $Aw_a=Bw_a=0$.

Suppose there is no nonzero common summand of odd dimension
at most nine. For $1\le i\le4$ the pairing therefore vanishes
under the two stated conditions. Thus $d_i$ is no more
than the sum of the codimensions imposed on the two
sides modulo their respective pairing kernels.

\paragraph{A first bound.}
The image $H$ of $G$ under $(A,B)$ has dimension
$N-j+r$ and lies in
\[
 K=\{(x,y)\in W^2:Bx=Ay\},
 \qquad \dim K=2j-l .
\]
Both $C\oplus0$ and $0\oplus C$ lie in $K$.
The vectors $w\in C$ for which $(w,0),(0,w)\in H$
form a subspace of dimension at least
$j-r-2(2j-l-(N-j+r))$. All these vectors lie in $Z$,
since otherwise one of them and a functional killing
$Z$ would give a split pair at $i=1$. Hence
\[
                  2N\le5j-r-l\le5j-5l/3 ,
\]
where $r\ge 2l/3$. In fact the image of $H$ in $(W/C)^2$
has dimension at least $r/2$ since its projections together
span $W/C$. But it lies in the kernel of the surjection
$(W/C)^2\to Z$ given by $(x,y)\mapsto Bx-Ay$, giving
$r/2\le 2r-l$.

\paragraph{Cost on strings.}
The two endpoints satisfy $Aw_1=Bw_i=0$ by commutation,
and $Bw_a=Aw_{a+1}$. Thus the cost is measured by the
image of $S_i$ in lists
\[
              (Bw_1,\ldots,Bw_{i-1})\in Z^{i-1}.
\]
Write $q_i$ for its dimension, $q_1=0$.
We have $q_i\le(i-1)(r-M)$. In fact at each step,
fixing the preceding entries fixes $Aw_a$, so the freedom
in $Bw_a$ is at most $r-\dim AW$, by the joint kernel on
$W$. Reversing the sequence gives $r-\dim BW$ instead.
Also each $Bw_a=Aw_{a+1}$ lies in $AW\cap BW$,
so $q_i\le(i-1)(2M-l)$.

Imposing $w_a\in C$ costs at most $q_i-q_{i-1}$ in
pairing rank for $i\ge2$. Indeed the strings of length one
less padded with a terminal zero are in the left kernel
and their lists in $Z^{i-1}$ already have dimension
$q_{i-1}$. At $i=1$ there is no cost.

\paragraph{Cost on functionals.}
Write $t_i$ for the dimension of the lists obtained by
restricting $D_i$ to $Z$, and put $v_i'=t_i/i$.
We have $v'_1=l$ and $v'_i\le l-r/2$ for $i\ge2$.
Indeed the first adjacent pair of restrictions satisfies
$\phi_1 A|_W=\phi_2 B|_W$, giving $r$ independent
conditions. Each further restriction costs at least
$\dim BW$ conditions when the previous ones are fixed.
Reading backwards gives the same estimate with $\dim AW$,
so $t_i\le 2l-r+(i-2)(l-M)$.

Both truncations of $D_{i+1}$ lie in the right kernel
for $S_i$, by padding the input at either end. The span
of their restrictions has dimension at least $it_{i+1}/(i+1)$.
Indeed, if the span in $(Z^*)^i$ has dimension $d$, its
annihilator in $Z^i$ has dimension $il-d$. The span of
the two copies of the annihilator padded with a zero at
either end has dimension at least $(i+1)(il-d)/i$ and
kills all the restricted lists from $D_{i+1}$.
To see this dimension bound, take a basis in echelon
form by first nonzero position. If $b_a$ basis elements
start in position $a$, the padded span has dimension at
least $\sum_{a=1}^{i+1}\max(b_a,b_{a-1})$, setting
$b_0=b_{i+1}=0$. This is at least
$\sum b_a+\max b_a$, which suffices.
Thus imposing $\phi_a(Z)=0$ costs at most
$i(v'_i-v'_{i+1})$ in pairing rank and the $v'_i$
are nonincreasing.

\paragraph{Summation.}
Multiply the bounds for the $d_i$ by $5-i$ and sum
for $i=1,\ldots,4$. By the second differences and
\eqref{bck:pair:low},
\[
 \begin{aligned}
 5N-11j+5r\le s_4
    &\le q_2+q_3+q_4+4(v'_1-v'_2)+6v'_2\\
    &\le 6\min(r-M,2M-l)+6l-r .
 \end{aligned}
\]
Here $i(5-i)\le6$ and we used $v'_2\le l-r/2$.
Thus
\[
 5N\le11j+6\min(l-M,2M-r)\le11j+4l-2r
       \le11j+\tfrac83l ,
\]
using the weighted average with weights $2/3,1/3$.
Add five times this bound to eight times
$2N\le5j-5l/3$ to obtain $41N\le95j$, a contradiction.
\end{proof}

\subsection{A necessary Bockstein rank in degree one}\label{bck:beyond:sec}

Fix an odd prime $p$. Write $\beta$ for the ordinary mod-$p$ Bockstein of
$0\to\mathbb F_p\to\mathbb Z/p^2\to\mathbb F_p\to0$.
Let $X$ be a connected nonempty finite free
$E=(\mathbb Z/p)^h$-CW complex with mod-$p$ cohomology
$M$ generated by $V=M_1=H^1(X;\mathbb F_p)$.
Write $M_i=H^i(X;\mathbb F_p)$, put $P=p-1$ and use the augmentation ideal $J$ in
$\mathbb F_p E$.

\begin{lemma}\label{bck:beyond:lift}
If $B=H^s(X;\mathbb F_p)$ is the highest occupied group
and $J^{p-2}B=0$, then
\[
                            JB\subseteq\beta M_{s-1}.
\]
\end{lemma}
\begin{proof}
Put $\widetilde B=H^s(X;\mathbb Z/p^2)$ and write
$\widetilde J$ for the augmentation ideal over $\mathbb Z/p^2$.
The coefficient sequence gives an exact sequence
\[
 M_{s-1}\xrightarrow{\beta} B\xrightarrow{i}\widetilde B
         \xrightarrow{\rho} B\longrightarrow0,\qquad
                  i\rho=p\,1_{\widetilde B}.
\]
In particular $\ker\rho=p\widetilde B$, without a freeness
assumption. For $N=g-1$, $g\in E$, one has
$N^{p-2}\widetilde B\subseteq p\widetilde B$ and hence
$N^p\widetilde B\subseteq p\widetilde J^2\widetilde B$.
By $(1+N)^p=1$ the same inclusion holds for $pN$.
Thus $p\widetilde J\widetilde B=p\widetilde J^2\widetilde B$,
forcing $p\widetilde J\widetilde B=0$ by nilpotence
(reduce the augmentation action on $p\widetilde B$ modulo $p$).
This gives $i(JB)=0$ as claimed.
\end{proof}

\begin{theorem}\label{bck:beyond:main}
Let $p\ge13$ be prime and $L$ an integer with
\[
                  h=2p+L,\qquad 1\le L\le(p-13)/21 .
\]
Suppose $J^p V=0$. If $\dim M<2^h$, then the highest
occupied degree $s$ is $h-1$ or $h-2$ and $B=M_s$ satisfies
\[
      J^{p-2} B=0,\quad
      JB\subseteq\beta M_{s-1},\quad
      \dim\beta M_{s-1}\ \ge\ \dim JB\ \ge\
                              \tfrac{41}{95}\dim B\ \ge\ 41p/95 .
\]
Every nonzero $\mathbb F_p E$-module direct summand of $B$
has dimension divisible by $p$. Moreover, there are two
independent elements $g_1,g_2\in E$ such that on restriction
to $D=\langle g_1,g_2\rangle$, all nonzero $\mathbb F_p D$-module
direct summands of $B$ have dimension divisible by $p$ and
\[
       \dim\big((g_1-1)B+(g_2-1)B\big)\ge(41/95)\dim B .
\] If $s=h-1$ then $\dim B=p$.
In particular the total Betti bound holds
if the last Bockstein has rank below $41p/95$, or if
$\beta V=0$.
\end{theorem}
\begin{proof}
Assume a deficit. Here $p\ge37$ since $L\ge1$.
The transfer estimate of Lemma~\ref{lt2p:transfer:cost} gives
$s\le h-1$ and $sp\ge hP$, leaving the two indicated
lengths. We first verify
\begin{equation}\label{bck:beyond:kill}
                   J^{p-2}B=0,\qquad
                   (J^P V)M_{s-1}=0 .
\end{equation}

For $s=h-2$ the shorter length argument of
the proof of Theorem~\ref{gt2p:away:main} up to its use of the lift
applies unchanged in degree one. Indeed the decreasing
filtration by total input radical order satisfies
$G_{i+L}B\subseteq J^i B\subseteq G_i B$ by the cochain
estimate since $sp=hP+L$. Thus the occupied weights on
the top have minimum at most $L$ and gaps at most $L+1$.
By Lemma~\ref{gt2p:range:count} their maximum is at most
$21L+10\le p-3$. This gives both assertions.

Suppose $s=h-1$. Extend scalars to the algebraic closure.
The total order allowed by top transfer is
$q=p+L\le9p/8$. With $b=\lfloor q/2\rfloor+1$ and $c=P$,
Lemma~\ref{lt2p:deep:count} gives $(J^P V)M_{s-1}\subseteq JB$
as in the longer length argument of Theorem~\ref{gt2p:away:main}.
Put $k=\overline{\mathbb F}_p$.
Let $a$ be the largest integer satisfying $a(a+1)/2\le q$.
If $\dim B\ge3$, put $U=V/\{v:vM_{s-1}=0\}$.
By Theorem~\ref{lt2p:support:main}, $B^*$ embeds into $U$ and
$\sigma(U/ku)\le q$ for an invariant line $ku$ in that image.
Here $\sigma$ sums the dimensions of positive radical powers.
Strict descent gives $J^{a+2}U=0$, hence $J^{a+2}B=0$.
We have $2a+4\le P$ since $a\le(3/2)\sqrt p$ and $p\ge37$.
This proves \eqref{bck:beyond:kill} in this case.

For $\dim B\le2$ the first assertion is immediate.
If $K=J^P V$ has nonzero product with $M_{s-1}$,
we have $0\ne KM_{s-1}\subseteq JB$.
Apply the two-form argument of the proof of Theorem~\ref{lt2p:support:main}
starting at this $K$ as in the proof of Corollary~\ref{lt2p:deep:p}.
It gives an enlarged kernel $K'\supseteq K$ with
$\sigma(A)\le q$ for $A=V/K'$ and a submodule
$N\subseteq K'$ with $J^2K'\subseteq N$, admitting a map
$N\to A$ whose kernel kills $M_{s-1}$ by multiplication.
Consequently $J^{a+1}V\subseteq K'$ and $J^{a+1}N$ kills
$M_{s-1}$. Hence $J^{2a+4}V$ kills $M_{s-1}$, a contradiction.
All vanishings descend to the prime field.

\paragraph{A pair of generators.}
The first assertion of \eqref{bck:beyond:kill} allows
Lemma~\ref{bck:beyond:lift}. By the second assertion,
Lemma~\ref{lt2p:change:class} applied to the top gives
$f(v)\otimes1_B=0$ for every $v\in J^P V$, with
$f:V\to k[2]$ the first connecting class over the algebraic
closure. Some such $f(v)$ is nonzero by Lemma~\ref{lt2p:image:line}.
Each is a two-form on the space of generators as in the
first paragraph of the proof of Theorem~\ref{eq2p:pairplane:main}. Indeed
closedness of the weight-$P$ part for the linear Koszul
differential forces its exterior-degree-zero part to vanish.
These facts use only the first group and $J^p V=0$.

Projecting the tensor identity to any nonzero summand
and taking the trace shows that its dimension is divisible
by $p$. Choose two basis generators $g_1,g_2$ on whose subgroup
a nonzero $f(v)$ restricts nontrivially. We may take
$v$ over the prime field by scalar extension from that field. Restriction
and the same projection and trace show that on this pair
too, every nonzero direct summand has dimension divisible by
$p$. Apply Theorem~\ref{bck:pair:bound} to the two differences
from the identity. This gives
\[
             \dim JB\ \ge\ \dim\big((g_1-1)B+(g_2-1)B\big)\ \ge\ (41/95)\dim B
\]
since a summand of positive dimension at most nine is
impossible. The result for the last Bockstein follows,
and $\beta V=0$ implies $\beta M=0$ by the derivation rule.

\paragraph{Dimension at the longer length.}
If $s=h-1$ then $\dim B\le h<3p$ by Theorem~\ref{lt2p:support:main}.
Suppose $\dim B=2p$. Use $U$ above and put $I=(\ker(V\to U))$.
As in the proof of Theorem~\ref{lt2p:change:main}, $\dim U=h$
and every relation in $\Lambda U$ mapping to zero in
$M/I$ is divisible by the product of a basis of
the embedded $B^*$.
Indeed in lengths at most $s$, the relation has zero
product into length $s$ with all complementary letters
since $I_s=0$. Under the volume pairing, wedging with any
element of $B^*$ thus gives zero. The divisibility follows
by completing a basis, and is automatic in length $h$.
Hence $\dim I<2^{h-2p}=2^L$. In particular $I_{L+1}=0$,
since a nonzero word there with a kernel letter would
give $2^L$ independent divisors using that letter.
Consequently $M_p=\Lambda^p U$ under the natural quotient
identification, and $J^P V$ kills $M_{p-1}$ and $M_p$
because $J^P V$ maps to zero in $U$ and $p>L$.
But $\binom{h}{p}\equiv2\bmod p$ by expanding
$(1+t)^{2p+L}$ modulo $p$. Thus Lemma~\ref{lt2p:change:class} at
length $p$ contradicts the nonzero $f(v)$ above.
This leaves $\dim B=p$.
\end{proof}

\subsection{Support in degree one beyond twice the prime}\label{bck:rows:sec}

Keep the assumptions and deficit of Theorem~\ref{bck:beyond:main}.
For $a\in J^P V$, let $f(a)$ denote its first connecting
class in $H^2(BE;\mathbb F_p)$ as in Subsection~\ref{lt2p:transfer:sec}.
This is a two-form by the preceding proof.
Write $F=H^1(BE;\mathbb F_p)$ and let $\mathcal A\subseteq
\Lambda^2 F$ consist of the classes $f(a)$ for $a\in J^P V$.
This is an image of a linear map over the prime field.
Use the support of a space of two-forms to mean the span
of their contractions by all vectors of the dual space.
\begin{theorem}\label{bck:rows:main}
The support of $\mathcal A$ has dimension at least $(h-s)p$.
For every nonzero $\mathbb F_p E$-module direct summand
$T$ of $B$, the image algebra $\mathbb F_p E/\operatorname{ann}_{\mathbb F_p E}(T)$
has embedding dimension at least this support dimension.
Every nonzero such summand satisfies $J^2 T\ne0$.
If $s=h-2$, the following conclusions also hold.
\begin{enumerate}
\item After projection to $\Lambda^2(F/A)$ for any line
$A$ in $F$, the support dimension is at least $p-L$.
\item $\dim B\le (95/41)(L+2)(s+1)<p^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Choose a basis of $F$ adapted to the support, with its
first $d$ characters spanning that support. Use the paired
representatives from Subsections~\ref{lt2p:transfer:sec}--\ref{lt2p:image:sec}, with
$x_i=g_i-1$ for the dual group basis. The coefficient of
a weight-$P$ term in the connecting cocycle $z(v)$ is
read at the socle by applying its complementary monomial
$M$, giving the corresponding coefficient of $f(Mv)$.
Write $\omega_{ij}(a)$ for these alternating entries.
For $w\in J^{P-1}V$ and any three distinct indices
the equation for $z(w)$ gives
\[
 \omega_{ij}(x_k w)-\omega_{kj}(x_i w)+\omega_{ki}(x_j w)=0 ,
\]
since $J^2w=0$ kills the norm terms. Thus an original
complement for the pair $i,j\le d$ cannot contain an
$x_k$ with $k>d$. The linear contraction adds a variable
at one of the two indices. Hence all factors in a
weight-$p$ complement are among the first $d$.
As in the proof of Theorem~\ref{eq2p:pairplane:main}, these are the only
terms above weight $P$, since the input has weight at
most $P$ and norm errors have weight at most one before
contraction.

Choose a word of length $s$ detected by transfer. In a
nonzero summand of its diagonal norm let $e$ be the excess
above total order $hP$ and let $n$ count slots receiving
$p$ factors. Linear choices supply at most $dP$ factors
in the support directions. Nonlinear choices use at most
$2e$ factors altogether since each choice of degree $j\ge2$
contributes $j-1$ to $e$. Thus
\[
                (h-s)P+e\le n,\qquad pn\le dP+2e ,
\]
giving $d\ge(h-s)p$.

Now take $s=h-2$ and put the prescribed line first.
In the quotient by that line use a basis adapted to the
projected support, of dimension $d'$. Any slot receiving
$p$ factors but no $x_1$ must come from a pair avoiding
the first index. Otherwise the initial complement without
$x_1$ forces the contraction to add $x_1$, using the first
position. For an initial pair avoiding the first index
use the same three-index equation confined to the remaining
coordinates. All $p$ factors of the slot must come from
the $d'$ coordinates. At most $P+2e$ slots use $x_1$.
Since $e\le sp-hP=L$, we obtain
\[
           p(P-e)\le d'P+2e,\qquad
           d'\ge p-L-3L/P>p-L-1 .
\]
This proves the first additional assertion.

\paragraph{The action algebra of a summand.}
For any nonzero summand $T$ we have $f(a)\otimes1_T=0$
by inclusion and projection on the identity used in
Theorem~\ref{bck:beyond:main}. In group coordinates the
exterior-two positions of a coboundary with coefficients
in $\operatorname{End}(T)$ give
\[
        D_i H_j-D_j H_i=\omega_{ij}(a)1_T,\qquad
                  D_i H=g_i H g_i^{-1}-H
\]
for suitable endomorphisms $H_i$. No norm terms enter
these positions. Take the first $d_0$ group variables
to generate the radical of the image algebra modulo its
square, and all the others with image in its square.
Such a basis exists by the surjection on augmentation
quotients. The first variables generate the image algebra
and each $x_j$ with $j>d_0$ is a polynomial of order at
least two in them.

As in the proof of Theorem~\ref{eq2p:freetop:main}, write
$D_j=\sum_{i\le d_0} A_i D_i$ for $j>d_0$, where $A_i$
belong to the ideal of left and right radical multiplications
in the commutative algebra generated by both actions.
Indeed $D_i$ is left minus right multiplication by $x_i$
followed by right multiplication by $g_i^{-1}$. Telescope
the polynomial for $x_j$ between left and right actions.
For $H'=H_j-\sum_{b\le d_0} A_b H_b$ we have
\[
               D_i H'=\omega_{ij}(a)1_T-
                    \sum_{b\le d_0}\omega_{ib}(a)A_b(1_T).
\]
If $\omega_{ij}(a)\ne0$, the right side is the action
of a unit. Right multiplication by $g_i$ gives
$[x_i,H']$ equal to a unit commuting with $x_i$.
Multiplying $H'$ on the right by the inverse unit makes
the commutator the identity. On any single Jordan block
of $x_i$ the diagonal block of a commutator with $x_i$
has trace zero, whereas the block size is positive and
at most $p-2$ by Theorem~\ref{bck:beyond:main}. This contradiction
shows that all forms are supported on the first $d_0$
characters. Thus $d_0\ge d$.

\paragraph{Many top products.}
For this paragraph assume $s=h-2$. Suppose $\dim B>(95/41)(L+2)(s+1)$.
Filter $M$ by the number of marked letters from $JV$.
Retain monomials in each length and order in the associated
graded as in Lemma~\ref{eq2p:large:main}. There are at least
$6s$ retained $s$-sets. All of them lie on at most
$s+2$ labels. Indeed the proof of that lemma shows each
used label is missed by at most $s+1$ sets. Choose any
retained $s$-set $S$. If three labels outside it occur,
at least $6s-3(s+1)\ge3(s-3)+1$ sets contain all three.
The cited subset bound gives more than
$7\cdot(7/2)2^{s-3}$ divisors using one or more of the
three. Together with the divisors of $S$ these exceed
$4\cdot2^s$. This reasoning uses no assumption that $S$
has order zero.

There is a retained $s$-set of order at most $L$, since
all words with more marked letters have zero transfer by
Lemma~\ref{lt2p:transfer:cost}. Thus at most $L+2$ marked labels
occur in the union. If their number is $t$, at most
$t(s+1)$ sets omit any of them. Consequently $t$ is the
highest occupied order, and the part of order at least
$t$ in $B$ has codimension at most $(L+2)(s+1)$.

This last part is invariant pointwise. Indeed for each
fixed tuple of $s-t$ independent letters of $V/JV$, extend
to a basis and prioritize that tuple before all other
unmarked letters and before comparing marked letters in
lexicographic retention. The preceding arguments work
for every such order, and $t$ is intrinsic as the highest
occupied order. Hence at most one monomial using that
tuple and $t$ marked letters is retained, since all
$t$ available marks are required. The products for this
tuple are considered first, so their image has dimension
at most one. It is a submodule since the unmarked letters
modulo $JV$ are invariant, and thus it is trivial. These
images span the highest part.

Take the same two generators as in Theorem~\ref{bck:beyond:main}.
The sum of the images of their augmentation operators
on the dual of $B$ has dimension equal to the codimension
of their common fixed space on $B$, thus at most $(L+2)(s+1)$.
Here replacing an operator by its inverse does not change
its fixed space. Apply Theorem~\ref{bck:pair:bound} on the dual.
A small summand would dualize back to one on $B$,
contrary to divisibility on this pair. We conclude
$\dim B\le(95/41)(L+2)(s+1)<p^2$, where the strict
inequality follows from $L\le(p-13)/21$ and $p\ge37$.

\paragraph{Two layers.}
For $s=h-2$ there is a form of rank at least four in $\mathcal A$.
Otherwise all nonzero members are decomposable and their
support planes intersect pairwise, since a sum on disjoint
planes has rank four. Two distinct planes then meet in
a line. If any third plane misses this line, it lies in
the three-space spanned by the first two planes by
intersecting both. Every plane containing the line must
also lie there since it meets the third plane. This would
give $d\le3$. Thus there is a common line, contradicting
the projected support estimate.

At either length suppose a nonzero summand $T$ satisfies $J^2 T=0$.
Split it as vector spaces into a complement of $JT$
and $JT$. In this order $x_i$ acts by just a lower left
block $X_i$. Denote by $Y_i$ the upper right block of
the corresponding $H_i$ in the coboundary for any
nonzero form in $\mathcal A$. The diagonal blocks of $D_i H_j$
are $-Y_j X_i$ and $X_i Y_j$. Hence
\[
               C_i=\begin{pmatrix}0&Y_i\\X_i&0\end{pmatrix}
               \quad\text{satisfy}\quad
               [C_i,C_j]=\omega_{ij}(a)1_T .
\]
For $s=h-2$ choose the form of rank at least four.
After a symplectic basis change on a nondegenerate four-space
we obtain two pairs $[D_1',Z_1]=[D_2',Z_2]=1_T$ with zero
cross commutators. Over the algebraic closure choose a
common eigenvector $v\ne0$ of the two $D_i'$ and subtract
their eigenvalues. Then $Z_1^a Z_2^b v$ for $0\le a,b<p$
are independent, by applying $(D_1')^a(D_2')^b$ for a
term of largest total degree in a relation. Only that
term contributes, with invertible coefficient $a!b!$.
This contradicts $\dim T\le\dim B<p^2$.

For $s=h-1$, divisibility and Theorem~\ref{bck:beyond:main}
give $T=B$ of dimension $p$. Choose just one pair
$D',Z$ with $[D',Z]=1_T$ by a basis change, using
any nonzero form. Over the algebraic closure any
nonzero subspace stable under both operators has dimension
divisible by $p$ by tracing this relation, so is all of
$T$. Every operator commuting with both is therefore
scalar, by taking an eigenspace. In the orthogonal
complement of this pair for the form, every corresponding
linear combination of the $C_i$ commutes with both.
Since its diagonal blocks are zero, it must vanish.
Hence the span of the $X_i$ has dimension at most two,
contradicting the embedding dimension bound $d_0\ge p$.
\end{proof}

\section{A superlinear rank range in the prime}\label{sec:sup}
\subsection{When many products come from one set of letters}\label{sup:match:sec}

Let $E$ be an elementary abelian $p$-group, $k$ a field of
characteristic $p$, and $J$ the augmentation ideal of $kE$.
Write $\ell(N)$ for the least nonnegative $b$ with $J^b N=0$.
Let $M$ be a graded equivariant quotient of the exterior
algebra on a finite module $V=M_1$. Use diagonal action and
grade by length. Fix integers $n>j\ge1$ with
$\dim M<2^{n+j}$. Assume every nonzero product in length
$n$ of letters from $J^{a_i}V$ satisfies $\sum_i a_i\le A$,
where $A\ge1$.

Choose a basis of $V$ adapted to the radical filtration,
with letter weights the radical orders. In each length
retain linearly independent monomials greedily in order of
decreasing total weight, breaking ties lexicographically.
This compares the actual products in $M$.
All divisors of a retained monomial are retained by the
complement argument in the proof of Lemma~\ref{gt2p:range:count}. In each
length the retained monomials of weight at least $i$ form
a basis of the span of products of total order at least $i$,
since the adapted basis spans each radical power by
letters of at least that weight. The number of distinct
retained weights in length $n$ therefore bounds $\ell(M_n)$
from above, as the diagonal action of $J$ raises order
strictly.

\begin{lemma}\label{sup:match:large}
Suppose some set of $n+j$ labels contains retained $n$-sets
whose complements within it include
$q=(2j+1)2^j$ pairwise disjoint $j$-sets. Then
\[
        \dim V/\{v:vM_{n-1}=0\}=n+j,\qquad
        \ell(M_n)\le 1+j(2j+\sqrt{2A}).
\]
\end{lemma}
\begin{proof}
Let $C$ be the span of the $n+j$ letters. The given
monomials account for at least
$2^{n+j}(1-(1-2^{-j})^q)$ divisors, by independent
avoidance of disjoint complements in a random subset.
The unused allowance is less than $2^{n-j-1}$ since
$(1-2^{-j})^q\le \exp(-(2j+1))<2^{-2j-1}$.
A retained set of size at least $n-j$ using a new letter
would supply at least $2^{n-j-1}$ further divisors containing
that letter. Thus products on $C$ span all lengths at
least $n-j$.

\paragraph{A constraint on insertion.}
Identify $M_n^*$ via restriction to $C$ and a volume form
with a subspace $T\subseteq\Lambda^j C$. Write
$\tau_t(\xi)=\operatorname{vol}(t\wedge \xi)$ on products
$\xi$ from $\Lambda^n C$. Inserting a letter $v\in V$
defines a linear map $F_v:T\to\Lambda^{j+1}C$ by
\[
         \operatorname{vol}(F_v(t)\wedge \xi)=\tau_t(v\xi)
                         \qquad(\xi\in\Lambda^{n-1} C).
\]
For $t,u\in T$,
\begin{equation}\label{sup:match:identity}
         F_v(t)\wedge u=(-1)^j F_v(u)\wedge t .
\end{equation}
Indeed evaluate against any $z\in\Lambda^{n-j-1}C$.
Choose $z'\in\Lambda^{n-j} C$ representing $vz$, possible
by the spanning just proved. The left hand side gives
$\tau_t(vuz)=(-1)^j\operatorname{vol}(t\wedge u\wedge z')$.
Interchanging $t,u$ changes this by $(-1)^j$, as required.

\paragraph{The monomial case.}
For the moment replace $T$ by the span $T_0$ of the
exterior monomials $e_I$ indexed by the complements of
all retained $n$-sets. Any map $F:T_0\to\Lambda^{j+1}C$
satisfying \eqref{sup:match:identity} is of the form
$t\mapsto t\wedge a$ for a unique $a\in C$.
In fact consider a coefficient indexed by a $(j+1)$-set
$H$ of $F(e_I)$, where $H$ does not contain $I$.
One of the disjoint complements $I'$ avoids $I\cup H$,
since $q>2j+1$. Apply \eqref{sup:match:identity} to
$e_I,e_{I'}$ and read the coefficient on $H\cup I'$.
The right side is zero since the set misses a letter
of $I$. Hence $F(e_I)=e_I\wedge a_I$.
For disjoint $I,I'$ the identity now equates the coordinates
of $a_I,a_{I'}$ outside $I\cup I'$.
For any label outside two arbitrary $I,I'$ choose one
of the disjoint complements avoiding both and that label,
and compare twice. Thus the specified coordinates yield
a single $a$, unique since no letter is common to the
disjoint complements.

\paragraph{Returning to the actual subspace.}
The order of consideration in length $n$ is realized by
decreasing a sum of integer letter scores, using a large
multiple of weight and distinct binary places for the
lexicographic tie break. The dual basis to the retained
products has its first nonzero coordinates on the retained
sets, since earlier products are spanned by earlier
retained ones. In $\Lambda^j C$ this gives a basis of $T$
with respective least-score terms the monomials of $T_0$,
up to nonzero scalars, by taking complements.

Scale each basis letter of $C$ by $z$ to its score power,
and normalize each transformed vector of this basis of $T$
by its least power of $z$. This gives a polynomial basis
family specializing at zero to the monomial basis up to
scalars. Over $k(z)$ the change is invertible and preserves
the dimension of the solution space of \eqref{sup:match:identity}
for arbitrary linear maps $F$, by exterior functoriality.
The equations in the images of the basis vectors have
polynomial coefficients. By a nonzero minor the solution
space over $k(z)$ has dimension at most that at zero,
namely $n+j$. Likewise the linear map sending $a$ to
multiplication by $a$ has rank at least its rank at zero,
namely $n+j$. Multiplications always solve the equations,
so they are all solutions on $T$, and are unique.
These ranks over $k$ are unchanged by field extension.

In particular $F_v(t)=t\wedge a$ for some $a\in C$.
Products on $C$ span $M_{n-1}$, hence $(v-a)M_{n-1}=0$.
Uniqueness shows that the effective quotient $U$ of $V$
in the statement has dimension $n+j$. No stability of
$C$ under the group is required.

\paragraph{Length.}
Let $d=\ell(U)$. The multiplication is a surjection
$\Lambda^n U\to M_n$. A radical-adapted basis of $U$
has total order $\sum_{i\ge1}\dim J^i U\ge d(d-1)/2$
by strict descent. Some $n$ of those letters have nonzero
product, and each lifts to the same radical power in $V$.
The $j$ omitted letters have orders at most $d-1$. Hence
\[
           d(d-1)/2\le A+j(d-1),\qquad
           d-1\le 2j+\sqrt{2A}.
\]
Since $E$ acts trivially on the determinant,
$\Lambda^n U\simeq(\Lambda^j U)^*$ equivariantly.
The tensor length bound gives $\ell(M_n)\le j(d-1)+1$,
as claimed.
\end{proof}

\begin{theorem}\label{sup:match:bound}
Under the standing assumptions of Subsection~\ref{sup:match:sec},
put $q=(2j+1)2^j$. Then
\[
       \ell(M_n)\le 8jq\,4^j\, A^{1-2^{-\max(1,j-1)}} .
\]
\end{theorem}
\begin{proof}
The previous lemma suffices in its case, so assume there
is no such family of disjoint complements.
Write $\alpha_i=1-2^{-i}$. In any set of labels of total
weight at most $A$, the number $D_i$ of distinct sums
from at most $i$ labels is at most $4 A^{\alpha_i}$.
Indeed take one subset for each distinct sum. Each label
occurs at most $D_{i-1}$ times for $i\ge1$, since
deleting it leaves distinct sums. Thus
$D_i(D_i-1)/2\le A D_{i-1}$ by nonnegative integrality.
Starting with $D_0=1$, if $D_i\ge2$ use $D_i^2/4$
as a lower bound and take square roots to get the claim.

Take one retained $n$-set per distinct weight, obtaining
a family $\mathcal F$ of size $m$. We may take $m>0$.
For fixed $S\in\mathcal F$, group $S'\in\mathcal F$ by
$D=S'\setminus S$, with $d=|D|=|S\setminus S'|$.
For each such $D$ all subsets of one corresponding $S'$
containing $D$ give $2^{n-d}$ divisors, disjoint between
groups since the part outside $S$ is exactly $D$. Hence
$\sum_D2^{-d}<2^j$.

For fixed $D$ with $d<j$, deleting $d$ letters of $S$
gives at most $4A^{\alpha_{j-1}}$ different total weights
after adjoining $D$. For $d=j$, all deletions are the
complements of the corresponding sets in $S\cup D$.
A maximal disjoint collection of deletions has size less
than $q$, so its union has at most $jq$ letters and
meets every deletion. Fixing one such letter and deleting
at most $j-1$ others gives a bound $4jq A^{\alpha_{j-1}}$.
Thus
\[
         \sum_{S'\in\mathcal F} 2^{-|S'\setminus S|}
              \le 2^j 4jq A^{\alpha_{j-1}} + 2^{-j-1}m .
\]
Apply Cauchy--Schwarz to the sum of indicators of the
subset families of $\mathcal F$, supported on fewer
than $2^{n+j}$ subsets. Their pairwise intersections
have size $2^{n-|S'\setminus S|}$. Consequently
\[
             2^{-j}m^2<
                  \sum_{S,S'\in\mathcal F} 2^{-|S'\setminus S|}.
\]
Substitution proves the stated estimate since
$\ell(M_n)\le m$.
\end{proof}

\subsection{A superlinear range in the prime}\label{sup:pack:app}

Let $p$ be an odd prime, $E=(\mathbb Z/p)^h$, $h\ge1$,
$J\subset\mathbb F_p E$ the augmentation ideal, and
$X$ a connected nonempty finite free $E$-CW complex.
Suppose its first positive mod-$p$ cohomology group $V$
occurs in odd degree $m$ and generates the cohomology
algebra $M$. Put $M_i=H^{im}(X;\mathbb F_p)$ and let $s$
be the greatest occupied length. Assume $J^p V=0$.

\begin{theorem}\label{sup:pack:main}
For $K\ge2$ an integer put $C_K=8K(2K+1)8^K$. Suppose
\[
              1\le h\le Kp,\qquad
              p>2\left((2K-1)C_K\right)^{2^{K-1}} .
\]
Then $\dim M\ge2^h$ if $m>1$. For $m=1$ the same bound
holds if the ordinary mod-$p$ Bockstein into $M_s$ has rank less than $41p/95$.
With the same assumptions on $X,V,J$ and, for $m=1$,
the Bockstein, we can replace the two numerical conditions
on $h,p$ involving $K$ by the following range. For
$D=\log_2\log_2 p\ge6$ the conclusions hold throughout
\[
                      1\le h\le p(D-\log_2 D-2).
\]
In particular, for each $0<\epsilon<1$ they hold for all
sufficiently large primes and $1\le h\le(1-\epsilon)pD$.
\end{theorem}

\begin{proof}
Assume a deficit $\dim M<2^h$. Write $P=p-1$.
By Lemma~\ref{lt2p:transfer:cost} one has $s\le h-1$ and $sp\ge hP$,
so $1\le j_0=h-s\le K$ and $h\ge p j_0$.
In particular $s-1>K$ as $p>2K+1$. Set
\[
        B=M_s,\qquad
        Q=M_{s-1}/\{w:Vw=0\},\qquad
        L=sp-hP=h-(h-s)p\le (K-1)p.
\]
If $j_0<K$ put $b=\max(\ell(B),\ell(Q))$.
If $j_0=K$ then $L=0$ and we take just $b=\ell(B)$.

\paragraph{The same weight bound in both lengths.}
Filter $M$ decreasingly by total input radical order, using
in $G_i M$ the span of products of letters in $J^{a_j}V$
with $\sum_j a_j\ge i$. As in the proof of Theorem~\ref{gt2p:away:main},
\[
                   G_{i+L}B\subseteq J^i B \subseteq G_i B .
\]
Indeed each letter has a representative of weight at most
$p-a_j$, so an input order of at least $i+L$ gives weight
at most $hP-i$ on the product. In a free module this gives
membership in $J^i$ by complementary monomials. Use the
equivariant projection onto a free cochain complex truncated
at the last degree by splitting contractible pairs, then
the top cohomology quotient. The other inclusion follows
by expanding the diagonal action.

Hence $G_{L+b}B=0$. Also $G_{L+b}Q=0$ in the quotient
filtration, since any product in this level in $M_{s-1}$
is killed by every further letter. For $Q$ first
quotient $M$ by the kernel used in its definition,
concentrated in length $s-1$. This is a stable ideal since
the generators kill it. As $s-1>1$ the space of generators
is unchanged. Each of the two algebras has dimension
strictly less than $2^h$ and is a quotient of the exterior
algebra by odd generation.

\paragraph{Short actions.}
Apply Theorem~\ref{sup:match:bound} with $n=s$, $j=j_0$ and
$A=L+b$ for $B$. If $j_0<K$, apply it also with
$n=s-1$ and $j=j_0+1$ for $Q$ in the quotient algebra.
Thus in both cases
\[
            b\le C_K(L+b)^{1-2^{-(K-1)}}.
\]
If $b\ge p/2$, then $L+b\le(2K-1)b$, so
\[
               p/2\le b\le
                  \left((2K-1)C_K\right)^{2^{K-1}},
\]
a contradiction. Thus $2b\le p-1$.
For $j_0<K$ the product map
$V\to\operatorname{Hom}(Q,B)$ is equivariant,
and the target is killed by $J^{2b-1}$ by the dual and
diagonal actions. For $j_0=K$, instead use
$G_P B\subseteq G_b B=0$ since $L=0$.
Consequently
\[
                 (J^P V)M_{s-1}=0,\qquad J^{p-2} B=0.
\]

Write $f$ for the first connecting class of the cochains
as in Subsection~\ref{lt2p:transfer:sec}. By
Lemmas~\ref{lt2p:image:line} and \ref{lt2p:change:class} some $v\in J^P V$ has
$f(v)\ne0$, yet $f(v)\otimes 1_B=0$.
If $m>1$, the two adjacent degrees to the top vanish.
Thus $B$ has a free coefficient lift modulo $p^2$
as in the proof of Theorem~\ref{gt2p:away:main}. The short blocks imply
$JB=0$ by Lemma~\ref{gt2p:lift:short}. A trivial line in $B$
now contradicts the tensor equality.

If $m=1$, the class $f(v)$ is alternating by the
weight-$P$ linear cocycle equation as in
the proof of Theorem~\ref{bck:beyond:main}, which uses only $J^p V=0$
and the first group. Restrict to a pair of group generators
detecting it. On this pair each nonzero summand of $B$ has
dimension divisible by $p$, by projection and trace.
Thus $\dim B\ge p$ and Theorem~\ref{bck:pair:bound} gives
$\dim JB\ge(41/95)\dim B$ since $p>9$.
By Lemma~\ref{bck:beyond:lift} the last Bockstein image contains
$JB$, again a contradiction.

Finally for $D\ge6$ put $K=\lfloor D-\log_2 D-1\rfloor$.
Then $K\ge2$, $K\ge D-\log_2D-2$ and
\[
  \log_2((2K-1)C_K)<3K+3\log_2 K+5\le 3D+2,\qquad
  2^{K-1}\le(\log_2 p)/(4D).
\]
Thus the binary logarithm of the prime threshold is
less than $1+(3D+2)(\log_2 p)/(4D)<\log_2 p$,
as required. The asymptotic statement follows since
$(\log_2D+2)/D$ tends to zero.
\end{proof}

\section{The action on top cohomology and cyclic blocks}\label{sec:ind}
\subsection{Individual directions in the top action}\label{ind:single:sec}

\begin{lemma}\label{ind:single:block}
Let $X,Y$ be commuting operators on a finite-dimensional
space $T$ over any field, with $Y$ nilpotent. Unless there is a nonzero
common direct summand on which $Y$ has one Jordan block
and $X$ is zero, we have
\[
                        \dim\ker Y\le 2\operatorname{rank}X .
\]
\end{lemma}
\begin{proof}
Write $K_i=\ker Y^i$ and
$D_i=K_i/(K_{i-1}+Y K_{i+1})$ for $i\ge1$.
Use $K_i',D_i'$ for the same spaces on the linear dual
with the transposed operators. The pairing
\[
                 (v,\varphi)\longmapsto\varphi(Y^{i-1}v)
\]
identifies $D_i'$ with the dual of $D_i$. Indeed on a
Jordan basis it pairs just the starting vectors of blocks
of length exactly $i$ with the corresponding terminal
coordinate functionals.

Let $U_i\subseteq D_i$ be the image of $K_i\cap\ker X$.
Its codimension is at most
\[
                \dim XK_i-\dim XK_{i-1}
\]
by the map $X$ on $K_i$. Define $U_i'$ in the same way
on the dual. If these subspaces pair nontrivially, take
representatives $v,\varphi$ pairing to one. The span of
$v,Yv,\ldots,Y^{i-1}v$ is killed by $X$. The functionals
$\varphi,\varphi Y,\ldots,\varphi Y^{i-1}$ vanish on $XT$
and pair perfectly with this span by the antidiagonal
ones and the zeros beyond them. Their common kernel is
a complement stable under both operators, giving the
excluded summand.

Thus the multiplicity $\dim D_i$ of each length is at
most the sum of the two codimensions. Sum over all lengths.
Each side contributes at most $\operatorname{rank}X$
by telescoping, and the total multiplicity is $\dim\ker Y$.
\end{proof}

Assume the standing topological hypotheses and a deficit.
For $a\in J^P V$ write $f(a)\in\Lambda^2 F$ for the
first connecting class as in Theorem~\ref{bck:rows:main}.
Set $\mathcal A=f(J^P V)$. Call $x,y\in J$ a detected
pair when some $\omega\in\mathcal A$ is nonzero on their
linear parts in $J/J^2$. For a pair of operators a common
direct summand means a subspace with a complement such that
both spaces are stable under both operators.

\begin{theorem}\label{ind:single:action}
Let $T$ be any nonzero $R$-module direct summand of $B$.
Let $x,y\in J$ have linear parts $u,v$ such that
$\omega(u,v)\ne0$ for some $\omega\in\mathcal A$.
Write $N=\dim T$ and $r_x,r_y$ for the ranks of $x,y$
on $T$. Then
\[
                  2r_x+r_y\ge N,\qquad r_x+2r_y\ge N .
\]
Every nonzero direct summand for this pair has dimension
divisible by $p$. The rank bounds apply to each such
summand as well. At $s=h-1$, the pair acts indecomposably
on $B$ and each rank is at least
\[
            \frac{p^2}{2\big(p+2(p+L+a+1)\big)},\qquad
            a=\max\{i\in\mathbb Z_{\ge0}:i(i+1)/2\le p+L\}.
\]
\end{theorem}

\begin{proof}
We first pass from an actual pair to arbitrary lifts.
In coordinates $x_i=g_i-1$ write $D_i H=g_iHg_i^{-1}-H$.
The adjacent identity as in the proof of Theorem~\ref{bck:rows:main}
gives
\[
                  D_i H_j-D_j H_i=\omega_{ij}1_T
\]
for the coefficients of $\omega$, by scalar extension
and projection to $T$. The $H_i$ are endomorphisms of $T$.

In the commutative algebra generated by left and right
composition by $R$ on $\operatorname{End}_k T$, telescope
the left and right evaluations of a polynomial for $x$.
This gives
\[
                   [x,-]=\sum_i A_iD_i
\]
where $A_i$ has residue $u_i$. In fact for a linear
variable the coefficient is right composition by $g_i$,
and terms of order at least two contribute only to the
ideal generated by left and right $J$ actions. This ideal
is nilpotent and has scalar quotient. Write $C_i$ for
the analogous coefficients for $y$. By commutation of all
these operators and the preceding equations,
\[
  [x,\sum_j C_j H_j]-[y,\sum_i A_i H_i]
         =\sum_{i,j}\omega_{ij} A_i C_j(1_T).
\]
The right side is the action of a unit of $R$ with
nonzero residue $\omega(u,v)$. Multiply on the right
by its inverse, which commutes with $x,y$. Thus
\[
                     [x,H]-[y,K]=1_T
\]
for suitable endomorphisms $H,K$. Projecting to any
common direct summand and taking the trace proves the
divisibility, and preserves this identity on the summand.
As $J^{p-2}T=0$ by Theorem~\ref{bck:beyond:main}, a single
Jordan block for either variable would have length below
$p$. Applying Lemma~\ref{ind:single:block} in both orders
therefore gives the two rank bounds.

At $s=h-1$ one has $\dim B=p$, so the pair acts
indecomposably even after extension of scalars. From
the proof of Theorem~\ref{bck:beyond:main} and Theorem~\ref{lt2p:support:main},
$B^*$ embeds in a module $U$ with
$\sigma(U/kw)\le p+L$ for an invariant line $kw$, where
$\sigma$ sums positive radical dimensions. Moreover
$J^{a+2} U=0$, whence $\sigma(U)\le p+L+a+1$.
The ranks of powers of $y$ on $B$ are the same as
the ranks of the corresponding powers of its involute on
$B^*$, for the involution $g\mapsto g^{-1}$. For block
lengths $b_i$ of $y$ it follows that
\[
             \sum_i\binom{b_i}{2}=\sum_{t>0}\dim y^t B
                    \le \sigma(B^*)\le p+L+a+1 .
\]
Cauchy--Schwarz and $\sum b_i=p$ give at least
$p^2/(p+2(p+L+a+1))$ blocks. Apply Lemma~\ref{ind:single:block}
again and interchange the two operators for the other bound.
\end{proof}

\subsection{Products on a detected plane}\label{ind:square:sec}

\begin{lemma}\label{ind:square:linear}
Let $X,Y$ be commuting endomorphisms of an odd-dimensional
space $T$ of dimension at least three over a field.
Suppose $T$ is indecomposable for this pair and
$X^2=XY=Y^2=0$. Then the product of any two nilpotent
endomorphisms of $T$ commuting with both $X$ and $Y$ is zero.
\end{lemma}
\begin{proof}
Set $W=XT+YT$ and let $C$ be the common kernel.
We have $W\subseteq C$. Any vector of $C$ outside $W$ would
give a split line by a functional vanishing on $W$,
so $W=C$. The two maps from $G=T/W$ to $W$ thus have
trivial joint kernel and their images span $W$.
Write $a=\dim G$ and $b=\dim W$. Passing to the transposed
pair interchanges $a,b$, preserves indecomposability and
reverses products, so we may suppose $a>b$.

Consider strings in $G$ as in the proof of Theorem~\ref{bck:pair:bound},
\[
 Xv_0=Yv_i=0,\qquad Xv_j=Yv_{j-1}=w_j
                       \quad (1\le j\le i).
\]
There is a nonzero string for $i=b$, since
$(b+1)a-(b+2)b\ge1$. Choose $i$ least with a nonzero
string. It is positive. The pairing with lists
$\phi_j\in W^*$ satisfying
$\phi_j X=\phi_{j+1}Y$ for $1\le j<i$, by evaluation
$\phi_1(w_1)$, has zero left kernel. Indeed that kernel
consists of sums of padded shorter strings by the
transpose calculation in the cited proof, valid for every
$i$. Hence there is a pair of value one. The retraction
in that proof applies since $C=W$ and $XW+YW=0$.
It splits off the span of the $w_j$ and the lifts of the
$v_j$. Thus by indecomposability the $v_j$ form a basis of
$G$ and the $w_j$ form a basis of $W$.

The space of strings of this minimal length is a line.
In fact $Xv_j=w_j$ for $j>0$ and $Yv_j=w_{j+1}$ for $j<i$.
A string starts with a multiple of $v_0$, and if its first
entry vanishes then the remaining entries form a shorter
string. An endomorphism commuting with the pair preserves
$W$ and carries strings in $G$ to strings. A nilpotent one
acts by zero on the line and therefore on $G$, since the
entries span $G$. It also kills $W$ since its image in
$T$ lies in $W$ and it commutes with $X,Y$. This gives
the assertion.
\end{proof}

\begin{corollary}\label{ind:square:top}
Use the notation and hypotheses of Theorem~\ref{ind:single:action}.
Suppose $\dim T=p$, in particular when $s=h-1$.
For every detected pair $x,y$ as there,
\[
                      (x^2,xy,y^2)T\ne0 .
\]
In particular let $R_T$ be the image algebra on $T$ and let
$\mathfrak n$ be its radical. Any subspace
$Q\subseteq\mathfrak n$ with $Q^2=0$ has codimension at least
$\tfrac12\operatorname{rank}\omega$ in $\mathfrak n$ for
every $\omega\in\mathcal A$.
\end{corollary}
\begin{proof}
The pair acts indecomposably by divisibility in
Theorem~\ref{ind:single:action}. If the indicated products
were zero, Lemma~\ref{ind:square:linear} applied to the images
of elements of $J$ would give $J^2 T=0$. For completeness,
the exclusion of such a summand holds over $k$ as well.
The coboundary equations of Theorem~\ref{ind:single:action}
on $T$ give the block commutators of
the proof of Theorem~\ref{bck:rows:main} for any nonzero $\omega$.
One pair with commutator the identity acts irreducibly in
dimension $p$ by trace. Operators from its orthogonal
complement are scalar by this irreducibility and zero by
their off-diagonal block form. The span of the original
group differences then has dimension at most two.
On the other hand the support of $\mathcal A$ has dimension
at least $p$ by Theorem~\ref{bck:rows:main} and scalar extension.
Any element of $J$ killing $T$ has linear part annihilating
this support by the commutator equation of
Theorem~\ref{ind:single:action}, since an identity commutator
with a single short nilpotent operator is impossible by
trace on one Jordan block. Thus the span has dimension
at least $p$, a contradiction.

Finally the preimage of $Q$ in $J$ maps into an isotropic
subspace for each $\omega$ on $J/J^2$, by the first
assertion. Its image has codimension at most
$\operatorname{codim}_{\mathfrak n} Q$. Quotienting by the
radical of the alternating form gives the asserted bound.
\end{proof}

\subsection{A contraction bound from one block}\label{ind:block:sec}

Use the hypotheses and notation of Theorem~\ref{ind:single:action}.
Suppose $\dim T=p$. For $u\in J/J^2$ define
\[
        \rho(u)=\dim\langle\omega(u,-):\omega\in\mathcal A\rangle .
\]
\begin{theorem}\label{ind:block:main}
For every $x\in J$ with linear part $u$, if the longest
Jordan block of $x$ on $T$ has length $d$, then
\[
                            \rho(u)\le p-d .
\]
In particular, at either length $s$, no line in $F$ over
the algebraic closure divides all the forms in $\mathcal A$
when such a summand $T$ exists.
\end{theorem}

\begin{proof}
Write $R_T$ for the image of $R$ on $T$.
Choose $v\in T$ and $\varphi\in T^*$ with
$\varphi(x^{d-1}v)=1$. Write $A=R_T v$, $C=\varphi R_T$,
where the action on functionals here is by composition.
Denote the dimensions by $a,c$, and the rank of the
evaluation pairing between $C$ and $A$ by $q$.
We have $q\ge a+c-p$ since the annihilator of $A$ in
$T^*$ has dimension $p-a$.

The joint map
\[
                R_T\longrightarrow A\oplus C,\qquad
                   b\longmapsto (bv,\varphi b)
\]
has rank at most $a+c-q$. Indeed, fixing the first entry
fixes the restriction of the second to $A$ by
$(\varphi b)(b'v)=\varphi(b'bv)$ for all $b'\in R_T$.
Thus the joint map has rank at most $p$.
The subspace coming from $k[x]$ has dimension $d$,
as is already witnessed by its first entry.
Consequently the subspace $H\subseteq J$ of $y$ such that
\[
                 yv=P(x)v,\qquad
                 \varphi y=\varphi P(x)
\]
for a common polynomial $P$ has codimension at most $p-d$
in $J$. We used the joint map modulo the image of $k[x]$,
then restricted along $J\to R_T$.

For $y\in H$, the span of $v,xv,\ldots,x^{d-1}v$ is a
common direct summand for $x,y$. It is stable under both,
and the joint kernel of $\varphi,\varphi x,\ldots,\varphi x^{d-1}$
is a stable complement since the two lists pair perfectly,
with ones on the antidiagonal and zeros beyond it.
As $1\le d<p$ by Theorem~\ref{bck:beyond:main}, the divisibility
of Theorem~\ref{ind:single:action} shows that every
$\omega(u,-)$ vanishes on the linear parts of $H$.
Their common kernel therefore has codimension at most
$p-d$, proving the inequality.

Suppose now $\mathcal A\subseteq e\wedge F$ with $e\ne0$,
writing $F$ for the extended character space.
Choose $u$ with $e(u)=1$. Contraction with $u$ maps
$e\wedge F$ injectively to $\ker(u:F\to k)$.
The support of $\mathcal A$ is the span of $e$ and these
contractions. Hence $\rho(u)\ge p-1$ by Theorem~\ref{bck:rows:main}.
For a lift $x$ of $u$, the action on $T$ must be nonzero
by Theorem~\ref{ind:single:action}, since otherwise any
detected pair using $x$ would consist of a single
nilpotent action with all blocks shorter than $p$.
Thus $d\ge2$, a contradiction.
\end{proof}

\begin{corollary}\label{ind:block:rank}
When $\dim T=p$, some member of $\mathcal A$ has rank
at least four, including when $s=h-1$.
\end{corollary}
\begin{proof}
Otherwise all nonzero members are decomposable.
Their planes meet pairwise by the rank of a sum on
disjoint planes. By the elementary plane argument in
the proof of Theorem~\ref{bck:rows:main} these planes lie in one
three-space or share a line. The support bound excludes
the first alternative and Theorem~\ref{ind:block:main}
excludes the second.
\end{proof}

\subsection{The square of the action radical}\label{ind:sqline:sec}

\begin{corollary}\label{ind:sqline:main}
Under the hypotheses of Theorem~\ref{ind:single:action} suppose
$\dim T=p$. For the image algebra $R_T$ on $T$ with radical
$\mathfrak n$, one has
\[
                             \dim\mathfrak n^2\ge 2 .
\]
\end{corollary}
\begin{proof}
By Corollary~\ref{ind:square:top} the square is nonzero.
Suppose it is a line. Nilpotence then gives $\mathfrak n^3=0$,
so multiplication defines a nonzero symmetric form $q$
on $H=\mathfrak n/\mathfrak n^2$ with values in $k$,
after identifying the line with $k$.

Every $\omega\in\mathcal A$ descends to $H$. Indeed,
if $u$ belongs to the kernel of $J/J^2\to H$, choose
a lift in $J$ killing $T$ by subtracting an element of
$J^2$ with the same image in $R_T$. No pair using that
lift can be detected by Theorem~\ref{ind:single:action}, since
one Jordan block of the other operator would give a
summand of dimension strictly between zero and $p$.
The descended form has the original rank since the map
to $H$ is onto. By Corollary~\ref{ind:square:top} it vanishes
on any $u,v$ with
\[
                       q(u,u)=q(u,v)=q(v,v)=0 ,
\]
since any two lifts then have all three products zero
on $T$.

If $q$ has rank one, every descended alternating form
vanishes on the radical hyperplane, hence has rank at
most two. Otherwise choose a basis of $H$ in which the
first $r\ge2$ vectors are orthonormal for $q$ and the
others span its radical. The isotropic vectors span $H$:
in the first $r$ directions use $e_i\pm t e_j$ for $i\ne j$
and $t^2=-1$ over the algebraic closure. Therefore the
radical of $q$ lies in the radical of every descended
alternating form. If $r\le3$ this again gives rank at
most two.

Finally for $r\ge4$ and distinct $i,j\le r$, take two
other distinct indices $a,b\le r$. The four choices
$e_i\pm t e_a$, $e_j\pm t e_b$ give orthogonal isotropic
pairs. Summing the four zero evaluations of $\omega$
gives $4\omega(e_i,e_j)=0$. Thus all the forms vanish.
Every case contradicts Corollary~\ref{ind:block:rank}.
\end{proof}

\subsection{Several symmetric forms}\label{ind:several:sec}

Let $k$ be an algebraic closure of a finite field of odd
characteristic. All vector spaces in this section are finite
dimensional over $k$.

\begin{lemma}\label{ind:several:quad}
Let $\mathcal Q$ be an $e$-dimensional space of symmetric
bilinear forms on $V$. Consider the alternating forms $\eta$
on $V$ such that
\[
  \eta(u,v)=0\quad\text{whenever}\quad
  Q(u,u)=Q(u,v)=Q(v,v)=0\quad(Q\in\mathcal Q).
\]
All these alternating forms vanish on a common subspace
$U\times U$ with $\operatorname{codim}_V U\le e(e+1)$.
If $e>0$ and every nonzero member of $\mathcal Q$ has rank
greater than $4e$, then all the alternating forms are zero.
\end{lemma}

\begin{proof}
We first show that the common isotropic vectors for a
family of $e$ symmetric forms of minimum nonzero combination
rank at least $2e+1$ span the ambient space, assuming the
forms are linearly independent. This is immediate for $e=0$.
Otherwise, if these vectors lie in a hyperplane, choose
a finite subfield of cardinality $q$ defining the forms
and the hyperplane in fixed coordinates. We can make $q$
arbitrarily large.

For a nontrivial complex additive character $\psi$ of that field
and a symmetric form $Q$ of rank $r$, the absolute value
of the average of $\psi(Q(v,v))$ is $q^{-r/2}$. Indeed,
in its squared absolute value substitute $v=w+z$ for the
first variable. Averaging over $w$ gives zero unless
$Q(-,z)=0$, when it gives one. Here a nonconstant
additive character has sum zero by translation, and
two is invertible. Thus averaging over all linear
combinations of the forms shows that the fraction of
common zeros in the ambient space is at least
\[
                    q^{-e}(1-q^{-1/2}).
\]
In the hyperplane every nonzero combination has rank
at least $2e-1$, as restriction drops rank by at most two.
The same calculation gives an upper bound of
$q^{-e}(1+q^{1/2})$ for the fraction of zeros within
the hyperplane. This contradicts containment for large
$q$, since the hyperplane has only $1/q$ of the points.

Now assume minimum rank greater than $4e$, with $e>0$.
For every $v$ the subspace
$W_v=\{u:Q(u,v)=0\ \forall Q\in\mathcal Q\}$
has codimension at most $e$. All nonzero combinations
still have rank at least $2e+1$ there.
If $v$ is common isotropic, the spanning result on $W_v$
gives $\eta(W_v,v)=0$. For arbitrary $v$ and each common
isotropic $u$ in $W_v$, the preceding conclusion applies
to $u$ since $v\in W_u$. Spanning once more gives
$\eta(W_v,v)=0$ for every $v$.

Fix a basis $Q_1,\ldots,Q_e$. It follows that
$\eta(-,v)$ lies in the span of the $Q_i(-,v)$ for every $v$.
For general $v,w$ the $2e$ columns $Q_i(-,v),Q_i(-,w)$
are independent. Indeed over a sufficiently large finite
field of definition, for any nonzero coefficient vector
in $2e$ entries the map from $(v,w)$ to the corresponding
column combination has rank greater than $4e$ by varying
one of $v,w$ alone. The union of all these kernels has
fraction at most $q^{2e}q^{-4e-1}<1$. A nonzero minor
therefore gives the required nonempty open set.
Fix $v$ admitting such a $w$. Comparing the expressions
for $\eta$ at $v,w,v+w$ forces identical coefficients
for $v$ and every $w$ in this open fiber by independence.
Consequently $\eta$ is a fixed linear combination of the
$Q_i$ by linearity and density. As it is alternating,
it vanishes.

For the general result use induction from $e=0$, which
is immediate. Unless the preceding case applies, some
nonzero $Q$ has rank $r\le4e$. It vanishes identically
on a subspace of codimension $\lceil r/2\rceil\le2e$,
by pairing successive orthonormal basis vectors over $k$
and including the radical. Restricting to this subspace
leaves at most $e-1$ independent symmetric forms.
The hypothesis persists there, so the total codimension
required is at most $2e+(e-1)e=e(e+1)$.
\end{proof}

\begin{corollary}\label{ind:several:main}
In Corollary~\ref{ind:square:top} put $e=\dim \mathfrak n^2$.
There is a subspace of $J/J^2$ of codimension at most
$e(e+1)$ on which all forms of $\mathcal A$ vanish
on all pairs of vectors. In particular each has rank at most $2e(e+1)$.
Moreover there exists a nonzero scalar component of multiplication
$\mathfrak n\times\mathfrak n\to\mathfrak n^2$ of rank
at most $4e$.
\end{corollary}
\begin{proof}
Use the symmetric forms on $J$ obtained by evaluating
$xy$ on $T$ and taking all linear functionals on
$\mathfrak n^2$. These have span of dimension $e$ since
products span $\mathfrak n^2$. By Corollary~\ref{ind:square:top}
the pullbacks of the alternating forms satisfy the
hypothesis of Lemma~\ref{ind:several:quad}. Project the
resulting subspace to $J/J^2$. Its codimension cannot
increase, and an alternating form vanishing on pairs from
a codimension-$c$ subspace has rank at most $2c$.
As some alternating form is nonzero and $e>0$, the
high-rank alternative of the lemma is impossible.
Ranks of the symmetric forms are unchanged under
pullback from $\mathfrak n$ along the surjection $J\to\mathfrak n$.
\end{proof}

\subsection{Transfer in logarithmic coordinates}\label{ind:log:sec}

Assume the standing topological hypotheses and a deficit.
Keep $k=\overline{\mathbb F}_p$, $P=p-1$, $R=kE$ with
augmentation ideal $J$, $V=H^1(X;k)$, and $B=H^s(X;k)$
in the highest occupied degree $s$. Put $D=J/J^2$,
so $F=D^*$ is the space of characters with coefficients
extended to $k$. Fix a group basis. Lift the corresponding
basis of $D$ to $J$ by
\[
                  g_i-1\bmod J^2\longmapsto
            \sum_{j=1}^{P}(-1)^{j-1}(g_i-1)^j/j ,
\]
and extend this section $k$-linearly. For $H\subseteq D$
of codimension $t=0$ or $1$, denote by $I_H\subseteq R$
the ideal generated by its lifted elements. For the first
connecting class $f$ as in Theorem~\ref{bck:rows:main}, consider
\[
  \mathcal A_H=\{f(a)|_{H\times H}:a\in I_H^P V\}
                       \ \subseteq\Lambda^2 H^* .
\]
Let $d_H$ be its support dimension, the dimension of the
span of all contractions by vectors of $H$. For a module
$M$ put $\sigma_H(M)=\sum_{i\ge1}\dim I_H^i M$.
These definitions use the fixed section. No subgroup
underlying $H$ is needed.

\begin{theorem}\label{ind:log:main}
If $s=h-2$, then $d_H\ge(2-t)p$.
If $s=h-1$, let $U=V/\{v:vH^{s-1}(X;k)=0\}$, with
$B^*\subseteq U$ as in Theorem~\ref{lt2p:support:main}. For any
nonzero invariant $w\in B^*$ we have
\[
             d_H\ge(1-t)p+\sigma_H(U/kw)
                    \ge (1-t)p+\lceil41p/95\rceil-1 .
\]
\end{theorem}

\begin{proof}
For $s=h-2$ put $l=0$ and choose a product of $s$ letters
with nonzero transfer to the full quotient, possible by
Lemma~\ref{lt2p:transfer:cost} and generation. For $s=h-1$ take
$l=\sigma_H(U/kw)$. As in the proof of Theorem~\ref{lt2p:support:main},
the functional $w$ evaluates products by a volume form
on $U/kw$. Choose a basis of that space adapted to the
powers of $I_H$ and lift each vector of order $b_i$ to
$I_H^{b_i}V$. Thus we have a word whose total input
order is $l$. It pairs nontrivially with $w$, so survives
in $B/JB$ and hence has nonzero transfer. In both cases
$l\le sp-hP$ by Lemma~\ref{lt2p:transfer:cost}.

In the longer case some form in $\mathcal A$ restricts
nontrivially to $H$, by Corollary~\ref{ind:block:rank} since
$\dim B=p$ and $t\le1$. This assertion uses all of
$J^P V$, before any restriction on the inputs.
Take a detected pair in $H$ and its two lifts. By
Theorem~\ref{ind:single:action} the pair acts indecomposably
on $B$. The transposed pair on $B^*$ is indecomposable
as well, and the module action there only changes the
signs since inversion negates each logarithm.
Thus Theorem~\ref{bck:pair:bound} gives
$\dim I_H B^*\ge\lceil41p/95\rceil$. Projecting to $U/kw$
costs at most one dimension. This proves the lower bound
on $l$.

\paragraph{Coordinates and the top weight.}
Choose linear coordinates with the first $t$ directions
complementary to $H$, and choose a basis within $H$
dual to a basis of $H^*$ starting with a basis of the support of
$\mathcal A_H$. Use their logarithmic lifts $x_i$
as truncated polynomial variables in $R$. This works
since their linear parts form a basis and $x_i^p=0$.
For these same coordinates use the cyclic tensor resolution
as in \cite[Theorem~5.7, proof]{Goel26d}.
In the mixed degree-two positions the entries of the
class $f(a)$ are its alternating coefficients in the
new linear basis. Indeed write $x_i=\sum_r A_{ri} y_r$
in the original variables $y_r=g_r-1$. In the free
tensor resolution send the new degree-one generators
to $\sum_r A_{ri} b_r$ in the old basis $b_r$.
On a mixed degree-two generator take the exterior
product of the two images. This gives the required
boundary by the Koszul differential. Extend to the
periodic generators and higher degrees by exactness.
With trivial coefficients this applies the alternating
minors of the residue matrix on mixed positions, as
asserted. Dually one can use the injective resolution,
with the same common normalization of socle generators.

Represent ordinary letters by the paired cocycles of
\cite[Lemma~5.3, proof]{Goel26d}, of weight at most $p$.
Here weight at most $b$ means annihilation by $J^{b+1}$.
As in the proof of Theorem~\ref{bck:rows:main}, an operation of degree
$p$ surviving in one slot must use the entire complementary
monomial of a weight-$p$ term. This arises from a linear
Koszul contraction on a weight-$P$ entry of the connecting
cocycle $z(v)$ of the original letter $v$. The weight-$P$
part has no polynomial position, by linear closedness,
and the other norm corrections give no weight-$p$ primitive.

If all $p$ factors of this operation are in $H$, then all
are among the $d_H$ support directions. Indeed the original
complement $M$ of degree $P$ is in $H$. The original
mixed pair cannot use the first index when $t=1$,
since contraction in that first position would add
$x_1$ if its complementary exponent were zero.
Thus the pair itself lies in the support coordinates,
by reading its coefficient at $f(Mv)|_{H\times H}$.
For $i,j$ in these coordinates and $k'$ in the remaining
directions of $H$, the three-index equation gives
\[
  f(x_{k'}u)_{ij}-f(x_i u)_{k'j}+f(x_j u)_{k'i}=0
                   \qquad(u\in I_H^{P-1}V),
\]
since $J^2u=0$ kills the norm terms. The last two
coefficients vanish. Taking $u=(M/x_{k'})v$ if possible
shows that $M$ uses only the support directions.
The contraction adds one of $x_i,x_j$, proving the claim.

\paragraph{The diagonal norm.}
Express the chosen letters as sums of monomials of degree
$b_i$ in the $H$ variables applied to arbitrary inputs,
with $b_i=0$ in the shorter case. Use these operations
on the paired representatives themselves.
The norm in $R$ is a nonzero multiple of $\prod_i x_i^P$,
since both span its socle. In the diagonal on the tensor
of $s$ slots each $x_i$ gives the sum of its copies
modulo total degree at least $p$. Indeed in degrees
below $p$ the logarithm of a product of commuting units
of constant term one is the sum of the logarithms,
by reducing the characteristic-zero identity in these
degrees. The identity persists under our linear change.
Compare the logarithmic coordinates of
\cite[Section 15.1]{PW5}.

Since transfer is nonzero, some monomial assignment of
the norm with the $l$ extra operations survives, by the
equivariant product calculation of
\cite[Theorem~5.7, proof]{Goel26d}. Each slot receives at most
$p$ factors. A nonlinear choice in the diagonal would
require at least $hP+l+P$ factors. But $sp-hP-l$ is
$L$ in the shorter case or $p+L-l$ in the longer case,
both strictly less than $P$ by the bound on $l$ and
$1\le L\le(p-13)/21$, $p\ge37$. Thus only linear choices
contribute.

At least $(h-s)P+l$ slots receive exactly $p$ factors,
since the total degree is $hP+l$.
At most $tP$ of them receive a direction outside $H$.
All remaining full slots use only the support directions,
of which the norm supplies $d_H P$ factors. Therefore
\[
                   p\big((h-s-t)P+l\big)\le d_H P+l ,
\]
or $d_H\ge (h-s-t)p+l$, as required.
\end{proof}

\begin{corollary}\label{ind:log:test}
Under the standing topological hypotheses, if the image
of $J$ in $\operatorname{End}_k B$ has dimension at most
$p+\lceil41p/95\rceil$, then the total mod-$p$ Betti
number is at least $2^h$.
\end{corollary}
\begin{proof}
Suppose a deficit. The radical $\mathfrak n$ of the image
algebra is the image of $J$. By Theorem~\ref{bck:rows:main}
its dimension modulo its square is at least $d_D$, by
applying that theorem to the entire module over the prime
field and then extending scalars. If $s=h-2$, then
$d_D\ge2p$ by Theorem~\ref{ind:log:main}, already too large.
If $s=h-1$, the same theorem gives
$d_D\ge p+\lceil41p/95\rceil-1$. Here $\dim B=p$
by Theorem~\ref{bck:beyond:main}, so Corollary~\ref{ind:sqline:main}
gives $\dim\mathfrak n^2\ge2$. This too contradicts the
dimension hypothesis.
\end{proof}

\subsection{An equivariant factorization of the top action}\label{ind:factor:sec}

For the following theorem let $p$ be any odd prime, $E$ an elementary abelian $p$-group,
$R=\mathbb F_p E$ and $J$ its augmentation ideal. Write
$\beta$ for the ordinary mod-$p$ Bockstein from the coefficient
sequence for $\mathbb Z/p^2$.

\begin{theorem}\label{ind:factor:main}
Let $B=H^s(X;\mathbb F_p)$ be the last nonzero group of a
nonempty finite free $E$-CW complex $X$, with $s\ge1$,
and set $W=H^{s-1}(X;\mathbb F_p)$. Suppose
\[
                   J^b B=J^w W=0,\qquad
                   2b\le p,\qquad b+w\le p
\]
for positive integers $b,w$. For each $g\in E$ there is
an $R$-map $S_g:B\to W$ satisfying
\[
             \beta S_g=\log(g)|_B,\qquad
             \log(g)=\sum_{j=1}^{p-1}\frac{(-1)^{j-1}}{j}(g-1)^j.
\]
In particular every action operator from $J$ factors through
$\beta:W\to B$ by an $R$-map.
\end{theorem}

\begin{proof}
Use the cellular cochains $\widetilde C$ with coefficients
in $\mathbb Z/p^2$, with differential $d$, and write $C$ for
their reduction. We can take both complexes zero above $s$.
Indeed in the highest degree above $s$ the differential
onto the top term is surjective modulo $p$, hence surjective.
It splits over the group ring as the target is free.
Delete this contractible pair and repeat, using that the
remaining terms are projective. These deletions respect
reduction and the coefficient sequence.

For modules of radical lengths at most $b$ and $w$,
the conjugation action on the Hom space is killed by
$J^{b+w-1}$, by the dual and diagonal tensor actions.
In particular the cyclic norm $N_g=\sum_{i=0}^{p-1}g^i$
kills both $\operatorname{Hom}(B,W)$ and
$\operatorname{End}(B)$ with these actions. Here and
below Hom without a subscript is taken over the field.

Choose a linear section $c:B\to C^s$ of the cohomology
quotient and a linear $H:B\to C^{s-1}$ with
\[
                     dH=gc-cg .
\]
Then $D=\sum_{i=0}^{p-1}g^{p-1-i}H g^i$ has $dD=0$
by telescoping. Its class $[D]:B\to W$ is independent
of $H$, since a difference gives $g^{-1}$ times the norm
of the corresponding class in $\operatorname{Hom}(B,W)$.
Changing $c$ by $dA$ allows changing $H$ by $gA-Ag$,
which adds zero by telescoping. This proves independence
of both choices. Conjugating both by any group element
therefore gives the same class, since $E$ is abelian.
Thus $[D]$ is $R$-linear.

Use a Jordan basis for $g-1$ on $B$. Let $\widetilde B$
be the free $\mathbb Z/p^2$-module on this basis and
$G=1+Z$ with $Z$ the same Jordan matrix of zeros and ones.
In particular $Z^p=0$ over $\mathbb Z/p^2$. Lift $c,H$
to maps from $\widetilde B$ into the corresponding
terms of $\widetilde C$. For some map $A$ one has
\[
              d\widetilde H=g\widetilde c-\widetilde c G+pA .
\]
Using $G$ on the source and the actual group action on
the target, the lift of the sum for $D$ satisfies
\[
 d\widetilde D=\widetilde c(1-G^p)
                +p\sum_{i=0}^{p-1} g^{p-1-i}A G^i .
\]
Divide by $p$, reduce and pass to cohomology. The last
sum gives zero, by the norm on $\operatorname{End}(B)$
applied to the reduction of $A$ followed by projection
to $B$. Here every top cochain is a cocycle. The first
term gives $-\log(g)|_B$ since
$\binom pj/p\equiv(-1)^{j-1}/j$ modulo $p$ for $1\le j<p$.
Thus $S_g=-[D]$ works. Each $g-1$ is a polynomial with
zero constant term in $\log(g)$ on $B$, by inverting
the series modulo degree $p$. Precomposition and addition
give the last assertion.
\end{proof}

\begin{corollary}\label{ind:factor:long}
Return to the standing topological hypotheses, assume a deficit
and suppose $s=h-1$. Put $W=M_{s-1}$. Then the factorization above holds,
also after scalar extension to $k=\overline{\mathbb F}_p$.
The space
\[
             \beta\operatorname{Hom}_{kE}(B,W)
                   \subseteq\operatorname{End}_{kE}(B)
\]
contains the full radical of the action algebra on $B$,
of dimension at least $p+\lceil41p/95\rceil+1$.
\end{corollary}
\begin{proof}
Let $K$ be the kernel of $V\to U$ and $I=(K)$ as in
the proof of Theorem~\ref{bck:beyond:main}. Here $\dim B=p$ and
$\dim U=h$. Put $q=p+L$ and let $a$ be the largest
integer with $a(a+1)/2\le q$. The same proof gives
$J^{a+2}U=0$ and $\dim I<2^q$, since the relations in
$\Lambda U$ for $M/I$ are divisible by a fixed product of
$p$ independent letters. Hence $I_{q+1}=0$ by the
independent divisors containing a kernel letter.
As $s-1=h-2>q$, the group $W$ is a quotient of
$\Lambda^{h-2} U$, dual to $\Lambda^2 U$ after a choice
of invariant volume. Thus $J^{2a+3}W=0$ and
$J^{a+2}B=0$, using the embedding $B^*\subset U$.
These vanishings descend to the prime field. We have
$3a+5\le p$ by $a\le(3/2)\sqrt p$ and $p\ge37$.
Apply Theorem~\ref{ind:factor:main}, then extend scalars.
The dimension bound follows from Corollary~\ref{ind:log:test}.
\end{proof}

\subsection{Long cyclic blocks in degree one}\label{ind:long:sec}

Use the standing topological hypotheses and assume a deficit
with $s=h-1$. Set $T=B^*\subset U$ as in
Theorem~\ref{ind:log:main}. Write $D=J/J^2$, and use $d_D$ from Subsection~\ref{ind:log:sec}.
Let $a$ be the largest integer with
$a(a+1)/2\le p+L$ and put
\[
                    c=a+2,\qquad r=\left\lfloor
                    \frac{p+1-c}{2}\right\rfloor .
\]
Thus $J^c U=0$ and $c\le r$ since $3a+5\le p$.

\begin{theorem}\label{ind:long:count}
In $E$ the span of all $g$ with $(g-1)^r V=0$ has codimension
at least
\[
          d_D-\dim U/(T+JU)
             \ \ge\ \lceil 41p/95\rceil-1-L .
\]
In particular every element outside this span has a block
of size at least $r+1$ on $H^1(X;\mathbb F_p)$.
\end{theorem}

\paragraph{The Bockstein on the quotient.}
Put $K=\ker(V\to U)$ and $I=(K)$. As in
Corollary~\ref{ind:factor:long}, $I_{p+L+1}=0$ and
$(M/I)_2=\Lambda^2 U$. For $v\in K$ and $z\in M_{s-2}$
we have $vz=0$ and $v\beta z=0$, so $(\beta v)z=0$.
If the projection $\alpha\in\Lambda^2 U$ of $\beta v$
were nonzero, one could choose $t\in T$ with
$t\wedge\alpha\ne0$ since $\dim T=p>2$. Multiplying
by a complement and evaluating by $t$ contradicts the
vanishing just proved. Thus $\beta$ induces
\[
                            \delta:U\to\Lambda^2 U .
\]
It extends to a square-zero derivation on $\Lambda U$,
since there are no relations in $M/I$ through degree three
and the square of an odd derivation is a derivation.

\paragraph{A cyclic operation on classes.}
Use ordinary cochains with their equivariant cup product.
Fix $g\in E$, write $g_i$ for its action on $M_i$, and
choose linear cocycle sections $c_i:M_i\to Z^i$.
Choose linear maps $h_i:M_i\to C^{i-1}$ satisfying
\[
                d h_i=g c_i-c_i g_i .
\]
Throughout this construction we work over the prime field.
Use the symbol $\gamma$ for the conjugation action of $g$
on maps and $N=\sum_{j=0}^{p-1}\gamma^j$. Put
\[
       H_i=h_i g_i^{-1},\qquad
       D_i=[N H_i]:M_i\to M_{i-1}.
\]
Indeed $dH_i=(\gamma-1)c_i$. As in
Theorem~\ref{ind:factor:main}, changing choices alters $D_i$
only by a norm in $\operatorname{Hom}(M_i,M_{i-1})$.
We use \emph{modulo norms} to mean modulo the image of
$N$ on the specified space of maps with conjugation action.

The following two identities hold modulo norms on the
respective spaces of maps for $i,j\ge1$.
\begin{align}
 D_{i+j}(uv)&=D_i(u)v+(-1)^i uD_j(v)
       &&\text{on }M_i\otimes M_j,\label{ind:long:prod}\\
 D_2\beta&=-\log(g)|_V &&\text{on } V .\label{ind:long:power}
\end{align}
For the first identity, precompose the sections and
homotopies at $i+j$ with multiplication. As the alternative
section use $c_i c_j$, writing juxtaposition for cup
product on two inputs. The two maps to cocycles differ
by a coboundary, so the same independence modulo norms
applies. A compatible homotopy for this alternative is
\[
                     H_i\,\gamma c_j+(-1)^i c_i H_j .
\]
Indeed its differential is $(\gamma-1)(c_i c_j)$.
Upon summing its translates, write
$\gamma^u c_i=c_i+d\sum_{v<u}\gamma^v H_i$,
with $0\le v<u$, and likewise for $c_j$.
The extra terms, modulo cochain boundaries, are
\[
 (-1)^i\left(\sum_{0\le v\le u<p}d(\gamma^u H_i)\,\gamma^v H_j
        +\sum_{0\le u<v<p} d(\gamma^u H_i)\,\gamma^v H_j\right)
                  =(-1)^i d(N H_i)\,N H_j=0.
\]
This gives \eqref{ind:long:prod}.

For \eqref{ind:long:power} lift $c_1,h_1$ modulo $p^2$ on a
free lift of $V$ with the matrix $G$ lifting $g_1$ as in
Theorem~\ref{ind:factor:main}. We may arrange
$d\widetilde c_1=p c_2\beta$ by changing the lift by a
multiple of $p$, since the original divided differential
represents $\beta$. Here $p$ times a mod-$p$ map denotes
its image in the coefficient sequence. Write
\[
        d\widetilde h_1=g\widetilde c_1-\widetilde c_1 G+pA .
\]
Applying $d$ gives $dA=-d h_2\beta$ modulo $p$, so
$A+h_2\beta$ takes values in cocycles there. Telescope
as in Theorem~\ref{ind:factor:main}. The divided differential of
$\sum_{u=0}^{p-1}g^{p-1-u}\widetilde h_1 G^u$ represents
$\beta D_1=0$ because $\beta$ vanishes on $M_0$.
The term $\widetilde c_1(1-G^p)$ contributes $-\log(g)|_V$.
The sum from $A$ contributes $-D_2\beta$ modulo norms,
since $N((A+h_2\beta)g_1^{-1})$ gives a norm on cohomology.
This proves \eqref{ind:long:power}.

\begin{proof}[Proof of Theorem~\ref{ind:long:count}]
Suppose $(g-1)^r V=0$. A tensor product of cyclic modules
with block lengths bounded by $b_1,\ldots,b_j$ is killed
by $(g-1)^{1+\sum (b_i-1)}$ by the diagonal action.
The same estimate holds with any factors dualized.
Consequently the norm $(\gamma-1)^{p-1}$ is zero on
\[
  V^*,\qquad
  \operatorname{Hom}(V\otimes B,B),\qquad
  \operatorname{Hom}(V\otimes V,U),\qquad
  \operatorname{Hom}(V,U),
\]
as $r+2c\le 2r+c\le p+1$ and $J^c B=0$.
In particular $\lambda_g=D_1$ is independent of choices
and $E$-invariant by conjugating the construction.

Apply \eqref{ind:long:prod} on $V\otimes B$.
Since $M_{s+1}=0$, for every $v\in V$ and $b\in B$ we have
\[
                         vD_s(b)=\lambda_g(v)b .
\]
Hence $\lambda_g$ vanishes on $K$. It also vanishes on
$T\subset U$. Indeed, for $v$ projecting to $0\ne t\in T$,
evaluate by $t$ on a $b$ with $t(b)\ne0$. The left side
pairs to zero because the volume evaluation repeats $t$.
Thus $\lambda_g$ belongs to $(U/(T+JU))^*$.

Now project \eqref{ind:long:prod} on $V\otimes V$ and
\eqref{ind:long:power} on $V$ to $U$. All norm errors vanish
after this projection. Since $M_2$ is generated by products,
the first projected identity says that the projection of
$D_2$ is contraction by $\lambda_g$ on $(M/I)_2=\Lambda^2 U$,
composed with the quotient. The second gives
\[
                       \log(g)|_U=-\iota_{\lambda_g}\delta .
\]
These formulas extend to $k$.

The linear map from $D$ to the radical modulo its square in
the action algebra on $B$ has rank at least $d_D$ by
Theorem~\ref{bck:rows:main}. For each of the indicated $g$,
its image there is represented by $\log(g)|_B$.
This is the negative transpose of the restriction of
$\log(g)|_U$ to $T$ by contragredience. Thus their images
span dimension at most $\dim U/(T+JU)$. This gives the first
bound. For the second use Theorem~\ref{ind:log:main} and
$\dim U/T=p+L$.
\end{proof}

\subsection{Short lifts of the visible generators}\label{ind:visible:sec}

Keep the hypotheses and notation of Theorem~\ref{ind:long:count},
in particular $s=h-1$, $T=B^*\subset U$, $c=a+2$ and
$K=\ker(V\to U)$. Write $\delta:U\to\Lambda^2 U$ for the
induced Bockstein in Subsection~\ref{ind:long:sec}. Here $M_i=H^i(X;k)$ and $W=M_{s-1}$.
Set
\[
              R_0=p+1-3c,\qquad
              V_g=\ker\big((g-1)^{R_0}:V\to V\big).
\]
\begin{theorem}\label{ind:visible:main}
The span in $E$ of the elements $g$ for which either
$(g-1)^r V=0$ or $V_g$ maps onto $U$ has codimension at least
\[
                  d_D-\dim U/(T+JU)
                   \ \ge\ \lceil41p/95\rceil-1-L.
\]
In particular every element outside this span has a
Jordan block on $V$ of size at least $1+\max(r,R_0)$.
\end{theorem}
\begin{proof}
For the first condition, the proof of Theorem~\ref{ind:long:count}
already gives $\log(g)|_U=-\iota_\lambda\delta$ for some
$\lambda\in(U/(T+JU))^*$. Now fix $g$ satisfying the
second condition. We work after extending scalars to $k$,
extending the Bockstein linearly. All the preceding
identities modulo norms remain true after restriction or
projection by equivariant maps. The subspace $V_g$ is an
$E$-module since $E$ is abelian. Restrict $D_1$ to
$V_g$, calling the result $\lambda$. Here
$R_0+2c\le p+1$, so as in Theorem~\ref{ind:long:count}
the norm terms vanish on $V_g^*$ and
$\operatorname{Hom}(V_g\otimes B,B)$.
Thus $\lambda$ is invariant and
\[
                 vD_s(b)=\lambda(v)b
                     \qquad(v\in V_g,\ b\in B).
\]
It descends to $U$ by surjectivity and vanishing on
$V_g\cap K$. The volume argument again shows that
$\lambda$ vanishes on $T$, so
$\lambda\in (U/(T+JU))^*$.

Write $\pi:V\to U$ for the quotient. We claim that
\[
            \pi D_2\beta(v)=\iota_\lambda\delta(\pi v)
                         \qquad(v\in V_g).
\]

\paragraph{Top products.}
Set
$W'=\ker((g-1)^{c+1}:W\to W)$. Multiplication into
$B$ by members of $W'$ separates points of $U$. Indeed,
fix $0\ne u\in U$. We have
\[
       \dim J^2 U\le\tfrac12\sigma(U)
                         \le (p+L+a+1)/2<p-1
\]
by Theorem~\ref{ind:single:action} and its proof.
Choose $t\in T$ outside $J^2U+ku$ and a functional
$\eta$ on $U$ killing $J^2U+ku$ with $\eta(t)=1$.
Choose $\zeta\in U^*$ with $\zeta(u)=1$, $\zeta(t)=0$.
The product map
$\Lambda^{h-2}U\simeq\Lambda^2 U^*\to W$ is defined by
the vanishing of $I_{s-1}$ and invariant volume as in
Corollary~\ref{ind:factor:long}. Since $J^2\eta=0$ and
$J^c\zeta=0$, the image $w$ of $\eta\wedge\zeta$
belongs to $W'$. Pairing the product of $u$ and $w$
with $t$ gives a nonzero determinant, as desired.

Now $J^{2c-1}W=0$. As $R_0+(c+1)+(2c-1)\le p+1$,
the norms vanish on
$\operatorname{Hom}(V_g\otimes W',W)$ and
$\operatorname{Hom}(V_g\otimes W',B)$.
Use \eqref{ind:long:prod} first on $V_g\otimes W'$ and
then on $M_2\otimes W'$ precomposed with
$\beta\otimes1$ on $V_g\otimes W'$. For $v\in V_g$,
$w\in W'$ this gives
\[
       D_s(vw)=\lambda(v)w-vD_{s-1}(w),
       \qquad 0=(D_2\beta v)w+(\beta v)D_{s-1}(w).
\]
For $u,v\in V_g$ the first equation gives
\[
       uvD_{s-1}(w)=\lambda(v)uw-\lambda(u)vw .
\]
The left side depends only on the image of $uv$ in
$\Lambda^2 U$ since $I_s=0$. Those images span
$\Lambda^2 U$ by surjectivity. Hence using this equation
on $\beta v$ in the second equation gives
$(D_2\beta v)w=(\iota_\lambda\delta(\pi v))w$.
Separation proves the claim.

Finally project \eqref{ind:long:power} from $V_g$ to $U$,
where again the norm terms vanish. This gives
$\log(g)|_U=-\iota_\lambda\delta$.
The dimension comparison at the end of
Theorem~\ref{ind:long:count} completes the proof.
\end{proof}

\section{Alternating forms and direct summands of the top group}\label{sec:alt}
\subsection{Alternating forms after restriction to subgroups}\label{alt:severalpairs:sec}

Let $p$ be an odd prime, $h\ge1$, $E=(\mathbb Z/p)^h$, $R=\mathbb F_p E$
and $J$ the augmentation ideal. Let $X$ be a connected nonempty
finite free $E$-CW complex with ordinary mod-$p$ cohomology
$M$ generated by $V=M_1$ in degree one, with $J^p V=0$.
The case $V=0$ is impossible, since otherwise the Euler
characteristic is one but divisible by $p$.
Put $P=p-1$ and write $s$ for the highest occupied degree,
$B=M_s$ and $j=h-s$. Suppose $\dim M<2^h$.
By Lemma~\ref{lt2p:transfer:cost}, $1\le j\le h/p$.
Use $f$ for the connecting class of the first two groups,
as in Subsection~\ref{lt2p:transfer:sec}. We use support to mean the span of all contractions by
vectors of the group, viewed as a vector space.
For a subgroup $H\subseteq E$
write $J_H$ for the augmentation ideal of $\mathbb F_p H$.

\begin{lemma}\label{alt:severalpairs:rank}
The space $\mathcal A=f(J^P V)$ consists of alternating
two-forms on $E$. For every subgroup $H$ of codimension
$t<j$, the support of $\mathcal A|_H$ has dimension
at least $(j-t)p$. If $p>2j$ then $\mathcal A$
contains a form of rank at least $2j$.
\end{lemma}
\begin{proof}
The alternating assertion is the linear cocycle equation
in the proof of Theorem~\ref{bck:beyond:main}, using only $J^p V=0$.
We detail the support calculation since the rank here
can be larger than in that result. The support is the
span of all contractions. Use just the classes
$f(a)|_H$ for $a\in J_H^P V$, which are the connecting
classes for the restricted action by naturality. Their
support has some dimension $d$. Choose a basis of $H$
dual to a basis of characters starting with a basis
of this support.

Use the paired representatives of Subsections~\ref{lt2p:transfer:sec}--\ref{lt2p:image:sec}
for $H$. A slot receiving $p$ augmentation factors in
the diagonal norm must use only the first $d$ directions.
Indeed, as in the proof of Theorem~\ref{bck:rows:main}, its complementary
monomial comes from a weight-$P$ mixed entry in the first
connecting cocycle by adding one factor at a position of
the pair. The pair belongs to the first $d$ positions,
by reading the coefficient on $J_H^P V$. If the original
complement contains $x_l=g_l-1$ for $l>d$, factor it out.
For $u\in J_H^{P-1}V$ and positions $a,b\le d$ the
three-index equation is
\[
    f(x_l u)_{ab}-f(x_a u)_{lb}+f(x_b u)_{la}=0
\]
on $H$. The last two terms vanish, so this complement
cannot contribute.

The last cohomology of $X$ transfers onto its nonzero
coinvariants for $H$, by the same top cancellation as in
Lemma~\ref{lt2p:transfer:cost}. Choose a product of $s$ letters with
nonzero transfer. In a surviving assignment of its norm
let $e$ be the excess over $(h-t)P$ in total degree
and let $z$ count slots receiving $p$ factors.
Every other slot receives at most $P$. Nonlinear terms
use at most $2e$ factors because degree $i\ge2$ costs
$i-1$ units of excess. Hence
\[
           (j-t)P+e\le z,\qquad pz\le dP+2e,
\]
which gives $d\ge(j-t)p$.

Suppose the greatest rank in $\mathcal A$ over the prime
field is $2r<2j$. Fix $\omega$ of that rank and split
$E=U\oplus N$ with $N$ its radical. Every $\eta\in\mathcal A$
vanishes on $N\times N$. Indeed all minors of size $2r+1$
of $\omega+z\eta$ vanish identically in $z$, since they
vanish at every field element and $2r+1<p$. Take rows and
columns of the nonsingular block on $U$, and one further
row and column in $N$. The linear coefficient gives the
assertion.

Consider the maps $C_\eta:N\to U^*$ given by
$C_\eta(v)(u)=\eta(v,u)$. Their ranks are at most $r$. Indeed a nonsingular cross minor of size $a$ gives a nonsingular
alternating block of size $2a$ since the $N$ block is
zero. Fix a map $C_0$ of maximum rank $a$.
Then $C_\eta(\ker C_0)\subseteq\operatorname{im} C_0$
for all $\eta$, by the same linear coefficient test on
$(a+1)$-minors of $C_0+z C_\eta$. If $C_0$ is injective
or onto the inclusion holds immediately.
The subgroup
\[
               H=N\oplus(\operatorname{im} C_0)^\perp
\]
uses the annihilator inside $U$ and has codimension $a$.
Every restricted form kills $\ker C_0$, so their support
has dimension at most $\dim H-\dim\ker C_0=2r$.
This contradicts $(j-a)p\ge p>2r$.
\end{proof}

\subsection{Operators with a common lower block}\label{alt:shared:sec}

\begin{lemma}\label{alt:shared:lemma}
Let $k$ be algebraically closed of characteristic $p\ge5$.
Let $\mathcal A$ be a space of alternating forms on a
finite-dimensional space $D$ over $k$, with $\dim\mathcal A\ge2$.
Let $T=T_+\oplus T_-$ be a nonzero finite-dimensional
space over $k$. There is no linear map
$X:D\to\operatorname{Hom}(T_+,T_-)$ with the following
property. For every $\omega\in\mathcal A$ there is a linear
map $Y^\omega:D\to\operatorname{Hom}(T_-,T_+)$ such that
\[
      Z^\omega_u=\begin{pmatrix}
                  0&Y^\omega_u\\ X_u&0
                 \end{pmatrix},\qquad
       [Z^\omega_u,Z^\omega_v]=\omega(u,v)1_T
                      \quad(u,v\in D).
\]
\end{lemma}

\begin{proof}
Suppose such maps exist. Restrict to a two-dimensional
pencil of forms, then restrict $D$ to a complement of
their common radical. The pencil still has dimension two,
and now its common radical is zero. Both $T_+$ and $T_-$
are nonzero, since otherwise all operators vanish.

\paragraph{A single radical.}
Fix a nonzero form $\omega$ of the pencil. We claim that
for each $0\ne z\in\operatorname{rad}\omega$ the map $X_z$
is an isomorphism. Let $K=\ker Z^\omega_z$, with
$K_\pm=K\cap T_\pm$ and suppose $K\ne0$. Then
$K=K_+\oplus K_-$ is stable under every $Z^\omega_u$
since these commute with $Z^\omega_z$.
Choose $\eta$ in the pencil for which
$\lambda=\eta(z,-)\ne0$.
Since $X_z$ kills $K_+$, the upper left block equation
for $\eta$ gives
\[
                    Y^\eta_z X_v|_{K_+}
                       =\lambda(v)1_{K_+}
\]
as maps into $T_+$. In particular, for $v$ with
$\lambda(v)\ne0$, the image $X_v K_+$ has dimension
$\dim K_+$ and is contained in $K_-$.
Moreover $K_+\ne0$, since otherwise every $Z^\omega_u$
kills $K$, contrary to a nonzero scalar commutator.
Thus $Y^\eta_z$ is nonzero on $K_-$.

Choose $u\in\ker\lambda$ outside the radical of $\omega$,
possible since that radical has codimension at least two.
Choose $v$ with $\omega(u,v)=1$. On $K_-$, postcompose
the lower right commutator equation for $\omega$ by
$Y^\eta_z$. Since $Y^\omega_u,Y^\omega_v$ map $K_-$
into $K_+$, we obtain
\[
 Y^\eta_z|_{K_-}
     =Y^\eta_z(X_uY^\omega_v-X_vY^\omega_u)|_{K_-}
     =-\lambda(v)Y^\omega_u|_{K_-}.
\]
In particular $\lambda(v)\ne0$. Since $Y^\eta_z X_u$
vanishes on $K_+$, so does $Y^\omega_u X_u$.
Thus $A=Z^\omega_u|_K$ has $A^2K_+=0$ and therefore
$A^3=0$. But $B=Z^\omega_v|_K$ satisfies $[A,B]=1_K$.
Successively using $[A^i,B]=i A^{i-1}$ for $i=3,2,1$
gives a contradiction since $p\ge5$. This proves
invertibility of $Z^\omega_z$, hence of $X_z$.

\paragraph{The pencil.}
Every nonzero form now has radical dimension at most
one. Otherwise the determinant of $X_z$ on a plane
in its radical would be a positive-degree homogeneous
polynomial nonvanishing away from zero, impossible over $k$.
If $\dim D$ is even, all nonzero forms would therefore
be nonsingular, contradicted by the determinant on
the pencil itself.

Suppose $\dim D$ is odd. Then each nonzero member of
the pencil has a radical line. Write the pencil as
$u\omega_0+v\omega_1$. A nonzero column of the adjugate
of its matrix over $k[u,v]$ gives a polynomial kernel
vector. Such a column exists by the rank just proved.
Divide its entries by their common homogeneous greatest
common divisor to obtain $z(u,v)$. It remains a kernel
vector by cancellation in the polynomial ring, and never
vanishes on the projective line, since a common zero
would give a common linear factor. Its degree is positive
because a constant nonzero vector would lie in the common
radical. Thus $\det X_{z(u,v)}$ is again a positive-degree
homogeneous polynomial nonvanishing on the projective
line, a contradiction.
\end{proof}

\begin{theorem}\label{alt:shared:top}
Let $p\ge5$ be prime, $E=(\mathbb Z/p)^h$ with $h\ge1$,
and $X$ a connected nonempty finite free $E$-CW complex.
Write $M_i=H^i(X;\mathbb F_p)$ and let $s$ be the highest
occupied degree. Suppose $V=M_1$ generates the ordinary
cohomology algebra $M$, $J^pV=0$ for the augmentation ideal
$J$, and $\dim M<2^h$. If
\[
                           (J^{p-1}V)M_{s-1}=0 ,
\]
then every nonzero $\overline{\mathbb F}_p E$-module
direct summand $T$ of the scalar extension of $M_s$
has $J^2T\ne0$.
\end{theorem}
\begin{proof}
The case $V=0$ is impossible since the Euler characteristic
would be one and divisible by $p$.
Take $k=\overline{\mathbb F}_p$, extend scalars, and put
$D=J/J^2$ over $k$.
The connecting classes $f(a)$ for $a\in J^{p-1}V$
span a space of dimension at least two by Lemma~\ref{lt2p:image:line}.
They are alternating forms on $D$, by the linear cocycle
calculation in the proof of Theorem~\ref{bck:beyond:main}, which uses
only the first group and $J^p V=0$ for this assertion.
Suppose $J^2T=0$. By Lemma~\ref{lt2p:change:class}, multiplication
vanishing gives $f(a)\otimes1_{M_s}=0$, so
$f(a)\otimes1_T=0$ by inclusion and projection.

In the cyclic tensor resolution, the mixed degree-two
coefficients of the resulting coboundary yield
\[
      (g_i H_l g_i^{-1}-H_l)-(g_l H_i g_l^{-1}-H_i)
                                    =f(a)_{il}1_T
\]
for endomorphisms $H_i$, with $g_i$ a group basis.
There are only the two incoming linear terms in these
positions, as in the proof of Theorem~\ref{bck:rows:main}.
Take $T_-=JT$ and fix a vector-space complement $T_+$.
The action of $g_i-1$ has just a lower left block $X_i$.
Use the upper right block of $H_i$ as $Y_i$.
The two diagonal blocks of $g_iH_lg_i^{-1}-H_l$
are $-Y_l X_i$ and $X_iY_l$. Thus the displayed equation
gives the hypotheses of Lemma~\ref{alt:shared:lemma} by
linearity on the directions $g_i-1\bmod J^2$. The $X_i$
are fixed independently of the chosen form. This is
impossible.
\end{proof}

\subsection{The prime three}\label{alt:three:sec}

\begin{theorem}\label{alt:three:main}
The conclusion of Theorem~\ref{alt:shared:top} holds also
at $p=3$ with all its other hypotheses retained,
including $J^3V=0$. Thus the exclusion
of a nonzero summand killed by $J^2$ holds at every odd
prime under those hypotheses.
\end{theorem}
\begin{proof}
Suppose such a summand $T$ exists. Work over
$k=\overline{\mathbb F}_3$, with $D=J/J^2$,
$\mathcal A=f(J^2V)$ and $j=h-s$ as in
Lemma~\ref{alt:severalpairs:rank}, after scalar extension. Its support dimension
$d$ is at least $3j$. We only use the support part
of that lemma, which has no hypothesis $p>2j$.
Use the operators $Z^\omega_u$ constructed from the
mixed coboundary equations in Theorem~\ref{alt:shared:top}
for every $\omega\in\mathcal A$. If $X_u=0$ then
$(Z^\omega_u)^2=0$, hence
$0=[(Z^\omega_u)^2,Z^\omega_v]=2\omega(u,v)Z^\omega_u$.
This forces $\omega(u,-)=0$ for all $\omega$, so the
span of the $X_u$ has dimension at least $d$.

\paragraph{Singular operators.}
There is an additional equation in the periodic position
for each group generator $g_i$. Since $\omega$ is purely
alternating, the degree-two periodic coefficient is zero.
Its only incoming differential in the cyclic tensor
resolution is the norm acting on $H_i$ by conjugation.
Writing $x_i=g_i-1$ on $T$, we have $x_i^2=0$. Thus
\[
      0=\sum_{a=0}^2(1+a x_i)H_i(1-a x_i)=x_iH_i x_i .
\]
This makes $X_iY^\omega_iX_i=0$. The cube of a sum
of two operators with scalar commutator is the sum of
their cubes in characteristic three. Indeed the three
mixed terms of each type add to zero after commuting
the factors. Consequently the lower left block of
$(Z^\omega_u)^3$ is zero for every direction $u$.
Since $T_+\ne0$, every $Z^\omega_u$ is singular.

\paragraph{Possible ranks.}
Pass to a complement of the common radical of all forms,
of dimension $d$. Let $0\ne\omega\in\mathcal A$ and take
$0\ne z\in\operatorname{rad}\omega$ on that complement.
For any $\eta$ with $\lambda=\eta(z,-)\ne0$ the proof
of Lemma~\ref{alt:shared:lemma} through the equation on $K_-$
applies to the nonzero graded kernel $K=\ker Z^\omega_z$.
It gives $Y^\eta_z|_{K_-}\ne0$ and
\[
   \omega(u,v)Y^\eta_z|_{K_-}
       =\big(\lambda(u)Y^\omega_v-\lambda(v)Y^\omega_u\big)|_{K_-}.
\]
Thus $\omega$ vanishes on $\ker\lambda\times\ker\lambda$.
It has rank two, and its radical lies in $\ker\lambda$.
For each nonzero $z$ in that radical some $\eta$ gives
nonzero $\lambda$, since the common radical was removed.
Applying the inclusion for every such $\eta$, and trivially
when $\lambda=0$, shows that every member of $\mathcal A$
vanishes on pairs from $\operatorname{rad}\omega$.

It follows that every form of rank at least four must
be nonsingular on the complement. If such a form exists,
the determinant on a pencil through it gives a nonzero
singular form, since $\dim\mathcal A\ge2$ by
Lemma~\ref{lt2p:image:line}. This singular form has rank two and
its radical of dimension $d-2$ is isotropic for the
nonsingular form. Thus $d=4$.
Otherwise all nonzero forms are decomposable, with support
planes intersecting pairwise. As in the proof of
Theorem~\ref{bck:rows:main}, they lie in a common three-space
or have a common line.

\paragraph{The case $d\le4$.}
We have $j=1$, $s=h-1$ and $s\ge2$ since $3j\le h$.
The commutator on a detected pair implies by trace
that $\dim T$ is divisible by three. Thus $\dim B\ge3$.
As in Theorem~\ref{lt2p:support:main}, the effective quotient
$U=V/\{v:vM_{s-1}=0\}$ has dimension $h$ and contains
$B^*$ via the volume identification. The order assumption
there holds by Lemma~\ref{lt2p:transfer:cost} with allowance $sp-hP$.
Choose a nonzero invariant $w\in B^*$ and let
$l=\sum_{i\ge1}\dim J^i(U/kw)$. A basis adapted to
these powers lifts to a word of total order $l$ detected
by $w$, hence by top transfer.

Use the proof of Lemma~\ref{alt:severalpairs:rank} with
$H=E$ and this particular word. Expand its letters as
augmentation monomials on inputs, using their prescribed
orders. Count the $l$ operations on the input representatives
as well as the diagonal norm. In a nonzero assignment of
norm excess $e$, if $z'$ slots receive $p$ factors each,
including their input operations, then
\[
             P+l+e\le z',\qquad pz'\le dP+2e+l .
\]
Indeed all factors in such slots use support coordinates,
and the extra operations supply at most $l$ of them.
This gives $d\ge p+l$, so $l\le d-3$.

No trivial line can split off $T$ even over a detected
pair, by restricting the tensor identity and taking trace.
Hence the common kernel on $T$ is exactly $JT$,
as a fixed vector outside $JT$ would split.
Thus $\dim T_+=\dim JT^*\le\dim JU\le l+1$.
Moreover for a detected pair $u,v$ the two images
$X_uT_+,X_vT_+$ span $T_-$ by the lower right
commutator identity. Consequently
$\dim T\le3(d-2)\le6$.
A form of rank four would give two commuting pairs
with identity commutators and force $\dim T\ge9$.
Indeed for a common eigenvector of the first operators,
the products of the partner operators with exponents
$0,1,2$ give nine independent vectors by applying
the shifted first operators to a term of greatest
total degree, as in the proof of Theorem~\ref{bck:rows:main}.
At $d=3$ we have $\dim T_+\le1$, hence $\dim T_-\le2$,
contradicting the span of the $X_u$ having dimension
at least three.

\paragraph{A common line.}
It remains to exclude a common line for $d\ge4$,
including $d=4$. The line descends to the prime field,
since two distinct support planes of prime-field forms
intersect in it. Let $H$ be the corresponding hyperplane
subgroup. If $j\ge2$, Lemma~\ref{alt:severalpairs:rank}
gives positive restricted support, a contradiction.
Thus $j=1$. As above $\dim B\ge3$ and the same volume
description holds. The restrictions to $H$ of the
connecting classes on $J_H^P V$ vanish. By the
zero-image calculation of the proof of Lemma~\ref{lt2p:image:line},
representatives of the generators have weight at most
$P$ for $H$. Since $\dim H=s$, transfer to the intermediate
quotient requires $sP$ factors and kills words with a
$J_H V$ letter. Thus $(J_H V)M_{s-1}\subseteq J_H B$.
A nonzero $E$-invariant $w\in B^*$ kills the right side.
Its volume form on $U/kw$ therefore gives $J_H U\subseteq kw$
by completing any nonzero projection to a basis.
In particular $\dim J_H T^*\le1$.

Choose a detected pair with one generator in $H$.
On $T^*$ the first difference has rank at most one and
the second squares to zero. There is no common direct
summand on which the first vanishes and the second acts
by a single Jordan block, since its dual would contradict
divisibility by three on this pair. Thus Lemma~\ref{ind:single:block}
gives at most two blocks of length at most two, so
$\dim T\le4$ and divisibility forces $\dim T=3$.
But $\dim\operatorname{Hom}(T_+,T_-)\le2<d$, again
a contradiction.
\end{proof}

\subsection{Quadratic relations among the logarithms}\label{alt:diff:sec}

Keep the assumptions of Subsection~\ref{alt:severalpairs:sec},
including $\dim M<2^h$ and $j=h-s$, and suppose in addition
that $(J^P V)M_{s-1}=0$. Extend scalars to
$k=\overline{\mathbb F}_p$. Use $D=J/J^2$, $F=D^*$ and
the space $\mathcal A$ of alternating forms on $D$
obtained by extending the prime-field space in
Lemma~\ref{alt:severalpairs:rank}. Let $T$ be a nonzero
$kE$-module direct summand of $B=M_s$ after extension.
Write $\mathfrak n$ for the image of $J$ on $T$.
For any detected pair of group elements, restriction
of $f(a)\otimes 1_B=0$ for the corresponding form,
followed by trace, shows that $\dim B$ is divisible by $p$.
Here and below a pair is detected if some form in
$\mathcal A$ is nonzero on it.

\begin{lemma}\label{alt:ann:common}
Suppose $j=1$, $p\ge7$ and $J^3T=0$.
The forms of $\mathcal A$ have no common exterior factor
of degree one.
\end{lemma}
\begin{proof}
Suppose the forms share a factor.
Their support has dimension at least $p$. Thus at least two
members defined over the prime field have different support
planes. The intersection is the common line, so the line
is defined over the prime field. Let $H$ be the associated
hyperplane subgroup of $E$.

The restrictions to $H$ of the classes on $J_H^P V$ vanish.
As in the proof of Lemma~\ref{lt2p:image:line}, the connecting cocycle
in the minimal resolution for $H$ then vanishes on this
layer since values there are in the socle. Its primitives
and the input letters have weight at most $P$ for $H$.
In top length $s=\dim H$ transfer to $X/H$ requires order
$sP$. A letter of $J_H V$ allows weight only $P-1$, so
\[
                        (J_H V) M_{s-1}\subseteq J_H B
\]
by the top coinvariant description.

Since $\dim B$ is divisible by $p$ by the trace on any
detected pair, it is at least three. Now
$\dim M<2^{s+1}$, so the argument for three or more top
products in Theorem~\ref{lt2p:support:main} identifies
$U=V/\{v:vM_{s-1}=0\}$ as an $h$-dimensional module
with $B^*$ embedded in $U$ via volume. Fix a nonzero
$E$-invariant $w\in B^*$. It kills $J_H B$ and evaluates
products by a volume form on $U/kw$. Therefore $J_H U$
lies in $kw$. Indeed any nonzero image in $U/kw$ could be
completed to a volume basis, contradicting the containment.
Every element of $H$ thus acts by a difference of rank
at most one on $T^*\subseteq B^*$.

Take a pair of group elements detected by a form over
the prime field, with the first element in $H$.
Such a pair exists since a nonzero alternating form cannot
have a hyperplane in its radical. On $T$ every nonzero
summand for this pair has dimension divisible by $p$,
by the same restricted tensor identity and trace as in
the proof of Theorem~\ref{bck:beyond:main}. On $T^*$ there can therefore
be no split summand on which the second difference acts by
a single block and the first by zero. Indeed the block
length is at most three and we could dualize back.
By Lemma~\ref{ind:single:block} the second difference has at most
two blocks. This gives $\dim T\le6<p$, a contradiction.
\end{proof}

\begin{theorem}\label{alt:diff:main}
If $p>\max(6,j(j+1)^2)$, then
\[
                         \dim\mathfrak n^2
                      \ \ge\ \max\left(2,\binom{j+1}{2}\right).
\]
\end{theorem}
\begin{proof}
Write $e=\dim\mathfrak n^2$, positive by
Theorem~\ref{alt:shared:top}. Suppose the conclusion fails.
Since the successive powers of $\mathfrak n$ descend
strictly until zero, we have $\mathfrak n^{e+2}=0$.
At $j=1$ this gives $e=1$ and $J^3T=0$.
In all cases $2(e+2)\le p$, since for $j\ge2$ we have
$2(e+2)\le j(j+1)+2$.
Therefore $J^{(p-1)/2}T=0$.
Let $X:D\to\mathfrak n$
send the basis directions of a group basis to the
corresponding logarithms. For each $\eta\in\mathcal A$
there is a linear map $Y:D\to\operatorname{End}_k T$
such that
\begin{equation}\label{alt:diff:mixed}
         [X(u),Y(v)]-[X(v),Y(u)]=\eta(u,v)1_T .
\end{equation}
Indeed write $D_i(H)=g_i H g_i^{-1}-H$ on endomorphisms.
All products of $p-1$ left and right radical multiplications
are zero by the length bound. Thus the logarithm of
conjugation by $g_i$ is the difference of left and right
multiplications by $\log g_i$, by the commuting formal
logarithm identity through degree $p-1$. Write
$\log(1+D_i)=A_iD_i$, with
$A_i=\sum_{l=1}^{p-1}(-1)^{l-1}D_i^{l-1}/l$.
Apply $A_i A_l$ to the mixed equation
$D_i H_l-D_l H_i=\eta_{il}1_T$. All the coefficient
operators commute and each $A_i$ fixes $1_T$.
This gives \eqref{alt:diff:mixed} with $Y_i=A_i H_i$.

Put
\[
 H=\{v\in D:X(v)\mathfrak n=0\},\quad
 m=\dim D/H,\quad
 L=\langle \eta(-,v):\eta\in\mathcal A,\ v\in H\rangle,\quad
 a=\dim L .
\]
For any $u,v\in D$ and $z\in\mathfrak n$ with
$X(u)z=X(v)z=0$, multiplication of \eqref{alt:diff:mixed}
on both sides by $z$ gives $\eta(u,v)z^2=0$.
Since some $z$ has nonzero square by polarization,
$H$ is isotropic for all forms and $L\subseteq H^\perp$.

\paragraph{Bounding the number of relevant directions.}
Take $u,v$ with $\eta(u,v)\ne0$ for some form.
In $\mathfrak n$ the common kernel of multiplication by
$X(u),X(v)$ has codimension at most $2e$ and every element
of this kernel has square zero. Thus every scalar component
of multiplication on $\mathfrak n$ is a symmetric form
vanishing there on all pairs. Each has rank at most $4e$,
by writing a matrix in a basis extending one of the kernel.
The common radical of $e$ such components forming a basis
has codimension at most $4e^2$. Pulling back along $X$ gives
\begin{equation}\label{alt:diff:size}
                                m\le 4e^2.
\end{equation}

\paragraph{Differentiating a relation.}
Take $v\in H$ and $\chi=\eta(-,v)$. Write $K=Y(v)$.
For $b,c\in\mathfrak n$, equation \eqref{alt:diff:mixed} gives
\[
                       b[X(u),K]c=\chi(u)bc .
\]
Hence for $x=X(u)$, $y=X(w)$ and $z=X(t)$,
\begin{align*}
 xyKz-zKxy
   &=(xyKz-xKyz)+(xKyz-xzKy)+(xzKy-zKxy)\\
   &=\chi(w)xz-\chi(t)xy+\chi(u)yz .
\end{align*}
If a quadratic polynomial $Q\in\operatorname{Sym}^2 D$
vanishes upon evaluation at $X$, summing this identity
gives $X(\partial_\chi Q)z=0$ for every $z=X(t)$, where
$\partial_\chi(uw)=\chi(u)w+\chi(w)u$.
Since these logarithms generate the radical as a nonunital
algebra, $\partial_\chi Q\in H$. This holds for all
$\chi\in L$ by linearity.

The product map factors through $\operatorname{Sym}^2(D/H)$.
Its kernel consists only of quadratics on the common
annihilator of $L$ in $D/H$. Indeed use coordinates with the
first $a$ coordinate functionals a basis of $L$ and note
that $2$ is invertible. Comparing dimensions yields
\begin{equation}\label{alt:diff:lower}
           e\ge \binom{m+1}{2}-\binom{m-a+1}{2}
                  = am-\binom a2 .
\end{equation}

\paragraph{Descent of the support estimate.}
We claim that if $a<j$, then
\begin{equation}\label{alt:diff:descent}
                         (a+1)m\ge(j-a)p .
\end{equation}
Put $P_0=H^\perp$. Every alternating form in $\mathcal A$
belongs to $L\wedge F+\Lambda^2 P_0$. Indeed in a basis of
$F$ adapted to $L\subseteq P_0$, contraction by any member
of $H$ must take values in $L$. Since $\mathcal A$ is
defined over the prime field, the analogous containment holds
for every simultaneous Frobenius translate of $L,P_0$.

Let $L_*$ be the intersection of all those translates of
$L$. At most $a+1$ of them already give this intersection,
by adjoining a translate whenever the dimension can drop.
Write $P_*$ for the sum of the corresponding translates
of $P_0$. Then
\[
                   \mathcal A\subseteq
                        L_*\wedge F+\Lambda^2 P_* .
\]
To see this, split $F=P_*\oplus C$ and project onto
$P_*\wedge C\simeq P_*\otimes C$. The image must lie
in each of the chosen translates of $L$ tensored with
$C$, and the $\Lambda^2 C$ component is zero.
The space $L_*$ is Frobenius stable, hence defined over
the prime field by uniqueness of reduced row echelon form.
Its annihilator therefore comes from a subgroup of $E$
of codimension at most $a$. The support on restriction
there has dimension at most $\dim P_*\le(a+1)m$.
Lemma~\ref{alt:severalpairs:rank} gives \eqref{alt:diff:descent}.

\paragraph{Comparison.}
If $a\ge j$, then \eqref{alt:diff:lower} with $m\ge a$
gives $e\ge\binom{j+1}{2}$. If $1\le a<j$ then
\eqref{alt:diff:lower} gives $e\ge(a+1)m/2\ge p/2$.
Finally if $a=0$ then $4e^2\ge m\ge jp$.
These alternatives all give $e\ge\binom{j+1}{2}$ since
$p>j(j+1)^2$. To finish when $j=1$ and $e=1$,
choose $z\in\mathfrak n$ with $z^2\ne0$. Then
$\{u\in D:X(u)z=0\}$ has codimension at most one and
is isotropic for every form by the same two-sided
multiplication. Thus all the forms have a common
exterior factor, contradicting Lemma~\ref{alt:ann:common}.
\end{proof}

\subsection{Application in a superlinear interval}\label{alt:sub_5}

\begin{corollary}\label{alt:final:main}
Let $p$ be an odd prime, $E=(\mathbb Z/p)^h$, $h\ge1$,
and $X$ a connected nonempty finite free $E$-CW complex
whose ordinary mod-$p$ cohomology $M$ is generated by
$V=H^1(X;\mathbb F_p)$ with $J^pV=0$. Write $s$ for
its highest occupied degree. Suppose for some integer
$K\ge2$ that
\[
        h\le Kp,\qquad
        p>2\left((2K-1)8K(2K+1)8^K\right)^{2^{K-1}}.
\]
If $\dim M<2^h$, then $1\le j=h-s\le K$,
$(J^{p-1}V)M_{s-1}=0$ and every nonzero
$\overline{\mathbb F}_p E$-module direct summand $T$
of the scalar extension of the top group satisfies
\[
   \dim\operatorname{im}\big(J^2\longrightarrow
                    \operatorname{End}(T)\big)
               \ge\max\left(2,\binom{j+1}2\right)
\]
over $\overline{\mathbb F}_p$, with $J$ also extended.
In particular the Betti bound holds if there exists a nonzero
such summand with image dimension at most one.
For each fixed $0<\epsilon<1$ and all sufficiently large
primes $p$, there is an integer $K\ge2$ for which the
displayed numerical hypotheses hold simultaneously
for all $1\le h\le(1-\epsilon)p\log_2\log_2 p$.
The preceding conclusions apply with this $K$.
No Bockstein assumption is imposed here.
\end{corollary}
\begin{proof}
Under a deficit, use the proof of Theorem~\ref{sup:pack:main}
through the paragraph on short actions. It uses the
top and effective penultimate lengths to obtain exactly
the claimed product vanishing before the split according
to generating degree. It also gives $1\le j\le K$.
The displayed prime threshold implies $p>\max(6,j(j+1)^2)$.
Now apply Theorem~\ref{alt:diff:main}, since the image of
$J^2$ is the square of the image of $J$. The asymptotic
range follows by the integer choice at the end of the
same proof in Section~\ref{sec:sup}.
\end{proof}

\section{Jordan blocks and operator products on top cohomology}\label{sec:jor}
\subsection{Two operators with zero product}\label{jor:cycle:sec}

Let $k$ be algebraically closed of characteristic $p>0$.
The next lemma does not require a bound on the Jordan
lengths or on the dimension.

\begin{lemma}\label{jor:cycle:main}
On a nonzero finite-dimensional $k$-space $T$ of
dimension $N$, suppose $x$ is nilpotent, $xz=zx=0$,
and endomorphisms $K,Y$ satisfy
\[
                         [x,K]=1_T+[z,Y].
\]
Put $Q=T/xT$, $C=\ker x$, and let $Z:Q\to C$ be induced by
$z$ and $P:C\to Q$ by $Y$. Order the blocks of $x$ by
increasing length. Use their starting vectors for the
basis of $Q$ and their terminal vectors for the basis of $C$.
Then $PZ$ is upper block triangular and $ZP$ lower block
triangular, with the blocks indexed by lengths, and
\[
                    (PZ)_{dd}=(ZP)_{dd}+d\,1
\]
on the multiplicity space of each length $d$.
Each eigenvalue of $PZ$ has algebraic multiplicity at most
$N/p$, and
\[
        p\mid N,\qquad
        \operatorname{rank} x+\operatorname{rank} z
                               \ge N-N/p .
\]
If $N=p$, the eigenvalues of $PZ$ are simple. The steps
from each eigenvalue of $(ZP)_{dd}$ to its translate by
$d$ form a single directed cycle. Including all the
intermediate unit steps traverses a translate of
$\mathbb F_p$ once.
\end{lemma}

\begin{proof}
Let $W$ commute with $x$. Denote its induced operators
on $Q,C$ by $W_Q,W_C$. Multiply the commutator equation
by $W$ and take traces. Since $z$ factors as projection
to $Q$, then $Z$, then inclusion of $C$, cyclicity of
trace gives
\begin{equation}\label{jor:cycle:trace}
       0=\operatorname{tr} W+
             \operatorname{tr}(W_C ZP)-\operatorname{tr}(W_Q PZ).
\end{equation}
Use $k[t]/(t^d)$ for a block of length $d$, with $x$
acting by $t$. For $d<e$ the map from length $e$ to
length $d$ sending $1$ to $1$ acts on starts and kills
terminals. In the reverse direction the map sending
$1$ to $t^{e-d}$ kills starts modulo $t$ and acts on
terminals. Both off-diagonal maps have trace zero.
Testing these maps between every such pair of blocks
in \eqref{jor:cycle:trace} gives the two triangularities.
On blocks of equal length $d$, a matrix $A$ on their
multiplicity space acts identically on starts and
terminals and has trace $d\operatorname{tr} A$ on $T$
when extended by zero. Testing every $A$ gives the
diagonal relation by nondegeneracy of the trace pairing.

The spaces $Q,C$ have the same dimension, so $PZ$ and $ZP$
have the same characteristic polynomial by the determinant
identity for the two products. Form a directed multigraph
on their eigenvalues. For every eigenvalue $\lambda$ of
$(ZP)_{dd}$ with its algebraic multiplicity, draw an edge
from $\lambda$ to $\lambda+d$ of integer weight $d$.
The triangularities and the diagonal relations identify
the incoming and outgoing multiplicities at each vertex.
Thus one can decompose the edges into simple directed
cycles, allowing loops. Follow edges to the first repeat,
remove the resulting cycle and continue. Each cycle has
positive integer weight divisible by $p$ since its steps
sum to zero in $k$. The total weight is exactly $N$, since
there is one edge per Jordan block with its block length.
There are at most $N/p$ cycles, and a fixed vertex occurs
at most once per cycle. This proves the multiplicity bound.
In particular $\dim\ker Z\le\dim\ker(PZ)\le N/p$, giving
the rank assertion. When $N=p$, one cycle uses all the
weight and all the edges. Subdividing each edge into
positive unit steps gives the asserted traversal.
\end{proof}

\subsection{The spectrum on the image}\label{jor:inside:sec}

Keep the notation of Lemma~\ref{jor:cycle:main}.
A step of weight $d$ starting at $\lambda$ has interior
points $\lambda+1,\ldots,\lambda+d-1$, counted with
multiplicity even if an eigenvalue repeats.

\begin{lemma}\label{jor:inside:main}
On $xT$ the spectrum of $A=xK$, with algebraic
multiplicities, is exactly the multiset of interior points.
For any scalar, its multiplicities on $xT$ for $A$ and
on $Q$ for $PZ$ sum to at most $N/p$.
\end{lemma}
\begin{proof}
Write $B=Kx$. We have $Ax=xB$ and
$B=A-1-zY+Yz$. Hence $xB=x(A-1)+xYz$.
Since $zx=0$ it follows that
\[
       A x^l=x^l(B-l+1)=x^l(A-l+Yz)\qquad(l\ge1).
\]
Indeed the first equality starts with $Ax=xB$ and
$Bx=Ax-x-zYx$ advances it, using $xz=0$.
Thus $A$ preserves each $x^lT$. Identify the successive
quotient $x^lT/x^{l+1}T$ with $Q$ modulo starts of
length at most $l$, by multiplication by $x^l$.
Since $AT\subseteq xT$, the formula on this quotient
is $PZ-l$. The upper triangularity in
Lemma~\ref{jor:cycle:main} gives precisely the contributions
$\lambda+d-l$ with $d>l$. Summing over $l\ge1$ proves
the spectrum assertion.
Each cycle of integer weight $mp$ from that lemma,
subdivided into unit steps, visits every point of its
translate of $\mathbb F_p$ exactly $m$ times when we
count the ends of the unit steps. Those ends are precisely
the interior points and the original edge ends, the latter
counted by $PZ$. Summing over cycles gives the result.
\end{proof}

Keep $k,T,N,p$ from Subsection~\ref{jor:cycle:sec}. Let $D$ be a finite-dimensional space, $X$ a linear family
of commuting nilpotent operators on $T$ indexed by $D$.
Suppose that for each alternating form $\eta$ in a space
$\mathcal A$ there is a linear family $Y^\eta$ with
\begin{equation}\label{jor:inside:mixed}
 [X(u),Y^\eta(v)]-[X(v),Y^\eta(u)]=\eta(u,v)1_T .
\end{equation}
Call a pair detected if some $\eta(u,v)\ne0$.

\begin{corollary}\label{jor:inside:hyp}
Suppose $x=X(u)$, $z=X(v)$ satisfy $xz=0$ and
$\eta(u,v)=1$. Put $\chi=\eta(-,v)$.
Every product of $N/p$ operators from $X(\ker\chi)$
kills $xT$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{jor:inside:main} with $K=Y^\eta(v)$ and
$Y=Y^\eta(u)$. For $w\in\ker\chi$ we have
\[
        [X(w),xK]=x[z,Y^\eta(w)]=-xY^\eta(w)z,
\]
which kills $xT$. Therefore these commuting nilpotents
preserve each generalized eigenspace of $A$ on $xT$.
Each has dimension at most $N/p$. Simultaneous strict
triangularization on each proves the claim.
\end{proof}

\subsection{Arbitrary lifts in dimension equal to the prime}\label{jor:lifts:sec}

Let $T$ have dimension $p\ge3$ over an algebraically closed field $k$ of characteristic $p$.
Let $L$ be a finite-dimensional vector space with a linear
surjection $w\mapsto\bar w$ to $D$ and a linear surjection
$X:w\mapsto X_w$ onto a commutative nilpotent algebra
$\mathfrak n\subseteq\operatorname{End}_k(T)$.
Suppose $X(\ker(L\to D))=\mathfrak n^2\ne0$ and
$x^{p-1}=0$ for every $x\in\mathfrak n$.
Let $\mathcal A\subseteq\Lambda^2 D^*$ have support
dimension at least $p$.
For each $\eta\in\mathcal A$ suppose there are
endomorphisms $K_v$ for $v\in L$ such that for all $w,v$
\begin{equation}\label{jor:lifts:mixed}
        [X_w,K_v]-[X_v,K_w]=R_{wv}\in k1_T+\mathfrak n,
     \qquad R_{wv}\equiv\eta(\bar w,\bar v)1_T
                                      \pmod{\mathfrak n}.
\end{equation}
Call two members of $L$ detected when their projections
are detected.

\begin{theorem}\label{jor:lifts:main}
For any detected $u,v\in L$, $X_uX_v\ne0$.
\end{theorem}

\begin{proof}
We record two consequences of \eqref{jor:lifts:mixed}.
First, on a detected pair, every common nonzero direct
summand of the two operators has dimension divisible by $p$.
Indeed normalize by multiplying the equation on the
right by $R_{uv}^{-1}$ for a detecting form. This commutes
with $X_u,X_v$, so projection and trace give the assertion.

Second, the forms cannot all vanish on the same hyperplane
$H_0\subset D$. We recall the argument of
Theorem~\ref{ind:block:main}. Fix $\bar u\notin H_0$ and
put $x=X_u$. If all forms vanish on $H_0\times H_0$,
the contractions at $\bar u$ span at least $p-1$
dimensions since they span the support together with
a defining functional of $H_0$. Thus $u$ belongs to
a detected pair. In particular $x\ne0$, as otherwise
any single Jordan block of the other operator would
contradict divisibility. Let $d$ be the largest length
of a block of $x$, so $2\le d<p$.
Choose $b\in T$, $\phi\in T^*$ with $\phi x^{d-1} b=1$.
In $R=k1_T+\mathfrak n$ the map $c\mapsto(cb,\phi c)$
has rank at most $p$. Indeed for $cb=0$ the functional
$\phi c$ kills $Rb$ by commutativity. The restriction
of this map to $k[x]$ has rank $d$. Thus for $w$ in
a subspace of $L$ of codimension at most $p-d$, $X_w$
agrees with a polynomial in $x$ on $b$ and by precomposition
on $\phi$, with the same polynomial in both places.
The string generated by $b$ is then a common direct
summand for $x,X_w$ with complement the joint kernel
of $\phi,\phi x,\ldots,\phi x^{d-1}$.
Both spaces are stable and the pairing is invertible
by its antidiagonal. Thus every such $w$ is undetected
with $u$, bounding the span of contractions by $p-d<p-1$.

\paragraph{Restriction to the image.}
Suppose $x=X_u$, $z=X_v$ satisfy $xz=0$ and
$\eta(\bar u,\bar v)=1$. Put $K=K_v R_{uv}^{-1}$,
$A=xK$. Then $[x,K]=1_T+[z,K_uR_{uv}^{-1}]$.
Lemma~\ref{jor:inside:main} shows that $A$ has simple spectrum
on $xT$. Write $\mathfrak b$ for the restriction of
$\mathfrak n$ to $xT$. For $y=X_w$ the commutator on
$xT$ satisfies
\[
        [y,A]|_{xT}=(x R_{wv} R_{uv}^{-1})|_{xT},
\]
since $x[z,K_w R_{uv}^{-1}]$ kills $xT$.
Thus the derivation $[\,\cdot\,,A]$ preserves
$\mathfrak b$ and its square. It is injective on
$\mathfrak b$ because a nilpotent commuting with a
simple-spectrum operator is zero. It therefore induces
an isomorphism on $\mathfrak b/\mathfrak b^2$. But the
displayed formula induces the map
\[
      y|_{xT}\ \longmapsto\
                   \eta(\bar w,\bar v)x|_{xT}
                    \pmod{\mathfrak b^2}.
\]
Hence $\mathfrak b$ is generated by $x|_{xT}$ since
the assertion holds modulo the square and one substitutes
successively until the nilpotent powers vanish. In particular
if $x^2=0$ then $x\mathfrak n=0$. If $x^2\ne0$,
$x|_{xT}$ has nonzero class fixed by the derivation.
Hence for every $w$ one has
\begin{equation}\label{jor:lifts:linear}
 y|_{xT}\equiv\eta(\bar w,\bar v)x|_{xT}
                                  \pmod{\mathfrak b^2}.
\end{equation}
The same formula holds for every form normalized on the
pair, so every contraction at $\bar v$ is proportional
to $\eta(-,\bar v)$ by adding forms vanishing on the pair.

\paragraph{The two squares.}
The case $x\mathfrak n=0$ is impossible.
Indeed then we may choose a new partner $v$ with
$\eta(\bar u,\bar v)=1$ and $z^2\ne0$.
These conditions are compatible after rescaling because
the two nonvanishing conditions are nonempty open ones
on $L$, using $\mathfrak n^2\ne0$ and polarization.
The product $xz$ is still zero. By
\eqref{jor:lifts:linear} in reverse order, with $-\eta$,
each direction in $\ker\eta(\bar u,-)$ has a lift $w$
with $X_w z=0$. In fact on $zT$ its initial lift agrees
with a polynomial in $z$ starting in degree two, which
can be subtracted without changing the direction.
For any two such lifts multiply \eqref{jor:lifts:mixed}
for any form by $z$ on both sides. A nonzero residue
would give $z^2$ times a unit equal to zero. Thus
all forms vanish on a common hyperplane, already excluded.
By symmetry both $x^2$ and $z^2$ must now be nonzero.

Consequently all contractions at $\bar u$ are proportional
to $\eta(\bar u,-)$, and likewise at $\bar v$.
Put $W=\ker\eta(-,\bar v)\cap\ker\eta(\bar u,-)$.
Again each direction in $W$ can be lifted to an operator
annihilating $x$. Using $x^2\ne0$ as above shows
that every form vanishes on $W\times W$. Since
$D=k\bar u+k\bar v+W$, all forms have $W$ in their
radical, contradicting support dimension at least $p$.
\end{proof}

\subsection{Sharp support bound for symmetric evaluations}\label{jor:sharp:sec}

Let $D$ be a finite-dimensional space over an infinite
field $k$ of characteristic different from two. For a
bilinear form $B$ write $Bu=B(u,-)\in D^*$. Let
$\mathcal S$ be a space of symmetric bilinear forms on
$D$ and $\mathcal A$ a nonzero space of alternating forms.
Use $\mathcal S u$ and $\mathcal A u$ for their spaces of
values. The support of $\mathcal A$ is the span of all
$\mathcal A u$.

\begin{theorem}\label{jor:sharp:main}
Suppose every pair annihilated by all forms of $\mathcal S$
is annihilated by all forms of $\mathcal A$. Equivalently,
$\mathcal A u\subseteq\mathcal S u$ for every $u\in D$.
Set $b=\max_u\dim\mathcal S u$. Then $b\ge2$ and
the support dimension $d$ of $\mathcal A$ satisfies
\[
                         d\le\left\lfloor\frac{(b+1)^2}4
                                      \right\rfloor .
\]
There is a common isotropic subspace for $\mathcal A$
of codimension $b-1$. The dimension bound is attained
for each $b\ge2$.
\end{theorem}

\begin{proof}
Choose $u$ with $\dim\mathcal S u=b$, $\mathcal A u\ne0$
and $Q(u,u)\ne0$ for some $Q\in\mathcal S$. These nonempty
open conditions can be imposed together by the minor tests,
polarization and infinitude of $k$. Put
\[
 E=\mathcal S u,\quad F=E\cap u^\perp,\quad
 R=\mathcal A u,\quad K=E^\perp\subseteq D .
\]
Then $0\ne R\subseteq F$, so $t=\dim F=b-1\ge1$.
Choose a linear lift $f\mapsto S_f$ from $E$ to
$\mathcal S$ with $S_f u=f$.

\paragraph{Two coefficient comparisons.}
If $B\in\mathcal S+\mathcal A$ satisfies $Bu=0$, then
for every $w\in D$ we have
\begin{equation}\label{jor:sharp:two}
                         Bw\in E,\qquad S_{Bw} w\in E .
\end{equation}
Indeed choose $Q_1,\ldots,Q_b\in\mathcal S$ with the
$Q_i u$ a basis of $E$. For each nonzero $s\in k$ the
columns $Q_i(u+sw)$ together with $Bw=s^{-1}B(u+sw)$
have rank at most $b$ by the hypothesis. Their exterior
product vanishes identically in $s$. At $s=0$ this gives
the first assertion. For $s\ne0$ replace the last column
by $Bw-S_{Bw}(u+sw)=-sS_{Bw}w$. All columns still belong
to $\mathcal S(u+sw)$. Dividing the last by $-s$ and
specializing the exterior product again gives the second
assertion. In particular any symmetric form in $\mathcal S$
killing $u$ kills $K$ by the first assertion and symmetry.

\paragraph{The maps on $R$.}
For $\eta\in\mathcal A$ put $r=\eta u$, $B=\eta-S_r$.
Since $B(D)\subseteq E$, transposing gives
$\eta y=-S_r y$ for every $y\in K$. Thus
$By=-2S_r y\in E$ and $(S_r y)(u)=r(y)=0$.
This shows that $K+ku$ is common isotropic of codimension
$b-1$. Define
\[
               M_y:R\longrightarrow F,\qquad
                    M_y r=S_r y\qquad (y\in K).
\]
The kernel of $y\mapsto M_y$ lies in the common radical
of $\mathcal A$, so
\begin{equation}\label{jor:sharp:count}
                  d\le b+\dim\{M_y:y\in K\}.
\end{equation}

For $y\in K$ define $N_y:F\to D^*$ by $N_y f=S_f y$.
It extends $M_y$. We claim
\begin{equation}\label{jor:sharp:commute}
               N_{y'} M_y r=N_y M_{y'}r
              \qquad(y,y'\in K,\ r\in R).
\end{equation}
Use the same $B=\eta-S_r$. Polarize the second assertion
of \eqref{jor:sharp:two} in $w,y$, and evaluate at $y'$.
Since $By=-2M_y r$, this gives
\[
          2 S_{M_y r}(w,y')= S_{Bw}(y,y').
\]
The right side is symmetric in $y,y'$. Comparing the
left sides and using symmetry of each lifted form gives
\eqref{jor:sharp:commute}.

We also have, with $\iota:F\to D^*$ the inclusion,
\begin{equation}\label{jor:sharp:prescribed}
                   R\subseteq(\iota-N_y)F\qquad(y\in K).
\end{equation}
Indeed $S_r(u-y)=r-M_y r$ and $\eta(u-y)=r+M_y r$
both belong to $\mathcal S(u-y)$, so $R\subseteq
\mathcal S(u-y)\cap F$. If $S\in\mathcal S$ satisfies
$S(u-y)\in F$, then $f=Su$ belongs to $F$ since
$S(y,u)=0$. The form $S-S_f$ kills $u$, hence kills
$K$, so $S(u-y)=f-N_y f$.

\paragraph{Maximal evaluation.}
Take $r_0\in R$ maximizing the dimension $l$ of
$W=\{M_y r_0:y\in K\}\subseteq F$. If $l=0$ all $M_y$
vanish, giving the bound directly. Assume $l>0$.
The kernel of evaluation at $r_0$
in the space of the $M_y$ consists of maps with image
in $W$. This follows by the first column argument in
\eqref{jor:sharp:two}, applied to these maps at $r_0$ using
$l$ independent columns. For any $y$ with $M_y r_0=0$,
equation \eqref{jor:sharp:commute} also gives $N_y W=0$.

If $r_0\notin W$, these kernel maps vanish on
$R\cap(W+kr_0)$ and take values in $W$. Their dimension
is at most $l(t-l-1)$. If $r_0\in W$, choose $y$ with
$M_y r_0=r_0$. Then \eqref{jor:sharp:commute} gives
$N_y w=w$ on $W$, so \eqref{jor:sharp:prescribed} implies
$\dim R\le t-l$. The kernel maps vanish on $kr_0$ and
again have dimension at most $l(t-l-1)$.
Adding the $l$ dimensions at $r_0$ gives
\[
                  \dim\{M_y:y\in K\}\le l(t-l)
                                   \le \lfloor t^2/4\rfloor .
\]
Apply \eqref{jor:sharp:count} and use
$b+\lfloor(b-1)^2/4\rfloor=\lfloor(b+1)^2/4\rfloor$.

\paragraph{Attainment.}
Let $m=\lfloor(b+1)/2\rfloor$, $n=b-m$, let $U$ be
the polynomials of degree below $m$ in one variable
and let $W_0$ have dimension $n$.
On $D=U\oplus\operatorname{Hom}(U,W_0)$ take the scalar
components of
\[
              (uv,Av+Bu)\qquad\text{and}\qquad Av-Bu
\]
on inputs $(u,A),(v,B)$ as the symmetric and alternating
spaces, respectively. The product $uv$ is ordinary
polynomial multiplication. Its vanishing forces $u=0$
or $v=0$, giving the pair condition. The alternating
space has zero common radical, by varying $v$ and $B$.
The symmetric evaluation has rank $m+n$ at $u\ne0$
and at most $n$ at $u=0$. Thus $d=m(n+1)$ attains
the bound.
\end{proof}

\subsection{Directions annihilating the action radical}\label{jor:zero:sec}

Let $k$ be algebraically closed of characteristic $p>2$,
let $D,T$ be finite-dimensional $k$-spaces with $N=\dim T>0$,
and let $\mathfrak n$ be a commutative nilpotent subalgebra
of $\operatorname{End}_k T$ generated without identity by
the image of a linear map $X:D\to\mathfrak n$. Suppose
$\mathfrak n^2\ne0$ and $\mathcal A\subseteq\Lambda^2 D^*$
is a nonzero space of forms. For each $\eta\in\mathcal A$
assume there is a linear map $Y:D\to\operatorname{End}_k T$
satisfying
\[
           [X(u),Y(v)]-[X(v),Y(u)]=\eta(u,v)1_T.
\]
Tracing gives $p\mid N$. Put $q=N/p$, $e=\dim\mathfrak n^2$,
and, as in the proof of Theorem~\ref{alt:diff:main}, use
\[
 H=\{v:X(v)\mathfrak n=0\},\quad m=\dim D/H,\quad
 L=\langle\eta(-,v):v\in H,\ \eta\in\mathcal A\rangle,\quad
 a=\dim L .
\]
Write $d$ for the support dimension of $\mathcal A$.

\begin{theorem}\label{jor:zero:main}
For any $v\in H$ and $\eta\in\mathcal A$ with
$\chi=\eta(-,v)\ne0$, every product of $q$ operators
from $X(\ker\chi)$ kills $\mathfrak nT$.
If $a\ge2$ and $q<p$ then $\mathfrak n^{q+1}=0$.
\end{theorem}
\begin{proof}
Take $u$ with $\chi(u)=1$, and put $x=X(u)$,
$z=X(v)$, $K=Y(v)$, $A=xK$. We have $xz=zx=0$ and
$[x,K]=1_T+[z,Y(u)]$. Use Lemma~\ref{jor:inside:main}
for $A$ on $xT$. The multiplicities are the counts of
interior unit steps on the cycles of Lemma~\ref{jor:cycle:main},
with endpoints omitted. In particular every multiplicity
is at most $q$. For zero the bound improves to
$q-\dim\ker Z$, where $Z:T/xT\to\ker x$ is induced by $z$.
Indeed subdividing a cycle of weight $lp$ into unit
steps visits each element of its coset of $\mathbb F_p$
exactly $l$ times, counting each terminal point but
omitting the initial point of each step. Among the
endpoints to remove, zero occurs with at least the
nullity of $Z$, by the multiplicity of zero in $PZ$.

On $\mathfrak nT/xT$ the operator $A$ is zero.
Since $\mathfrak nT\subseteq\ker z$, the extra multiplicity
is at most
\[
       \dim\ker z-\dim xT=\dim\ker Z.
\]
Thus every generalized eigenspace of $A$ on $\mathfrak nT$
has dimension at most $q$. For $w\in\ker\chi$ we have
\[
   [X(w),A]=x[z,Y(w)]=-xY(w)z,
\]
which vanishes on $\mathfrak nT$. The operators in
$X(\ker\chi)$ therefore preserve those eigenspaces.
They are commuting nilpotents, so a product of $q$
vanishes on each by simultaneous strict triangularity.

If $a\ge2$, there are two independent contractions with
either the same $v$ or the same $\eta$. Indeed, if
two independent values of the bilinear contraction
map have both arguments different, examine the two
cross values. Each nonzero cross value gives an
independent pair sharing one argument. If both vanish,
add the two $v$ arguments and retain the two forms.
Thus an entire plane in $L$ consists of contractions.
Every direction lies in the kernel of some nonzero
contraction in this plane. We obtain
$X(w)^q\mathfrak nT=0$ for all $w$. Polarize using
$q!$ invertible to conclude that all products of $q$
generators kill $\mathfrak nT$, as required.
\end{proof}

\begin{theorem}\label{jor:zero:dim}
Suppose $X(u)^{p-1}=0$ for all $u\in D$. Then
\[
         d-(q+1)^2\le m\le 2e(e+1).
\]
Moreover either $2e(e+1)\ge d$ or $e\ge d-(q+1)^2$.
\end{theorem}
\begin{proof}
Write $C=\{w\in T:\mathfrak n w=0\}$ and
$b=\max(\dim T/\mathfrak nT,\dim C)$.
The maps $X(v)$ with $v\in H$ factor as maps from
$T/\mathfrak nT$ into $C$. Let $H'$ be a complement
in $H$ of its intersection with the common radical of
$\mathcal A$. For any nonzero $v\in H'$ choose a detecting
form and partner $u$ as in the preceding proof. In the
notation there, Lemma~\ref{jor:cycle:main} gives
\[
        \operatorname{rank} X(v)\ge \dim\ker x-q\ge b-q
\]
since $C\subseteq\ker x$ and $xT\subseteq\mathfrak nT$.
The map $X$ is injective on $H'$. Indeed if $z=0$ the commutator
equation reads $[x,K]=1_T$, which can occur for a nilpotent
$x$ only if all its Jordan block sizes are divisible by $p$.
This follows by taking the trace in each diagonal Jordan
block, and is excluded by the hypothesis.

Pad these matrices with zeros to size $b$ by $b$. A linear
space of such matrices in which each nonzero member has
rank at least $b-q$ has dimension at most $(q+1)^2$.
For $b\le q+1$ this is immediate. Otherwise put $c=b-q-1$.
The cone of rank at most $c$ matrices has dimension
at least $2bc-c^2$, since the first $c$ rows and columns
are arbitrary when the leading $c$ by $c$ minor is
invertible, with the remaining block then determined.
To see directly that at least $2bc-c^2$ linear equations
are needed to cut this cone down to zero, take its
homogeneous coordinate ring. By the Nullstellensatz
the quotient by such equations is finite-dimensional,
since each coordinate becomes nilpotent. Thus the ring
is a finite module over the algebra generated by those
linear forms, by lifting a homogeneous basis and inducting
on degree. If there are $l$ forms, the dimension through
degree $n$ is $O((n+1)^l)$. The $2bc-c^2$ free coordinates
above are algebraically independent, so $l\ge 2bc-c^2$.
This proves the bound. In particular
$d-m\le\dim H'\le(q+1)^2$.

For the upper bound on $m$, take a pair $u,v$ detected
by some form, and let $W$ be the common kernel in
$\mathfrak n$ of multiplication by $X(u),X(v)$.
It has codimension $c\le2e$. Multiplying the mixed
equation by $w\in W$ on both sides gives $w^2=0$.
Hence $W^2=0$ by polarization. The kernel in $W$ of
\[
      W\longrightarrow\operatorname{Hom}(\mathfrak n/W,\mathfrak n^2),
                 \qquad w\longmapsto (z\mapsto wz),
\]
is the full annihilator of $\mathfrak n$ in itself.
Its codimension in $\mathfrak n$ is at most $c+ce$.
Pulling back by $X$ gives $m\le 2e(e+1)$.

If $a=0$ then $H$ lies in the common radical of all
the forms and $m\ge d$. Otherwise the quadratic
differentiation calculation in the proof of Theorem~\ref{alt:diff:main}
uses only the mixed identity and yields
$e\ge am-\binom a2\ge m$. This proves the alternative.
\end{proof}

\subsection{All powers of the action radical}\label{jor:higher:sec}

Let $k$ be a field of odd characteristic $p$, let $D$ and
$T$ be finite-dimensional $k$-spaces with $T\ne0$, and
let $\mathfrak n\subseteq\operatorname{End}_k T$ be a
commutative nilpotent algebra generated, without identity,
by the image of a linear map $X:D\to\mathfrak n$.
Assume $\mathfrak n^2\ne0$. Put $r=\max\{i:\mathfrak n^i\ne0\}$ and assume $2\le r<p$.
Suppose a space $L\subseteq D^*$ of dimension $a\ge1$
has the following property. For each $\chi\in L$ there
exists an endomorphism $K$ of $T$ such that
\begin{equation}\label{jor:higher:rule}
         b[X(u),K]c=\chi(u)bc
          \qquad (u\in D,\ b,c\in\mathfrak n).
\end{equation}

\begin{theorem}\label{jor:higher:main}
Let $U\subseteq D$ pair perfectly with $L$.
The logarithms in the application below are examples of
the operators $X(u)$. The subalgebra generated by
$X(U)$ in $\operatorname{gr}_{\mathfrak n}(k1_T+\mathfrak n)$,
with the identity included and generators taken in
degree one, is isomorphic to
\[
                     \operatorname{Sym}(U)/
                            \operatorname{Sym}^{>r}(U).
\]
In particular for $1\le i\le r$ one has
\[
      \dim(\mathfrak n^i/\mathfrak n^{i+1})
             \ge \binom{a+i-1}i,\qquad
      \dim\mathfrak n^2\ge\binom{a+r}r-a-1.
\]
Every $u\in D$ outside the annihilator of $L$ has
$X(u)^r\ne0$.
\end{theorem}

\begin{proof}
Write $E(F)$ for evaluation of a polynomial $F\in
\operatorname{Sym}(D)$ at $X$, and use
$\partial_\chi$ for the derivation sending $u$ to
$\chi(u)$. First, for every polynomial $F$ whose terms
all have degree at least two, and $z=X(t)$, we claim
\begin{equation}\label{jor:higher:tel}
 E(F)Kz-zKE(F)=E(\partial_\chi F)z-\chi(t)E(F).
\end{equation}
For a monomial $F=uG$ put $x=X(u)$, $y=E(G)$.
Expand the left side as
\[
             x[y,K]z-x[z,K]y+z[x,K]y .
\]
For the first term expand the commutator by the product
rule on $G$ and use \eqref{jor:higher:rule}, since the
outside factors on both sides remain in $\mathfrak n$.
This gives $xE(\partial_\chi G)z$. The two other terms
give $-\chi(t)xy+\chi(u)zy$, proving the claim by linearity.

Suppose $E(F)=0$ and $F$ has no terms below degree $i\ge2$.
For any list of $l$ derivatives in $L$, $0\le l\le i$,
write $F_l$ for their successive application to $F$.
We show that
\begin{equation}\label{jor:higher:iterate}
                         E(F_l)\mathfrak n^l=0 ,
\end{equation}
with the zeroth power taken in the unital algebra.
This holds for $l=0$. Given the assertion for $l<i$,
take any product $G$ of $l$ letters, including $1$ when
$l=0$. Then $F_l G$ has zero evaluation and still has
no terms below degree $i$. Apply \eqref{jor:higher:tel} to
this polynomial with the next functional. We obtain
\[
  E(F_{l+1})E(G)z + E(F_l) E(\partial_\chi G)z=0.
\]
The second term is zero by induction, as the last two
factors have joint order at least $l$ when $l>0$.
The products $E(G)z$ generate the ideal
$\mathfrak n^{l+1}$, proving \eqref{jor:higher:iterate}.

If a nonzero $Q\in\operatorname{Sym}^i U$, $2\le i\le r$,
has $E(Q)\in\mathfrak n^{i+1}$, subtract a polynomial in
$D$ of degrees at least $i+1$ with that evaluation.
For the resulting relation $F$, choose $i$ derivatives
in $L$ extracting a nonzero coefficient of $Q$ times a
product of factorials. These are invertible since $i<p$.
Then $E(F_i)$ is a nonzero scalar plus a nilpotent, hence
a unit. This contradicts \eqref{jor:higher:iterate} at $l=i$.
A relation in degree one would give one in degree two
by squaring. This proves the algebra description and the
bounds. Any $u$ outside the annihilator of $L$ can be
included in such a space $U$, proving the final assertion.
\end{proof}

\subsection{Consequences for the top cohomology action}\label{jor:app:sec}

Let $p$ be an odd prime, $h\ge1$, $E=(\mathbb Z/p)^h$
and $k=\overline{\mathbb F}_p$. Put $J=\ker(kE\to k)$
and $D=J/J^2$. For a connected nonempty finite free
$E$-CW complex $X$ write $M=H^*(X;k)$, $V=M_1$,
$s=\max\{i:M_i\ne0\}$ and $j=h-s$. Assume
\begin{equation}\label{jor:app:hyp}
 V\text{ generates }M,\quad J^pV=0,\quad
            (J^{p-1}V)M_{s-1}=0,\qquad \dim M<2^h .
\end{equation}
Here $\dim$ denotes dimension over $k$.
The case $V=0$ would give Euler characteristic one,
impossible for this action. As in Subsection~\ref{alt:severalpairs:sec},
let $\mathcal A$ consist of the first connecting classes
$f(a)$ for $a\in J^{p-1}V$. Here $f(a)$ is the composite
of the invariant map $k\to V$ sending $1$ to
$a$ and the first connecting morphism $V\to k[2]$ of
the cochains. These are alternating forms on $D$.
Call $u,v\in J$ detected if some such form is nonzero on
their images in $D$.

Let $T$ be a nonzero $kE$-module direct summand of $M_s$.
Write $X_w$ for the action of $w\in J$ on $T$.
We use $\mathfrak n$ for the image of $J$ in
$\operatorname{End}_k T$ and set
\[
       e=\dim\mathfrak n^2,\qquad
       q=\dim T/p,\qquad r=\max\{i\ge0:\mathfrak n^i\ne0\}.
\]

\begin{lemma}\label{jor:app:bridge}
One has $j\ge1$, support dimension $d$ of $\mathcal A$
at least $jp$, $q$ a positive integer, and $r\ge2$.
The action of $J$ on $T$ satisfies \eqref{jor:lifts:mixed}
with $L=J$ there. If $J^{p-1}T=0$, then logarithms
of a group basis give a linear family on $D$ satisfying
\eqref{jor:inside:mixed}.
\end{lemma}
\begin{proof}
All the assumptions on cohomology descend to the prime
field by scalar extension. The support and degree bounds
follow from Lemma~\ref{alt:severalpairs:rank} and its setup and the
nonzero square from Theorems~\ref{alt:shared:top} and \ref{alt:three:main}.
For $\eta=f(a)$, the product identity of the proof of Lemma~\ref{lt2p:change:class} gives $\eta\otimes 1_{M_s}=0$ before taking
trace, since $a$ kills $M_{s-1}$ and $M_s$. Project this
identity to $T$. In a group basis $g_i$, the mixed
positions of the coboundary equation now read
\[
      D_i H_l-D_l H_i=\eta_{il}1_T,\qquad
      D_i H=g_i H g_i^{-1}-H
\]
for some endomorphisms $H_i$, as in
the proof of Theorem~\ref{alt:shared:top}. Here the coordinates on $D$
are given by the classes of $g_i-1$. The mixed equations
hold without the square-zero hypothesis used for the
subsequent block decomposition there.

Following the proof of Theorem~\ref{ind:single:action}, write
\[
             [X_w,-]=\sum_i A_i(w)D_i
\]
where $X_w$ is the action of $w\in J$ and the $A_i(w)$
belong to the commutative algebra generated by left
and right multiplications by $kE$ on $\operatorname{End}_k T$.
In fact choose fixed polynomial expressions for a basis
of $J$ in $g_i-1$ and extend linearly. Telescope the
difference of the left and right evaluations, using
$[g_i-1,H]=(D_i H)g_i$. The residue of $A_i(w)$ is
the $i$th coordinate of $\bar w\in D$ because terms
of degree at least two leave a radical factor.
Take $K_v=\sum_i A_i(v)H_i$. The mixed equation gives
\[
       [X_w,K_v]-[X_v,K_w]
          =\sum_{i,l}\eta_{il}A_i(w)A_l(v)(1_T),
\]
which has exactly the required residue.
In particular a detected pair yields an identity after
right multiplication by a unit as in the proof of
Theorem~\ref{jor:lifts:main}, so trace gives $p\mid\dim T$.

For the last assertion use the linear section sending the
$i$th basis vector to $w_i=\sum_{n=1}^{p-1}
(-1)^{n-1}(g_i-1)^n/n$. For logarithmic coordinates
see \cite[Section 15.1]{PW5}. In the preceding
telescoping take the displayed expressions for $w_i$.
Only $A_i(w_i)$ is needed, and on $1_T$ it gives
\[
           g_i\sum_{n=1}^{p-1}(-1)^{n-1}(g_i-1)^{n-1}
                         =1_T-(g_i-1)^{p-1}=1_T .
\]
Thus the mixed equations have scalar right sides on
this section. The logarithms generate $\mathfrak n$
by their linear terms and nilpotence.
\end{proof}

\begin{theorem}\label{jor:app:prime}
Under \eqref{jor:app:hyp}, suppose $\dim T=p$ and
$J^{p-1}T=0$. Every detected pair of elements in $J$
has nonzero product on $T$.
For any linear section $\sigma:D\to J$ of the quotient
let $b$ be the largest rank, over $u\in D$, of the map
\[
    D\longrightarrow\operatorname{End}_k(T),\qquad
              v\longmapsto X_{\sigma(u)}X_{\sigma(v)}.
\]
Then
\[
       jp\le d\le\left\lfloor\frac{(b+1)^2}{4}\right\rfloor,
       \qquad e\ge b\ge \lceil 2\sqrt{jp}\,\rceil-1 .
\]
\end{theorem}
\begin{proof}
At $p=3$ the hypotheses are incompatible by
Lemma~\ref{jor:app:bridge}. Apply Theorem~\ref{jor:lifts:main} using Lemma~\ref{jor:app:bridge},
since the image of $J^2$ is $\mathfrak n^2$.
Take for $\mathcal S$ all scalar components of the
symmetric bilinear map
$(u,v)\mapsto X_{\sigma(u)}X_{\sigma(v)}$.
The pair condition in Theorem~\ref{jor:sharp:main} holds by the
first assertion. The ranks used to define $b$ agree with
the symmetric evaluation ranks by transposition.
The theorem follows since the products lie in
$\mathfrak n^2$.
\end{proof}

\begin{theorem}\label{jor:app:general}
Under \eqref{jor:app:hyp} suppose $J^{p-1}T=0$.
Then
\[
         2e(e+1)\ge jp \qquad\text{or}\qquad
                            e\ge jp-(q+1)^2 .
\]
If $e<\min(\sqrt{jp}/2,p/2)$, then
\[
                        e\ge\binom{j+r}r-j-1 .
\]
Under this last strict upper bound on $e$, if $j\ge2$
and $q<p$, then $J^{q+1}T=0$.
\end{theorem}
\begin{proof}
Use the logarithms from Lemma~\ref{jor:app:bridge}.
The first alternative statement follows from
Theorem~\ref{jor:zero:dim}. Use $H,L,m,a$ of
Subsection~\ref{jor:zero:sec}. Under the strict upper bound,
$a=0$ is impossible as $d\le m\le2e(e+1)\le4e^2<jp$
would follow.
If $1\le a<j$, the descent argument of
the proof of Theorem~\ref{alt:diff:main} gives $(a+1)m\ge(j-a)p$.
The forms are defined over the prime field, so
the Frobenius translates of $L,H^\perp$ obey the same
containment, and the subgroup bound in Lemma~\ref{alt:severalpairs:rank}
applies to the annihilator of the intersection of the
translates of $L$. The quadratic estimate used in
Theorem~\ref{jor:zero:dim} then gives
$e\ge am-\binom a2\ge(a+1)m/2\ge p/2$, also impossible.
Consequently $a\ge j$. For $v\in H$, multiply
\eqref{jor:inside:mixed} on both sides by arbitrary radical
operators to obtain \eqref{jor:higher:rule} for
$\chi=\eta(-,v)$. Extend by linearity to $L$.
Since $2\le r\le p-2$, Theorem~\ref{jor:higher:main}
applies, giving the binomial estimate by restriction to
a $j$-dimensional subspace of $L$.
For the last assertion use Theorem~\ref{jor:zero:main}.
\end{proof}

\begin{corollary}\label{jor:app:range}
Retain the notation and basic topological setup of this
section, without assuming \eqref{jor:app:hyp}. Assume generation
by $V$ and $J^p V=0$. Suppose for some integer
$K\ge2$ that
\[
        h\le Kp,\qquad
        p>2\left((2K-1)8K(2K+1)8^K\right)^{2^{K-1}}.
\]
If the top group has a $p$-dimensional module direct
summand $T$ with $e<\lceil2\sqrt{p}\,\rceil-1$, then
$\dim M\ge2^h$.
\end{corollary}
\begin{proof}
A deficit gives the product vanishing and $J^{p-1}T=0$
by the proof of Theorem~\ref{sup:pack:main} through the short actions,
as in Corollary~\ref{alt:final:main}. Theorem~\ref{jor:app:prime}
contradicts the strict bound since $j\ge1$.
\end{proof}

\section{Isotropic kernels and square-root product bounds}\label{sec:iso}
\subsection{Two estimates for arbitrary summand dimension}\label{iso:exceptions:sec}

Assume the setup of Subsection~\ref{jor:app:sec}. In detail, let
$p$ be an odd prime, $E=(\mathbb Z/p)^h$ with $h\ge1$,
$k=\overline{\mathbb F}_p$ and $J$ the augmentation ideal
in $kE$. On a connected nonempty finite free $E$-CW
complex let $M$ be the ordinary cohomology algebra over
$k$, generated by $V=M_1$ in degree one. Let $s$ be its
highest occupied degree. Assume
\[
        J^p V=0,\qquad (J^{p-1}V)M_{s-1}=0,\qquad
                       \dim M<2^h .
\]
Let $T$ be a nonzero $kE$-module direct summand of $M_s$
with $J^{p-1}T=0$. Write $N=\dim T=pq$, where $q$ is
a positive integer by Lemma~\ref{jor:app:bridge}.

Put $D=J/J^2$, and let $\mathcal A=f(J^{p-1}V)\subseteq
\Lambda^2 D^*$ be the space of first connecting forms.
Here $f(a)$ is obtained by evaluating the first connecting
morphism $V\to k[2]$ of the cochains at $a\in J^{p-1}V$.
A pair in $D$ is detected if some form in $\mathcal A$
takes a nonzero value on it. Put $j=h-s$.
The support dimension $d=\dim\sum_u\mathcal A u$
satisfies $d\ge jp$ and $j\ge1$ by Lemma~\ref{jor:app:bridge}.
For any linear section $\sigma:D\to J$ denote the action
of $\sigma(u)$ on $T$ by $X_u$. Take $\mathcal S$ to be
the space of all scalar components of the symmetric
bilinear map $(u,v)\mapsto X_uX_v$. For a bilinear form
$B$ write $Bu=B(u,-)$, and set $c=\max_u\dim\mathcal A u$.

\begin{lemma}\label{iso:exceptions:low}
The space $\mathcal A$ is spanned by alternating forms
of rank at most $2c$.
\end{lemma}
\begin{proof}
For $w\in J^{p-2}V$ define $L_w:D\to\mathcal A$ by
$L_w(x)=f(\sigma(x)w)$. This does not depend on the
section since $J^2 w=0$. The three-index cocycle equation
in the proof of Theorem~\ref{eq2p:pairplane:main} and the proof of Lemma~\ref{alt:severalpairs:rank}, extended by trilinearity
from the group basis, is
\[
    L_w(x)(y,z)=L_w(y)(x,z)-L_w(z)(x,y).
\]
For repeated basis indices this follows by alternation.
The map $y\mapsto L_w(y)(x,-)$ has image contained in
$\mathcal A x$. Thus $L_w(x)$ is the difference of a
matrix of rank at most $c$ and its transpose.
These forms span $\mathcal A$ since products of one
augmentation variable with $J^{p-2}V$ span $J^{p-1}V$.
\end{proof}

\begin{lemma}\label{iso:exceptions:point}
For every $u\in D$,
\[
         \dim(\mathcal S u+\mathcal A u)-\dim\mathcal S u
                                      \le(q+1)^2 .
\]
In particular if $b=\max_u\dim\mathcal S u$ and
$n=\max_u\dim(\mathcal S u+\mathcal A u)$, then
$0\le n-b\le(q+1)^2$.
\end{lemma}
\begin{proof}
Fix $u$, put $x=X_u$, and define
\[
          K=(\mathcal S u)^\perp=\{v\in D:xX_v=0\}.
\]
Take $K'$ complementary in $K$ to
$K\cap(\mathcal A u)^\perp$. Its dimension is the rank
of the restriction of $\mathcal A u$ to $K$, exactly
the difference in the statement.

For each $0\ne v\in K'$ the pair $u,v$ is detected by
some $\eta\in\mathcal A$. Write $z=X_v$. Then $xz=zx=0$,
and there are endomorphisms $P,Q$ with
\[
                           [x,P]=1_T+[z,Q].
\]
Indeed Lemma~\ref{jor:app:bridge} gives the mixed equation
for arbitrary lifts of the directions. Its right side
is a unit in the action algebra since its residue is
$\eta(u,v)\ne0$. Multiply on the right by the inverse,
which commutes with both actions.

Put $m=\dim T/xT=\dim\ker x$. By Lemma~\ref{jor:cycle:main},
$\operatorname{rank}z\ge m-q$. Here $m>q$ since the
$m$ blocks of $x$ each have size at most $p-1$ and
$N=pq$. The maps $z$ factor from $T/xT$ to $\ker x$.
Consequently $K'$ maps injectively to a linear space
of $m$ by $m$ matrices whose nonzero members have
rank at least $m-q$. Its dimension is at most $(q+1)^2$
by the determinantal count in the proof of Theorem~\ref{jor:zero:dim}.
Indeed the claim is immediate if $m=q+1$, and otherwise
the rank-at-most-$(m-q-1)$ cone has codimension $(q+1)^2$
and meets this linear space only at zero.
\end{proof}

\subsection{Differentiating an isotropic kernel}\label{iso:moving:sec}

Let $D$ be finite-dimensional over an infinite field of
characteristic different from two. Let $\mathcal S$ and
$\mathcal A$ be nonzero spaces of symmetric and alternating
bilinear forms respectively. Write $Bu=B(u,-)$ and put
\[
 b=\max_{u\in D}\dim\mathcal S u,\quad
 n=\max_{u\in D}\dim(\mathcal S u+\mathcal A u),\quad
 d=\dim\sum_{u\in D}\mathcal A u .
\]
Assume that on a nonempty Zariski open set of $u$ the
kernel $U_u=(\mathcal S u)^\perp\subseteq D$ is isotropic for
every member of $\mathcal A$.

\begin{theorem}\label{iso:moving:bound}
With this notation one has
\[
 d\le
 \begin{cases}
     \lfloor(n+1)^2/4\rfloor &\text{if } n>b,\\
     b+\lfloor b^2/4\rfloor &\text{if } n=b .
 \end{cases}
\]
In either case, if
$\delta_*=\max_u\big(\dim(\mathcal S u+\mathcal A u)
                         -\dim\mathcal S u\big)$, then
$2\sqrt d\le b+\delta_*+1$.
\end{theorem}

\begin{proof}
Choose $u$ in the indicated open set attaining both rank
maxima and such that $Q(u,u)\ne0$ for some $Q\in\mathcal S$.
This is possible by infinitude and polarization.
Set
\[
 E_0=\mathcal S u,\quad R=\mathcal A u,\quad
 E=E_0+R,\quad F=E_0\cap u^\perp,\quad
 U=E_0^\perp,\quad K=E^\perp .
\]
Thus $\dim F=b-1$ and $\dim(E\cap u^\perp)=n-1$.
Lift $f\in E_0$ linearly to $S_f\in\mathcal S$ with
$S_f u=f$. For $y\in K$ put
\[
      M_y:R\to F,\quad M_y(\eta u)=\eta y,\qquad
      N_y:E_0\to D^*,\quad N_y f=S_f y .
\]
Indeed $\eta y$ annihilates $U$ by isotropy and $u$
by $y\in K$. To check well-definedness, use the first
column comparison of the proof of Theorem~\ref{jor:sharp:main} for
the sum of the two spaces. If $B\in\mathcal S+\mathcal A$
kills $u$ then $B(D)\subseteq E$. For any $w$ the
column $Bw$ evaluated as $t^{-1}B(u+tw)$ for $t\ne0$,
together with $n$ columns of the sum evaluated at $u+tw$
independent at $t=0$, has rank at most $n$. Specializing
the exterior product gives the claim. Taking $B=\eta$
when $\eta u=0$ shows $\eta y=0$, as needed.
For $f=\eta u\in R\cap E_0$ apply it to $B=\eta-S_f$
and transpose, obtaining $M_y f=-N_y f$.
Finally $\ker(y\mapsto M_y)$ in $K$ lies in the common
radical, so
\[
                         d\le n+\dim\{M_y:y\in K\}.
\]

\paragraph{Moving both inputs.}
For all $y,y'\in K$ we have
\begin{equation}\label{iso:moving:commute}
                        N_y M_{y'}= N_{y'}M_y .
\end{equation}
Fix $w\in D$. Along $u+tw$ the kernels $U_{u+tw}$
have the same dimension near $0$. Choose rational vectors
$y(t),y'(t)$ regular at $0$ in these kernels with values
$y,y'$ at zero, using row reduction on a fixed nonzero
$b$-minor and fixing the free coordinates.
Write $a,a'$ for the linear coefficients in the expansions
of the two vectors. For $f\in E_0$ the equation
$S_f(u+tw,y(t))=0$ gives $f(a)=-(N_y f)(w)$, and
similarly for $a'$. Isotropy gives
\[
               0=\eta(a,y')+\eta(y,a')
                =(N_y M_{y'}(\eta u)-N_{y'} M_y(\eta u))(w)
\]
by taking the linear coefficient of
$\eta(y(t),y'(t))=0$. These identities of rational functions
hold since the field is infinite and the chosen open
condition holds at zero. This proves \eqref{iso:moving:commute}.

\paragraph{Dimension.}
Put $\mathcal M=\{M_y:y\in K\}$. Choose $r\in R$
maximizing $l=\dim W$ for $W=\mathcal M r\subseteq F$.
If $n>b$ also choose $r\notin F$, possible since
$R\not\subseteq E_0$ in that case. If $M_y r=0$, then
$M_y R\subseteq W$ by the first column comparison for
$\mathcal M$ at $r$, and $N_y W=0$ by
\eqref{iso:moving:commute}. Therefore $M_y$ kills
$R\cap(W+kr)$ since it agrees with $-N_y$ on $R\cap F$.
Both $W$ and $r$ lie in $E\cap u^\perp$. The dimension of
$R/(R\cap(W+kr))$ is at most $n-1-l$, and at most
$n-2-l$ if $n>b$. Thus evaluation and its kernel give
\[
           \dim\mathcal M\le
             \begin{cases}
                 l(n-1-l) & (n>b),\\
                 l(n-l) & (n=b).
             \end{cases}
\]
Maximizing these quadratics proves both bounds.
For the final claim, $n\le b+\delta_*$. If $n=b$ and
$\delta_*>0$ use $4b+b^2<(b+2)^2$. When $\delta_*=0$,
the pointwise containment supplies the sharper bound
of Theorem~\ref{jor:sharp:main} directly.
\end{proof}

\begin{corollary}\label{iso:moving:top}
In the setting of Subsection~\ref{iso:exceptions:sec}, let
$j=h-s$, and let $b$ be the maximum rank of the maps
$v\mapsto X_uX_v$ over $u\in D$. For every linear section,
\[
                2\sqrt{jp}\le b+1+(q+1)^2 .
\]
\end{corollary}
\begin{proof}
Since the chosen lifts generate the image radical and
its square is nonzero by Lemma~\ref{jor:app:bridge},
polarization gives $X_u^2\ne0$ on a nonempty open set.
For such $u$, any $v,w\in U_u$ have $X_vX_u=X_wX_u=0$.
Multiply the mixed equation for $v,w$ from
Lemma~\ref{jor:app:bridge} by $X_u$ on both sides. The left
side vanishes, so the right side cannot have been a unit.
Thus $\eta(v,w)=0$ for every $\eta\in\mathcal A$.
The claim follows from Theorem~\ref{iso:moving:bound} and
Lemma~\ref{iso:exceptions:point} since $d\ge jp$ and the
symmetric ranks are the transposed map ranks.
\end{proof}

\subsection{Exceptional partners and the last radical power}\label{iso:partners:sec}

Keep the hypotheses and notation of Subsection~\ref{iso:exceptions:sec},
with any linear section $\sigma$. Write
$\delta=n-b$ where $b$ and $n$ are the maximum evaluation
ranks of $\mathcal S$ and $\mathcal S+\mathcal A$.
This difference may be smaller than the maximum pointwise
excess $\delta_*$ in Theorem~\ref{iso:moving:bound}.
Let $\mathfrak n$ be the image of $J$ in $\operatorname{End}_k T$
and let $r$ be the largest index with $\mathfrak n^r\ne0$.

\begin{theorem}\label{iso:partners:main}
Suppose $r>q=\dim T/p$. If $\delta>0$ then
\[
                     jp\le d\le n=b+\delta\le b+(q+1)^2 ,
                 \qquad j=h-s .
\]
In this case, for generic $u\in D$, all contractions
$\eta(-,v)$ with $\eta\in\mathcal A$ and $X_u X_v=0$
span a single line on which evaluation at $u$ is nonzero.
\end{theorem}

\begin{proof}
Since $J^{p-1}T=0$, we have $q+1\le r\le p-2$.
For generic $u$ one has $X_u^{q+1}\notin\mathfrak n^{q+2}$.
Indeed the $X_u$ span the radical modulo its square, so their
products of length $q+1$ span the nonzero graded piece
$\mathfrak n^{q+1}/\mathfrak n^{q+2}$. The pure powers
span it as well by polarization. Choose such a $u$
attaining both evaluation maxima. Put
\[
       x=X_u,\qquad U=\{v:xX_v=0\}=(\mathcal S u)^\perp .
\]
Since $\delta>0$ there is a pair $(\eta,v)\in\mathcal A\times U$
with $\eta(u,v)\ne0$.

\paragraph{The arbitrary lifts.}
Fix any such pair and put $z=X_v$, $\chi=\eta(-,v)$.
As in the proof of Lemma~\ref{jor:app:bridge} and Theorem~\ref{jor:lifts:main}, the
mixed equation on the chosen lifts has right side
$R_{wv}\in k1_T+\mathfrak n$ of residue $\eta(w,v)$.
In particular $R_{uv}$ is a unit. Normalize on the
right by its inverse to obtain
\[
                [x,K]=1_T+[z,Y]
\]
where $K=K_v R_{uv}^{-1}$ and $Y=K_u R_{uv}^{-1}$ in
the notation of that proof. On $xT$ set $A=xK$ and
let $\mathfrak b$ be the restriction of $\mathfrak n$.
The generalized eigenspaces of $A$ on $xT$ have
dimension at most $q$ by Lemma~\ref{jor:inside:main}.

The derivation $\Delta=[\,\cdot\,,A]$ preserves
$\mathfrak b$ and $\mathfrak b^2$. Indeed for any lift
$w'\in J$ of $w$, with action $y$, on $xT$ one has
\[
                 [y,A]=x R_{w'v} R_{uv}^{-1},
\]
using the chosen lifts in both subscripts on the right.
The term involving $x[z,K_{w'} R_{uv}^{-1}]$ vanishes
there by $xz=zx=0$. In particular if $w\in\ker\chi$,
then $\Delta(y|_{xT})\in\mathfrak b^2$.

Project $y|_{xT}$ onto the generalized zero eigenspace of
$\Delta$ in $\mathfrak b$, writing the result as $y_0$.
Then $y|_{xT}-y_0\in\mathfrak b^2$ since the other
generalized eigenspaces map into nonzero generalized
eigenspaces or zero in the quotient. Moreover $y_0$
preserves every generalized eigenspace of $A$.
Indeed on a block of maps between two distinct such
spaces the commutator operator is a nonzero scalar plus
a nilpotent. Now $y_0$ is nilpotent, so $y_0^q=0$
on $xT$. It follows that $y^q|_{xT}\in\mathfrak b^{q+1}$.
Lifting the latter restriction to $\mathfrak n^{q+1}$
and multiplying by $x$ gives
\[
                       xy^q\in\mathfrak n^{q+2}
                             \qquad(w\in\ker\chi).
\]

\paragraph{A single line.}
Choose a scalar component of the polynomial
$w\mapsto xX_w^q\bmod\mathfrak n^{q+2}$ nonzero at $u$.
It vanishes on $\ker\chi$ for every detecting pair above.
Thus every such $\chi$ divides this same polynomial,
and there are only finitely many possible lines.
The image of the nonempty open set
$\{(\eta,v)\in\mathcal A\times U:\eta(u,v)\ne0\}$
under the contraction map is irreducible, so lies in
one of these lines. By density every contraction from
$\mathcal A\times U$ lies in this line, which has a
generator nonzero at $u$.

Consequently $U\cap(\mathcal A u)^\perp$ belongs to
the common radical of $\mathcal A$, since evaluation
at $u$ detects every nonzero vector of this line.
That intersection has codimension $n$. The support lower
bound is Lemma~\ref{alt:severalpairs:rank}, and
Lemma~\ref{iso:exceptions:point} bounds $\delta$.
\end{proof}

\subsection{A bound independent of the summand dimension}\label{iso:longline:sec}

Keep the topological hypotheses of
Subsection~\ref{iso:exceptions:sec} and the notation of
Theorem~\ref{iso:partners:main}. In particular $N=pq$ and
$j=h-s$.

\begin{theorem}\label{iso:longline:main}
Suppose $r>q$. Then for every linear section of the
augmentation quotient one has
\[
          b\ge 2\sqrt{jp+1}-2 .
\]
In fact $n>b$ implies $b\ge jp/2$.
\end{theorem}
\begin{proof}
As in Corollary~\ref{iso:moving:top}, the generic kernel is
isotropic for all forms by multiplying the mixed equations
on both sides by $X_u$. For $n=b$,
Theorem~\ref{iso:moving:bound} gives $jp\le d\le b+b^2/4$,
which suffices. Suppose $n>b$. Then $q\ge2$ since at
$q=1$ every detected pair has nonzero product by
Theorem~\ref{jor:app:prime}, giving $\mathcal A u\subseteq\mathcal S u$ at every $u$.

Choose $u$ as in Theorem~\ref{iso:partners:main} and take
$U=(\mathcal S u)^\perp$. The contractions $\eta(-,v)$
for $v\in U$ span one line $k\lambda$. Their values
on $U$ vanish by isotropy, so $U\subseteq\ker\lambda$.
Put $P_0=U^\perp\subset D^*$ and note $\dim P_0=b$.
Every form restricted to $\ker\lambda$ kills $U$.
Equivalently, using a basis of $P_0$ starting with
$\lambda$ and extending it to $D^*$, we have
\[
              \mathcal A\subseteq
                   \lambda\wedge D^*+\Lambda^2 P_0 .
\]
Thus the restricted support has dimension at most $b-1$.

\paragraph{Descent.}
If the line is not defined over the prime field, its
Frobenius translate is a different line. The same
containment holds for the translated line and subspace,
since $\mathcal A$ is defined over the prime field.
Splitting $D^*$ into $P_0+\operatorname{Fr}(P_0)$ and a
complement shows all forms are supported on the first
summand. Indeed the mixed projection must lie in the
tensor product of each of the two lines with the
complement and hence is zero. This gives $jp\le d\le 2b$.

Otherwise $\ker\lambda$ comes from a subgroup $H$ of
codimension one. For $j\ge2$, Lemma~\ref{alt:severalpairs:rank}
implies $b-1\ge(j-1)p\ge jp/2$.

\paragraph{The case $j=1$ over the prime field.}
Here $s=h-1$ and $\dim B\ge\dim T=pq\ge2p$ for
$B=M_s$. By Theorem~\ref{lt2p:support:main}, the quotient
$U_0=V/\{v:vM_{s-1}=0\}$ has dimension $h$ and
contains $B^*$ via volume. The order assumption there
holds with $sp-h(p-1)$ by Lemma~\ref{lt2p:transfer:cost}.
Take an invariant $0\ne w\in B^*$ and put
\[
                  l=\sum_{i\ge1}\dim J_H^i(U_0/kw).
\]
Its volume evaluation gives a product of $s$ letters
of prescribed total $H$-order $l$ by lifting a basis
adapted to these powers. The product transfers nontrivially
to $X/H$, since $w$ kills $J_H B$.

Let $d'$ denote the support dimension for the connecting
forms of $H$ on $J_H^{p-1}V$, so $d'\le b-1$ by naturality.
We have $l\le d'$. Indeed use the norm count of
the proof of Lemma~\ref{alt:severalpairs:rank} for $H$ with the extra $l$
input operations as in the proof of Theorem~\ref{alt:three:main}.
The rank of $H$ is $s$ itself. In a surviving assignment
with norm excess $e'$ and $z$ slots receiving $p$
factors including their input operations, one has
\[
                l+e'\le z,\qquad pz\le d'(p-1)+2e'+l .
\]
For the first inequality each other slot receives at
most $p-1$ factors. For the second use that full slots
take only support variables, at most $2e'$ factors
come from nonlinear norm terms, and at most $l$ from
the inputs. This proves the assertion. We conclude
\[
                      \dim J_H T^*\le l+1\le b
\]
by projecting the inclusion $T^*\subseteq U_0$ modulo $kw$.

Some pair in $H$ is detected by $\mathcal A$.
Otherwise $d'=0$ and the preceding argument gives
$\dim J_H T^*\le1$. Take a detected pair in $E$ with
first member in $H$, possible since no nonzero alternating
form has a hyperplane in its radical. On that pair all
nonzero summands have dimension divisible by $p$ by the
mixed equations and trace in the proof of Lemma~\ref{jor:app:bridge},
and likewise after duality. The second difference has
block lengths at most $p-1$ by hypothesis, and the first
has rank at most one on $T^*$. By Lemma~\ref{ind:single:block}
the second has at most two blocks, giving
$N\le2(p-1)$, a contradiction.

On a detected pair in $H$ there is no trivial split line
on $T^*$ by the same divisibility. The common kernel
has dimension at least $N-2\dim J_H T^*$ and lies
in $J_H T^*$, since a fixed vector outside it splits
by a functional killing $J_H T^*$. Hence
$b\ge\dim J_H T^*\ge N/3\ge 2p/3$.

This proves $b\ge jp/2$ when $n>b$.
Finally $x/2\ge2\sqrt{x+1}-2$ for $x\ge8$.
For $x=jp<8$ one can instead use integrality. Indeed
at $p=3$ the condition $J^{p-1}T=0$ is excluded
by Theorem~\ref{alt:three:main}, and for $x=5,7$ the ceilings
of $x/2$ and $2\sqrt{x+1}-2$ agree.
\end{proof}

\subsection{Simultaneous exceptional directions}\label{iso:triple:sec}

Use the hypotheses of Subsection~\ref{iso:exceptions:sec}.
From here through Theorem~\ref{iso:endpoint:main} take the logarithmic section of
Lemma~\ref{jor:app:bridge}. In a fixed group basis $g_i$, it sends
the class of $g_i-1$ to the sum of
$(-1)^{n-1}(g_i-1)^n/n$ for $1\le n<p$. Fix $u\in D$ with $x=X_u$,
$x^2\ne0$. Set
\[
 U=\{v\in D:xX_v=0\},\quad
 a=\dim(\mathcal A u+\mathcal S u)-\dim\mathcal S u .
\]
Choose a complement $L$ to $U\cap(\mathcal A u)^\perp$ in $U$.
As in the proof of Lemma~\ref{iso:exceptions:point}, $\dim L=a$ and
each nonzero member is detected with $u$.
Put $Q=T/xT$, $C=\ker x$, $m=\dim Q=\dim C$ and write
$Z_v:Q\to C$ for the map induced by $X_v$ when $v\in L$.
The rank calculation in that proof gives $\operatorname{rank}Z_v\ge m-q>0$
for $v\ne0$.

\begin{theorem}\label{iso:triple:main}
For every $\lambda\in L^*$ there is a map $P:C\to Q$
with
\begin{equation}\label{iso:triple:eq}
         Z_w P Z_v-Z_v P Z_w=\lambda(v) Z_w-\lambda(w) Z_v
                      \qquad (v,w\in L).
\end{equation}
Suppose $a>0$.
\begin{enumerate}
\item For every positive $l<p$ at most the maximal rank
of this family, its minors of size $l$ span all homogeneous
polynomials of degree $l$ on $L$. In particular if the maximum
rank is below $p$, every nonzero $v$ attains that rank.
\item If some $Z_v$ is invertible, then $p^{a-1}\le m^2$.
If in addition $a\ge2$, then $p$ divides $m$.
\end{enumerate}
\end{theorem}
\begin{proof}
Take $\eta\in\mathcal A$ with $\eta(u,-)|_L=\lambda$,
possible by the definition of $L$. Write $Y_v$ for the
operators in the scalar mixed equations
\[
       [X_v,Y_w]-[X_w,Y_v]=\eta(v,w)1_T
\]
of Lemma~\ref{jor:app:bridge}. Since $x^2\ne0$, multiplying on
both sides by $x$ shows $\eta(U,U)=0$. Thus
$[X_v,Y_w]=[X_w,Y_v]$ for $v,w\in L$ and multiplying
on the right by $x$ yields $X_vY_w x=X_wY_v x$.
On the other hand
\[
     X_wY_v x=-\lambda(v)X_w-X_wX_vY_u+X_wY_u X_v
\]
by the mixed equation for $u,v$. Equate this to its
counterpart with $v,w$ exchanged. The commuting products
cancel, giving \eqref{iso:triple:eq} with $P$ the restriction
of $Y_u$ to $C$ followed by quotient to $Q$.

Choose a basis $v_0,\ldots,v_{a-1}$ of $L$ and the
corresponding coordinate functions $t_i$.
Write $Z_i=Z_{v_i}$ and choose $P_i$ for $\lambda=t_i$.
For $Z=\sum_i t_i Z_i$, equation \eqref{iso:triple:eq} gives
\[
       t_i\partial_j Z=(Z_j P_i)Z-Z(P_i Z_j-\delta_{ij}1_Q).
\]
Thus the span of the minors of each size is preserved
by $t_i\partial_j$, by differentiating in the rows for
the first term and the columns for the second. For size
$l<p$ at most the maximal rank this span is nonzero.
The diagonal operators act on degree-$l$ monomials
with distinct simultaneous weights, since all exponents
are less than $p$. Interpolating their eigenvalues
separates each monomial in the span of minors from the
other terms of any minor. Starting with one such monomial,
the operators $t_i\partial_j$ move individual factors
with nonzero coefficients to give every monomial.
This proves the first assertion, since the $l$th powers
of the variables have no common zero off the origin.

For the last assertion take $Z_0$ invertible. Put
$H_i=P_i Z_0$ and $V_j=Z_0^{-1}Z_j$ for $i,j>0$.
Equation \eqref{iso:triple:eq} with $w=v_j$, $v=v_0$ gives
\[
                  [H_i,V_j]=\delta_{ij}1_Q .
\]
Taking trace gives the divisibility for $a\ge2$.
All ordered products $V_1^{b_1}\cdots V_{a-1}^{b_{a-1}}$
with $0\le b_j<p$ are linearly independent in
$\operatorname{End}(Q)$. Indeed in a nonzero relation choose
a term of maximal total degree. Apply the derivations
$[H_i,-]$ in a fixed order, each $b_i$ times using its
exponents. By the product rule all other terms vanish
and the chosen term gives its coefficient times the
product of the factorials times $1_Q$, a contradiction.
No commutation within either list is required.
\end{proof}

\subsection{Divisibility for an invertible member}\label{iso:divide:sec}

\begin{lemma}\label{iso:divide:operators}
Let $k$ be an algebraically closed field of characteristic
$p>0$ and $Q$ a finite-dimensional $k$-space. Suppose
$H_i,V_i$ for $1\le i\le b$ are endomorphisms of $Q$
satisfying
\[
             [H_i,V_j]=\delta_{ij}1_Q,\qquad
                     H_i[V_j,V_l]=0
\]
for all indices. Then $p^b$ divides $\dim Q$.
\end{lemma}
\begin{proof}
Induct on $b$, with $b=0$ immediate. The relations hold on
all subquotients stable under the displayed operators.
By a composition series we may assume $Q$ is nonzero
and simple for the algebra they generate.

Put $C=\bigcap_{i=1}^b\ker H_i$. Suppose first that $C\ne0$.
Consider the images of $C$ under the ordered products
\[
               V_1^{d_1}\cdots V_b^{d_b},
                        \qquad 0\le d_i<p .
\]
They span a space of dimension $p^b\dim C$. Indeed in any
nontrivial relation with coefficients in $C$ take a multi-index
of greatest total degree with nonzero coefficient. Apply
$H_i$ exactly $d_i$ times for each $i$ in a fixed order.
Each $H_i$ differentiates the ordered product on $C$ by the
first relations. All other terms vanish, and this leaves the
chosen coefficient times invertible factorials.

This span is stable under all the $H_i$. It contains the
images of $C$ under arbitrary words in the $V_i$, by
induction on word length. An adjacent swap introduces an
error in which the commutator maps the suffix applied to
$C$ back into $C$ by the second relations, so the prefix
is a shorter word. Thus we can order the word modulo the
span. Any $V_i^p$ commutes with every $H_j$, so it preserves
$C$. If an exponent in the ordered word is at least $p$,
use the same adjacent swaps to move $p$ copies to the far
right and then apply induction. This proves stability under
the $V_i$ too. Simplicity gives the claim.

If $C=0$, the second relations force all $V_i$ to commute.
In particular $V_1^p$ commutes with every operator, hence
is scalar by simplicity and existence of an eigenvalue.
Write the scalar as $\lambda^p$. Each Jordan block of
$V_1$ has eigenvalue $\lambda$ and length at most $p$.
Every length is divisible by $p$ by taking the diagonal
block trace in $[H_1,V_1]=1_Q$. Thus
\[
                    \dim Q=p\dim\ker(V_1-\lambda).
\]
The kernel is stable under all remaining pairs. Apply
induction with $b-1$ to conclude.
\end{proof}

\begin{corollary}\label{iso:divide:main}
Under the hypotheses of Theorem~\ref{iso:triple:main}, if
some $Z_v$ is invertible, then $p^{a-1}$ divides $m$.
\end{corollary}
\begin{proof}
Use the basis starting at the invertible member $Z_0$
and $V_j=Z_0^{-1}Z_j$, $H_i=P_i Z_0$ as in the cited proof.
For $i,j,l>0$, the triple relation gives
\[
           V_j H_i V_l-V_l H_i V_j
                =\delta_{il}V_j-\delta_{ij}V_l.
\]
Move $H_i$ to the right using $[H_i,V_l]=\delta_{il}1_Q$
and the equation with $j$ in place of $l$. The scalar terms
cancel and $[V_j,V_l]H_i=0$. The first relations also
imply $[H_i,[V_j,V_l]]=0$, so Lemma~\ref{iso:divide:operators}
applies with $b=a-1$.
\end{proof}

\subsection{A linear bound for the exceptional directions}\label{iso:singular:sec}

Keep the hypotheses of Subsection~\ref{iso:triple:sec}, including
the logarithmic section and $x^2\ne0$.

\begin{theorem}\label{iso:singular:main}
The dimension $a$ of $L$ satisfies $a\le q+1$.
\end{theorem}

\begin{proof}
Suppose $a\ge2$. For $0\ne v_0\in L$ use the notation
$Z_0=Z_{v_0}$. Each $\lambda$ with $\lambda(v_0)=1$
has an associated $P$ in \eqref{iso:triple:eq} coming from
the form $\eta$ used there. Every eigenvalue of both
$Z_0 P$ and $P Z_0$ has algebraic multiplicity at most
$q$ by Lemma~\ref{jor:cycle:main}. Indeed the equation used there
is $[x,Y_{v_0}]=1_T+[X_{v_0},Y_u]$, so the map induced
by the last partner $Y_u$ is exactly $P$.

Suppose some $0\ne v_0\in L$ admits $t\in\ker Z_0$ with
\[
                     h_0=\dim\{Z_v t:v\in L\}>0 .
\]
In \eqref{iso:triple:eq} take $w=v_0$ and evaluate at $t$.
For $\lambda(v_0)=1$ this gives
$Z_0P Z_v t=-Z_v t$. Thus $h_0\le q$. If $h_0=a-1$
the result follows.

Otherwise choose a basis $v_0,\ldots,v_{a-1}$ of $L$
so the first $a-h_0$ vectors annihilate $t$ under $Z$,
and the last $h_0$ give independent vectors $Z_j t$,
writing $Z_j=Z_{v_j}$. Use $P_i$ from the triple relation
for the dual basis vectors. For $0\le l<a-h_0$,
$1\le i<a-h_0$ and $a-h_0\le j<a$ one has
\[
                       Z_l P_i Z_j t=-\delta_{il} Z_j t .
\]
Hence all the $P_i Z_j t$ lie in $\ker Z_0$, and together
with $t$ are linearly independent by applying $Z_l$ for
successive $l>0$ in the indicated range.
This proves
\[
          q\ge\dim\ker Z_0\ge1+h_0(a-h_0-1)\ge a-1,
\]
using the rank bound and $(h_0-1)(a-h_0-2)\ge0$.

The same reasoning applies to the family $Z_v^*:C^*\to Q^*$
with maps $-P^*$ by transposition of \eqref{iso:triple:eq}.
The rank bound is unchanged, and the eigenvalue $-1$
in the argument for this family is controlled by the
multiplicity of $1$ for $P Z_0$.

If neither family admits such a vector $t$, the kernels
of all nonzero members are the same, and so are the
images by duality. Pass to the quotient by the common
kernel and restrict the codomain to the common image.
These maps are now invertible off zero between fixed
spaces of the same positive dimension. On a plane in
$L$ their determinant is a positive-degree homogeneous
binary polynomial without a projective zero, impossible
over $k$.
\end{proof}

\subsection{The preceding point of an edge}\label{iso:endpoint:sec}

Keep the assumptions and notation of Subsection~\ref{iso:triple:sec}
for a logarithmic section. In particular $x=X_u$ with
$x^2\ne0$ and
$Z_v:T/xT\to\ker x$ for $v\in L$. Write $a=\dim L$
and $q=\dim T/p$.

\begin{theorem}\label{iso:endpoint:main}
If $x$ has maximal rank among the $X_w$, $w\in D$,
then $a\le q$. Consequently the maximum symmetric
evaluation rank $b$ on the logarithmic section satisfies
\[
                         2\sqrt{jp}\le b+q+1\le \dim\mathfrak n^2+q+1 .
\]
\end{theorem}
\begin{proof}
Put $Q=T/xT$, $C=\ker x$, $Q_1=(C+xT)/xT$ and
$C_>=C\cap xT$. These are the starts of the length-one
blocks and the ends of the longer blocks, respectively.
Maximal rank gives $X_w C\subseteq xT$ for every $w$.
Use a nonsingular maximal minor of $x$ in bases adapted
to its image and kernel, and take the linear coefficient
of the bordered minors for $x+t X_w$. Thus
\[
                             Z_v Q_1\subseteq C_>
                                      \qquad(v\in L).
\]

Assume $a\ge2$. As in Theorem~\ref{iso:singular:main}, after
transposition if necessary, there is a nonzero $v_0$
with $\ker Z_0$ not killed by the whole family, where
$Z_0=Z_{v_0}$. The transposed problem uses $x^*,X_v^*$
and $-Y_v^*$ in the mixed equations, preserving maximal
rank, and the induced maps on starts and ends are the
transposes between $C^*$ and $Q^*$.
Write $K=\ker Z_0$ and $K_1=K\cap Q_1$.

Choose $P$ as in Theorem~\ref{iso:singular:main} from a
form with $\lambda(v_0)=1$. Then $PZ_0$ is upper block
triangular in increasing lengths, $Z_0P$ lower block
triangular. By Lemmas~\ref{jor:cycle:main} and \ref{jor:inside:main}, an eigenvalue
$\alpha$ in a diagonal block of $Z_0P$ of length $d$
gives an edge from $\alpha$ to $\alpha+d$ in the cycle
count, and every scalar occurs at most $q$ times among
all unit steps counting each start and omitting the end.
Indeed on each closed cycle this convention counts the
same multiplicities as counting ends instead of starts.

In particular each edge ending at zero uses one visit to
$-1$. The edges of length at least two ending there
contribute at least $\dim K-\dim K_1$ such visits, all
in their interiors. The induced $PZ_0$ on $Q/Q_1$ kills
the image of $K$. The edges of length one ending there
contribute at least $\dim K_1$ visits at their starts,
since $PZ_0$ kills $K_1$ on $Q_1$. For each $t\in K$
the space $W_t=\{Z_v t:v\in L\}$ lies in the $-1$
eigenspace of $Z_0 P$ by \eqref{iso:triple:eq}.
It therefore accounts for at least $h_0=\dim W_t$
visits at starts. If $t\in K_1$, then $W_t\subseteq C_>$,
so these occur on edges of length at least two and can
be counted in addition to the starts of length one.

If some $t\in K_1$ has $h_0>0$, choose it.
The two counts give $q\ge\dim K+h_0$.
Otherwise choose $t\in K$ with $h_0>0$.
Then $K_1$ is killed by every $Z_v$, and the counts give
$q\ge\dim(K/K_1)+h_0$. In the first case put $K'=0$
and in the second $K'=K_1$. In both cases the independence
test in Theorem~\ref{iso:singular:main} gives
\[
                       \dim(K/K')\ge 1+h_0(a-h_0-1).
\]
Indeed $t$ survives in this quotient and all the test
maps $Z_l$ kill $K'$, so they still isolate the vectors
$P_i Z_j t$. For $h_0=a-1$ only $t$ is required.
It follows that
\[
                      q\ge1+h_0(a-h_0)\ge a
\]
since $1\le h_0\le a-1$.

Finally take $u$ attaining all three rank maxima for
$X_u,\mathcal S u,\mathcal S u+\mathcal A u$, with
$X_u^2\ne0$. These open conditions meet as before.
Then $a=n-b$. For $n>b$ use Theorem~\ref{iso:moving:bound}
to obtain $2\sqrt{jp}\le n+1\le b+q+1$.
For $n=b$ use $2\sqrt{jp}\le\sqrt{b^2+4b}<b+2$
and $q\ge1$. In both cases $b\le\dim\mathfrak n^2$
since all products lie in the radical square.
\end{proof}

\subsection{A sufficient condition in the superlinear range}\label{iso:sub_9}

\begin{corollary}\label{iso:range:main}
Let $p$ be an odd prime, $h\ge1$, $E=(\mathbb Z/p)^h$,
$k=\overline{\mathbb F}_p$ and $J$ the augmentation ideal
of $kE$. Suppose for some integer $K\ge2$ that
\[
        h\le Kp,\qquad
        p>2\left((2K-1)8K(2K+1)8^K\right)^{2^{K-1}}.
\]
Let $M$ be the cohomology over $k$ of a connected
nonempty finite free $E$-CW complex. Suppose $V=M_1$
generates $M$ and $J^pV=0$.
If the highest nonzero group has a nonzero module direct
summand $T$ for which, putting $q=\dim T/p$ and
$e=\dim\operatorname{im}(J^2\to\operatorname{End}_k T)$,
one of the following holds, then $\dim M\ge2^h$.
\begin{enumerate}
\item $p$ does not divide $\dim T$.
\item $q$ is integral and $e<2\sqrt{p}-q-1$.
\item $q$ is integral, $J^{q+1}T\ne0$ and
$e<2\sqrt{p+1}-2$.
\end{enumerate}
\end{corollary}
\begin{proof}
If there is a deficit then the proof of Theorem~\ref{sup:pack:main} through the short actions gives both $(J^{p-1}V)M_{s-1}=0$
and $J^{p-2}M_s=0$ for the top degree $s$.
Hence the setup of Subsection~\ref{iso:exceptions:sec} holds
and $q$ is integral. As $j=h-s\ge1$ by
Lemma~\ref{alt:severalpairs:rank} and its setup, the second and third
cases contradict Theorem~\ref{iso:endpoint:main} and
Theorem~\ref{iso:longline:main}, respectively. For the latter
use $b\le e$ for every section and $r\ge q+1$.
\end{proof}

\section{Derivations and linear bounds for augmentation products}\label{sec:der}
\subsection{Derivations from quadratic relations}\label{der:relation:sec}

Let $D,T$ be finite-dimensional vector spaces over an
infinite field $k$ of characteristic different from two.
Let $X:D\to\operatorname{End}_k T$ be linear with commuting
nilpotent values generating the nonunital algebra $\mathfrak n$.
Assume $\mathfrak n^2\ne0$ and for each alternating form
$\eta$ in a nonzero space $\mathcal A$ there is a linear family
$Y$ of endomorphisms with
\[
                [X_u,Y_v]-[X_v,Y_u]=\eta(u,v)1_T .
\]
Let $\mathcal S$ consist of all scalar components of the
symmetric bilinear map $(u,v)\mapsto X_uX_v$.
Write $\operatorname{ev}:\operatorname{Sym} D\to k1_T+\mathfrak n$
for evaluation at $X$ and let $I_2=\ker(\operatorname{ev})\cap
\operatorname{Sym}^2 D$. Thus $\mathcal S$ is the annihilator
of $I_2$ under the pairing of $uv$ with $S(u,v)$.

\begin{lemma}\label{der:relation:main}
For $Q=\sum_i u_i v_i\in I_2$ and $\eta\in\mathcal A$,
the linear map
\[
        D_Q(w)=\sum_i\big(\eta(v_i,w)u_i+\eta(u_i,w)v_i\big)
\]
extends as a derivation of the symmetric algebra preserving
the full ideal of relations. On evaluation it is implemented
by commutator with
\[
                       P=\sum_i (X_{u_i}Y_{v_i}+Y_{u_i}X_{v_i}).
\]
In particular it induces derivations on $\mathfrak n$
and its associated graded algebra. For $S\in\mathcal S$,
the form $(w,t)\mapsto S(D_Q w,t)+S(w,D_Q t)$ is again
in $\mathcal S$.
\end{lemma}
\begin{proof}
For any $w$, commute $\sum_i X_{u_i} X_{v_i}=0$ with $Y_w$.
Using the mixed equation for each factor gives
\[
                   0=[X_w,P]+X_{D_Q(w)} .
\]
Indeed the terms involving $Y_{v_i},Y_{u_i}$ give
$X_{u_i}[X_w,Y_{v_i}]+[X_w,Y_{u_i}]X_{v_i}$.
Hence $[P,X_w]=X_{D_Q(w)}$. The product rule on both sides
extends the equality to every polynomial, proving stability
of the kernel. The derivation preserves degree before
evaluation and every radical power afterwards. The final
claim follows by pairing with the stable subspace $I_2$.
\end{proof}

\begin{corollary}\label{der:relation:dual}
Use $Su=S(u,-)$ for evaluations, and let
$f\odot g$ be the form $f(w)g(t)+f(t)g(w)$.
If $X_u X_y=0$, then for every $S\in\mathcal S$ and
$\eta\in\mathcal A$,
\[
                  (Su)\odot(\eta y)+(Sy)\odot(\eta u)
                                                      \in\mathcal S .
\]
\end{corollary}
\begin{proof}
Take $Q=uy$ in Lemma~\ref{der:relation:main}.
\end{proof}

\subsection{When the combined evaluation rank does not increase}\label{der:equal:sec}

Keep the hypotheses of Subsection~\ref{der:relation:sec} and let
$d=\dim\sum_{w\in D}\mathcal A w$ denote the support dimension
of $\mathcal A$, with $\mathcal A w=\{\eta w:\eta\in\mathcal A\}$.
Use the same convention for $\mathcal S$ and set
\[
 b=\max_u\dim\mathcal S u,\qquad
 n=\max_u\dim(\mathcal S u+\mathcal A u),\qquad
 e=\dim\mathfrak n^2 .
\]
Choose $u$ attaining both maxima, with $X_u^2\ne0$
and $\mathcal A u\ne0$. These open conditions meet by
infinitude and polarization since $\mathfrak n^2\ne0$.
Put
\[
 E_0=\mathcal S u,\quad F=E_0\cap u^\perp,\quad
 U=E_0^\perp,\quad H=\{y:X_y\mathfrak n=0\},\quad
 R=\{y:\eta y=0\text{ for all }\eta\in\mathcal A\}.
\]
Here $\dim D/R=d$, $\dim F=b-1$, and $U$ is isotropic
for every $\eta$ by multiplying the mixed equation on
both sides by $X_u$. We recall the first column comparison
of the proof of Theorem~\ref{iso:moving:bound}. If $B\in\mathcal S+\mathcal A$
satisfies $Bu=0$ then $B(D)\subseteq E_0+\mathcal A u$.
Indeed adjoin the column $Bw$ to $n$ evaluations at $u+tw$
independent at $t=0$. The exterior product is zero at
$t\ne0$ since $Bw=t^{-1}B(u+tw)$, hence also at zero.

\begin{theorem}\label{der:equal:main}
If $n=b$, then $d\le\dim\mathcal S\le e$.
\end{theorem}
\begin{proof}
Write $A=\mathcal A u\subseteq F$. For $z\in U$ put
\[
 M_z:A\to F,\quad M_z(\eta u)=\eta z,\qquad
 N_z:E_0\to D^*,\quad N_z(Su)=Sz .
\]
Isotropy gives $\eta z\in E_0$, and it kills $u$ since
$\eta u\in E_0$. The column comparison followed by
transposition gives well-defined maps with
$N_z|_A=-M_z$. Put $\mathcal M=\{M_z:z\in U\}$.
Choose $\alpha=\eta u\ne0$ maximizing
$l=\dim W$ where $W=\mathcal M\alpha$.
The kernel of $z\mapsto M_z$ on $U$ equals $U\cap R$, so
\[
                 d\le b+\dim\mathcal M ,
\]
with strict inequality if $R\not\subseteq U$.

Choose $S_0\in\mathcal S$ with $S_0(u,u)=1$.
For $y,z\in U$ and $r=\theta u\in A$ the form
\[
            B=S_0u\odot M_zr+S_0z\odot r
\]
belongs to $\mathcal S$ by Corollary~\ref{der:relation:dual}.
It has $Bu=M_zr$ and $By=S_0(z,y)r$, so
\begin{equation}\label{der:equal:composition}
                     N_y M_z r=S_0(z,y)r .
\end{equation}
For $M_z\alpha=0$ it follows that $N_z W=0$ by symmetry.
Also $M_z A\subseteq W$ for these kernel maps by the first
column comparison applied to $\mathcal M$ at $\alpha$.

\paragraph{The vector is outside its evaluation image.}
If $\alpha\notin W$, every such kernel map vanishes on
$A\cap(W+k\alpha)$ since $M_z=-N_z$ on $A$.
Consequently
\[
            \dim\mathcal M\le l+l(b-2-l)=l(b-1-l).
\]
For $Su\in F$ and $y\in U$, the form
$Su\odot M_y\alpha+Sy\odot\alpha$ belongs to $\mathcal S$
and kills $u$. Modulo the line $k\alpha$ in $D^*$
these forms give all products of the projections of
$F$ and $W$. The two spaces have dimensions $b-2$ and
$l$ respectively with the latter contained in the former.
The products therefore span $(b-2)l-\binom l2$ dimensions
by completing a basis. Thus
\[
          \dim\mathcal S\ge b+(b-2)l-\binom l2
                       \ge b+l(b-1-l)\ge d .
\]

\paragraph{The vector belongs to its evaluation image.}
Otherwise choose $y\in U$ with $M_y\alpha=\alpha$.
By \eqref{der:equal:composition} and symmetry,
\[
           S_0(y,z)\alpha=N_z M_y\alpha=-M_z\alpha .
\]
Hence $l=1$, and $N_y$ acts on $W$ as minus identity.
For any $M_z$ with $M_z\alpha=0$ we get $S_0(y,z)=0$
and $N_yM_z=0$. As $M_z A\subseteq W$, we obtain $M_z=0$.
Thus $\dim\mathcal M=1$ and $d\le b+1$.

If $M_y$ is the identity on $A$, then $u-y\in R$ and
$u-y\notin U$ by $S_0(u,u)=1$. Hence $d\le b$.
Otherwise choose $f\in A$ with $M_y f\ne f$ and take
$S\in\mathcal S$ with $Su=f$. Corollary~\ref{der:relation:dual}
for $u,y,\eta$ gives the nonzero form
$(f-M_y f)\odot\alpha$ in the evaluation kernel at $u$.
This gives $\dim\mathcal S\ge b+1$.
Finally $\dim\mathcal S\le e$ since all products belong
to $\mathfrak n^2$.
\end{proof}

\begin{theorem}\label{der:strict:main}
Suppose $n>b$ and the characteristic is different from
three as well as two. Then $U=H$.
\end{theorem}
\begin{proof}
There is a nonempty open set of $y\in U$ detected with
$u$, since $\mathcal A u$ is not contained in $E_0$.
For such $y$ fix $\eta$ with $\eta(u,y)=1$. The map
$D_Q$ of Lemma~\ref{der:relation:main} for $Q=uy$
has eigenvalues $-1,1$ on $u,y$ respectively, and kills
their common orthogonal space for $\eta$, a complement.
On $X_u X(D)$ the induced derivation on the action algebra
has eigenvalues only in $\{-2,-1\}$ since $X_u X_y=0$.
On $X_y X(D)$ it has eigenvalues only in $\{1,2\}$.
These sets are disjoint. But $X_y X(D)\subseteq X_u X(D)$
by maximal rank of $w\mapsto X_u X_w$. Apply the first
column comparison to the maps $v\mapsto X_v X_w$ indexed
by $w$ at $v=u$. Their evaluation rank agrees with
$\dim\mathcal S v$ by transposition. Thus $X_y X(D)=0$,
so $y\in H$. Such vectors span $U$ and $H\subseteq U$,
as required.
\end{proof}

\subsection{Counting the complete spectrum}\label{der:full:sec}

Let $k$ be algebraically closed of characteristic $p>2$,
and let $T$ be a nonzero finite-dimensional vector space
over $k$.

\begin{lemma}\label{der:full:spectrum}
Suppose $x$ is nilpotent, $xz=zx=0$ and
$[x,K]-[z,Y]=1_T$. Put
\[
                            P=xK+Yz .
\]
The algebraic multiplicity of each scalar as an eigenvalue
of $P$ is constant on its translate of $\mathbb F_p$.
\end{lemma}
\begin{proof}
On $xT$ the operator $P$ agrees with $xK$, so the spectrum
there consists of the interior points in the directed cycles
of Lemmas~\ref{jor:cycle:main} and \ref{jor:inside:main}. On $T/xT$ the induced operator
is the product of the map induced by $Y$ from $\ker x$
to $T/xT$ with the map induced by $z$ from $T/xT$ to $\ker x$.
These are precisely the original edge ends in the same count.
Thus the full spectrum with multiplicities consists of all
the ends of the unit steps subdividing those cycles.
A cycle of weight $mp$ visits each element of its translate
exactly $m$ times.
\end{proof}

For the topological statements in this section assume
the setting of Subsection~\ref{jor:app:sec}. Explicitly let
$p$ be an odd prime, $h\ge1$, $E=(\mathbb Z/p)^h$,
$k=\overline{\mathbb F}_p$, $J$ the augmentation ideal
of $kE$ and $D=J/J^2$. Let $M$ be the cohomology over $k$
of a connected nonempty finite free $E$-CW complex.
Write $V=M_1$, $s$ for the highest occupied degree
and $j=h-s$. Assume
\begin{equation}\label{der:full:hyp}
 V\text{ generates }M,\quad J^pV=0,\quad
               (J^{p-1}V)M_{s-1}=0,\quad \dim M<2^h .
\end{equation}
Write $X_w$ for the action of $w\in J$ on a nonzero
$kE$-module direct summand $T$ of $M_s$. Put
$\mathfrak n=X(J)$ and $q=\dim T/p$.
Let $\mathcal A$ consist of the first connecting classes
obtained by evaluating the connecting morphism
$V\to k[2]$ of the cochains at elements of $J^{p-1}V$.
These are alternating forms on $D$. Their support
dimension $d=\dim\sum_u\mathcal A u$ satisfies $d\ge jp$,
and $j,q$ are positive integers by Lemma~\ref{jor:app:bridge}.
Bars denote projection from $J$ to $D$.
Call a pair of directions, or any lifts of the pair,
detected if some member of $\mathcal A$ is nonzero
on the pair.

\begin{proposition}\label{der:full:lifts}
Suppose $x=X_u$, $z=X_v$ for $u,v\in J$ satisfy $xz=0$
and $\eta(\bar u,\bar v)=1$ for $\eta\in\mathcal A$.
If the $\eta$-orthogonal complement of
$\langle\bar u,\bar v\rangle$ contains any pair detected
by $\mathcal A$, then $p^2\mid\dim T$.
\end{proposition}
\begin{proof}
By Lemma~\ref{jor:app:bridge} take operators $K_w$ with
\[
 [X_a,K_b]-[X_b,K_a]=R_{ab}\in k1_T+\mathfrak n,\qquad
 R_{ab}\equiv\eta(\bar a,\bar b)1_T\pmod{\mathfrak n}.
\]
Multiply every $K_w$ and every $R_{ab}$ on the right by
the inverse of the original $R_{uv}$. This preserves the
equations and residues and gives $R_{uv}=1_T$.
By Lemma~\ref{der:full:spectrum}, $P=xK_v+K_u z$ has the
stated multiplicity property. Commuting $xz=0$ with $K_w$
gives
\[
                   [P,X_w]=xR_{vw}+zR_{uw}.
\]
Thus $\operatorname{ad}P$ preserves $\mathfrak n$ and
$\mathfrak n^2$. If $\bar w$ is in the indicated complement,
the right hand side belongs to $\mathfrak n^2$.
Project $X_w$ to the generalized zero eigenspace of
$\operatorname{ad}P$ on $\mathfrak n$. This changes $X_w$
by an element of $\mathfrak n^2$, since the class in the
quotient is killed by $\operatorname{ad}P$. As
$\mathfrak n^2=X(J^2)$ the projected operator equals
$X_{w'}$ for a lift $w'$ of the same direction.
It preserves each generalized eigenspace of $P$ on $T$.
Indeed on a space of maps between two different generalized
eigenspaces the commutator acts by a nonzero scalar plus a
nilpotent.

Make this correction on both members of a detected pair
in the complement. Apply Lemma~\ref{jor:app:bridge} afresh to
the corrected lifts with a detecting form, normalizing
their right hand side to $1_T$ as above. Projection onto
each generalized eigenspace of $P$ commutes with both
corrected actions. Multiplying the equation by this
projection and taking traces shows that $p$ divides the
dimension of each generalized eigenspace. As these
dimensions are constant on translates of size $p$,
their sum is divisible by $p^2$.
\end{proof}

\begin{theorem}\label{der:full:top}
Assume also $J^{p-1}T=0$ and $p^2\nmid\dim T$.
Then every detected pair of elements of $J$ has nonzero
product on $T$. For every linear section of $J\to D$,
with $b$ the maximum rank of multiplication by one section
value on the section image in $\operatorname{End}_k T$,
\[
              jp\le d\le\lfloor(b+1)^2/4\rfloor ,
\]
where $j$ is the group rank minus the top degree and
$d$ is the support dimension of $\mathcal A$.
\end{theorem}
\begin{proof}
By Lemma~\ref{jor:app:bridge}, $j\ge1$, $d\ge jp$,
$\dim T=pq$ for a positive integer $q$, and
$\mathfrak n^2\ne0$, so $p\ge5$. For $q=1$ apply
Theorem~\ref{jor:app:prime}. Let $q\ge2$ and suppose a
detected pair $u,v$ has zero product on $T$.
For each $\eta$ detecting the pair, normalize its value
to one. By Proposition~\ref{der:full:lifts} the complement
is isotropic for $\eta$, so $\eta$ has rank two.
By density and the minor equations all members of
$\mathcal A$ have rank at most two.

We recall the common factor argument of
\cite[Section 50.5]{PW5} and the proof of Theorem~\ref{bck:rows:main}. Each nonzero form
is decomposable, and their support planes intersect
pairwise since the sum of two forms on disjoint planes
would have rank four. Choose two different planes.
Any plane missing their intersection line is contained in
their three-dimensional sum, as it meets them in distinct
lines. If such a plane exists, a plane containing the
common line but leaving the sum cannot meet it. Thus all
planes then lie in the sum, impossible as $d\ge5$.
Consequently there is a common factor line. It is unique
and defined over the prime field since $\mathcal A$ is,
or by taking two different support planes over that field.

Let $H$ be the corresponding hyperplane subgroup. The
connecting forms on $J_H^{p-1}V$ vanish by restriction.
For $j\ge2$ this contradicts Lemma~\ref{alt:severalpairs:rank}.
For $j=1$ the volume and transfer argument of
the proof of Theorem~\ref{iso:longline:main} (case $j=1$ over the prime field)
applies with restricted support $d'=0$. Indeed it uses
$s=h-1$, $\dim M_s\ge pq\ge2p$ and the actual subgroup
of rank $s$ there. It gives $\dim J_H T^*\le d'+1=1$.
Take a detected pair of group elements with first member
in $H$. Every nonzero simultaneous summand has dimension
divisible by $p$ by projection and trace, also on the dual.
The first difference on the dual has rank at most one,
and the second has block lengths at most $p-1$.
Thus Lemma~\ref{ind:single:block} bounds the number of blocks of
the second by two, giving $pq\le2(p-1)$, impossible.
This proves the pair assertion. Apply Theorem~\ref{jor:sharp:main}
to the symmetric product evaluations on any section.
\end{proof}

\subsection{Successive orthogonal pairs}\label{der:iterate:sec}

In this section take $D$ finite-dimensional over an
algebraically closed field $k$ of characteristic $p>2$
and $T$ nonzero and finite-dimensional. Let $X:D\to\operatorname{End}_k T$ be linear with commuting nilpotent
values, with scalar mixed equations
\[
                  [X_u,Y_v]-[X_v,Y_u]=\eta(u,v)1_T
\]
for an alternating form $\eta$ and a linear family $Y$.
In the application take the logarithmic section of
Lemma~\ref{jor:app:bridge} with $J^{p-1}T=0$.

\begin{theorem}\label{der:iterate:pairs}
Suppose there are $t$ mutually $\eta$-orthogonal planes
with bases $(u_i,v_i)$ such that $\eta(u_i,v_i)=1$ and
$X_{u_i}X_{v_i}=0$. Then $p^t$ divides $\dim T$.
If the common orthogonal complement contains a pair
detected by any form admitting scalar mixed equations
with this $X$, then $p^{t+1}$ divides $\dim T$.
\end{theorem}
\begin{proof}
For $t=0$ the extra conclusion is trace of the mixed equation
on the detected pair. Otherwise use $u=u_1,v=v_1$ and
$P=X_uY_v+Y_uX_v$ as in Lemma~\ref{der:full:spectrum}.
For $w$ orthogonal to $u,v$ we have $[P,X_w]=0$ by
the commutator calculation of Proposition~\ref{der:full:lifts}
with scalar right hand sides. On each generalized eigenspace
the restricted operators satisfy the mixed equations for
the restricted forms by compressing their partners along
the other generalized eigenspaces. The remaining pairs keep
zero products. By induction each multiplicity is divisible
by $p^{t-1}$, or by $p^t$ under the additional hypothesis.
The constancy on translates supplies the last factor of $p$.
\end{proof}

\begin{corollary}\label{der:iterate:rad}
Let $H=\{v:X_v X(D)=0\}$ and assume $X(D)$ has a member
with nonzero square. Set $t=\dim\eta H$. Then
$p^t\mid\dim T$, with $p^{t+1}\mid\dim T$ if
$\operatorname{rank}\eta>2t$.
\end{corollary}
\begin{proof}
Sandwiching the mixed equation on $H\times H$ between
two copies of an operator with nonzero square gives
$\eta(H,H)=0$. In the symplectic quotient by the radical
of $\eta$, extend a basis of the image of $H$ to a
symplectic basis, lifting the original vectors inside
$H$. Each of the $t$ corresponding pairs has zero
product, and if the rank exceeds $2t$ another pair
remains in the common orthogonal complement.
\end{proof}

\subsection{The common annihilator}\label{der:annih:sec}

Resume \eqref{der:full:hyp} and the notation following it.
Assume in addition that $J^{p-1}T=0$. Take
the logarithmic section as in Subsection~\ref{iso:triple:sec} and
\cite[Section 15.1]{PW5}. For $w\in D$ write $X_w$ for
the action of the logarithmic lift of $w$, using
$\sum_{i=1}^{p-1}(-1)^{i-1}(g-1)^i/i$ for each basis
element $g$ of $E$ and extending linearly.
The scalar mixed equations of Subsection~\ref{der:relation:sec}
hold by Lemma~\ref{jor:app:bridge}.
Here $T$ is a nonzero module direct summand of the top group
and $q=\dim T/p$ is a positive integer. Use
$b,n,e,H,R$ as in Subsection~\ref{der:equal:sec}.

\begin{theorem}\label{der:annih:main}
One has $\dim H/(H\cap R)\le q$. In particular if $n>b$ then
$d\le b+q$. In all cases
\[
                            jp\le d\le e+q
\]
with $j$ the difference between the group rank and the
top degree.
\end{theorem}
\begin{proof}
Choose a complement $L$ to $H\cap R$ in $H$, of dimension
$a$. For $v\in L$ put $z_v=X_v$. Every nonzero $v$
admits an $\eta$ with $\eta(-,v)\ne0$. Thus $z_v\ne0$,
since otherwise the mixed equation on a detecting pair
would give an identity commutator with an operator of
block lengths less than $p$, impossible by trace on a
single block. Also $\mathcal A$ vanishes on $H\times H$
by multiplying the mixed equation on both sides by an
operator with nonzero square.

Suppose $a\ge2$. After transposition if necessary, there
exist $0\ne v_0\in L$ and $t\in T$ with $z_{v_0}t=0$
and $z_vt\ne0$ for some $v\in L$. Indeed otherwise all
nonzero members have the same kernel and the same image,
impossible by the determinant on a plane as in
Theorem~\ref{iso:singular:main}. The transposed mixed equations
use $X_w^*$ and $-Y_w^*$.

Fix $\eta$ detecting $v_0$ with some partner.
Choose $u$ with $\eta(u,v_0)=1$, with $x=X_u$ of maximal
rank in the family and $x^2\ne0$, by intersecting open
sets and rescaling. All $z_v$ annihilate $x$ and factor
through $Z_v:Q=T/xT\to C=\ker x$. In particular the
class of $t$ in $Q$ still witnesses that
$\ker Z_{v_0}$ is not killed by the whole family.

The distinction from Theorem~\ref{iso:endpoint:main} is that
the forms $\eta'(u,-)|_L$ for this fixed $u$ need
not span $L^*$. Nevertheless the triple relation holds
for every $\lambda\in L^*$ with a map $P:C\to Q$.
Indeed for any $w\in D$ and any $\eta'$ write
$Y'$ for its mixed operators. The calculation of
Theorem~\ref{iso:triple:main} on $T$ gives
\[
 z_lY'_w z_v-z_vY'_w z_l
   =\eta'(w,v)z_l-\eta'(w,l)z_v\qquad(v,l\in L).
\]
It uses only $X_w z_v=X_w z_l=0$ and $\eta'(v,l)=0$.
Use the restriction of $Y'_w$ to $C$ followed by
projection to $Q$. The functionals $\eta'(w,-)|_L$
as $w,\eta'$ both vary span $L^*$ by the definition of
$L$. Linear combinations therefore give
\[
           Z_l P Z_v-Z_v P Z_l=\lambda(v)Z_l-\lambda(l)Z_v
\]
for every required functional.

For $\lambda_0=\eta(u,-)|_L$ use specifically the map
from $Y_u$, so that the Jordan cycle count of
Lemmas~\ref{jor:cycle:main} and \ref{jor:inside:main} applies to $x,z_{v_0}$ with
this partner. We spell out why the other choices of
$P$ require no cycle count. Put $K_0=\ker Z_{v_0}$,
$Q_1=(C+xT)/xT$ and $K_1=K_0\cap Q_1$. Use a class
$s\in K_1$ moved by the family if one exists, and
otherwise a class $s\in K_0$ moved by the family.
Set $K'=0$ in the first case and $K'=K_1$ otherwise.
Write $h_0=\dim\{Z_v s:v\in L\}$. The count of visits
to $-1$ from the proof of Theorem~\ref{iso:endpoint:main} gives
\[
                      q\ge\dim(K_0/K')+h_0.
\]
Indeed the interior visits before endpoints at zero
give at least $\dim K_0-\dim K_1$. The images of $s$
give $h_0$ starts at $-1$ by the triple identity for
$\lambda_0$. In the first case these starts occur on
longer blocks by maximal rank of $x$, so the $\dim K_1$
starts from length one may also be counted.

Take a basis of $L$ starting with $v_0$, its first
$a-h_0$ members killing $s$ and the remaining members
giving independent images. Write $P_i$ for maps chosen
for the dual functionals, numbering from zero. For
$i=1,\ldots,a-h_0-1$ and $j$ among the last $h_0$ indices,
the vectors $P_iZ_j s$ lie in $K_0$. They are independent
with $s$ modulo $K'$ by applying $Z_l$ for
$1\le l<a-h_0$, since this gives $-\delta_{il}Z_j s$
and $K'$ is killed by all the maps.
Thus $q\ge1+h_0(a-h_0)\ge a$.

At $p=3$ the assumptions are impossible as
$\mathfrak n^2\ne0$ by Lemma~\ref{jor:app:bridge}.
If $n>b$, Theorem~\ref{der:strict:main} gives $U=H$
and hence $d\le b+\dim H/(H\cap R)\le b+q$.
If $n=b$ use Theorem~\ref{der:equal:main}.
The support lower bound is Lemma~\ref{jor:app:bridge}.
\end{proof}

\subsection{Relations modulo higher powers}\label{der:graded:sec}

For the next lemma use the scalar mixed equations and algebraic
setup of Subsection~\ref{der:relation:sec}.
Write $I^{\rm gr}_2$ for the space of quadratic polynomials
$Q$ whose evaluation lies in $\mathfrak n^3$.
Let $\mathcal S_2$ be the space of scalar components of
$(u,v)\mapsto X_uX_v\bmod\mathfrak n^3$. Thus $\mathcal S_2$
annihilates $I^{\rm gr}_2$ and
$\dim\mathcal S_2=\dim\mathfrak n^2/\mathfrak n^3$ since
the products span this quotient.

\begin{lemma}\label{der:graded:lift}
For $Q\in I^{\rm gr}_2$ and $\eta\in\mathcal A$ there is
an operator $P$ with
\[
       [P,\mathfrak n]\subseteq\mathfrak n,\qquad
       [P,X_w]\equiv X_{D_Q(w)}\pmod{\mathfrak n^2}
                  \quad(w\in D).
\]
In particular $D_Q$ extended by the product rule preserves
$I^{\rm gr}_2$ and Corollary~\ref{der:relation:dual} holds for
$\mathcal S_2$ whenever $X_u X_y\in\mathfrak n^3$.
\end{lemma}
\begin{proof}
Choose a polynomial $G$ of degrees at least three
with $\operatorname{ev}(G)=\operatorname{ev}(Q)$.
For a word $a_1\cdots a_l$ use the sum
\[
       \sum_{i=1}^l X_{a_1}\cdots X_{a_{i-1}}
                       Y_{a_i}X_{a_{i+1}}\cdots X_{a_l}
\]
and take $P$ by combining these sums with the coefficients
of $Q-G$, choosing one ordering per monomial.
Commuting $\operatorname{ev}(Q-G)=0$ with $Y_w$ gives
\[
           [P,X_w]=\operatorname{ev}(\partial_w(Q-G)),
               \qquad \partial_w(a)=\eta(a,w)
\]
where $\partial_w$ is extended as a derivation.
This proves the two assertions on generators.
Thus $\operatorname{ad}P$ preserves each radical power
and induces the desired derivation on the associated
graded algebra. Pairing with $I^{\rm gr}_2$ gives the
dual assertion.
\end{proof}

Return to \eqref{der:full:hyp} with $J^{p-1}T=0$,
allowing any positive integer $q=\dim T/p$.
These hypotheses exclude $p=3$ because
$\mathfrak n^2\ne0$ by Lemma~\ref{jor:app:bridge}.
Take $X_u$ for $u\in D$
to be the action of the logarithmic section in
Lemma~\ref{jor:app:bridge}, and set
$r=\max\{i:\mathfrak n^i\ne0\}$, so $2\le r\le p-2$.
Some $\eta\in\mathcal A$ has rank at least four. Indeed
if all ranks are at most two, the common factor argument
of Theorem~\ref{der:full:top} excludes $q\ge2$ independently
of divisibility of $q$ by $p$. For $q=1$ use the common
hyperplane argument in
the proof of Theorem~\ref{jor:lifts:main}, which uses only the hypotheses
of that algebraic theorem. These hypotheses hold here by
Lemma~\ref{jor:app:bridge} and $J^{p-1}T=0$.

\begin{theorem}\label{der:graded:main}
Under \eqref{der:full:hyp} with $J^{p-1}T=0$ and the
logarithmic section the following conclusions hold.
\begin{enumerate}
\item For every detected pair $u,v\in D$ with
$X_u X_v\in\mathfrak n^3$, each $1\le i\le r$ with
$X_u^i\notin\mathfrak n^{i+1}$ satisfies $q\ge i+1$.
\item If $q\le r$, then
\[
              jp\le d\le \dim\mathfrak n^2/\mathfrak n^3 .
\]
\item For $q=1$ every detected pair has nonzero product even
modulo $\mathfrak n^3$.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose $\eta$ of rank at least four with $\eta(u,v)=1$
by intersecting open sets and rescaling. Apply
Lemma~\ref{der:graded:lift} to $Q=uv$. The map $D_Q$ sends
$u$ to $-u$, sends $v$ to $v$, and kills their common
orthogonal complement $W$ for $\eta$. For $w\in W$
correct $X_w$ to a generalized zero eigenvector of
$\operatorname{ad}P$ by changing it in $\mathfrak n^2$
as in Proposition~\ref{der:full:lifts}. Since $W$ contains
a detected pair, the same projection and trace argument
shows that every generalized eigenspace of $P$ on $T$
has dimension divisible by $p$.

Similarly project $X_u$ to the generalized $-1$
eigenspace of $\operatorname{ad}P$ on $\mathfrak n$,
obtaining $x'$ congruent to $X_u$ modulo $\mathfrak n^2$.
Then $(x')^i\ne0$. The operator $x'$ sends the generalized
$\lambda$-space on $T$ into the generalized
$(\lambda-1)$-space, by the same calculation on spaces
of maps. Thus there are at least $i+1$ distinct eigenvalues
since $i<p$. This gives the first assertion.
In particular $i=1$ is always available on a detected
pair. Otherwise $X_u$ could be corrected to zero by a
lift change in $J^2$, contradicting Lemma~\ref{jor:app:bridge}
after unit normalization and trace on one short block
of $X_v$.

If $q\le r$, take a generic $u$. Then $X_u^r\ne0$
by polarization, since $r<p$ and the products span
$\mathfrak n^r$. Hence $\mathcal A u\subseteq\mathcal S_2 u$
by the first assertion, since the common kernel of
$\mathcal S_2 u$ consists of the $v$ with
$X_u X_v\in\mathfrak n^3$. Thus the two maximum
evaluation ranks of Theorem~\ref{der:equal:main} agree for
$\mathcal S_2$. Its proof applies to this space using
Lemma~\ref{der:graded:lift} for the dual products. To see
isotropy directly here, choose $S$ with $Su=\eta u$.
The first column comparison for $\eta-S$ and its
transpose give $Sz=-\eta z$ for $z\in U=(\mathcal S_2u)^\perp$,
so $2\eta z=(\eta-S)z\in\mathcal S_2u$. This supplies
isotropy with no assumption that the products vanish
before projection. The lower bound on $d$ is
Lemma~\ref{jor:app:bridge}.
\end{proof}

\subsection{Bounds for the action on a summand}\label{der:sub_7}

\begin{theorem}\label{der:application:main}
Retain the topological hypotheses of Subsection~\ref{der:full:sec}
including the deficit and impose $J^{p-1}T=0$.
Let $q=\dim T/p$, $e=\dim\mathfrak n^2$ and
$d=\dim\sum_{w\in D}\mathcal A w$. Then
\[
       \dim(\mathfrak n/\mathfrak n^2)\ge d\ge jp,\qquad
                          e\ge d-q.
\]
If $p\nmid q$ then $e\ge d$ and
$\dim\mathfrak n\ge2jp$.
\end{theorem}
\begin{proof}
The lower bound on $d$ is Lemma~\ref{jor:app:bridge}.
For the first inequality use the argument of
the proof of Corollary~\ref{ind:sqline:main}. A direction in the kernel
of $D\to\mathfrak n/\mathfrak n^2$ has a lift killing
$T$, since the image of $J^2$ is $\mathfrak n^2$.
A detected pair using this lift would give, by the
mixed equations of Lemma~\ref{jor:app:bridge} and unit
normalization, a commutator equal to the identity with
the other action. Each Jordan block has length less than
$p$, so this is impossible by trace on one block.
Thus the kernel lies in the common radical of
$\mathcal A$, giving the claim.

For the second inequality use Theorem~\ref{der:annih:main}
and its proof with the logarithmic section.
If $p\nmid q$, Theorem~\ref{der:full:top} gives nonzero
product on every detected pair. Equivalently
$\mathcal A u\subseteq\mathcal S u$ for every $u$
since the common kernel of $\mathcal S u$ consists
of the zero-product partners of $u$. Thus $n=b$
and Theorem~\ref{der:equal:main} gives $e\ge d$.
Add the embedding dimension bound to finish.
\end{proof}

\begin{corollary}\label{der:application:range}
Let $p\ge13$ be prime, $E=(\mathbb Z/p)^h$, $h\ge1$,
$k=\overline{\mathbb F}_p$ and $J$ the augmentation ideal
of $kE$. Let $M$ be the cohomology over $k$ of a connected
nonempty finite free $E$-CW complex, generated by $V=M_1$
with $J^pV=0$. Assume either
\[
      2p<h\le 2p+(p-13)/21
\]
or
\[
      2p<h\le 2p+p/6,\qquad
      p>2\big((2K-1)8K(2K+1)8^K\big)^{2^{K-1}}
                    \quad\text{with } K=3 .
\]
If there is a deficit then $s=\max\{i:M_i\ne0\}$
is $h-1$ or $h-2$ and $\dim M_s<p^2$.
For every nonzero module direct summand $T$ of $M_s$
with $\mathfrak n$ the image of $J$ in $\operatorname{End}_k T$ we then have
\[
      \dim\mathfrak n^2\ge(h-s)p,\qquad
      \dim\mathfrak n\ge 2(h-s)p .
\]
In particular the total Betti number is at least $2^h$
if there exists a nonzero $kE$-module direct summand of $M_s$ with
$\dim\mathfrak n^2<p$ or $\dim\mathfrak n<2p$.
\end{corollary}
\begin{proof}
Suppose $\dim M<2^h$. In the first range use
Theorems~\ref{bck:beyond:main} and~\ref{bck:rows:main}(2), including the product
vanishing in the proof of Theorem~\ref{bck:beyond:main}. We get the two
possible lengths, $(J^{p-1}V)M_{s-1}=0$,
$J^{p-2}M_s=0$, and $\dim M_s<p^2$.
These assertions over the prime field extend to $k$.

In the second range $p>200$ and
$1\le h-s\le h/p<3$ by Lemma~\ref{lt2p:transfer:cost}.
The same vanishings follow from the proof of Theorem~\ref{sup:pack:main} through the short actions. To verify
the dimension bound write $B=M_s$, $L=h-2p$.
At $s=h-1$ we have $\dim B\le h$ by
Theorem~\ref{lt2p:support:main} if $\dim B\ge3$,
using the order allowance $sp-h(p-1)$ from
Lemma~\ref{lt2p:transfer:cost}. This suffices.

At $s=h-2$ reuse the many-products argument of
the proof of Theorem~\ref{bck:rows:main}. We detail the range check.
Suppose $\dim B\ge p^2$. This exceeds $6s$ and
$(95/41)(L+2)(s+1)$ since
\[
             (95/41)(1/6+1/100)(13/6)<1 .
\]
In the filtration by number of $JV$ letters the subset
argument of the proof of Lemma~\ref{eq2p:large:main} as used in
Theorem~\ref{bck:rows:main} applies since $s\ge24$,
$\dim M<4\cdot 2^s$ and at least $6s$ products are retained.
Their union has at most $s+2$ letters and each is missed
by at most $s+1$ products. By Lemma~\ref{lt2p:transfer:cost} the
smallest order is at most $sp-h(p-1)=L$.
Hence at most $L+2$ marked letters occur. All but at most
$(L+2)(s+1)$ products use every marked letter in the union.
They occupy the highest order, which is invariant pointwise
by the fixed-tuple argument in Theorem~\ref{bck:rows:main}. Indeed
for any independent tuple of unmarked letters modulo $JV$
of the required length, prioritizing this tuple leaves at
most one retained product on it at the highest order.
The image for that tuple is a submodule of dimension at
most one and such images span the highest order.

Take a detected pair of group generators, available by
Lemma~\ref{jor:app:bridge}. As in the proof of
Theorem~\ref{der:full:top}, every nonzero direct summand
for this pair on $B^*$ has dimension divisible by $p$.
The sum of the images of the two differences on $B^*$
has dimension at most $(L+2)(s+1)$ since its annihilator
contains the highest order in $B$. But Theorem~\ref{bck:pair:bound}
gives dimension at least $(41/95)\dim B$, a contradiction
since $p>9$ precludes the small odd summand. This proves
the dimension bound throughout both ranges.

Now $p^2\nmid\dim T$ for any such $T$. Apply
Theorem~\ref{der:application:main} with $j=h-s$.
\end{proof}

\section{Symplectic subalgebras and prime-dimensional top summands}\label{sec:sym}
\subsection{Singular elements of a symplectic Lie subalgebra}\label{sym:symp:sec}
Let $k$ be algebraically closed of odd characteristic $p$.
For a symplectic space $(L,\eta)$ identify $\operatorname{Sym}^2 L$
with $\mathfrak{sp}(L)$ by
\[
                 uv\longmapsto
                 (w\mapsto\eta(u,w)v+\eta(v,w)u).
\]
Indeed the symplectic form identifies endomorphisms in this
Lie algebra with symmetric bilinear forms and $2$ is invertible.
For $A\in\mathfrak{sp}(L)$ the commutator with $uv$ corresponds
to $(Au)v+u(Av)$ by substitution.

\begin{lemma}\label{sym:symp:bound}
Suppose $\dim L=2a$ with $a\ge2$. Let
$\mathfrak g\subseteq\mathfrak{sp}(L)$ be a Lie subalgebra
in which every singular endomorphism is nilpotent. Then
\[
         \dim\mathfrak g\le
                \begin{cases}
                   6 & a=2,\\
                   a^2+1 & a\ge3.
                \end{cases}
\]
\end{lemma}
\begin{proof}
We recall the needed case of Engel's theorem. A Lie algebra
$\mathfrak l$ of nilpotent operators on a nonzero finite
space kills some common nonzero vector. Induct on
$\dim\mathfrak l$, with the zero algebra immediate.
Take a maximal proper subalgebra $\mathfrak h$. Its
commutator action on $\mathfrak l/\mathfrak h$ consists
of nilpotents since left and right multiplication by the
same nilpotent commute. By induction some
$x\notin\mathfrak h$ normalizes $\mathfrak h$.
Maximality gives $\mathfrak l=\mathfrak h+kx$.
The space killed by $\mathfrak h$ on the original
representation is nonzero by induction and stable under
$x$. Take a nonzero vector there killed by $x$.

Now a Lie subalgebra consisting of nilpotent operators
on a symplectic space of dimension $2b$, and preserving the
form infinitesimally, has dimension at most $b^2$.
Indeed for $b>0$ Engel's theorem gives a common nonzero
killed vector $e$. The perpendicular space is stable.
On $e^\perp/ke$ use induction, starting at zero.
The kernel on this quotient has dimension at most
$2b-1$, since among the symplectic endomorphisms killing
$e$ the ones inducing zero there correspond to
$e\cdot e^\perp$ under the identification above.

Take $e,f$ with $\eta(e,f)=1$ and write
$L=ke\oplus L_0\oplus kf$ with $L_0=\langle e,f\rangle^\perp$.
Give the three summands weights $1,0,-1$, respectively.
Filter endomorphisms by requiring the weight change to
be at least $i$, for $-2\le i\le 2$. Write $\mathfrak g_i$
for the possible weight-$i$ components of elements of
$\mathfrak g$ in this filtration step. Their dimensions
sum to $\dim\mathfrak g$ and
$[\mathfrak g_i,\mathfrak g_j]\subseteq\mathfrak g_{i+j}$
by taking components. These are integer weights on the
matrix blocks, independent of reduction modulo $p$.

The degree-zero part lies in $kef+\operatorname{Sym}^2 L_0$.
Each element there is the block diagonal of a block
triangular representative in $\mathfrak g$. Hence if
the diagonal is singular, it is nilpotent. The kernel
of the action on $ke$ consequently acts on $L_0$ by
nilpotents, faithfully, so
$\dim\mathfrak g_0\le1+(a-1)^2$.
The degrees $2,-2$ lie in $ke^2,kf^2$. They cannot
both occur since their bracket would give a nonzero
multiple of $ef$, singular and nonnilpotent.

Write $\mathfrak g_1=eU$, $\mathfrak g_{-1}=fW$ for
$U,W\subseteq L_0$. For $u\in U,w\in W$ their bracket
corresponds to
\[
                         uw+\eta(u,w)ef.
\]
If $a\ge3$, the first term has rank at most two on
$L_0$ of dimension at least four. This is a singular
degree-zero element, so nilpotence gives $\eta(u,w)=0$.
Thus $\dim U+\dim W\le2a-2$. For $a=2$ the sum is
at most three, since if $U=W=L_0$ their respective
internal brackets produce both degrees $2,-2$.
Adding the bounds proves the lemma.
\end{proof}

\subsection{Application to the first connecting forms}\label{sym:symp:app}

Use the topological hypotheses of Theorem~\ref{der:application:main}
with $p$ odd, $h\ge1$ and $\dim T=p$. In particular $M$ is the cohomology over
$k=\overline{\mathbb F}_p$ of a connected nonempty finite free
$E=(\mathbb Z/p)^h$-CW complex. Write $V=M_1$, $s$ for
the highest occupied degree, $j=h-s$ and $J$ for the
augmentation ideal of $kE$. Assume that $V$ generates,
$J^p V=0$, $(J^{p-1}V)M_{s-1}=0$ and $\dim M<2^h$.
Here $T$ is a nonzero $kE$-module direct summand of $M_s$
with $J^{p-1}T=0$. Write $\mathfrak n$ for the action
image of $J$ on $T$, $D=J/J^2$, $X:D\to\mathfrak n$
for the logarithmic section followed by action, and
$\mathcal A$ for the alternating first connecting forms
on $J^{p-1}V$ as in Subsection~\ref{der:full:sec}.
Here $\mathcal A$ is a space of forms on $D$ obtained
by evaluating the first connecting morphism $V\to k[2]$
on these invariant letters. Write $\eta w=\eta(w,-)$.
A pair is detected when some such form takes a nonzero
value on it. Put $d=\dim\sum_{w\in D}\mathcal A w$,
$e=\dim\mathfrak n^2$. By Theorems~\ref{der:graded:main} and \ref{der:application:main},
the first two graded pieces of $\mathfrak n$ have dimension
at least $d\ge jp$, with $j\ge1$. In particular $p=3$
is impossible since $J^{p-1}T=0$. Some member of
$\mathcal A$ has rank at least four by the argument
preceding Theorem~\ref{der:graded:main}. We assume a deficit for the topological results through
Theorem~\ref{sym:dual:prime}. The hypotheses for
Corollary~\ref{sym:dual:final} are stated there in full,
without assuming a deficit.

\begin{theorem}\label{sym:symp:main}
If $\eta\in\mathcal A$ has rank $2a\ge4$ then
\[
     \dim\mathfrak n^2/\mathfrak n^3\ge
           \begin{cases}4&a=2,\\ a^2+a-1&a\ge3.\end{cases}
\]
For the same form we have
\[
            p\ge a+1+\sqrt e+\sqrt{e+1},\qquad e\ge d\ge jp.
\]
In particular $p\ge11$ and every form of rank $2a$ in
$\mathcal A$ satisfies $3a+2\le p$.
\end{theorem}
\begin{proof}
Put $L=D/\operatorname{rad}\eta$. Project the space
$I_2^{\rm gr}$ of quadratic relations modulo $\mathfrak n^3$
to $\operatorname{Sym}^2 L$, and denote the resulting
space of symplectic operators by $\mathfrak g$.
This is a Lie subalgebra by Lemma~\ref{der:graded:lift}.
Indeed $D_Q$ for $Q\in I_2^{\rm gr}$ preserves the relation
space by derivation, kills the radical of $\eta$ and acts
on $L$ by the symplectic operator of the projected quadratic.
The action on the projected quadratics is the commutator
by the formula at the start of Subsection~\ref{sym:symp:sec}.

\paragraph{Singularity.}
Suppose the element induced by $Q$ on $L$ is singular.
Its generalized zero space is symplectic and nonzero.
In fact generalized eigenspaces pair to zero unless their
eigenvalues sum to zero, by moving a sufficiently high power
of the operator minus one eigenvalue to the other side.
Thus there is an $\eta$-detected pair in the generalized
zero space on $L$. Any lifts of the pair to $D$ are
generalized zero vectors of $D_Q$ because $D_Q$ kills
$\operatorname{rad}\eta$.

Choose $P$ implementing $D_Q$ modulo $\mathfrak n^2$
as in Lemma~\ref{der:graded:lift}. On the two directions just
found, project the logarithmic actions to the generalized
zero space of $\operatorname{ad}P$ on $\mathfrak n$.
As in Proposition~\ref{der:full:lifts}, these corrections lie
in $\mathfrak n^2$ because the two classes in the quotient
are generalized zero vectors. The corrected operators
therefore come from lifts in $J$ of the same pair and
preserve every generalized eigenspace of $P$ on $T$.
By the mixed equations of Lemma~\ref{jor:app:bridge} for these
lifts, unit normalization and trace on each such space,
all their dimensions are divisible by $p$.
Since $\dim T=p$, the operator $P$ has just one eigenvalue
and $\operatorname{ad}P$ is nilpotent.
The map $D\to\mathfrak n/\mathfrak n^2$ is surjective
with kernel contained in $\operatorname{rad}\eta$ by
the proof of Theorem~\ref{der:application:main}. Consequently the induced
operator on $L$, a quotient of this action, is nilpotent.

Lemma~\ref{sym:symp:bound} now applies. The codimension of
$I_2^{\rm gr}$ in $\operatorname{Sym}^2 D$ is at least
the codimension of $\mathfrak g$ in $\operatorname{Sym}^2 L$.
As $\dim\operatorname{Sym}^2 L=2a^2+a$, this proves the
first assertion.

\paragraph{Two evaluation kernels.}
By Theorems~\ref{der:graded:main} and \ref{der:application:main}, $e\ge d\ge jp\ge p$
and $\dim(\mathfrak n/\mathfrak n^2)\ge d$.
Take $t\in T$ maximizing both $m=\dim\mathfrak n t$ and
$l=\dim\mathfrak n^2 t$ by intersecting the two open sets.
Put $V_0=\mathfrak n t$, $W=T/(kt+V_0)$ and
$c=\dim\{w\in V_0:\mathfrak n w=0\}$.
By nilpotence $kt$ meets $V_0$ trivially.
For $i=1,2$ let $K_i$ be the kernel of evaluation at $t$
on $\mathfrak n^i$. Every element of $K_i$ maps $T$
into $\mathfrak n^i t$ by the first column comparison
at $t$ as in Subsection~\ref{der:equal:sec}. It kills $kt+V_0$
by commutativity. Thus $K_1$ embeds in the space of
$\mathfrak n$-linear maps $W\to V_0$, and $K_2$ in the
space of linear maps $W\to\mathfrak n^2 t$.
The first space has dimension at most $c\dim W$ by
a composition series of $W$, since maps from each trivial
one-dimensional factor have image in the common kernel.
Consequently
\[
               p+e\le\dim\mathfrak n\le m+c(p-1-m),
                     \qquad e\le l(p-m).
\]
In particular $p-1-m>0$.

By the proof of Theorem~\ref{der:application:main}, $\eta$ descends to
$\mathfrak n/\mathfrak n^2$ without changing rank.
The image of $K_1$ in that quotient has codimension
$m-l$ since evaluation modulo $\mathfrak n^2t$
has precisely this kernel after passage to the quotient.
Consider also $Z=\{z\in\mathfrak n:zt\text{ is killed by }\mathfrak n\}$.
It has codimension $m-c$ in $\mathfrak n$. Every such
$z$ kills $V_0$ by commutativity, so $ZK_1=0$. Thus the
images of $Z$ and $K_1$ are orthogonal for the descended
form by Theorem~\ref{der:full:top} applied to arbitrary lifts.
The rank of a bilinear form vanishing on a pair of
subspaces is at most the sum of their codimensions.
It follows that
\[
                             2a\le2m-c-l .
\]
Put $b=p-m>1$. Then
\[
 p\ge a+b+\frac{c+l}{2}
 \ge a+1+\frac12\left(b+\frac eb+(b-1)+\frac{e+1}{b-1}\right)
 \ge a+1+\sqrt e+\sqrt{e+1}.
\]
Since some form has rank at least four by the argument
preceding Theorem~\ref{der:graded:main}, and $e\ge p$, this excludes
$p\le7$. For $a\ge3$ use $e\ge a^2+a-1>a^2$ and integrality.
For $a\le2$ the assertion follows from $p\ge11$.
\end{proof}

\subsection{Products through two spaces}\label{sym:tensor:sec}

For the complex case see Song, Chen, Sun and Hu
\cite[Conjecture 1, equation (2) and Theorem 9]{SCSH}.
We give an independent proof over infinite fields.

\begin{lemma}\label{sym:tensor:rank}
Over an infinite field, any one of the three ranks of a
tensor on four finite-dimensional spaces, grouping its
indices in pairs, is at most the product of the other two.
\end{lemma}
\begin{proof}
Display the tensor as a matrix $M$ of rectangular blocks.
The ranks in question are the usual rank, the dimension
$k$ of the span of the blocks, and the rank after
transposing within every block, denoted by $\Gamma$.
By permuting tensor factors it suffices to show
$\operatorname{rank} M^\Gamma\le k\operatorname{rank} M$.
Induct on the sum of $k$ and the number of block rows.
The zero matrix is immediate.

Choose a linear combination of block columns maximizing
the dimension $j$ spanned by its blocks. By invertible
changes of block rows and columns make this the first
block column, with $j$ independent blocks at the top
and zeros below. All blocks in the lower block rows
belong to the span of the first $j$ blocks by the first
column comparison. Indeed for a lower block row, add a
parameter times any other block column to the first,
divide the new lower entry by the parameter and specialize
the vanishing exterior product with the top $j$ entries.
All four index changes of basis preserve the three ranks.

Let $r$ be the ordinary rank of the first block column.
Change the basis of internal columns to confine the first
block column to the first $r$ internal columns. Split all
blocks vertically at $r$, obtaining two block matrices
$M_1,M_2$ with the same block indexing. For $M_2$ the
dimension spanned by the blocks is at most $k-j$ since
restriction killed the first $j$ independent blocks.
It has ordinary rank at most $\operatorname{rank} M$.
For $M_1$ write $B$ for the lower block rows, below the
first $j$. All lower block rows of $M_2$ vanish.
We have $r+\operatorname{rank}B\le\operatorname{rank}M$
by the first block column, and $B$ has block span of
dimension at most $j$. The first $j$ block rows of
$M_1^\Gamma$ have just $jr$ ordinary rows. After
a row permutation $M^\Gamma$ stacks the two transposed
parts. Hence by induction
\[
 \operatorname{rank} M^\Gamma
 \le jr+j\operatorname{rank}B+(k-j)\operatorname{rank}M
 \le k\operatorname{rank}M .
\]
The induction on $B$ also works when $j=k$ since the
number of block rows has dropped.
\end{proof}

Return to Subsection~\ref{sym:symp:app}. Fix a form $\eta\in\mathcal A$
of rank $2a\ge4$ and put $L=D/\operatorname{rad}\eta$.
For clarity, here and below the evaluation notation of
Theorem~\ref{sym:symp:main} refers to a generic $t\in T$,
\[
\begin{gathered}
 V_0=\mathfrak n t,\quad W=T/(kt+V_0),\quad
 K_i=\{x\in\mathfrak n^i:xt=0\},\\
 m=\dim V_0,\quad l=\dim\mathfrak n^2t,\quad
 c=\dim\operatorname{soc}V_0 .
\end{gathered}
\]
We use $\operatorname{soc}$ for the common kernel of
the radical operators. We bound $\dim\mathfrak n K_1$, meaning the dimension
of the span of all products of one member of each space.
Let $U$ be the image of $K_1$ in $L$ under
$\mathfrak n\to\mathfrak n/\mathfrak n^2\to L$ and
write $u=\dim U$. The second map is the quotient from
the proof of Theorem~\ref{sym:symp:main}.

\begin{proposition}\label{sym:tensor:bounds}
With $b=p-m$ and $c$ as in that proof, one has
\[
    \dim\mathfrak n K_1\le (m-c)\dim\mathfrak n W,\qquad
    2a-m+l\le u\le a .
\]
For $u\ge3$ one also has
$\dim\mathfrak n K_1\ge u(u+1)/2-1$.
\end{proposition}
\begin{proof}
For $y\in K_1$ view $y$ as a map $W\to V_0$.
For $x\in\mathfrak n$ the product $xy$ factors as
$W\to V_0/\operatorname{soc}V_0\to V_0$ with factors
depending linearly on $y,x$ respectively. It also factors as $W\to\mathfrak n W\to V_0$ with
factors depending linearly on $x,y$ respectively,
since $xy=yx$. Thus the tensor
$(x,y,w,\phi)\mapsto\phi(xyw)$ with $w\in W$ and
$\phi\in V_0^*$ has ranks at most $m-c$ and
$\dim\mathfrak n W$ for the pairings of $x$ with $\phi$
and with $w$ respectively. The remaining rank is the
product dimension, so apply Lemma~\ref{sym:tensor:rank}.
The lower bound on $u$ follows from the codimension
$m-l$ before projection to $L$. As $K_1^2=0$, the
space $U$ is isotropic by Theorem~\ref{der:full:top}.

Choose an isotropic $U'$ paired perfectly with $U$ in $L$.
The space $U\cdot U'$ of quadratics identifies with
$\mathfrak{gl}(U)$ by restriction of the symplectic action
to $U$. Its action on $U'$ is the negative transpose
and on the perpendicular complement is zero.
Pick lifts of bases of $U,U'$ in $K_1,\mathfrak n$
respectively. The dimension of their mixed products
modulo $\mathfrak n^3$ is at least the codimension
in $U\cdot U'$ of its intersection with $\mathfrak g$.
Indeed any relation on these products projects into
$\mathfrak g$ by definition. The intersection is a Lie
subalgebra of $\mathfrak{gl}(U)$ with every singular
element nilpotent, by Theorem~\ref{sym:symp:main} and its proof.

For clarity such a subalgebra in dimension $u\ge3$
has dimension at most $1+u(u-1)/2$. Split off a line
of weight one with a complement of weight zero, and
filter as in Lemma~\ref{sym:symp:bound}. In degree zero
the kernel of the scalar on the line acts by nilpotents
on the complement, hence has dimension at most
$(u-1)(u-2)/2$ by successive common killed vectors.
The degree one rows and degree minus one columns have
zero pairing. Otherwise their bracket has on the line
a nonzero scalar and on the complement rank one,
giving a singular degree-zero element that is not nilpotent.
Thus the two dimensions sum to at most $u-1$, proving
the claimed estimate and the product bound.
\end{proof}

\subsection{Polynomial subalgebras from one kernel}\label{sym:kernel:sec}

In this section and the next, $c$ has a new meaning.
In the setting of Theorem~\ref{der:application:main} assume
$\dim T=p$. Use the logarithms $X_w$ on $D=J/J^2$
from Section~\ref{sec:der}, with $\mathfrak n$ the action radical,
and put
\[
 A=\operatorname{gr}_{\mathfrak n}(k1_T+\mathfrak n),\qquad
 x_w=X_w\bmod\mathfrak n^2,\qquad
 r=\max\{i:A_i\ne0\}.
\]
Thus $2\le r\le p-2$. Let $\mathcal A$ denote the space
of alternating first connecting forms as in Section~\ref{sec:der}.
For a quadratic relation $yz$ in $A$, meaning $x_y x_z=0$,
and $\eta\in\mathcal A$, Lemma~\ref{der:graded:lift} gives
a graded derivation with
\begin{equation}\label{sym:kernel:rule}
              x_w\longmapsto
                \eta(y,w)x_z+\eta(z,w)x_y.
\end{equation}
The mixed identity needed there is Lemma~\ref{jor:app:bridge}.
We also use Theorem~\ref{der:graded:main}: a pair with zero
product in $A$ is undetected.

Write $f\odot g$ for the symmetric bilinear form
$(w,t)\mapsto f(w)g(t)+f(t)g(w)$.

\begin{lemma}\label{sym:kernel:cone}
The directions $v$ with $x_v^2=0$ span a common isotropic
space for all forms of $\mathcal A$.
For each such $v$, and every $\eta,\theta\in\mathcal A$,
the symmetric product $\eta(v,-)\odot\theta(v,-)$
is a scalar component of the map $(w,t)\mapsto x_w x_t$.
\end{lemma}
\begin{proof}
For $x_v^2=x_w^2=0$, apply \eqref{sym:kernel:rule} for $v^2$
to $x_w^2$. This gives $4\eta(v,w)x_v x_w=0$,
so $\eta(v,w)=0$ by pair detection.
For a quadratic relation $Q=\sum_i y_i z_i$, the sum
of the formulas \eqref{sym:kernel:rule} defines a derivation
by the same lemma of Section~\ref{sec:der}. Apply it to $x_v^2$.
Writing
\[
      v'=\sum_i(\eta(y_i,v)z_i+\eta(z_i,v)y_i)
\]
we obtain $x_v x_{v'}=0$. Thus $\theta(v,v')=0$,
which means precisely that the stated symmetric product
annihilates $Q$. The claim follows by linear duality.
\end{proof}

Let $\mathcal S$ be the space of scalar components of
$(w,t)\mapsto x_w x_t$.
Choose $u$ maximizing $\dim\mathcal S u$ with
$x_u^r\ne0$ and $\mathcal A u\ne0$. This is possible
by the open conditions and polarization since $r<p$.
Write
\[
 b=\dim\mathcal S u,\quad x=x_u,\quad
 U=\{y:x x_y=0\},\quad
 P=\langle\eta(y,-):\eta\in\mathcal A,\ y\in U\rangle,
 \qquad c=\dim P .
\]

\begin{theorem}\label{sym:kernel:main}
Suppose $r\ge3$. Then $x_y x_z=0$ for all $y,z\in U$.
For any subspace $B\subseteq D$ pairing perfectly with $P$,
the subalgebra of $A$ generated by $x$ and the $x_w$
with $w\in B$, including the unit, is the polynomial
algebra in $c+1$ variables truncated above degree $r$.
Consequently
\[
          \dim A_i\ge\binom{c+i}i\quad (1\le i\le r),
      \qquad
          \dim\mathfrak n^2\ge\binom{c+r+1}r-c-2 .
\]
Writing $d=\dim\sum_w\mathcal A w$ one has $d\le b+c(b-1)$.
\end{theorem}
\begin{proof}
We use the argument of Theorem~\ref{der:equal:main} on the
graded piece, as justified in the proof of Theorem~\ref{der:graded:main}.
By pair detection $\mathcal A w\subseteq\mathcal S w$
for every $w$, in particular $P$ annihilates $u$.
For $y\in U$ and $\eta\in\mathcal A$ choose $S$ with
$Su=\eta u$. The first column comparison at $u$ for
$\eta-S$ gives $(\eta-S)(D)\subseteq\mathcal S u$.
On transposing, $\eta y=-S y$, so $\eta y\in\mathcal S u$.
This proves isotropy on $U$.

Fix $\eta$ with $\alpha=\eta u\ne0$.
For $S\in\mathcal S$ with $S(u,u)=0$ and $y\in U$,
the form
\[
                 (S u)\odot(\eta y)+(S y)\odot\alpha
\]
belongs to $\mathcal S$ by \eqref{sym:kernel:rule}
and kills $u$. It kills $U$ by maximal evaluation and
symmetry. Evaluate at $z\in U$ to get $S(y,z)\alpha=0$.
Hence $x_y x_z$ is a scalar multiple of $x^2$.
Since $x x_y=0$ and $x^3\ne0$, this multiple vanishes.

Choose a basis $w_1,\dots,w_c$ of $B$ and a dual basis
$\gamma_1,\dots,\gamma_c$ of $P$. For each $\gamma_i$
take a sum of the derivations \eqref{sym:kernel:rule}
using the relations $uy$ for $y\in U$, with the linear
combination of the $\eta(y,-)$ equal to $\gamma_i$.
The resulting derivation kills $x$ and every $x_z$
with $z\in U$, by the two isotropy assertions.
On $x_{w_j}$ it has value $\delta_{ij}x$ plus a vector
in $x_U=\{x_y:y\in U\}$.

Consider a nonzero formal homogeneous relation of degree
$2\le i\le r$ among the proposed generators.
Choose a monomial with nonzero coefficient having maximal
total degree in the last $c$ variables. Apply the
corresponding derivations with these exponents in a
fixed order. They kill both $x$ and all possible extra
vectors, so only terms differentiating distinct factors
can contribute. Any product with an extra vector after
differentiating all the last variables is zero, since
it also has a factor $x$ or a second extra vector.
Terms of smaller total degree in those variables
are killed, and among terms of the same degree only
the chosen exponents can give a nonzero result.
We obtain a nonzero scalar times $x^i$, using $i<p$,
a contradiction. A linear relation would give a
quadratic one by squaring. The dimension claims follow
by counting monomials.

Finally for $y\in U$ the rule $\eta u\mapsto\eta y$
is well-defined by the first column comparison for a
form killing $u$. Its values lie in $P$. Thus modulo the
common radical the dimension contributed by $U$ is at
most $c\dim\mathcal A u\le c(b-1)$, as $\mathcal A u$
annihilates $u$ but $\mathcal S u$ does not.
This gives the last inequality.
\end{proof}

\subsection{Layer dimensions of the module}\label{sym:layers:sec}

Let $\mathfrak n$ be any nonzero commutative nilpotent
algebra of endomorphisms of a finite-dimensional space
$T$ over an infinite field $k$. Set $\mathfrak n^0=k1_T$,
$r=\max\{i:\mathfrak n^i\ne0\}$, $N=\dim T$ and
\[
   T_i=\mathfrak n^iT/\mathfrak n^{i+1}T,\qquad
   t_i=\dim T_i\quad (0\le i\le r).
\]
We first compare powers in the actual action. This does
not require faithfulness of the associated graded action.

\begin{theorem}\label{sym:layers:main}
For $0\le l\le r$, write $e_l=\dim\mathfrak n^l$,
$w=r+1-l$ and $b_i=\sum_{j=i}^{i+w-1}t_j$ for $0\le i\le l$.
Write $r+1=qw+\rho$ with $0\le\rho<w$. Then
\[
        e_l\le b_i b_{l-i},\qquad
        q\left\lceil 2\sqrt{e_l}\right\rceil+2\rho\le 2N .
\]
In particular $t_i t_{r-i}\ge e_r$ for every $i$ and
$(r+1)\sqrt{e_r}\le N$.
\end{theorem}
\begin{proof}
Take the tensor $(x,y,v,\phi)\mapsto\phi(xyv)$ for
$x\in\mathfrak n^i$, $y\in\mathfrak n^{l-i}$,
$v\in T$ and $\phi\in T^*$. The rank grouping $x,y$
is $e_l$. Using $yx=xy$, the pairing grouping $x,v$
factors through
$\mathfrak n^i T/\mathfrak n^{i+w}T$, since $y$ kills
the denominator. The rank is at most $b_i$.
The other pairing has rank at most $b_{l-i}$.
Use Lemma~\ref{sym:tensor:rank}.

Thus $\lceil2\sqrt{e_l}\rceil\le b_i+b_{l-i}$. Sum over
$i=0,w,2w,\ldots,\lfloor l/w\rfloor w$.
In each list the $q$ intervals are disjoint and omit
$\rho$ layers. Every layer is nonzero, since an equality
$\mathfrak n^j T=\mathfrak n^{j+1}T$ would propagate to
zero. Thus each sum on the right is at most $N-\rho$.
This proves the inequalities.
\end{proof}

\begin{corollary}\label{sym:layers:segment}
Assume the setting of Theorem~\ref{sym:kernel:main}, so
$N=p$, $r\ge3$ and there is a polynomial subalgebra on
$c+1$ variables truncated above degree $r$ in the
associated graded algebra. Then for all $0\le a,b\le r$,
\[
     t_a t_b\ \ge\ \binom{c+i}{i},\qquad
                  i=r-|a+b-r|.
\]
In particular
\[
                    (r+1)^2\binom{c+r}r\le p^2 .
\]
\end{corollary}
\begin{proof}
The last assertion also follows directly from
Theorems~\ref{sym:kernel:main} and~\ref{sym:layers:main}.
For the first, let $P_j$ denote the degree-$j$ part of
the polynomial subalgebra and let $x$ be its distinguished
first generator. For $0\le s\le s+i\le r$ we claim
$P_i$ acts injectively as a space of maps $T_s\to T_{s+i}$.
Indeed a nonzero $F\in P_i$ has $x^{r-i}F$ nonzero in
degree $r$. The degree-$r$ action on $T_0$ is faithful,
since $\mathfrak n^r$ already kills $\mathfrak n T$ and
$\mathfrak n^{r+1}=0$. If $F$ killed $T_s$, the composite
$x^{r-s-i}F x^s$ would kill $T_0$, a contradiction.

Now for $0\le j\le i$ use the same tensor as in
Theorem~\ref{sym:layers:main}, with inputs in $P_j,P_{i-j}$
and $T_s,T_{s+i}^*$. The products span $P_i$, so
the first rank is $\binom{c+i}i$. The other two ranks
are bounded by $t_{s+j}$ and $t_{s+i-j}$ via the two
orders of multiplication. Take
$s=\max(0,a+b-r)$, $i=a+b-2s$ and $j=a-s$
and apply Lemma~\ref{sym:tensor:rank}.
\end{proof}

\subsection{Evaluation modulo the socle}\label{sym:small:sec}

Return to the hypotheses of Subsection~\ref{sym:symp:app} and the
evaluation notation of Subsection~\ref{sym:tensor:sec}, with the
deficit and $\dim T=p$. Write $C=\dim\operatorname{soc}T$ for
the dimension of the common kernel of $\mathfrak n$ and
$B=\dim T/\mathfrak n T$. The socle lies in $\mathfrak n T$,
since otherwise a functional vanishing on $\mathfrak n T$
would split a trivial line, excluded by projection and
trace on a detected pair as in Lemma~\ref{jor:app:bridge}.
Put $D_0=p-B-C$ and $u=m-c$, with $m,c,l$ from the two
evaluation kernels in the proof of Theorem~\ref{sym:symp:main}.
Use primes on the dual, so $C'=B$ and $D_0'=D_0$.
Choose the vectors to maximize the evaluation ranks
on $\mathfrak n$, on $\mathfrak n^2$ and on the action
modulo the socle simultaneously.

\begin{lemma}\label{sym:small:action}
On each of the two sides we have
\[
 \begin{gathered}
 2d\le\dim\mathfrak n\le pc-c^2-(c-1)u,\qquad
 d\le e\le D_0^2,\qquad e\le l(p-m),\\
 1\le u\le D_0,\qquad l\le\binom{u+1}2,\qquad
                         d\le u+l(D_0-u).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
The first upper bound is $m+c(p-1-m)$ with $m=c+u$.
The lower bounds on the action dimensions and the estimate
using $l$ were proved above. For $x,y\in\mathfrak n$ the
two compositions $xy=yx$ factor through
$\mathfrak n T/\operatorname{soc}T$. Lemma~\ref{sym:tensor:rank}
on $(x,y,v,\phi)\mapsto\phi(xyv)$ gives $e\le D_0^2$.

The rank of the evaluation $x\mapsto xt\bmod\operatorname{soc}T$
is $u$, positive since $\mathfrak n^2t\ne0$. The space
$\mathfrak n^2 t$ is spanned by $xyt$ and this expression
vanishes if either input is in the kernel $Z$ of this
evaluation. This gives the bound on $l$ by symmetry.
By maximality on the quotient every $z\in Z$ maps $T$
into $V_0+\operatorname{soc}T$, with $V_0=\mathfrak n t$.
It kills that sum and sends $\mathfrak n T$ into
$\mathfrak n^2t$ by commutativity. Hence restriction
to $\mathfrak n T$ on $Z$ has rank at most $l(D_0-u)$.
In the entire algebra any element killing $\mathfrak n T$
annihilates every other element by multiplication.
Its direction therefore belongs to the common radical
of the descended alternating forms by Theorems~\ref{der:full:top} and \ref{der:application:main}. The restriction map on $\mathfrak n$ thus
has rank at least $d$, proving the last bound. The same
argument applies to the transposed operators.
\end{proof}

\begin{lemma}\label{sym:small:long}
If $j=1$ we have
\[
      d\ge p+\lceil41p/95\rceil-1,\qquad
      d\ge 2p-2-C+\dim J^2T^*,
\]
where $J^2T^*$ is the subspace spanned by the images
of the square of the transposed radical on $T^*$.
\end{lemma}
\begin{proof}
By Theorem~\ref{lt2p:support:main} and Lemma~\ref{lt2p:transfer:cost}, the effective
quotient $U=V/\{v:vM_{s-1}=0\}$ has dimension $h$
and contains $M_s^*$ by volume, since $\dim M_s\ge p$.
Take any nonzero invariant $w\in M_s^*$ and put
$l_0=\sum_{i\ge1}\dim J^i(U/kw)$. A basis of the quotient
adapted to these powers lifts to letters of total order
$l_0$ giving a word with nonzero transfer by evaluation
against $w$. The count of the proof of Lemma~\ref{alt:severalpairs:rank}
with these extra input operations, as in
the proof of Theorem~\ref{iso:longline:main}, gives $d\ge p+l_0$.
Explicitly, in a surviving norm assignment of excess $e'$
over $h(p-1)$ with $z$ full slots,
\[
       p-1+l_0+e'\le z,\qquad pz\le d(p-1)+2e'+l_0 .
\]
The first bound counts all factors and the second counts
factors in full slots, which use only support directions.
Nonlinear norm terms supply at most $2e'$ such factors
and the input operations at most $l_0$. These inequalities
give the claim at arbitrary $h$.

In the inclusion $T^*\subseteq U$, projection modulo $kw$
loses at most one dimension in each positive radical power.
The action algebra on the dual uses transposes with the
same radical powers since inversion preserves $J$.
The first power has image dimension $p-C$, at least
$\lceil41p/95\rceil$ by Theorem~\ref{bck:pair:bound} on a
detected pair. Indeed $p\ge11$ by Theorem~\ref{sym:symp:main},
and each nonzero pair summand has dimension divisible by
$p$ by projection and trace, also on the dual.
Counting the first power, or both first and second powers,
proves the two bounds.
\end{proof}

\subsection{The span of the evaluation kernels}\label{sym:span:sec}

Retain the notation of Lemma~\ref{sym:small:action}.
Thus $T$ has dimension $p$, $B=\dim T/\mathfrak nT$,
$C=\dim\operatorname{soc}T$, $D_0=p-B-C$, $V_0=\mathfrak n t$
for a generic $t$, and $m=\dim V_0$, $c=\dim(V_0\cap\operatorname{soc}T)$,
$u=m-c$. Fix an alternating form $\eta\in\mathcal A$
of rank $2a\ge4$. Write $L=D/\operatorname{rad}\eta$.

\begin{lemma}\label{sym:span:evaluate}
Let $Z_t=\{y\in\mathfrak n:yt\in\operatorname{soc}T\}$
and let $R$ be the span of these subspaces as $t$ varies
over the nonempty open set where the three evaluation
ranks of Subsection~\ref{sym:small:sec} are maximal.
Write $\gamma=\operatorname{codim}_{\mathfrak n} R$.
Then $a\le\gamma<u$ and, for generic $t$,
\[
 \begin{split}
    d&\le u+(B-1)(u-\gamma),\\
    d&\le u+(D_0-u)\left(\binom{u+1}2-\binom{\gamma+1}2\right),\\
    \dim\mathfrak n Z_t&\le(u-\gamma)(D_0-u).
 \end{split}
\]
\end{lemma}
\begin{proof}
By the maximal evaluation argument in Lemma~\ref{sym:small:action},
$Z_t$ maps $T$ into $V_0+\operatorname{soc}T$ and kills
that space. Thus $Z_t^2=0$. By Lemma~\ref{sym:kernel:cone},
the images of all these $Z_t$ together span an isotropic
subspace of $L$. Indeed for any $y\in Z_t$ its class in
$\mathfrak n/\mathfrak n^2$ has square zero in degree two,
so any representative in $D$ is among the directions in
that lemma. This proves $\gamma\ge a$.

Now apply the same maximal evaluation argument to $R$
itself. The rank on $R$ of evaluation at $t$ modulo the
socle is $u-\gamma$ since $Z_t\subseteq R$ on the open
set. It is maximal there by density. Consequently
\[
                    Z_t T\subseteq Rt+\operatorname{soc}T .
\]
Take $t$ as the first of $B$ generators of $T$ over
$k1_T+\mathfrak n$, by choosing its class nonzero in
$T/\mathfrak nT$ and completing to a basis of that quotient.
The generators suffice by nilpotence. A member of $Z_t$
induces a map $T\to T/\operatorname{soc}T$ determined by
the images of the last $B-1$ generators. Each image lies
in a fixed space of dimension $u-\gamma$.
Any element of $\mathfrak n$ mapping all of $T$ into
the socle kills $\mathfrak n T$ by commutativity. As in
Lemma~\ref{sym:small:action} such elements are undetected.
Adding $\operatorname{codim}Z_t=u$ proves the first bound.
In particular $\gamma<u$ since $u<p\le d$.

Further $Z_t\mathfrak n T\subseteq\mathfrak n Rt$.
The latter space is spanned by products evaluated at
$t$, with one input in $R$. Both inputs may be taken
modulo $Z_t$ since $Z_t$ kills $V_0$. Inside the symmetric
square on $u$ variables the products using at least one
of $u-\gamma$ specified variables span the dimension in
parentheses. Apply the restriction argument of
Lemma~\ref{sym:small:action} to obtain the second bound.

Finally take the product tensor
$(x,y,v,\phi)\mapsto\phi(xyv)$ for $x\in\mathfrak n$,
$y\in Z_t$, $v\in T$ and $\phi\in T^*$.
The order $x(yv)$ factors through the image of $Rt$ modulo
the socle. The order $y(xv)$ factors through
$\mathfrak n T/(V_0+\operatorname{soc}T)$.
Lemma~\ref{sym:tensor:rank} gives the last inequality.
\end{proof}

\begin{theorem}\label{sym:span:bound}
For $a\ge3$ we have
\[
           p\ \ge\ \frac{3a}{2}+2+
                 \frac{\sqrt{15}}2\sqrt{e+d-p+1}.
\]
In particular every rank $2a$ occurring in $\mathcal A$ satisfies
$p\ge(3+\sqrt{15})a/2$.
\end{theorem}
\begin{proof}
Put $b=p-m$ and $v=\dim\operatorname{im}(Z_t\to L)$,
so $2a-u\le v\le a$. For $a\ge3$ we have
$\dim\mathfrak n Z_t\ge v^2/2$. Indeed use the proof
of Proposition~\ref{sym:tensor:bounds} with $Z_t$ in place
of $K_1$. The lower bound there needs only isotropy of
the projected space and the lifts. For $v\ge3$ it gives
$v(v+1)/2-1\ge v^2/2$. If $0<v<3$ then $v<a$, so in
the intersection with $\mathfrak{gl}_v$ every operator
kills the nonzero perpendicular complement in $L$.
Thus every operator in the intersection is nilpotent,
giving dimension at most $v(v-1)/2$ by successive
common killed vectors. This gives the lower bound also
in these cases, with $v=0$ immediate.

Combining with Lemma~\ref{sym:span:evaluate} gives
\[
          \max(2a-u,0)^2\le2(u-a)(D_0-u).
\]
Consequently $u+(D_0-u)/4\ge3a/2$. For $u\ge2a$
this is immediate, and otherwise subtracting $3a/2$
from $u+(2a-u)^2/(8(u-a))$ gives
$(3u-4a)^2/(8(u-a))\ge0$.
Since $C\ge c$ and $B\ge c'$ on using the dual,
$D_0-u\le b-c'$. Hence
\[
         p=u+b+c\ge3a/2+3b/4+c+c'/4 .
\]
Average with the dual inequality.
By $e+d\le \dim\mathfrak n\le m+c(b-1)$,
\[
       (b-1)(c-1)\ge e+d-p+1,\qquad
       \frac{3b+5c}{4}\ge
                       2+\frac{\sqrt{15}}{2}\sqrt{e+d-p+1},
\]
and similarly on the dual. This proves the first assertion.
For $a\ge3$ use $e\ge a^2+a-1$ and $d\ge p$.
The remaining cases use $p\ge11$.
\end{proof}

\subsection{Comparison with evaluation on the dual}\label{sym:dual:sec}

Keep the assumptions of Subsection~\ref{sym:small:sec}.
In particular $T$ has dimension $p$, and $B,C$ are the
dimensions of its quotient by $\mathfrak nT$ and its
socle, respectively.

\begin{lemma}\label{sym:dual:cross}
We have $d\le u+C(D_0-u)$ and $d\le u'+B(D_0-u')$.
\end{lemma}
\begin{proof}
For $Z_t$ as in Lemma~\ref{sym:span:evaluate}, every $y\in Z_t$
kills $V_0+\operatorname{soc}T$. Choose $C$ generators
$\phi_i$ of the dual module by lifting a basis modulo
the transposed radical. The lifts generate by nilpotence.
For each $i$ the functional $\phi_i y$ on $\mathfrak n T$
factors through
\[
                  \mathfrak n T/(V_0+\operatorname{soc}T)
\]
of dimension $D_0-u$. If all these functionals vanish,
then $\phi y$ kills $\mathfrak n T$ for every $\phi\in T^*$,
by commutativity and stability of $\mathfrak n T$.
Thus $y$ kills $\mathfrak n T$. As in Lemma~\ref{sym:small:action}
such operators are undetected. Adding the codimension
$u$ of $Z_t$ proves the first bound, and transposition
gives the other.
\end{proof}

\begin{theorem}\label{sym:dual:prime}
Under the topological hypotheses of Subsection~\ref{sym:symp:app},
including the deficit and the $p$-dimensional summand, one
has $p\ge37$.
\end{theorem}
\begin{proof}
Suppose $11\le p\le31$, having excluded smaller primes
in Theorem~\ref{sym:symp:main}. In this proof put $t=d-2$.
By Lemma~\ref{sym:span:evaluate} for a form of rank at least
four, using both $T$ and the dual, we have
\[
             u,u'\ge3,\qquad t\le B(u-2),\qquad
                                      t\le C(u'-2).
\]
We first bound $B,C$ from below. For $j=1$ we have
$d\ge p+41p/95-1$ by Lemma~\ref{sym:small:long} and
for $j\ge2$ we have $d\ge2p$.
If $c\le3$, Lemma~\ref{sym:small:action} gives
\[
       2d\le pc-c^2-3(c-1)\le3p-15 ,
\]
since the right side of the first inequality increases
for $1\le c\le3$. This contradicts either lower bound
on $d$. The same argument applies to $c'$, hence
$B,C\ge4$.

\paragraph{An upper bound.}
Substitute $u\ge2+t/B$ into $d\le u+C(D_0-u)$
and use $D_0=p-B-C$. With $g=t(1-1/C)$ the result is
\[
      p-3\ge (C-1)+\frac{g}{C-1}+B+\frac gB
                  \ge 2\sqrt g+B+\frac gB\ge4\sqrt g .
\]
Indeed $t/C=g/(C-1)$ and $(t/B)(1-1/C)=g/B$.
In particular $g\le(p-3)^2/16$.

If $j\ge2$, $p\ge13$ and $c\le5$, the same argument as before gives
$4p\le2d\le pc-c^2-3(c-1)\le5p-37$, impossible.
Here the maximum over integers $1\le c\le5$ is at five
for $p\ge13$. At $p=11$ it is at four and equals $19$,
again impossible. Thus $C\ge6$ and
$g\ge(2p-2)5/6>(p-3)^2/16$. The last comparison holds
at $11$ and $31$ and follows in between by concavity.

\paragraph{The volume bound at $j=1$.}
Write $z=l'\ge1$. Lemma~\ref{sym:small:long} gives
$z\le t+4-2p+C$ since $z\le\dim J^2T^*$.
On the other hand $t+2\le u'+z(D_0-u')$ by
Lemma~\ref{sym:small:action}. As $z\ge1$, replacing $u'$
by $2+t/C$ preserves this inequality. It gives
\[
    g\le z(p-2-B-C-t/C),\qquad
    2\sqrt g\le z+g/z\le g+2-p-B .
\]
Solving the quadratic inequality in $\sqrt g$ yields
\[
                  g\ge p+B+2\sqrt{p+B-1}.
\]
For $11\le p\le29$, even $p+4+2\sqrt{p+3}$
exceeds $(p-3)^2/16$, by concavity and the endpoints.

It remains to consider $p=31$. Now $g\le49$.
If $B\ge6$ then $g\ge49$, with equality possible only
at $B=6$. Equality in $B+g/B\ge2\sqrt g$ would instead
require $B=7$. For $B=5$ the lower bound gives
$g\ge36+2\sqrt{35}>47.5$, so $2\sqrt g+B+g/B>28$.
For $B=4$ it gives $g\ge35+2\sqrt{34}>46$ and again
$2\sqrt g+B+g/B>28$. This exhausts the possibilities.
\end{proof}

\begin{corollary}\label{sym:dual:final}
Let $p\le31$ be an odd prime, $h\ge1$, $E=(\mathbb Z/p)^h$,
$k=\overline{\mathbb F}_p$ and $J$ the augmentation ideal of
$kE$. Let $M$ be the cohomology over $k$ of a connected
nonempty finite free $E$-CW complex with highest occupied
degree $s$. Suppose $V=M_1$ generates $M$, $J^p V=0$,
$(J^{p-1} V)M_{s-1}=0$ and $M_s$ has a $p$-dimensional
$kE$-module direct summand $T$ with $J^{p-1}T=0$.
Then the total mod-$p$ Betti number is at least $2^h$.
\end{corollary}
\begin{proof}
A deficit contradicts Theorem~\ref{sym:dual:prime}.
Extension of the coefficient field preserves the dimensions.
\end{proof}

\section{String estimates and dimensions of top summands}\label{sec:str}
\subsection{Fixing both ends of a string}\label{str:joint:sec}

All spaces in this section are finite-dimensional over an
infinite field $k$ of characteristic $p>0$. Let $T$ have
dimension $N>0$ and let $\mathfrak n\subseteq\operatorname{End}_k T$
be a commutative nilpotent algebra, without identity.

\begin{lemma}\label{str:joint:rank}
For $t\in T$ and $\phi\in T^*$ write
\[
      E_{t,\phi}(a)=(at,\phi a),\qquad a\in k1_T+\mathfrak n .
\]
Its rank is at most $N$. For any nonzero linear subspace
$F$ of $k1_T+\mathfrak n$, of dimension $e$, and generic $t,\phi$,
\[
    \dim E_{t,\phi}(F)\ge l+e/l-1\ge 2\sqrt e-1,
                  \qquad l=\max_{b\in T}\dim F b.
\]
\end{lemma}
\begin{proof}
Write $A=k1_T+\mathfrak n$. As in the proof of Theorem~\ref{ind:block:main},
if $at=0$ then $\phi a$ annihilates $At$ by commutativity.
The two contributions to the rank are bounded by
$\dim At$ and $N-\dim At$.

Choose $t$ with $\dim Ft=l$ and let $K=\{a\in F:at=0\}$.
Every such $a$ sends $T$ into $Ft$. Indeed take $a_i\in F$
with the $a_i t$ a basis of $Ft$. For each $b\in T$, wedge
the $a_i(t+zb)$ with $a(t+zb)=zab$. The result vanishes
identically by maximality and infinitude of the field.
Its linear coefficient gives $ab\in Ft$.
Thus evaluating on the left by $l$ functionals whose
restrictions form a basis of $(Ft)^*$ determines every
member of $K$. One functional gives rank at least
$(e-l)/l$ on $K$, and so does a generic one.
Adding $l$ proves the bound for this choice and hence on
a nonempty open set of pairs by the nonzero minors.
\end{proof}

Let $L$ be a vector space and $X:L\to\mathfrak n$ a linear
surjection. For a space $\mathcal A$ of alternating bilinear
forms on $L$, put
\[
 R=\{v\in L:\eta(v,u)=0\text{ for all }u\in L,\ \eta\in\mathcal A\},
                \qquad d=\dim L/R .
\]
Thus $d$ is the dimension of the span of the contractions
of the forms. A pair $u,v$ is detected if some
$\eta\in\mathcal A$ is nonzero on it. A common direct
summand for two operators is a subspace with a complement,
both stable under both operators.

\begin{theorem}\label{str:joint:main}
Suppose that for every detected pair $u,v$ all common
direct summands for $X_u,X_v$ have dimension divisible
by $p$. Let $b$ be the largest Jordan block length
among the operators $X_u$. Assume $p\nmid b$ throughout this theorem.
Then
\[
               \ker(E_{t,\phi}X)\subseteq R
\]
whenever $\phi X_u^{b-1}t\ne0$ for at least one $u\in L$.
Consequently $d\le N-1$. If $X^{-1}(F)\subseteq R$ for a
nonzero subspace $F\subseteq\mathfrak n$ of dimension $e$,
then
\[
                           d+2\sqrt e\le N .
\]
\end{theorem}
\begin{proof}
The splitting argument of Theorem~\ref{ind:block:main} and
the proof of Theorem~\ref{jor:lifts:main} tests a single direction.
Here fix the vector and functional first. The condition
$\phi X_u^{b-1}t\ne0$ then holds on a dense open set
of $u\in L$, with the \emph{same} kernel
$\ker(E_{t,\phi}X)$ for all of them.

Take $v$ in that kernel, so $yt=0$ and $\phi y=0$
for $y=X_v$. For each $u$ in the open set write $x=X_u$.
The lists
\[
           t,xt,\ldots,x^{b-1}t\qquad\text{and}\qquad
           \phi,\phi x,\ldots,\phi x^{b-1}
\]
pair perfectly. Their pairing matrix has nonzero constant
antidiagonal and zeros beyond it since $x^b=0$. The span
of the first list and the common kernel of the second
are complementary and $x$-stable. Commutativity shows
that $y$ kills the first list and has image in the common
kernel of the second. Thus there is a common direct
summand of dimension $b$. The pair is undetected.
For every $\eta\in\mathcal A$ the linear form
$u\mapsto\eta(u,v)$ vanishes on a dense open set and
therefore everywhere. This proves the inclusion.

The admissible pairs $t,\phi$ contain a nonempty open
set by choosing a single operator with a block of size $b$.
Since $t\ne0$ and $t\notin\mathfrak n t$ by nilpotence,
Lemma~\ref{str:joint:rank} gives $\dim E_{t,\phi}(\mathfrak n)
\le N-1$. If $X^{-1}(F)\subseteq R$, the preimage of
$E_{t,\phi}(F)$ under $E_{t,\phi}X$ lies in $R$ as well.
Consequently for generic $t,\phi$,
\[
 d\le\dim E_{t,\phi}(\mathfrak n)-\dim E_{t,\phi}(F)
          \le N-1-(2\sqrt e-1).
\]
\end{proof}

\subsection{Consequences for the top action}\label{str:action:sec}

Let $p$ be an odd prime, $h\ge1$, $E=(\mathbb Z/p)^h$,
$k=\overline{\mathbb F}_p$ and $J$ the augmentation ideal of $kE$.
Let $M$ be the ordinary cohomology over $k$ of a connected
nonempty finite free $E$-CW complex, with highest occupied
degree $s$. Put $V=M_1$, $B=M_s$, $D=J/J^2$ and $j=h-s$.
In this section suppose
\begin{equation}\label{str:action:hyp}
 V\text{ generates }M,\qquad J^pV=0,\qquad
 (J^{p-1}V)M_{s-1}=0,\qquad \dim M<2^h.
\end{equation}
Here $V\ne0$, since otherwise the Euler characteristic would
be one, impossible for this action.

Let $f:V\to k[2]$ be the connecting morphism of the first
two cohomology groups of the cochains, in the derived
category of $kE$-modules. For $a\in J^{p-1}V$, write
$f(a)$ for its composite with $k\to V$ sending $1$ to $a$.
By Lemma~\ref{alt:severalpairs:rank} and Lemma~\ref{jor:app:bridge} these classes
form a space $\mathcal A$ of alternating forms on $D$,
defined over the prime field, with support dimension
$d\ge jp$ and $j\ge1$. The support is the span of all
contractions, as in Subsection~\ref{str:joint:sec}. Call a pair
in $J$ detected if its image in $D$ is detected.

\begin{theorem}\label{str:action:main}
Under \eqref{str:action:hyp}, let $T$ be a nonzero $kE$-module
direct summand of $B$, of dimension $N$. Let $\mathfrak n$
be the image of $J$ in $\operatorname{End}_k T$ and set
$e=\dim\mathfrak n^2$. Then $p\mid N$ and $N>p$.
If $J^{p-1}T=0$, then
\[
             N\ge d+2\sqrt e,\qquad N\ge(j+1)p .
\]
The condition $J^{p-1}T=0$ is automatic when $j=1$.
\end{theorem}
\begin{proof}
On any detected pair $u,v\in J$ the action operators
$X_u,X_v$ on $T$ have all common summand dimensions
divisible by $p$. Indeed the proof of Lemma~\ref{jor:app:bridge}
gives, for the detecting form,
\[
              [X_u,K_v]-[X_v,K_u]=R_{uv}
\]
with $R_{uv}\in k1_T+\mathfrak n$ of nonzero residue.
This holds for arbitrary lifts from $D$. Multiply on the
right by $R_{uv}^{-1}$, which commutes with both action
operators. Multiply the resulting identity by the projection
onto any common summand along a common stable complement
and take traces. Both commutators contribute zero since the
projection commutes with $X_u,X_v$. This proves the claim,
in particular $p\mid N$ as some pair is detected.

Suppose $J^{p-1}T=0$. Apply Theorem~\ref{str:joint:main}
with $L=J$, $X$ the action and the forms pulled back from
$D$. The maximum block length is at most $p-1$. We have
$F=\mathfrak n^2\ne0$ by Lemma~\ref{jor:app:bridge}.
If $X_v\in F$, change $v$ by an element of $J^2$ to
make its action zero. This preserves detection, whereas
a zero action and any other operator would have a common
summand of dimension below $p$, by taking a single block.
Thus $X^{-1}(F)$ lies in the common radical. We obtain
$N\ge d+2\sqrt e>jp$, proving both estimates.

If $j=1$ then $h\ge p$ by the support bound and
$\dim B\ge p$ by divisibility. By Theorem~\ref{lt2p:support:main} and Lemma~\ref{lt2p:transfer:cost}, the quotient $U=V/\{v:vM_{s-1}=0\}$
has dimension $h$ and contains $B^*$ as a module. Indeed
$s=h-1\ge2$, the order allowance is $sp-h(p-1)\ge0$,
and $\dim M<2^{s+1}$. The product hypothesis gives
$J^{p-1}U=0$, hence $J^{p-1}B=0$ by duality since
inversion preserves $J$.

It remains to exclude $N=p$ when $j\ge2$ and
$J^{p-1}T\ne0$. Some $x\in\mathfrak n$ satisfies
$x^{p-1}\ne0$, by polarization since $(p-1)!$ is invertible.
Thus $x$ has a single block. Every commuting operator is
a polynomial in $x$, as its value on a cyclic vector
determines it. Hence $\mathfrak n=xk[x]$, and taking the
linear coefficient gives a nonzero functional $\lambda$ on
$D$. Every direction in $\ker\lambda$ has a lift with zero
action by subtracting an element of $J^2$. Consequently all
forms vanish on $\ker\lambda\times\ker\lambda$, by using
two such lifts and a one-dimensional common summand.
Equivalently $\mathcal A\subseteq\lambda\wedge D^*$.

The line $k\lambda$ is unique, since membership in two
such spaces for distinct lines would force support
dimension at most two by completing a basis, whereas
$d\ge jp$. Frobenius therefore fixes this line, and scaling
one coordinate to one exhibits a defining functional over
the prime field. Thus a subgroup of codimension one has
zero restricted support, contradicting
Lemma~\ref{alt:severalpairs:rank} since $j\ge2$.
\end{proof}

\subsection{A summand on two generators}\label{str:volpair:sec}

Let $p$ be an odd prime, $E=(\mathbb Z/p)^h$ with $h\ge1$,
$k=\overline{\mathbb F}_p$, and $J$ the augmentation ideal in $kE$.
Let $M$ be the ordinary cohomology over $k$ of a connected
nonempty finite free $E$-CW complex, generated by $V=M_1$.
Assume $J^pV=0$, $\dim M<2^h$, and that the highest
occupied degree is $s=h-1$ with
$(J^{p-1}V)M_{s-1}=0$. Write $B=M_s$ and $b=\dim B$.
By Lemma~\ref{jor:app:bridge}, $p\mid b$ and the alternating
first connecting forms $\mathcal A=f(J^{p-1}V)$ on
$D=J/J^2$ have support dimension $d\ge p$.
Thus $h\ge p$, $s\ge2$ and $b\ge p$.

By Theorem~\ref{lt2p:support:main} and Lemma~\ref{lt2p:transfer:cost} the quotient
\[
      U=V/K,\qquad K=\{v\in V:vM_{s-1}=0\}
\]
has dimension $h$ and contains $B^*$ via the volume pairing.
Here the order allowance in that theorem is $sp-h(p-1)$.
We have $J^{p-1}U=0$ by the assumed product vanishing,
hence also $J^{p-1}B=0$.
For any independent pair of group elements detected by
a form in $\mathcal A$ write $H$ for their subgroup,
$x,y$ for the two differences, and put
\[
              Y=xU+yU,\quad a=\dim Y,\quad
              C=\ker(x|_U)\cap\ker(y|_U).
\]

\begin{lemma}\label{str:volpair:split}
There is a direct $kH$-module summand $L$ of $U$
containing $B^*$ with
\[
                             b\le\dim L\le3a .
\]
\end{lemma}
\begin{proof}
No trivial direct summand of $B^*$ over $H$ exists.
Indeed the corresponding summand of $B$ would contradict
projection and trace in the mixed equation of
Lemma~\ref{jor:app:bridge}. Hence $B^*\cap C\subseteq xB^*+yB^*$,
as a vector outside the latter space could be split off
by a functional killing both images.
Take a complement $C_1$ to $(B^*+Y)\cap C$ in $C$.
Choose a vector space complement $L$ to $C_1$ in $U$
containing $B^*+Y$. Both spaces are stable since $C_1$
is fixed and $L$ contains both images. We have
\[
 \begin{aligned}
 \dim L&=\dim(B^*+Y)+
                 \operatorname{codim}_U(C+B^*+Y)\\
        &\le b+a-\dim(B^*\cap Y)
                 +2a-b+\dim(B^*\cap C)\le3a,
 \end{aligned}
\]
using $\operatorname{codim}_U C\le2a$.
\end{proof}

\begin{lemma}\label{str:volpair:wedge}
Let $L\subseteq U$ be any direct $kH$-module summand
containing $B^*$. Put $m=\dim L$. For each integer $k_0$
satisfying
\[
                         m-b<k_0<b
\]
we have $p\mid\binom m{k_0}$.
\end{lemma}
\begin{proof}
Put $I=(K)\subseteq M$. We recall the argument from
the proof of Theorem~\ref{lt2p:change:main}. Every element of the kernel of
$\Lambda U\to M/I$ is divisible by
the wedge of a basis of $B^*$. Indeed, in degree $i\le s$
a relation multiplied by any $s-i$ further letters has
zero image in $B$, since $I_s=0$. The volume description
of $B^*$ shows its wedge with each vector in $B^*$ is
zero, by perfect pairing with $\Lambda^{s-i}U$.
In degree $h$ the divisibility is automatic. Thus
$\dim I<2^{h-b}$ by the deficit, so $I_i=0$ for $i>h-b$.
A nonzero product of length $i$ using a letter of $K$
would give $2^{i-1}$ independent divisors using that
letter, by multiplying any relation of fixed length by
a complementary product.

Let $i=h-k_0$. Then $i>h-b$, so $M_i$ is a quotient of
$\Lambda^i U$ and the dual embeds into $\Lambda^{k_0} U$
by invariant volume. Its image contains
\[
                       B^*\wedge\Lambda^{k_0-1}U .
\]
In fact the dual functionals obtained by multiplying
into degree $s$ and then applying $B^*$ give these wedges.
Since $\dim L/B^*=m-b<k_0$, this image contains
$\Lambda^{k_0}L$. A module projection from $U$ onto $L$
induces a projection onto this exterior power. Restricting
it to the image shows that $\Lambda^{k_0}L$ is a direct
summand of $M_i^*$ over $H$.

Choose $v\in J^{p-1}V$ whose first connecting form detects
the given pair. Since $v\in K$ and $I_i=I_{i+1}=0$,
it kills $M_{i-1}$ and $M_i$ by multiplication.
By the proof of Lemma~\ref{lt2p:change:class} we obtain
$f(v)\otimes1_{M_i}=0$ before taking trace.
Restrict to $H$ and project onto the dual of the summand
just found. Its dimension is divisible by $p$, since
otherwise trace would split the scalar inclusion and
force the nonzero restricted class to vanish.
\end{proof}

\begin{theorem}\label{str:volpair:main}
For every integer $2\le q\le(p+1)/2$ with $qp\le b$, every detected
pair satisfies
\[
                           3a\ge(2q-1)p .
\]
In particular $B$ has no $kE$-module direct summand of
dimension $2p$.
\end{theorem}
\begin{proof}
If $3a<(2q-1)p$, the summand of Lemma~\ref{str:volpair:split}
has $qp\le m<(2q-1)p$. Take $k_0=(q-1)p$.
Then $m-b<k_0<b$. But modulo $p$ the coefficient of
$t^{k_0}$ in $(1+t)^m$ is
$\binom{\lfloor m/p\rfloor}{q-1}\ne0$, since
$q\le\lfloor m/p\rfloor\le2q-2<p$. This contradicts
Lemma~\ref{str:volpair:wedge}.

Now suppose a $kE$-module direct summand $T$ of $B$ has
dimension $2p$. By Theorem~\ref{str:action:main} and the
nonzero square of Lemma~\ref{jor:app:bridge}, we have $d\le2p-2$.
For an invariant nonzero $w\in B^*\subseteq U$, the volume
count of the proof of Lemma~\ref{sym:small:long} gives
\[
            d\ge p+\sum_{n\ge1}\dim J^n(U/kw).
\]
To recall why this also holds here, the volume word from
Theorem~\ref{lt2p:support:main} has input order equal to the sum,
say $l$, and nonzero transfer. In a surviving norm term
with excess $e'$ and $z$ full slots, the argument of
the proofs of Lemma~\ref{alt:severalpairs:rank} and Theorem~\ref{alt:three:main}, also used
for a subgroup in the proof of Theorem~\ref{iso:longline:main}, gives
$p-1+l+e'\le z$ and $pz\le d(p-1)+2e'+l$.
Eliminating $z$ gives $(p-1)(d-p-l)\ge(p-2)e'$.
This uses only the support and the input orders.
Thus $\dim JU\le d-p+1\le p-1$, contradicting the first
assertion at $q=2$ since $a\le\dim JU$.
\end{proof}

\subsection{The size of a minimal ambient summand}\label{str:digits:sec}

Keep the hypotheses of Subsection~\ref{str:volpair:sec}.
Write $I_H$ for the augmentation ideal of $kH$.
We first record a consequence of the proof of
Lemma~\ref{str:volpair:wedge}. For every integer $0<k_0<b$,
the dual $M_{h-k_0}^*$ contains
$B^*\wedge\Lambda^{k_0-1}U$ inside $\Lambda^{k_0}U$.
Every $kH$-module direct summand of the latter exterior
power lying in this image has dimension divisible by $p$,
by restricting the projection and applying the same trace.
In particular any direct summand $A$ of $U$ over $H$
with $0<\dim A<b$ has $A\cap B^*=0$. Otherwise its
determinant line gives a forbidden summand at $k_0=\dim A$.

\begin{lemma}\label{str:digits:min}
Suppose $b>3$. Take $L$ of minimum dimension among the
$kH$-module direct summands of $U$ containing $B^*$.
Write $\ell=\dim I_H^2U$. Then
\[
                       m=\dim L\le 5a/2+\ell .
\]
\end{lemma}
\begin{proof}
Write $T_0=B^*\subseteq L$ and $L=k^z\oplus P^n\oplus R$
with $P=(kH/I_H^2)^*$ and $R$ having no direct summand
of either kind. Here $P$ is the linear dual with action by
precomposition by multiplication. Its basis $u_1,u_2,w$
satisfies $xu_1=yu_2=w$, with all other actions of
$x,y$ on the basis zero.
Set
\[
     A=I_H R,\quad Z=I_H^2 R,\quad
     r=\dim A/(A\cap\operatorname{soc}_H R).
\]
The joint action of $x,y$ on $A$ gives $r\le2\dim Z$.

First remove only the trivial part by projection.
The intersection $T_0\cap k^z$ is zero since fixed vectors
of $T_0$ lie in $I_H T_0$. Thus $T_0$ is a graph over
$T'\subset P^n\oplus R$. The graph map to $k^z$ kills
all fixed vectors of $T'$ for the same reason.
Its image on $T'\cap I_H(P^n\oplus R)$ therefore has
dimension at most $r$, since $I_H P$ is fixed.
Every component vanishing on that intersection extends
to a module map on $P^n\oplus R$ by extending linearly
modulo the radical. If $z>r$, after changing coordinates
one such component can be separated, and the graph
of its extension, with the other trivial coordinates
arbitrary, is a smaller direct summand containing $T_0$.
Thus $z\le r$.

Next project off only $P^n$. If $T_0$ meets $P^n$
nontrivially, their intersection contains a nonzero fixed
vector, since $I_H$ is nilpotent. After changing basis among
the copies this vector lies in a single copy of $P$,
contrary to the opening observation since $b>3$.
Thus $T_0$ is a graph over a submodule of $k^z\oplus R$.
A module map from a module $D'$ into
$P$ corresponds to a linear functional on $D'/I_H^2D'$,
by evaluating at $1$. The inverse sends a functional $f$
to the map $v\mapsto (a\mapsto f(av))$. Hence if
$n>\dim Z$ some nonzero linear combination of the component
functionals vanishes on the intersection with $Z$.
It extends as a linear functional on $(k^z\oplus R)/Z$,
so the corresponding module map extends to $k^z\oplus R$.
The same graph argument contradicts minimality.
Thus $n\le\dim Z$.

For completeness we recall the first estimate of
the proof of Theorem~\ref{bck:pair:bound}. Since $R$ has no trivial
summand, its fixed space lies in $A$. The image of
$R\to A^2$ under $(x,y)$ has dimension
$\dim R-\dim A+r$ and lies in the kernel of
$(a_1,a_2)\mapsto ya_1-xa_2$, of dimension
$2\dim A-\dim Z$. A fixed $w\in A$ for which
$(w,0),(0,w)$ both lie in the image must lie in $Z$.
Otherwise the two preimages and $w$ give a copy of $P$,
split using a functional on $A$ killing $Z$ and taking
$w$ to one as in the cited proof. Requiring both
memberships costs at most twice the codimension of the
image in the kernel. Thus
\[
    \dim A-r-2(3\dim A-\dim Z-\dim R-r)\le\dim Z,
       \qquad 2\dim R\le5\dim A-r-\dim Z .
\]
It follows that
\[
 2m\le 5(\dim A+n)+2z+n-r-\dim Z
       \le5a+r\le5a+2\ell .
\]
\end{proof}

\begin{lemma}\label{str:digits:carry}
Let $L$ be as in Lemma~\ref{str:digits:min}, with $m=\dim L$.
Suppose $b\ge qp$, $q\ge2$ an integer and
$(2q-1)p\le m\le 2qp-2$ and $2qp\le p^2$.
Then the $kH$-indecomposable summands of $L$ of dimension
at least $p$ have total dimension at least $(2q-1)p$.
\end{lemma}
\begin{proof}
Put $m=(2q-1)p+r_0$ with $0\le r_0<p$.
In a decomposition $L=\bigoplus_i L_i$ write
$\dim L_i=h_i p+r_i$ with $0\le r_i<p$.
If $\sum_i r_i>r_0$, put $h'=\sum_i h_i\le2q-2$.
Take $k_0=(q-1)p+r_0+1$, so
$m-b<k_0<qp\le b$ by $r_0\le p-2$.
Choose $0\le b_i\le h_i$ with
$\sum b_i=\min(h',q-1)$. The remaining degree
$k_0-p\sum b_i$ is between zero and $\sum r_i$,
since the latter is at least $r_0+p$ and is $m-h'p$.
Distribute it as $\sum a_i$ with $0\le a_i\le r_i$.
Then the summand $\bigotimes_i\Lambda^{pb_i+a_i}L_i$
of $\Lambda^{k_0}L$ has dimension prime to $p$ by
expanding $(1+t)^{p h_i+r_i}$ modulo $p$.
This contradicts the opening observation.
Therefore $\sum r_i=r_0$ and $\sum h_i=2q-1$,
which proves the bound.
\end{proof}

\subsection{Removing several types of small summands}\label{str:seven:sec}

Retain the notation of Subsection~\ref{str:digits:sec}.
For integers $1\le i\le5$ let $P_i$ be the $kH$-module with basis
$v_0,\ldots,v_i,w_1,\ldots,w_i$ and action
\[
    xv_0=yv_i=0,\qquad xv_a=yv_{a-1}=w_a\ (1\le a\le i),
    \qquad xw_a=yw_a=0 .
\]
In particular $P_1$ equals the module $P=(kH/I_H^2)^*$ from
the proof of Lemma~\ref{str:digits:min} up to
interchanging the starting vectors. The fixed space of
$P_i$ equals $I_H P_i$ and has dimension $i$.

\begin{lemma}\label{str:seven:cost}
Suppose a finite $kH$-module $R$ has no direct summand
isomorphic to $k$ or to any $P_i$ with $1\le i\le5$.
Write
\[
  W=I_H R,\quad A_0=\dim W,\quad l=\dim I_H W,
\]
\[
  r=\dim W/(W\cap\operatorname{soc}_H R),\quad
  M_{\max}=\max(\dim xW,\dim yW).
\]
Then
\[
              6\dim R\le13 A_0+9l-2r-6M_{\max} .
\]
\end{lemma}
\begin{proof}
We use the strings and functionals in
the proof of Theorem~\ref{bck:pair:bound}, taking the two maps to be
$x,y$ on $R$. We give the changes for the longer count.
Write $S_i$ for the strings of $i+1$ vectors in the
quotient by the common kernel, satisfying the endpoint
and adjacency equations for the $v_a$ above, with
$w_a=xv_a=yv_{a-1}$ in $W$. Put $s_i=\dim S_i$,
$s_{-1}=s_0=0$. As there is no trivial summand the
common kernel lies in $W$. There are at most seven
$W$-valued conditions at $i=5$, so
\[
           s_5\ge6(\dim R-A_0+r)-7A_0 .
\]
The pairing with lists of functionals on $W$ satisfying
$\phi_a x=\phi_{a+1}y$ has rank
$d_i=s_i-2s_{i-1}+s_{i-2}$ by the transpose calculation
in the cited proof. It vanishes after requiring all $w_a$
fixed and all functionals zero on $I_HW$, since any
nonzero pairing then splits off precisely $P_i$.
Hence $d_i$ is at most the sum of the two costs in rank.

For the first cost let $q_i$ be the dimension of the
image of $S_i$ in the lists $(yw_1,\ldots,yw_{i-1})$.
Their vanishing is the fixed-vector condition by
commutativity and the endpoints. For $i\ge2$ put
$u_i=q_i/(i-1)$, and put $u_1=0$.
As in the string estimate of Section~\ref{sec:bck},
$u_i\le r-M_{\max}$ by fixing successive entries in forward
or reverse order. Use \emph{both} copies of $S_{i-1}$
padded by zero. These are in the left kernel and their
lists together span at least $(i-1)u_{i-1}$ dimensions
by the padding inequality of the proof of Theorem~\ref{bck:pair:bound}.
Indeed padding a subspace of dimension $d'$ in lists
of length $m'>0$ at either end gives combined dimension
at least $d'+d'/m'$ by counting first nonzero positions.
At $i=2$ the required lower bound is zero.
Thus $u_i$ is nondecreasing and the first cost is at most
$(i-1)(u_i-u_{i-1})$ for $i\ge2$, zero for $i=1$.

For the second cost take $v'_i$ as in Section~\ref{sec:bck}, the
dimension of the restricted lists on $I_H W$ divided
by $i$. Its proof using both truncations applies in every
length, giving a nonincreasing sequence with
$v'_1=l$, $v'_2\le l-r/2$ and cost at most
$i(v'_i-v'_{i+1})$. Multiplying by $6-i$ for $1\le i\le5$
and using $(6-i)(i-1)\le6$ and $(6-i)i\le9$ gives
\[
 s_5=\sum_{i=1}^5(6-i)d_i
 \le 6(r-M_{\max})+5(l-v'_2)+9v'_2
 \le 6(r-M_{\max})+9l-2r .
\]
Comparison proves the estimate.
\end{proof}

\subsection{Coupling the extension obstructions}\label{str:eight:sec}

Retain the notation of Subsection~\ref{str:seven:sec}, extending
the definition of $P_i$ there to $i=6$ by the same formula.
Take $L$ of minimum dimension among direct $kH$-module
summands of $U$ containing $B^*$. Write
\[
 L=S\oplus R,\qquad S=k^z\oplus\bigoplus_{i=1}^6 P_i^{n_i},
\]
where $R$ has none of the displayed summands.
Use $W=I_H R$, $Z=I_H W$, $A_0=\dim W$, $l=\dim Z$,
$r=\dim W/(W\cap\operatorname{soc}_H R)$ and
$M_{\max}=\max(\dim xW,\dim yW)$.

\begin{lemma}\label{str:eight:joint}
Suppose $b>204$. Then
\[
     z\le\min\{r,2(l-n_1)\},\qquad
     n_2\le 2(l-n_1)+\dim R-b .
\]
\end{lemma}
\begin{proof}
Any nonzero fixed
vector in $S$ can be put in a direct summand of dimension
at most $1+\sum_{i=1}^6 i(2i+1)=204$. Thus $B^*$ meets
$S$ trivially. It is a graph over $T'\subset R$ of
dimension $b$, with graph map $\psi:T'\to S$.
Put $Y=T'\cap Z$.

We use minimality as follows. Select a nonzero combination
of the components of one type. If its restriction as a
map on $T'$ equals the sum of a map extending to $R$ and
maps factoring through the other types of $\psi$, change
basis among the copies to make it the first component.
Replace that copy by the graph of the stated sum on
the other summands. More precisely this graph is a direct
summand complementary to the first copy and contains $B^*$,
contradicting minimality.

\paragraph{One arrow pair.}
As in Lemma~\ref{str:digits:min}, maps into $P_1$ correspond
to linear functionals modulo the second radical power
of the source, by taking the coefficient on $w_1$.
Write $D_1\subseteq Y^*$ for the span on $Y$ of these
functionals from the $n_1$ components.
They are independent there. Indeed vanishing on $Y$
allows extension to $R/Z$ and hence extension of the
component to $R$. Thus $\dim D_1=n_1$. Moreover $D_1$
meets trivially the span on $Y$ of the coefficients on
$w_1,w_2$ of the $P_2$ components. Otherwise a nonzero
combination of the $P_1$ functionals could be canceled
on $Y$ by functionals of the $P_2$ components. These
are available through maps $P_2\to P_1$ because
$I_H^2P_2=0$. The difference would extend to $R$,
contradicting the preceding minimality test.

\paragraph{Trivial components.}
Let $D'$ consist of those $t\in T'\cap W$ whose
$\psi$-components in all the $P_i$ belong to $I_H P_i$.
Projection from the graph off the trivial part identifies
$D'$ with its projected intersection with the radical of
the remaining module. Thus the graph map $g:T'\to k^z$
has rank $z$ on $D'$. Indeed any component vanishing
there would extend after that projection by taking a
linear functional modulo the radical. The map $g$ kills
$\operatorname{soc}_H T'$ since there is no split trivial
line in $B^*$. Therefore $z$ is at most the rank of
$t\mapsto(xt,yt)$ on $D'$, which is at most $r$.
For $t\in D'$ both $xt,yt$ lie in $Y$ and are killed by
$D_1$, since the $P_1$ components of $t$ are fixed.
This also gives $z\le 2(\dim Y-n_1)\le2(l-n_1)$.

\paragraph{Two arrow pairs.}
A module map from a module $Q$ to $P_2$ corresponds to
two linear functionals $f_1,f_2$ on $Q/I_H^2 Q$ satisfying
$f_1 x=f_2 y$. Indeed take the coefficients on $w_1,w_2$.
The three coefficients on $v_0,v_1,v_2$ are then
$f_1 y,f_1 x=f_2 y,f_2 x$, which also proves sufficiency.
By the disjointness proved above, imposing vanishing of
both functionals on $Y$ costs at most $2(l-n_1)$
conditions on combinations of the $P_2$ components.
Extend remaining pairs linearly to $R/Z$ by choosing a
fixed linear rule. The only further requirement is
$f_1 x-f_2 y=0$ on $R$. This functional already kills
$T'$ by compatibility and $W$ since the extensions
kill $Z$. Thus at most $\dim R-b$ further conditions
suffice. No nonzero combination extends, proving the bound.
\end{proof}

\begin{lemma}\label{str:eight:size}
If $b>204$, then $23m\le56(a+\ell)-3b$.
\end{lemma}
\begin{proof}
The argument of Lemma~\ref{str:seven:cost} at length six
uses $7-i$ in place of $6-i$ and the respective maxima
$9,12$ for $(7-i)(i-1)$ and $(7-i)i$. Thus
\[
 7\dim R-15A_0+7r\le s_6
        \le 9(r-M_{\max})+6(l-v'_2)+12v'_2
        \le 9(r-M_{\max})+12l-3r .
\]
Adding the estimate at length five gives
\[
                13\dim R\le28A_0+21l-3r-15M_{\max} .
\]
For $i\ge3$ we have $23(2i+1)\le56i$. Consequently
\[
\begin{aligned}
 23m&\le23\dim R+56(a-A_0)+23z+13n_1+3n_2\\
    &\le26\dim R+56(a-A_0)+23z+7n_1+6l-3b\\
    &\le56a+48l+23z+7n_1-6r-30M_{\max}-3b\\
    &\le56a+55l+\tfrac{27}2r-30M_{\max}-3b .
\end{aligned}
\]
Here we used $n_1\le l-z/2$ and $z\le r$ in the last
step. Now $r\le2M_{\max}$ and $l\le\ell$ give the result.
\end{proof}

\begin{theorem}\label{str:digits:main}
Under the assumptions of Subsection~\ref{str:volpair:sec},
$B$ has no $kE$-module direct summand of dimension $qp$
for the following choices of the integer $q$ and the prime $p$.
\[
   q=3,4\quad\text{for every odd prime},\qquad
   5\le q\le8\quad\text{for }p\ge2q+1 .
\]
\end{theorem}
\begin{proof}
Suppose there is such a summand. In particular $b\ge qp$.
As $J^{p-1}B=0$, we have $p\ge5$ by
Lemma~\ref{jor:app:bridge}. Use $e$ of Theorem~\ref{str:action:main}
for this summand. By Theorem~\ref{der:application:main} we have
$e\ge d\ge p$ since $p\nmid q$. Theorem~\ref{str:action:main}
and the volume count in the proof of Theorem~\ref{str:volpair:main}
give
\[
 d+2\sqrt d\le qp,\qquad a\le d-p+1,\qquad
 a+\ell\le d-p+2 .
\]
Indeed projection modulo the invariant line loses at most
one dimension in each of the first two radical powers.

At $p=5$ use Theorem~\ref{str:volpair:main} with its parameter
equal to three, giving $a\ge9$. Hence $d\ge13$ and
$d+2\sqrt d>20$. At $p=7$ use that theorem with the
actual $q$. It gives $a\ge12$ for $q=3$ or $a\ge17$
for $q=4$. The respective bounds $d\ge18$ and $d\ge23$
again give contradictions.

Now $p\ge11$ and $p\ge2q+1$. Fix a detected pair and
take the minimum $m$ of Lemma~\ref{str:digits:min}.
We claim
\[
                    (2q-1)p\le m\le 2qp-2.
\]
For the lower bound, otherwise $q\le\lfloor m/p\rfloor
\le2q-2<p$ and $k_0=(q-1)p$ contradicts
Lemma~\ref{str:volpair:wedge}, as in Theorem~\ref{str:volpair:main}.

For $q\le5$, the estimate of Lemma~\ref{str:digits:min} gives
\[
       m\le \tfrac52(a+\ell)
         \le \tfrac52(q-1)p-5(\sqrt d-1)\le 2qp-2 .
\]
For $6\le q\le8$ and $b>204$, Lemma~\ref{str:eight:size}
gives
\[
            23m\le(53q-56)p-112(\sqrt d-1)\le 46qp-46 .
\]
Here $7q\le56$ and $d\ge p\ge13$.
For $6\le q\le8$ and $b\le204$, the previous estimate
$m\le(5/2)(a+\ell)$ suffices again. Indeed
$d\ge p+a-1\ge (2q+2)p/3-1$ by Theorem~\ref{str:volpair:main}.
For $q=6,7,8$ respectively, $p$ belongs to $[13,34]$,
$[17,29]$, $[17,23]$. On each such interval
\[
 5\big(\sqrt{(2q+2)p/3-1}-1\big)\ge (q-5)p/2+2 ,
\]
by concavity and substitution of the endpoints.
This proves the claim.

By Lemma~\ref{str:digits:carry}, the indecomposable summands
of $L$ of dimension at least $p$ have total dimension
at least $(2q-1)p$. We compare their radical dimensions
and second radical dimensions, whose respective sums are
at most $a$ and $\ell$.
For $p\ge17$ each such summand has none of the excluded
types through $P_6$. Applying the length-six estimate
in the proof of Lemma~\ref{str:eight:size}, namely
$7\dim R\le15 A_0+12l-r-9M_{\max}$, on each and adding gives
\[
              a+\ell\ge (7/15)(2q-1)p\ge(q-1)p .
\]
At $p=13$ use Lemma~\ref{str:seven:cost}, giving
$a+\ell\ge (6/13)(2q-1)p\ge(q-1)p$ since $q\le6$.
At $p=11$ the summation in the proof of
Theorem~\ref{bck:pair:bound} gives $5\dim R\le11A_0+8l/3$
on each such summand since none has a direct summand
of dimension at most nine. Thus
$a+\ell\ge(5/11)(2q-1)p\ge(q-1)p$ since $q\le5$.
In all cases this contradicts $a+\ell\le d-p+2$ and
$d+2\sqrt d\le qp$ with $d>1$.
\end{proof}

\subsection{Rank consequences}\label{str:sub_7}

We now drop the standing deficit assumption. Use the group,
coefficient field and notation $M,V,s,B,J$ from
Subsection~\ref{str:action:sec}, always with $h\ge1$ and a connected
nonempty finite free $E$-CW complex. Extension of
coefficients to $k$ preserves the dimensions of ordinary
cohomology.

\begin{corollary}\label{str:final:top}
Suppose that $V$ generates $M$, that $J^pV=0$ and
$(J^{p-1}V)M_{s-1}=0$. Then $\dim M\ge2^h$ whenever one
of the following conditions holds.
\begin{enumerate}
\item $B$ has a $kE$-module direct summand of dimension $p$.
\item $s=h-1$ and $B$ has a nonzero $kE$-module direct
summand of dimension below $5p$.
\item $s=h-1$, $p\ge17$ and either $h<17p$ or $B$ has a
nonzero $kE$-module direct summand of dimension below $9p$.
\end{enumerate}
\end{corollary}
\begin{proof}
Under a deficit, the divisibility and exclusion at $p$ are
Theorem~\ref{str:action:main}. At $s=h-1$ use
Theorems~\ref{str:volpair:main} and~\ref{str:digits:main}.
For $p\ge17$ this gives $\dim B\ge9p$ by taking $B$ itself.
If $h<17p$, use $L=U$ of dimension $h$ in
Lemma~\ref{str:volpair:wedge} and take $k_0=8p$.
Here $h-\dim B<8p<\dim B$ and
$9\le\lfloor h/p\rfloor\le16<p$, so the coefficient of
$t^{8p}$ in $(1+t)^h$ is nonzero modulo $p$,
a contradiction.
\end{proof}

\begin{corollary}\label{str:final:range}
Assume $V$ generates $M$ and $J^pV=0$. Suppose either
\[
 p\ge13,\qquad 2p<h\le2p+(p-13)/21 ,
\]
or, for an integer $K\ge2$,
\[
       h\le Kp,\qquad
       p>2\big((2K-1)8K(2K+1)8^K\big)^{2^{K-1}} .
\]
If $\dim M<2^h$, every nonzero $kE$-module direct summand
of $B$ has dimension at least $3p$, and
\[
         \operatorname{rank}(\beta:M_{s-1}\to M_s)
                     \ge (41/95)\dim B\ge123p/95 ,
\]
where $\beta$ is the ordinary mod-$p$ Bockstein extended
linearly to $k$. In particular a Bockstein rank below
$123p/95$ implies $\dim M\ge2^h$. This sufficient condition
also holds, for each fixed $0<\epsilon<1$ and all sufficiently
large odd primes, throughout
$1\le h\le(1-\epsilon)p\log_2\log_2 p$.
\end{corollary}
\begin{proof}
In both ranges a deficit forces $J^{p-2}B=0$ and
$(J^{p-1}V)M_{s-1}=0$ by the proofs of
Theorem~\ref{bck:beyond:main} and Theorem~\ref{sup:pack:main},
respectively, before using the Bockstein. Thus
Theorem~\ref{str:action:main} applies with $j=h-s\ge1$.
If $j\ge2$ it gives the bound $3p$, and for $j=1$
we have even $5p$ by Corollary~\ref{str:final:top}.

Both numerical hypotheses force $p>9$. The two differences
of a detected pair of group generators on $B$ have no
nonzero common direct summand of dimension below $p$ by
projection and trace. Their combined image therefore
has dimension at least $(41/95)\dim B$ by
Theorem~\ref{bck:pair:bound}. It lies in $JB$, contained in
$\beta M_{s-1}$ by Lemma~\ref{bck:beyond:lift}. These statements
extend from the prime field. Finally the numerical argument
at the end of the proof of Theorem~\ref{sup:pack:main} places the
asymptotic interval in the second range, using
$K=\lfloor D_0-\log_2 D_0-1\rfloor$ with
$D_0=\log_2\log_2 p$ for large $p$.
\end{proof}

\section{Top degree one below the group rank}\label{sec:hmo}
\subsection{The first possible relation}\label{hmo:det:sec}

Let $p$ be an odd prime, $h\ge1$, $E=(\mathbb Z/p)^h$,
$k=\overline{\mathbb F}_p$, and $J$ the augmentation ideal
of $kE$. Let $M$ be the ordinary cohomology over $k$
of a connected nonempty finite free $E$-CW complex.
Use the hypotheses of Subsection~\ref{str:volpair:sec}. Namely,
assume $V=M_1$ generates $M$, $J^pV=0$, the highest
occupied degree is $s=h-1$, and
\[
          (J^{p-1}V)M_{s-1}=0,\qquad \dim M<2^h .
\]
Put $B=M_s$, $b=\dim B$, $K=\{v\in V:vM_{s-1}=0\}$,
$U=V/K$, and $I=(K)\subseteq M$.
By Theorem~\ref{str:action:main} and Subsection~\ref{str:volpair:sec}, $p\mid b$,
$b>p$, $\dim U=h$, and $B^*$ embeds into $U$ via volume.

We take negative cohomology groups to be zero.
As in Subsection~\ref{str:action:sec} let $f:V\to k[2]$ in the
derived category of $kE$-modules be the connecting morphism
of the two lowest cohomology groups. For $v\in J^{p-1}V$
let $f(v)\in\operatorname{Ext}_{kE}^2(k,k)$ be its composite
with $k\to V$ sending one to $v$. We write $f(v)\otimes1_U$
for the class in $\operatorname{Ext}_{kE}^2(U,U)$ obtained
by tensoring over $k$ with $U$ using diagonal action.
These $f(v)$ are alternating forms on $J/J^2$.
A pair $g_1,g_2\in E$ is detected if some such form is
nonzero on the classes of $g_1-1,g_2-1$. A detected pair
generates a rank-two subgroup by alternation and the
identification $k\otimes_{\mathbb F_p}E\simeq J/J^2$.

\begin{theorem}\label{hmo:det:main}
If the natural map $\Lambda^b U\to (M/I)_b$ has nonzero
kernel, then $b$ is a power of $p$. In particular
\[
                           h\ge\min(2b,p^2).
\]
\end{theorem}
\begin{proof}
As in the proof of Lemma~\ref{str:volpair:wedge}, the kernel of
$\Lambda U\to M/I$ is contained in the principal ideal
generated by the wedge $\Delta$ of a basis of $B^*$.
Indeed each relation in degree at most $s$ gives zero
when multiplied into degree $s$ and tested against $B^*$,
so its wedge with each vector of $B^*$ vanishes.
The degree-$h$ case is automatic. Since $\dim(\Delta)=2^{h-b}$
as an ideal, the deficit gives $\dim I<2^{h-b}$.
Thus $I_i=0$ for $i>h-b$, by counting the $2^{i-1}$
independent divisors containing a specified kernel letter
in any nonzero monomial of degree $i$ using that letter.

For $h-b<i\le h$ we have $p\mid\dim M_i$.
Indeed there is $v\in J^{p-1}V$ with nonzero first
connecting class by Subsection~\ref{str:action:sec}.
It belongs to $K$, so it kills $M_{i-1}$ and $M_i$
by $I_i=I_{i+1}=0$. Apply Lemma~\ref{lt2p:change:class}.

If there is a nonzero relation in degree $b$, it spans
$k\Delta$ and the kernel equals $(\Delta)$.
Consequently, for every $0\le j<b$,
\[
  0\equiv\dim M_{h-j}
       =\binom hj-\binom{h-b}j\pmod p ,
\]
including the convention of zero for the second binomial
when $j>h-b$. This says that $(1+t)^h$ and $(1+t)^{h-b}$
agree modulo $t^b$ over $\mathbb F_p$. Canceling a unit
gives $(1+t)^b\equiv1\bmod t^b$.
If $b=p^a m$ with $p\nmid m$, the first positive term
of $(1+t)^b=(1+t^{p^a})^m$ occurs at degree $p^a$.
Thus $b=p^a$.

Finally suppose $h<2b$ and $h<p^2$. As $p<b\le h$,
the first assertion gives injectivity in degree $b$.
Since $b>h-b$, we get
\[
             0\equiv\dim M_b=\binom hb
                  \equiv\binom{\lfloor h/p\rfloor}{b/p}
                    \not\equiv0\pmod p .
\]
The last comparison follows by expanding $(1+t)^h$
in characteristic $p$, since $p\mid b$ and
$b/p\le\lfloor h/p\rfloor<p$.
\end{proof}

\begin{corollary}\label{hmo:det:range}
Retain the standing hypotheses of Subsection~\ref{hmo:det:sec}
except for the deficit, without a kernel assumption. If
$p\ge19$ and $h<18p$, then $\dim M\ge2^h$.
\end{corollary}
\begin{proof}
A deficit would give $b\ge9p$ by Corollary~\ref{str:final:top},
so Theorem~\ref{hmo:det:main} would give $h\ge18p$.
\end{proof}

\subsection{The exterior power above the middle}\label{hmo:full:sec}
Use only the hypotheses of Subsection~\ref{hmo:det:sec}, with
$h=2b<p^2$. In particular no additional bound on the
length of the filtration of $U$ is imposed. Write $q=b/p$,
so $2\le q<p/2$. Let $I_H$ denote the augmentation ideal
of a rank-two subgroup $H$ of $E$.

\begin{theorem}\label{hmo:full:power}
Multiplication descends to an isomorphism
$\Lambda^{b+1}U\to M_{b+1}$.
For each $v\in J^{p-1}V$ the first connecting class satisfies
$f(v)\otimes1_U=0$. In particular for each pair of group
elements detected by such a class, all direct summands of
$U$ over their subgroup $H$ have dimension divisible by $p$.
\end{theorem}
\begin{proof}
Multiplication descends since $I_{b+1}=0$.
Let $N$ denote the quotient of $\Lambda(U/B^*)$ given by
the shifted image of multiplication by $\Delta$ in $M/I$.
As $I_i=0$ for $i>b$ and every relation is divisible by
$\Delta$, we have, for $1\le t\le b$,
\[
     0\equiv\dim M_{b+t}
       =\binom{2b}{b+t}-\binom bt+\dim N_t\pmod p .
\]
Here we used the trace in Theorem~\ref{hmo:det:main}.
At $t=b-p$ this gives
$\dim N_{b-p}\equiv-q\bmod p$, hence $\dim N_{b-p}\ge p-q>1$.
Since $N$ is generated by $N_1$ as a unital exterior quotient,
$\dim N_1>b-p$. At $t=1$ both binomial coefficients vanish
modulo $p$. Thus $\dim N_1=b$, since $N_1$ is a quotient of
the $b$-space $U/B^*$. There is no relation in degree $b+1$.

Each $v$ as in the statement kills $M_b$ and $M_{b+1}$,
so the proof of Lemma~\ref{lt2p:change:class} gives
$f(v)\otimes1_{\Lambda^{b+1}U}=0$.
The map
\[
 U\longrightarrow \Lambda^{b+1}U\otimes(\Lambda^b U)^*,
 \qquad u\longmapsto (z\mapsto u\wedge z)
\]
followed by exterior contraction is $\binom{2b-1}b\,1_U$
up to sign. Indeed on a basis vector the contributing
$b$-sets are exactly the ones omitting that vector.
Both maps are equivariant and the coefficient is
$\binom{2q-1}q\ne0$ in $k$ by expansion in characteristic
$p$. Tensoring and restricting to this split summand gives
the required vanishing on $U$. Restriction to $H$, projection
to a direct summand and trace now give the last assertion
because the detected class restricts nontrivially.
\end{proof}

\begin{lemma}\label{hmo:full:two}
Suppose $p\ge19$ and $H$ is generated by a detected pair.
Write $a=\dim I_H U$, $\ell=\dim I_H^2 U$. Then
\[
                         17\dim U\le 36(a+\ell),\qquad
       23\dim U\le 48(a+\ell)\quad\text{if }p\ge29.
\]
\end{lemma}
\begin{proof}
There are no direct summands of $U$ of dimensions
$1$ through $17$, by Theorem~\ref{hmo:full:power}.
In particular the trivial module and the modules $P_i$
of Subsection~\ref{str:seven:sec}, with the same definition for
$1\le i\le8$, are excluded. Apply the count of
the proof of Lemma~\ref{str:seven:cost} at lengths $k_0=7,8$.
For clarity write $W=I_H U$, $r_0=\dim W/(W\cap\operatorname{soc}_H U)$,
and $m_0=\max(\dim xW,\dim yW)$ for the two differences.
With $A=\max_{1\le i\le k_0}(k_0+1-i)(i-1)$ and
$D=\max_{1\le i\le k_0}(k_0+1-i)i$, the count gives
\[
 \begin{aligned}
 (k_0+1)\dim U-(2k_0+3)a+(k_0+1)r_0
 &\le s_{k_0}\\
 &\le A(r_0-m_0)+D\ell-(D-k_0)r_0/2 .
 \end{aligned}
\]
Indeed there are $k_0+2$ equations on $k_0+1$ entries
modulo the common kernel. The two costs in that proof
are summed with weights $k_0+1-i$. The first uses
$u_{k_0}\le r_0-m_0$. The second uses the weight $k_0$
at $i=1$, the bound $D$ thereafter and $v'_2\le\ell-r_0/2$.
The maxima $(A,D)$ are $(12,16)$ and $(16,20)$, respectively.
Adding gives $17\dim U\le36(a+\ell)+r_0/2-28m_0$.
The two differences give $r_0\le2m_0$, as required.
When $p\ge29$ we may also take lengths ten and eleven,
since the summands through dimension $23$ are excluded.
The respective maxima are $(25,30)$ and $(30,36)$.
Adding now gives
\[
             23\dim U\le48a+66\ell+19r_0/2-55m_0
                    \le48a+48\ell
\]
using $r_0\le2m_0$ and $\ell\le2m_0$.
\end{proof}

\begin{theorem}\label{hmo:full:end}
Under the deficit hypotheses of Subsection~\ref{hmo:det:sec},
if $p\ge19$ and $h=2b<p^2$, then $b>24p$.
Consequently for $p\ge19$ the conclusion of
Corollary~\ref{hmo:det:range} extends to $h\le18p$.
\end{theorem}
\begin{proof}
Choose a detected pair, which exists by the support bound.
With $d$ the support dimension, the proof of
Theorem~\ref{str:digits:main} gives
$a+\ell\le d-p+2$ and $d+2\sqrt d\le b$.
Indeed the second estimate uses the entire top group and
$p\nmid q$, while the first uses the volume count after
projection modulo one invariant line. Since $d\ge p$,
Lemma~\ref{hmo:full:two} gives
\[
                   17b/18\le a+\ell<b-p .
\]
This forces $b>18p$, so $p>36$ by $2b<p^2$.
Now the second estimate gives $23b/24<b-p$, proving
$b>24p$. For $h=18p$, a deficit would force
$b\ge9p$ by Corollary~\ref{str:final:top}, and hence $h=2b$
by Theorem~\ref{hmo:det:main} since $18p<p^2$. This contradicts
the first assertion.
\end{proof}

\subsection{Obtaining the product vanishing}\label{hmo:auto:sec}
We do not assume a deficit or product vanishing in the
statement below.

\begin{corollary}\label{hmo:auto:main}
Let $p\ge19$ be prime, $1\le h\le18p$, $E=(\mathbb Z/p)^h$,
$k=\overline{\mathbb F}_p$, $J=\ker(kE\to k)$.
Suppose $M$ is the cohomology over $k$ of a connected
nonempty finite free $E$-CW complex, with highest occupied
degree $s=h-1$. Assume $V=M_1$ generates $M$ and $J^pV=0$.
Then $\dim M\ge 2^h$ under any one of the following conditions.
\begin{enumerate}
\item $(J^{p-1}V)M_{s-1}=0$.
\item $p\ge37$ and $b=\dim M_s\ge3$.
\item $p\ge37$ and $5120^2(h-p+1)\le(p-2)^2$.
\end{enumerate}
In particular, for all sufficiently large primes the bound
holds throughout this range of $h$ under the generation,
top degree and $J^p$ hypotheses alone.
\end{corollary}
\begin{proof}
The first assertion is Theorem~\ref{hmo:full:end}.
Suppose there is a deficit. By Lemma~\ref{lt2p:transfer:cost},
$sp\ge h(p-1)$ so $h\ge p$. Write $L=h-p$ and $B=M_s$.
In the second case let $U=V/\{v:vM_{s-1}=0\}$.
By Theorem~\ref{lt2p:support:main}, for some invariant line $kw$ in
$U$ we have
\[
                 \sum_{i\ge1}\dim J^i(U/kw)\le L.
\]
If $J^{p-1}U\ne0$, then $J^{p-2}(U/kw)\ne0$.
Strict descent gives $L\ge(p-2)(p-1)/2>17p$ for $p\ge37$,
contrary to $h\le18p$. This proves the product vanishing.

In the third case we need only address $b\le2$, so $J^2 B=0$.
Let $Q=M_{s-1}/\{w:Vw=0\}$. We apply the first part of
the proof of Theorem~\ref{sup:pack:main} before its numerical
specialization. Filter by total input radical order,
using $G_i$ for the span of products of letters in $J^{a_j}V$
with $\sum a_j\ge i$. The inclusion
$G_{i+L}B\subseteq J^iB$ follows from the weight estimate
there, since $sp=h(p-1)+L$. Thus $G_{L+2}B=0$
and also $G_{L+2}Q=0$ as multiplication by every letter
lands in $G_{L+2}B$ on that subspace.
Quotient $M$ by the kernel defining $Q$ in degree $s-1$,
a stable ideal since all positive degrees annihilate it.
The generators are unchanged. In Theorem~\ref{sup:match:bound}
take $n=s-1=h-2>2$, $j=2$ and order cap $L+1$.
The Loewy length of $Q$, the least $c$ with $J^cQ=0$,
is at most $5120\sqrt{L+1}\le p-2$.
As $\operatorname{Hom}_k(Q,B)=Q^*\otimes B$ is killed
by $J^{p-1}$ by the diagonal action, the equivariant
multiplication $V\to\operatorname{Hom}_k(Q,B)$ kills
$J^{p-1}V$. This again gives the first case.
Finally $h-p+1\le17p+1$, proving the asymptotic claim.
\end{proof}

\subsection{Compatible lists and extension of the small components}\label{hmo:relative:sec}

Let $H$ be elementary abelian of rank two over an odd prime
$p$, $k=\overline{\mathbb F}_p$ and $I_H$ the augmentation
ideal of $kH$. Write $x,y$ for the two differences from one
in a fixed group basis. We start afresh for this algebraic section. All modules here are finite-dimensional
over $k$. For every $i\ge1$ use the module $P_i$ of
Subsection~\ref{str:seven:sec}, with the same formula in all lengths.
It has basis $v_0,\ldots,v_i,w_1,\ldots,w_i$ with
$xv_0=yv_i=0$, $xv_j=yv_{j-1}=w_j$ for $1\le j\le i$ and
all $w_j$ killed by $I_H$.

For a module $R$ write $W=I_H R$, $Z=I_H W$, $A=\dim W$,
$l=\dim Z$, and $r=\dim W/(W\cap\operatorname{soc}_H R)$.
Given a subspace $G\subseteq W^*$ of dimension $g$, let
\[
 d_i(G)=\dim\{(f_1,\ldots,f_i)\in G^i:
                  f_j x=f_{j+1}y\text{ on }R,\ 1\le j<i\}.
\]

\begin{lemma}\label{hmo:relative:count}
Let $k_0\ge2$ be an integer. Suppose $R$ has no direct
summand of type $k$ or $P_i$ for $1\le i<k_0$. Then
\[
 \dim R+\frac{d_{k_0+1}(G)}{k_0}
                 \le (2+1/k_0)A+k_0 l .
\]
For $1\le i\le k_0+1$ one has
\[
 d_i(G)\le g+\frac{i-1}{k_0}\big(d_{k_0+1}(G)-g\big).
\]
\end{lemma}
\begin{proof}
For the second inequality, lists of length $j+1$ with
$j\ge2$ are pairs of lists of length $j$ agreeing in
the middle $j-1$ entries. The difference on the overlap
takes values among the compatible lists. Thus
$d_{j+1}(G)\ge2d_j(G)-d_{j-1}(G)$ and $d_1(G)=g$.
Use the chord bound for this convex sequence.

For the first inequality put $n=k_0-1$ and use the strings
of the proof of Theorem~\ref{bck:pair:bound} and the proof of Lemma~\ref{str:seven:cost}.
Write $s_n$ for the dimension of lists $v_0,\ldots,v_n$
in $R/\operatorname{soc}_H R$ with the endpoint and
adjacency equations displayed above. The common kernel lies
in $W$, since a fixed vector outside $W$ would split off
a trivial line. The equations have $n+2$ outputs in $W$.
Use $xv_0,xv_1-yv_0,\ldots,xv_n-yv_{n-1},-yv_n$.
Every compatible list of $n+2$ functionals in $G$
annihilates this output map, by collecting the coefficients
of all $v_j$. Thus
\[
 s_n\ge k_0(\dim R-A+r)-(k_0+1)A+d_{k_0+1}(G).
\]
We recall the upper count to emphasize that it is uniform
in $n$. The pairings of shorter strings with compatible
functionals from $W^*$ have ranks $s_i-2s_{i-1}+s_{i-2}$,
with $s_{-1}=s_0=0$. The rank identity and the retraction
in the proof of Theorem~\ref{bck:pair:bound} hold at every length.
After requiring the $w_j$ fixed and the functionals zero
on $Z$, any nonzero pairing splits off $P_i$. Thus the two
costs in the proof of Lemma~\ref{str:seven:cost} bound each rank.
Specifically the first is at most $(i-1)(u_i-u_{i-1})$
for $i\ge2$, zero at one, with $u_1=0$ and $u_i$ the
dimension of the lists $(yw_1,\ldots,yw_{i-1})$ divided by
$i-1$. The two padded copies give monotonicity, and
$u_i\le l$ since each entry lies in $Z$. The second cost
is at most $i(v'_i-v'_{i+1})$ with $v'_i$ the dimension
of the restrictions to $Z$ of compatible lists of length
$i$ from $W^*$, divided by $i$. Both truncations give
monotone decrease from $v'_1=l$. Multiplying by $k_0-i$
for $1\le i\le n$ gives
\[
              s_n\le 2(k_0^2/4)l\le k_0^2 l
\]
by telescoping, since both weights $(k_0-i)(i-1)$ and
$(k_0-i)i$ are at most $k_0^2/4$.
Combining the two estimates and dropping $r$ suffices.
\end{proof}

Let a module $L$ be the direct sum
\[
         L=R\oplus k^z\oplus\bigoplus_{i=1}^{k_0-1}P_i^{n_i}
\]
where $R$ is as in Lemma~\ref{hmo:relative:count}.
Let a submodule $T\subseteq L$ have dimension $b$ and project
injectively to $T'\subseteq R$. Assume no proper direct
summand of $L$ contains $T$. Put $t=\dim(T'\cap W)$.

\begin{lemma}\label{hmo:relative:extensions}
For $1\le i<k_0$ we have
\[
 n_i\le i l+
  (i-1)\left((2+1/k_0)t-b+(k_0+1+1/k_0)l\right).
\]
\end{lemma}
\begin{proof}
View $T$ as a graph over $T'$. No nonzero combination
of its $n_i$ maps to $P_i$ can extend to $R$, since a
basis change and a graph of that extension would remove
one copy as in Lemma~\ref{str:eight:joint}.
Maps into $P_i$ are specified by the $i$ coefficients on
$w_j$, linear functionals $f_j$ killing the second radical
power and satisfying $f_j x=f_{j+1}y$ for $1\le j<i$.
Indeed the coefficients on $v_0$ and $v_j$ for $1\le j\le i$
must be $f_1y$ and $f_j x$, respectively, and these
formulas suffice by the defining equations of $P_i$.

On combinations of the graph maps, require that the
functionals kill $T'\cap Z$, at cost at most $il$.
Choose linear extensions to $R/Z$ by a fixed linear rule.
The $i-1$ differences $f_j x-f_{j+1}y$ vanish on $T'+W$,
so their ambient dimension is
$(i-1)(\dim R-A-b+t)$.
We may change the extensions independently by all rows
vanishing on $T'+Z$. Their restrictions to $W$ give
exactly
\[
         G=((T'\cap W)+Z)^\perp\subset W^*,
                            \qquad g\ge A-t-l .
\]
The possible changes of the differences therefore have
dimension $ig-d_i(G)$ by their defining equations.
A vanishing class of differences modulo these changes
would give an extension of the original combination.
Consequently
\[
\begin{aligned}
 n_i&\le il+(i-1)(\dim R-A-b+t)-ig+d_i(G)\\
 &\le il+(i-1)\left(\dim R+\frac{d_{k_0+1}(G)}{k_0}
                 -A-b+t-(1+1/k_0)g\right).
\end{aligned}
\]
The first estimate of Lemma~\ref{hmo:relative:count} cancels
the long-list term, and the lower bound on $g$ cancels
the coefficient of $A$.
\end{proof}

\subsection{A lower bound on the second radical image}\label{hmo:relative:application}

Return to the hypotheses of Subsection~\ref{str:volpair:sec},
with $k=\overline{\mathbb F}_p$. Thus $p$ is
an odd prime, $E=(\mathbb Z/p)^h$, $h\ge1$, and $J$ is the
augmentation ideal of $kE$. The ordinary cohomology $M$
over $k$ of a connected nonempty finite free $E$-CW complex
is generated by $V=M_1$ with $J^pV=0$. Assume a deficit
$\dim M<2^h$, highest occupied degree $s=h-1$ and
$(J^{p-1}V)M_{s-1}=0$. Write
\[
 B=M_s,\quad b=\dim B,\qquad
 U=V/\{v:v M_{s-1}=0\}.
\]
Recall $B^*\subseteq U$ by volume. A pair of group elements
is detected if some first connecting class from $J^{p-1}V$
is nonzero on it. Such pairs exist by Subsection~\ref{str:action:sec}.

\begin{theorem}\label{hmo:relative:main}
Let $q\ge2$ be an integer and set
$D=8q$, $k_0=32qD^2$. Suppose $p>k_0^3$ and $B$ has a
$kE$-module direct summand of dimension $qp$.
For the subgroup $H$ generated by any detected pair we have
\[
                         \dim I_H^2 U\ge \frac{p}{16D^2 k_0}.
\]
Consequently for fixed $q$ and $p$ tending to infinity
these hypotheses exclude $\dim J^2U=o(p)$.
\end{theorem}
\begin{proof}
Set $a=\dim I_H U$ and $\ell=\dim I_H^2 U$.
Let $L$ be a smallest $kH$-module direct summand of $U$
containing $T=B^*$. Write $m=\dim L$. We first record
\[
           a\le(q-1)p,\qquad
           (2q-1)p\le m\le3a,\qquad qp\le b\le m .
\]
In fact the support dimension is at most $qp-1$ by
Theorem~\ref{str:action:main}, since $J^{p-1}$ kills $B$.
The volume estimate from the proof of Theorem~\ref{str:volpair:main}
gives the first inequality. The upper bound on $m$ follows
from Lemma~\ref{str:volpair:split}. If $m<(2q-1)p$ then
$m-b<(q-1)p<b$ and $\binom{m}{(q-1)p}$ is nonzero modulo
$p$ since $q\le\lfloor m/p\rfloor\le2q-2<p$, contrary to
Lemma~\ref{str:volpair:wedge}.

Split $L$ as in Lemma~\ref{hmo:relative:extensions}, removing
the displayed types until none remain in $R$.
The sum of the removed modules meets $T$ trivially.
Otherwise its intersection with $T$ contains a nonzero fixed
vector. As in Lemma~\ref{str:eight:joint} this vector lies in a
direct summand of dimension at most
\[
                1+\sum_{i=1}^{k_0-1}i(2i+1)< k_0^3<b .
\]
Indeed each $P_i$ has fixed space of dimension $i$, so
a basis change in the multiplicity space puts the component
in at most $i$ copies. The determinant of the resulting
summand contradicts the trace test of Subsection~\ref{str:digits:sec}.
Thus $T$ projects isomorphically to $T'\subseteq R$.
Also $z\le2\ell$ by the first projection argument of
Lemma~\ref{str:digits:min}, since $I_H$ maps every $P_i$ into
its fixed space. Here and below $A,l,r,t$ refer to the
notation of Subsection~\ref{hmo:relative:sec}. We have $l\le\ell$.

To estimate $t$, apply Lemma~\ref{hmo:relative:count} to
$(T')^*$ with $G=0$. On this module every nonzero
summand over $H$ has dimension divisible by $p$ by the
detected-pair trace in the proof of Theorem~\ref{str:action:main}.
In particular all the indicated small types are excluded.
Its first radical image has dimension
$b-\dim\operatorname{soc}_H T'$ by duality, and its second
has dimension at most $3\ell$. Indeed $I_H^2$ is generated
by $x^2,xy,y^2$, and the three ranks on $T'$ are at most
$\ell$ each. Transposition preserves these ranks and
inversion preserves the ideal. Consequently
\[
 \begin{aligned}
 t&\le\dim\operatorname{soc}_H T'+r\\
  &\le b/2+b/(4k_0)+(3k_0/2+2)\ell,
 \end{aligned}
\]
using $r\le2l$ and $k_0/(2k_0+1)\ge1/2-1/(4k_0)$.
Substitution in Lemma~\ref{hmo:relative:extensions} gives
\[
                n_i\le i(2b/k_0+10k_0\ell).
\]
In this step $(2+1/k_0)(1/2+1/(4k_0))-1\le 2/k_0$,
and the coefficient of $\ell$ after division by $i$ is
at most $4k_0+15/2+3/k_0\le10k_0$.

Finally $\dim P_i=2i+1$ and $\dim I_H P_i=i$.
For $i\ge D$ the ratio is at most $2+1/D$.
The same coefficient on $A$ suffices for $R$ at an
additional cost $k_0\ell$ by Lemma~\ref{hmo:relative:count}.
Thus
\[
 \begin{aligned}
 (2q-1)p\le m
 &\le (2+1/D)a+(k_0+2)\ell+\sum_{1\le i<D}n_i\\
 &\le (2q-2)p+p/8+6qpD^2/k_0+11D^2k_0\ell .
 \end{aligned}
\]
We used $b\le3qp$ and $\sum_{i<D}i\le D^2$.
Since $6qD^2/k_0=3/16$, rearranging proves the result.
\end{proof}

\section{Effective generators and quadratic rank ranges up to prime forty-seven}\label{sec:eff}
\subsection{How many generators the top products see}\label{eff:scalar:sec}

Let $M$ be a finite-dimensional graded quotient of an exterior
algebra on $V=M_1$, over an infinite field $k$ of odd characteristic.
Put $B=M_s\ne0$, where $s\ge1$, and suppose $\dim M<2^{s+1}$.
Write
\[
       U=V/\{v:vM_{s-1}=0\}.
\]
We use the algebraic part of Theorem~\ref{lt2p:support:main}: if
$\dim B\ge3$ then $\dim U=s+1$. No radical order bound
is needed for this conclusion.

\begin{lemma}\label{eff:scalar:single}
Every scalar form $\tau\in\Lambda^s V^*$ obtained by
postcomposing the product with $B\to k$ has support
dimension at most $2s$, where the support dimension is
the codimension of its contraction kernel.
\end{lemma}
\begin{proof}
We induct on $s$, assuming $\tau\ne0$. At $s=1$ the
assertion is immediate. At $s=2$, $1+\dim V+1<8$
and the rank is even. Let $s\ge3$. Work on the effective
space $D=V/\ker(\iota_{(-)}\tau)$ so contraction into
$\tau$ is injective there. For $x\in D$ put
\[
          C_x:D\to\Lambda^{s-2}D^*,\qquad
          C_x(y)=\iota_y\iota_x\tau .
\]
Choose $x$ maximizing the rank, and put $K=\ker C_x$,
which contains $x$. Then for every $v\in D$, $u\in K$,
we have $C_v(u)\in\operatorname{im}C_x$. Indeed wedge
$C_{x+tv}(u)=t C_v(u)$ with the images under $C_{x+tv}$
of vectors giving a basis of $\operatorname{im} C_x$
at zero. The wedge vanishes by maximality and infinitude,
so its linear coefficient vanishes. Every form in the
image of $C_x$ kills $K$ on each remaining slot.
Hence $\tau$ vanishes whenever two inputs lie in $K$.

As in the proof of Lemma~\ref{lt2p:deep:count}, take the exterior quotient
$A$ on $D/K$ defined by the forms $\iota_u\tau$, $u\in K$,
of degree $s-1$. In each degree up to $s-1$ quotient by
the common kernel against complementary products, and
set higher degrees to zero. These kernels form an ideal.
The degree-$s-1$ dimension is $\dim K$ by injectivity.
The degree-one dimension is $\dim D/K$, since the single
form $\iota_x\tau$ already has zero contraction kernel on
$D/K$.

We have $2\dim A\le\dim M$. In fact let $I$ be generated
in $M$ by the inverse image of $K$ in $V$. For
$0\le i\le s-1$ the pairing of $(M/I)_i$ with
$I_{s-i}$ given by $\tau$ is well defined because two such
letters give zero. Its rank equals $\dim A_i$ by the
definition using all contractions. Sum the two rank bounds
over $i$. Thus $\dim A<2^s$. If $\dim K\ge3$, the algebraic
part of Theorem~\ref{lt2p:support:main} for $A$ gives $\dim D/K=s$.
But then the nonzero $(s-1)$-form $\iota_x\tau$ on $D/K$
has a kernel line, as is seen by contraction into a volume
form. This is impossible. Hence $\dim K\le2$. Applying the
induction hypothesis to $\iota_x\tau$ on $A$ shows
$\dim D/K\le2(s-1)$, proving the claim.
\end{proof}

\begin{theorem}\label{eff:scalar:all}
We have $\dim U\le2s$.
\end{theorem}
\begin{proof}
Only $\dim B\le2$ remains by Theorem~\ref{lt2p:support:main} and
the immediate case $s=1$. If each member of a basis of
$B^*$ gives a form of support dimension $s$, the intersection
of the contraction kernels has codimension at most $2s$.
Otherwise take a member giving a form $\tau$ of larger
support. Let $I$ be generated by its contraction kernel.
The quotient $M/I$ has dimension at least
$2^s+2^{s-1}$ by the nonvolume count of
the proof of Theorem~\ref{lt2p:support:main}. Indeed besides the divisors
of a volume basis of an $s$-plane, the first term using
$r\ge2$ complementary letters gives $(2^r-2)2^{s-r}$
additional independent products, by testing proper nonempty
subsets of these letters against their complements.
If any generator of $I$ were active in degree $s$, the
divisors of a nonzero word containing that generator
would give $\dim I\ge2^{s-1}$, contrary to the deficit.
Thus the contraction kernel of $\tau$ already kills
$M_{s-1}$, so $\dim U$ is the support dimension of
$\tau$. Apply Lemma~\ref{eff:scalar:single}.
\end{proof}

\subsection{Consequences for the top dimension}\label{eff:slots:sec}

Let $p$ be an odd prime, $P=p-1$, $h\ge1$,
$E=(\mathbb Z/p)^h$, $D=J/J^2$ with $J$ the augmentation
ideal of $\mathbb F_p E$. Use ordinary mod-$p$ cohomology
$M$ of a connected nonempty finite free $E$-CW complex.
Assume that $V=M_1$ generates $M$, that $J^p V=0$,
and that $\dim M<2^h$. Write $s$ for the greatest occupied
degree, $B=M_s$, $b=\dim B$, and put
\[
             U=V/\{v:vM_{s-1}=0\},\qquad
             F_i=J^i U/J^{i+1}U .
\]
We put $M_i=0$ for negative $i$. Here $V\ne0$ by the Euler characteristic, and $s\le h-1$
by Lemma~\ref{lt2p:transfer:cost}. All dimensions in Subsection~\ref{eff:scalar:sec}
can be computed after extending scalars to the algebraic closure.

For $a\in J^P V$ let $f(a)$ be the first connecting
class evaluated on $a$ as in Subsection~\ref{str:action:sec}.
These are alternating forms on $D$ by Lemma~\ref{alt:severalpairs:rank}.
The support of a space of alternating forms is the span
in the dual of all their contractions by vectors.
A pair is detected if some form in this space is nonzero
on it. For group elements we use the classes of their
differences from one in $D$. We call the factors assigned
to one input of a product in a diagonal norm calculation
a slot, and count multiplicities.
\begin{theorem}\label{eff:slots:layers}
Suppose $p\nmid b$. Then
\[
       \dim F_i\ge P\quad(0\le i<P),\qquad
       \dim F_P\ge 2,\qquad \dim U\ge P^2+2 .
\]
\end{theorem}
\begin{proof}
Write $f:V\to\mathbb F_p[2]$ for the first connecting
morphism of the cochains as in Subsection~\ref{str:action:sec}.
On the invariant vectors $a\in J^P V$, let $f(a)$ denote
its composite with the map sending one to $a$.
This linear map on $J^P V$ factors through $J^P U$.
Indeed any such $a$ in the kernel kills $M_{s-1}$ and
$M_s$ by multiplication, so Lemma~\ref{lt2p:change:class} applies at
$s$ since $p\nmid b$. By Lemma~\ref{lt2p:image:line} these
connecting classes span at least two dimensions.
Thus $\dim F_P\ge2$.

Suppose $\dim F_i<P$ for some $1\le i\le P-1$.
On the associated graded module $F$, choose $w\in F_{i-1}$
maximizing the rank $r$ of $D\to F_i$, $y\mapsto yw$.
The maximum over the algebraic closure is attained over
the prime field, since a nonzero minor of degree $r<p$
does not vanish at all rational points. Write $H$ for
the kernel. As in \cite[Theorem~5.7, proof]{Goel26d},
\[
                 H F_{i-1}\subseteq Dw,\qquad H(Dw)=0.
\]
Indeed for $y\in H$ wedge $y(w+tu)=tyu$ with the images
at $w+tu$ of a basis modulo $H$. The coefficient of $t$
vanishes by maximality over the algebraic closure.
This proves the inclusion. The vanishing is commutativity.

Identify $E$ with $D$ as vector spaces by taking differences
modulo $J^2$. Choose a group basis adapted to $H$ and call
the $r$ positions outside $H$ distinguished. If a monomial
$A$ of degree $P$ in the differences from one has two or
more factors from $H$, then
\[
                           f(Av)=0\quad (v\in V).
\]
Indeed reserve two such factors and first apply $i-1$
others. The two reserved factors annihilate $F_{i-1}$ in
succession. Thus the graded product is zero in $F_P=J^P U$
since $J^p U=0$, and the factorization applies.
If $r=P-1$, then $Dw=F_i$, so one factor from $H$
already suffices, by applying $i$ others first.

Now use the diagonal norm calculation of
the proof of Lemma~\ref{alt:severalpairs:rank}, on the whole group.
In the paired representatives, a slot receiving $p$
augmentation factors uses a degree-$P$ complementary
monomial from an entry of the first connecting cocycle
and one extra factor. The coefficient of this monomial
is read on $Av\in J^P V$ at the socle, where the entries
represent $f(Av)$ without boundaries. Hence each such
slot in a surviving term uses at least $P-1$
distinguished factors if $r<P-1$, and at least $P$ if
$r=P-1$. In either case this is at least $r+1$ and at
least two for $p\ge5$. At $p=3$ we have $r\ge1$ since
$F_P\ne0$ and $F$ is generated in degree zero, so the
second case applies. This uses only the description
of the top weight in that proof, before any bound by
the support of the alternating forms.

Choose a product in degree $s$ with nonzero transfer by
Lemma~\ref{lt2p:transfer:cost}. For a surviving assignment let $e$
be its excess above $hP$ in total degree and $z$ the
number of slots receiving $p$ factors. The rest receive
at most $P$, so $z\ge(h-s)P+e\ge P+e$.
The linear terms of the diagonal use at most $rP$
distinguished factors. All terms of degree at least two
together use at most $2e$ factors, since degree $j$
costs $j-1$ in excess. Therefore
\[
                  (r+1)P+2e\le rP+2e,
\]
impossible.

For $i=0$ choose a basis of $U$ adapted to $JU$ and lift
its elements in $JU$ to $JV$. Products of $s$ lifted
basis letters span $B$ by the definition of $U$.
Take one with nonzero transfer. Its letters are distinct
since $p$ is odd. At least $P$ slots receive $p$ factors
as above, and none can be a letter from $JV$, since $J^pV=0$
makes $Av=0$ for every such letter and degree-$P$ monomial.
Thus $\dim F_0\ge P$. Summing gives the last assertion.
\end{proof}

\subsection{A bound from two filtrations}\label{eff:double:sec}
Let $p\ge19$ be prime and keep the hypotheses and notation
of Subsection~\ref{eff:slots:sec}. Extend scalars to
$k=\overline{\mathbb F}_p$. In this section assume also
\[
                   s=h-1,\qquad h<p^2,\qquad p\nmid b .
\]
Let $\sigma(A)=\sum_{j\ge1}\dim J^j A$ for any finite module.
We continue to write $D=J/J^2$. On the associated graded
module $F$ of $U$, use $H^t$ for products of $t$ elements
of a subspace $H\subseteq D$.

\begin{lemma}\label{eff:double:price}
If $H$ has codimension $r$, $t=2$ or $4$, and
$D^{P-t}H^t F_0=0$, then $r\ge P-t+1$.
For the same $H,t$, if some top product containing two letters from $J^{P-1}V$
has nonzero transfer, then $rP\ge(P-t+1)(3P-4)$.
\end{lemma}
\begin{proof}
The calculation in Theorem~\ref{eff:slots:layers} applies
also to arbitrary linear coordinates over $k$ as in
\cite[Theorem~5.7, proof]{Goel26d}. Indeed lift a basis of $D$
adapted to $H$ by linear combinations of the original
differences. These give truncated polynomial coordinates
and the product of their $P$th powers is a nonzero scalar
times the norm since it spans the socle. The diagonal has
the sum of the individual variables as its linear part in every such basis. In these
coordinates too, the socle entries on invariant vectors
in the minimal injective resolution represent the class
without boundaries. Every degree-$P$ word with at least
$t$ factors from $H$ kills $U$, by the graded vanishing
and $J^p U=0$. Thus its coefficient on $V$ in the top
weight of the connecting cocycle is zero by factorization.
Each slot receiving $p$ factors in a surviving assignment
therefore receives at least $P-t+1$ from the $r$ other
positions. With $e$ the excess and $z$ the number of such
slots we have
\[
                z\ge P+e,\qquad (P-t+1)z\le rP+2e .
\]
This gives the first assertion. For the second choose
representatives of weight at most two on the two specified
letters by the proof of Lemma~\ref{lt2p:transfer:cost}, keeping the usual
representatives on all others. Each of these two slots
now receives at most two in place of $P$, giving
$z\ge P+2(P-2)+e$. Since $P-t+1\ge2$ this suffices.
\end{proof}

We recall the evaluation for use also on subspaces.
Let $G$ be a graded module over $\operatorname{Sym}D$,
$X$ a subspace in one degree and $Y=DX$ in the next.
There exists $H\subseteq D$ of codimension at most
$\dim Y$ with $H^2X=0$. Indeed choose $w\in X$
maximizing $\dim Dw$, and let $H$ be its kernel of
evaluation. Then $HX\subseteq Dw$ and $H(Dw)=0$ by the
same wedge calculation as in Theorem~\ref{eff:slots:layers}.

\begin{lemma}\label{eff:double:forbidden}
There cannot exist a submodule $K\subseteq U$ such that
\[
          \sigma(U/K)\le h,\qquad
          \sum_{j\ge1}\dim J^{j+2}K\le h .
\]
\end{lemma}
\begin{proof}
Put $A=U/K$, $A_i=J^iA/J^{i+1}A$. For integers $i,t$
satisfying $1\le t\le i$ and $i+t\le P-4$, first use
the evaluation on $A_{i-1}$, obtaining a subspace $H_1$
of codimension at most $\dim A_i$ with $H_1^2A_{i-1}=0$.
Consequently $H_1^2 F_{i-1}$ is contained in the image
of $K\cap J^{i+1}U$ in $F_{i+1}$. After $t+1$ further
factors we reach the subspace
\[
       X=\operatorname{im}\big(J^{t+1}K\cap J^{i+t+2}U
                                   \longrightarrow F_{i+t+2}\big).
\]
The next image $DX$ lies in
\[
       Y_{i,t}=\operatorname{im}\big(J^{t+2}K\cap J^{i+t+3}U
                                   \longrightarrow F_{i+t+3}\big).
\]
Apply the second evaluation on $X$ to obtain $H_2$
of codimension at most $\dim Y_{i,t}$ with $H_2^2 X=0$.
For $H=H_1\cap H_2$, four factors from $H$ kill every
degree-$P$ word on $F_0$. Indeed arrange the two pairs
as above using commutativity, since the final degree
$i+t+4$ is at most $P$. Lemma~\ref{eff:double:price} gives
\[
                      P-3\le\dim A_i+\dim Y_{i,t}.
\]

Sum over the indicated pairs. Each $i$ occurs at most $i$
times, so the first terms sum to at most $\sigma(A)$.
For fixed $t$ the spaces $Y_{i,t}$ are distinct graded
pieces of the filtration induced by $J^jU$ on $J^{t+2}K$.
They contribute at most $\dim J^{t+2}K$ in total.
Counting the pairs gives
\[
          (P-3)\left\lfloor (P-4)^2/4\right\rfloor\le2h .
\]
But $P$ is even and at least $18$, and
$(P-3)(P-4)^2/4>2(P+1)^2$ there, by the value
$735>722$ at $18$ and increase of
$(P-3)((P-4)/(P+1))^2$. This contradicts $h<p^2$.
\end{proof}

\subsection{Divisibility of the top dimension}\label{eff:div:sec}

\begin{theorem}\label{eff:div:main}
Let $p\ge19$ be prime and $1\le h<p^2$. For a connected
nonempty finite free $(\mathbb Z/p)^h$-CW complex assume
that the ordinary mod-$p$ cohomology $M$ is generated by
$V=M_1$, with $J^pV=0$, and that its greatest occupied
degree is $s=h-1$. If $\dim M<2^h$, then
$p\mid\dim M_s$.
\end{theorem}
\begin{proof}
Assume the contrary, so the setting of
Subsection~\ref{eff:double:sec} holds. By Lemma~\ref{lt2p:transfer:cost}
we have $h\ge p$ and the total input order of a product
in length $s$ transferring nontrivially is at most $h-p$.

If $b\ge3$, Theorem~\ref{lt2p:support:main} gives an invariant line
in $U$ whose quotient has $\sigma$ at most $h-p$.
Since $J^pU=0$, restoring the line costs at most $p-1$.
This contradicts Lemma~\ref{eff:double:forbidden} with $K=0$.

Take $b\le2$. Choose a nonzero invariant functional on
$B$ giving a scalar $s$-form $\tau$ on $U$ by multiplication.
Every product it detects has nonzero transfer by
Lemma~\ref{lt2p:transfer:cost}. We first handle the case that $\tau$
is a volume form on a quotient $A=U/K$ of dimension $s$.
Here $K$ is its contraction kernel. A basis adapted to
the radical filtration on $A$ lifts at the same orders
and gives $\sigma(A)\le h-p$.

If $K=0$, Lemma~\ref{eff:double:forbidden} already applies.
Otherwise $b=2$. If $JB=0$, choose a second independent
functional giving a form $\beta$. If any invariant form
has support dimension greater than $s$, choose that form
as $\tau$ and go to the next case below. Otherwise $\beta$
is a volume form on a second quotient $A'$ with
$\sigma(A')\le h-p$. Since the two contraction kernels
meet trivially on $U$, the map $K\to A'$ is injective.
This gives the second bound of Lemma~\ref{eff:double:forbidden}.
If $JB\ne0$, take $\beta$ from a functional nonzero on $JB$.
Apply the two-form argument of the proof of Theorem~\ref{lt2p:support:main}
starting with the contraction kernel of the invariant
volume form. Indeed the product with $K$ has image $JB$,
and $g\beta=\beta+c_g\tau$ with some $c_g\ne0$.
That argument gives $N\subseteq K$ with $J^2K\subseteq N$
and the equivariant map
\[
                 N\longrightarrow\Lambda^{s-1}A^*\simeq A,
                 \qquad w\longmapsto\iota_w\beta .
\]
It is injective here by the definition of $U$.
Thus $\dim J^{j+2}K\le\dim J^j A$ for $j\ge1$, again
impossible by Lemma~\ref{eff:double:forbidden}.

\paragraph{The nonvolume case.}
Assume $\tau$ has support dimension greater than $s$.
It has zero contraction kernel on $U$ by the proof of
Theorem~\ref{eff:scalar:all}. Put $Y=J^{P-1}U$.
If $\tau$ detects a product with two letters from $Y$,
lift them at the same orders. For $1\le i\le P-1$
apply the evaluation of Subsection~\ref{eff:double:sec} to
$F_{i-1}$. By Lemma~\ref{eff:double:price} with $t=2$,
\[
         P\dim F_i\ge(P-1)(3P-4).
\]
Summing and using Theorem~\ref{eff:scalar:all} gives
\[
      (P-1)^2(3P-4)\le P\dim U\le 2P(h-1)<2P(P+1)^2 .
\]
This is impossible since the difference of the two extreme
expressions is $P^3-14P^2+9P-4>0$ for $P\ge18$.

Thus $\tau$ vanishes with two inputs from $Y$.
By Theorem~\ref{eff:slots:layers}, $\dim Y\ge P+2$.
Form the contraction algebra as in
Lemma~\ref{eff:scalar:single}, now for the subspace $Y$,
using only the vanishing with two inputs and injectivity
of contraction on $U$. It has dimension below $2^s$ by
the same two rank bounds, and its dimension in degree
$s-1$ is $\dim Y$. By the algebraic part of
Theorem~\ref{lt2p:support:main} the degree-one quotient has dimension
$s$. It is $A=U/K$ where
\[
          K=\{w\in U:\iota_w\iota_y\tau=0
                                    \text{ for all }y\in Y\}.
\]
This is a submodule containing $Y$. For every $w\in K$,
the space $Y+kw$ still has the two-input vanishing.
Applying the same argument to it gives a kernel contained
in $K$ of the same codimension $s$, hence equal to $K$.
Consequently $\tau$ vanishes on any two letters of $K$.
Thus contraction embeds $K$ equivariantly in
$\Lambda^{s-1}A^*\simeq A$.

Finally take any nonzero $y\in Y$ and let $u\in A$
be its image under this embedding. Then $\iota_y\tau$
is a volume on $A/ku$. A basis adapted to the filtration
by images of $J^iA$ lifts at total order at least
$\sigma(A)-P$, since quotienting by a line costs at most
one at each of the $P$ positive levels. Together with a
lift of $y$ of order at least $P-1$, this gives a product
detected by $\tau$. Hence $\sigma(A)-1\le h-p$.
Now $\sigma(K)\le\sigma(A)$ and Lemma~\ref{eff:double:forbidden}
gives the final contradiction.
\end{proof}

\subsection{An automatic product vanishing below the square of the prime}\label{eff:sub:sec}

\begin{theorem}\label{eff:sub:main}
Let $p\ge19$ be prime, $P=p-1$, $1\le h<p^2$,
$E=(\mathbb Z/p)^h$, $k=\overline{\mathbb F}_p$ and
$J$ the augmentation ideal of $kE$.
Let $M$ be the cohomology over $k$ of a connected
nonempty finite free $E$-CW complex. Assume $V=M_1$
generates $M$, $J^p V=0$, the highest occupied degree
is $s=h-1$ and $\dim M<2^h$. Then
\[
                        (J^P V)M_{s-1}=0 .
\]
\end{theorem}
\begin{proof}
Put $B=M_s$, $b=\dim B$. By Theorem~\ref{eff:div:main},
$p\mid b$. The proof below only needs $b\ge3$ initially.
Write
\[
       K=\{v:vM_{s-1}=0\},\qquad U=V/K,
\]
and let $I=(K)$ be the ideal of $M$ generated by $K$.
By Theorem~\ref{lt2p:support:main} and Lemma~\ref{lt2p:transfer:cost} we have $\dim U=h$
and $T=B^*\subseteq U$ by volume.
For any invariant line $kw$ of $T$ we have
$\sigma(U/kw)\le h-p$, so $\sigma(U)\le h-1$ by $J^p U=0$.
Assume $J^P U\ne0$.

\paragraph{A subgroup of small codimension.}
Some $1\le i\le P-1$ has $\dim J^i U/J^{i+1}U\le2$.
Indeed otherwise
$\sigma(U)\ge3(P-1)P/2+P>p^2$.
The evaluation in Theorem~\ref{eff:slots:layers} at this
layer gives an actual subgroup $H\subset E$ of codimension
$r\le2$ with $J_H^P U=0$, where $J_H$ is its augmentation
ideal. To recall the argument, this layer and the preceding
one descend to the prime field. Evaluation at a vector
in the preceding layer having maximal rank has a kernel
of codimension at most two over the prime field, by the
minor argument. Two factors from that kernel kill the
preceding layer in the associated graded module, so any
$P$ such factors kill $U$ since $J^p U=0$. Use the
subgroup corresponding to the kernel in $J/J^2$.

Put $a=\dim J_H U$. Let $f$ be as in Subsection~\ref{eff:slots:sec}. Let $d_H$ denote the support dimension
of the alternating forms $f(J_H^P V)|_H$, in the notation
of Lemma~\ref{alt:severalpairs:rank}. We do not apply the rank lower bound
of that lemma to the restricted space. We continue to take
transfer for all of $E$.

\paragraph{A word with prescribed orders.}
Let $Q=U/kw$ for the line chosen above. Then $J^{P-1}Q\ne0$
since $\dim J^{P-1}U\ge2$. Choose a basis of $Q$ beginning
with $P-1$ independent letters, one from each
$J^iQ\setminus J^{i+1}Q$ for $1\le i\le P-1$.
Extend first by letters of $J_H Q$ until their span together
with the initial letters contains $J_H Q$, then to a basis.
This adds at least $a-P$ letters of $J_H Q$.
Lift the initial letters from the specified powers and
the additional $J_H Q$ letters from $J_H V$, with no
order specified on the rest. The product evaluates
nontrivially against $w$ by volume and so transfers
nontrivially.

Choose a group basis with the $r$ outside generators
first, followed by a basis of $H$ adapted to the support
of the forms. This can be done over the prime field.
Expand the initial letters as sums of monomials of the
specified orders applied to elements of $V$, using the
differences of this basis. Expand the additional letters
from $J_H V$ likewise, using one difference from $H$.
Some resulting product still transfers nontrivially.
Its total number of input operations is
\[
                      L\ge P(P-1)/2+a-P,
\]
and only the initial $P-1$ slots can have input operations
outside $H$.

\paragraph{The slots using only subgroup directions.}
Use the diagonal norm on paired representatives as in
the proof of Lemma~\ref{sym:small:long}, including the input operations.
Call a slot full when it receives $p$ factors in total.
If a full slot uses only $H$ directions, all its factors
come from the $d_H$ support positions. Here are details
of the restriction step. The weight-$p$ term is obtained
from a weight-$P$ complementary monomial by lowering one
position of a mixed pair and adding the corresponding
factor, as in the proof of Lemma~\ref{alt:severalpairs:rank}. The complementary
monomial therefore uses only $H$, and so does the lowered
position. If the other position were outside $H$, its
exterior index would be one and its coefficient exponent
$P$. The projection there, preceding the lowering in the
ordered tensor contraction, kills that entry by
\cite[Theorem~5.1, proof]{Goel26d}. Thus both positions belong
to $H$. The coefficient is read at the socle of the
connecting cocycle evaluated on $J_H^P V$, in the mixed
positions for $H$, hence the pair belongs to the support.
If the original complement contained a direction in $H$
outside the support, factor out this direction and apply
the three-index cocycle equation inside $H$ exactly as in
the proof of Lemma~\ref{alt:severalpairs:rank}. The other two entries vanish,
so the coefficient would be zero.

Let $e_o,e_i$ be the excesses in a surviving norm assignment
from the outside and inside generators respectively.
For a group difference every term of its diagonal consists
of copies of that same difference on a nonempty set of
slots. Thus the number of outside factors from the norm
is exactly $rP+e_o$, and the number from the support
positions is at most $d_HP+e_i$. If $z$ counts all full
slots and $z_H$ counts those using only $H$, then
\[
\begin{aligned}
 z&\ge P+L+e_o+e_i,\\
 z_H&\ge z-(P-1)-rP-e_o\ge1+L+e_i-rP,\\
 pz_H&\le d_HP+e_i+L .
\end{aligned}
\]
Indeed the first line counts all $hP+L+e_o+e_i$ factors
over $h-1$ slots of capacity $P$ except for the full ones.
Consequently
\begin{equation}\label{eff:sub:large}
 d_H\ge L-rp+p/P
       \ge \tfrac12p^2-\tfrac92 p+3+a>p .
\end{equation}

\paragraph{Upper bounds on the same support.}
For $v\in J_H^P V$ we have $v\in K$.
Thus $f(v)\otimes1_B=0$ by the proof of Lemma~\ref{lt2p:change:class},
also after restriction to $H$. The mixed equation argument
of the proof of Lemma~\ref{jor:app:bridge} applied over $H$ to just
these classes gives divisibility by $p$ of all common
summand dimensions on any detected pair in $J_H$ acting
on $B$. This uses only the tensor identity. In detail,
the mixed coboundary equations give
$[X_u,Y_v]-[X_v,Y_u]$ equal to a unit of the commutative
action algebra on a detected pair, by the left and right
multiplication calculation there. Multiplication on the
right by the inverse and projection and trace give the
divisibility as in the proof of Theorem~\ref{str:action:main}.
Since $T\subseteq U$, $J_H^P B=0$ by duality.
Apply Theorem~\ref{str:joint:main} on $J_H$ to the restricted forms.
The maximum block length is below $p$, so
\[
                              d_H\le b-1 .
\]

We justify the other two estimates needed here under
the present hypotheses. Since $d_H>0$, choose $v\in J_H^P V$
with nonzero restricted class. It belongs to $K$, so the
determinant and trace proof of Theorem~\ref{hmo:det:main}
gives $h\ge2b$. Indeed the kernel of $\Lambda U\to M/I$
is contained in the ideal of the determinant of $T$, giving
$\dim I<2^{h-b}$.
Above $h-b$ this ideal vanishes by counting divisors,
so the trace applies using this $v$. A relation at $b$
would force $b$ a power of $p$ as in that proof, impossible
since $p<b\le h<p^2$. If $h<2b$, trace would now contradict
$\dim M_b=\binom hb\not\equiv0\bmod p$.

Write $b=qp$. We have $2\le q<p/2$. Choose a detected
pair of group elements inside $H$, and let $H'$ be their
subgroup. By the argument of Lemmas~\ref{str:volpair:split} and \ref{str:volpair:wedge}
there is a direct $kH'$-summand of $U$ containing $T$ of
dimension $m\le3\dim J_{H'}U\le3a$, and
$p\mid\binom m{k_0}$ for $m-b<k_0<b$.
Indeed the first bound uses only absence of a split trivial
line in $T$ on the pair. For the second, the argument
above $h-b$ still gives the tensor vanishing on $M_{h-k_0}$
using a $v\in J_H^P V$ detecting this pair, and one
restricts to $H'$ before projection and trace. In particular
$m\ge(2q-1)p$, since otherwise $k_0=(q-1)p$ contradicts
the binomial divisibility. Hence $3a\ge2b-p$.

Inserting these inequalities in \eqref{eff:sub:large} gives
$b/3\ge p^2/2-29p/6+4$. But $b/3<p^2/6$, a contradiction
for $p\ge19$.
\end{proof}

\subsection{Strings in three pairs of maps}\label{eff:second:sec}

Let $H$ be elementary abelian of rank two over an odd prime
$p$, $k=\overline{\mathbb F}_p$, $x,y$ the two differences
from one in a basis of $H$, and $I_H=(x,y)\subseteq kH$.
Use the modules $P_i$ of Subsection~\ref{str:seven:sec} in all lengths
$i\ge1$. The two maps on the top basis $v_0,\ldots,v_i$
have values in the bottom basis $w_1,\ldots,w_i$, with
\[
 xv_0=yv_i=0,\qquad xv_j=yv_{j-1}=w_j\quad(1\le j\le i)
\]
and $x,y$ kill the bottom basis. Denote just the pair of
maps between the two different spaces by $C_i$.

Let $R$ be a finite-dimensional $kH$-module with no direct
summand of type $k$ or $P_i$ for $1\le i\le8$. Write
\[
 W=I_H R,\quad Z=I_H W,\qquad
 A=\dim W,\quad l=\dim Z,\quad r=\dim W/(W\cap\operatorname{soc}_H R).
\]
In addition to the pair from $R/\operatorname{soc}_H R$
to $W$, consider the pair
\[
          x,y:\quad W/(W\cap\operatorname{soc}_H R)\longrightarrow Z.
\]
For each pair a string of index $i$ is a list of $i+1$
domain vectors satisfying the endpoint and adjacency
equations for the $v_j$ above, allowing the $w_j$ to vary.
Write $s_i$ for the string dimension of the first pair and
$e_i$ for that of the second. In particular $s_0=e_0=0$.
Use also the reduced pair
$\bar x,\bar y:R/W\to W/Z$.

\paragraph{Splitting short strings.}
For any pair of maps from a space $G$ to a space $A_1$
with zero common kernel, we can split off pairs $C_i$
until the remainder has no strings up to a specified index.
Here a splitting refers to direct sums in both spaces
intertwining the maps. Indeed for the first index $i$
with a nonzero string, its pairing with compatible lists
of functionals $(f_1,\ldots,f_i)$ on $A_1$ has positive
rank by the transpose argument of the proof of Theorem~\ref{bck:pair:bound}.
Compatibility means $f_j x=f_{j+1}y$ for $1\le j<i$,
and the rank is the second difference of the string dimensions.
For a nonzero pairing normalized to $f_1(w_1)=1$,
the functionals are dual to the $w_j$ by the endpoint
equations. Also $f_1y,f_1x,\ldots,f_i x$ are dual to
the $v_j$. These give the two projections.
The string dimension at index $j$ on $C_i$ is
$\max(0,j-i+1)$ by following the coordinates along the
adjacency equations.

For the reduced pair first split off its common kernel in
the domain with zero target. Then split through index two
as above, and denote the numbers of $C_1,C_2$ by $b_1,b_2$.
For the first pair let $t_j$ be the dimension of the
space of restrictions to $Z$ of compatible lists of
length $j$ on $W$. Let $q_2$ be the rank of the map
from strings of index two of the first pair to $Z$,
given by $yw_1=xw_2$.

\begin{lemma}\label{eff:second:lift}
We have
\[
 b_1\le3l-2r+e_1-t_3,\qquad
 b_2\le\tfrac43t_3-t_4+q_2 .
\]
\end{lemma}
\begin{proof}
Write $\partial_i$ for the map on $R^{i+1}$ with outputs
\[
             xv_0,\ xv_1-yv_0,\ \ldots,\ xv_i-yv_{i-1},\ -yv_i .
\]
For a string in the reduced pair lift its entries to $R$
and apply $\partial_i$. Its obstruction to lifting to a
string is the resulting class in
$O_i=Z^{i+2}/\partial_i(W^{i+1})$. The annihilator of
the image in $O_i^*$ consists of the restricted compatible
lists of length $i+2$ used to define $t_{i+2}$. Indeed
the corresponding functionals on $Z^{i+2}$ must vanish on
$Z^{i+2}\cap\partial_i(R^{i+1})$. This is equivalent to
extending to $W^{i+2}$ so as to annihilate
$\partial_i(R^{i+1})$, exactly the compatibility conditions.

At index one $\dim O_1=3l-2r+e_1$ by the definition of
the second pair. The standard strings in the $C_1$ copies
have independent obstructions. Otherwise a nonzero
combination lifts to a string with $xu=yv=0$ and
$xv=yu=w\notin Z$. Commutativity gives $xw=yw=0$.
A functional taking $w$ to one and killing $Z$ gives
a retraction onto $P_1$ by the argument of
the proof of Theorem~\ref{bck:pair:bound}, impossible.

At index two take the subspace of $O_2$ generated by
obstructions of index-one strings padded with a zero at
either end. Its annihilator consists of lists on $Z$
whose two truncations belong to the $t_3$-space, by
the formula for $\partial_i$. Thus the annihilator has dimension at
most $4t_3/3$ by the dual padding inequality of
the proof of Theorem~\ref{bck:pair:bound}. The rank of the obstruction
map modulo this subspace is therefore at most $4t_3/3-t_4$.

Consider the $b_2$ standard strings on the split $C_2$
copies. For combinations in the kernel of this last map,
subtract padded strings to cancel the obstruction, then
lift to genuine strings in $R$, using fixed linear choices.
On these lifts $yw_1$ must distinguish the combinations.
Otherwise a nonzero combination would give $yw_1=xw_2=0$,
so both outputs would be fixed by commutativity and the
endpoints. They still pair nontrivially with a compatible
list coming from the projection to a $C_2$ copy in the
reduced pair. In fact the padded strings pair to zero,
and changing lifts changes outputs only in $Z$.
The list on $W$ kills $Z$, so the retraction argument
of the proof of Theorem~\ref{bck:pair:bound} would split off $P_2$ in
$R$, impossible. This proves the bound using $q_2$.
\end{proof}

\begin{lemma}\label{eff:second:rows}
Among functionals on $R/Z$, let $F_i$ be the span of
all bottom rows of all module maps $R\to P_i$, namely the
coefficients on $w_1,\ldots,w_i$. Then
\[
      \operatorname{codim} F_2\le b_1,\qquad
      \operatorname{codim} F_3\le b_1+2b_2 .
\]
\end{lemma}
\begin{proof}
The bottom rows are arbitrary functionals on $R/Z$
whose restrictions to $W/Z$ are a compatible list for
the reduced pair. Indeed the top rows are then prescribed
by $f_1y,f_1x,\ldots,f_i x$, and these formulas suffice.
If $w\in W/Z$ annihilates all the bottom rows,
the list with $w$ in position $a$ and zero elsewhere
is in the image of the endpoint and adjacency equations
on $i-1$ entries for the reduced pair, by transposition.
This holds at every position $1\le a\le i$.
For $i=2$ it places $w$ in
$\bar x(\ker\bar y)\cap\bar y(\ker\bar x)$, hence among
the outputs of index-one strings.
For $i=3$ the first and last positions give, after sign
changes, entries with
\[
   \bar x u_0=0,\quad \bar y u_0=\bar x u_1,\quad
   \bar y u_1=w=\bar x v_1,\quad
   \bar y v_1=\bar x v_2,\quad \bar y v_2=0 .
\]
The middle position gives $\bar x a=0$, $\bar y b=0$,
$\bar y a+\bar x b=w$ after sign changes.
Thus $(a,v_1-b,v_2)$ is a string of index two, as is
$(u_0,u_1-a,b)$. Their indicated outputs include
$\bar y a,\bar x b$. Hence $w$ belongs to the span of
the index-two string outputs. These outputs lie in the
targets of the $C_1,C_2$ copies by the splitting above.
In both cases the annihilator on all of $R/Z$ lies
in $W/Z$, as each individual row permits arbitrary
extensions outside that subspace.
\end{proof}

\begin{lemma}\label{eff:second:cost}
The count of strings on $R$ satisfies
\[
  9\dim R\le19A+s_8-9r,\qquad
  s_8\le 8l+3t_2+\tfrac43t_3+\tfrac12t_4
                           +\tfrac{16}7 e_7-9q_2.
\]
Also $t_2\le2l-r$ and $t_3\le3l-2r+e_1$.
\end{lemma}
\begin{proof}
The common kernel on $R$ lies in $W$ since no trivial
line splits off. The first inequality counts ten equations
on nine entries of $R/\operatorname{soc}_H R$.
For the second use the two costs in
the proof of Lemma~\ref{str:seven:cost}. The string cost sums to at
most $16u_8-9u_2$, since $(9-i)(i-1)$ is at most sixteen
and is seven at $i=2$. Here $u_2=q_2$, while
$7u_8\le e_7$ because the eight outputs give a string
for the second pair by commutativity, whose outputs are
precisely the seven entries used to define $u_8$.
The functional cost is bounded by summing
$i(9-i)(v'_i-v'_{i+1})$ and keeping positive coefficients.
With $v'_i=t_i/i$, this gives the first four terms displayed.
Finally the restricted lists are compatible for the second
pair. By transposing the string equations on that pair the
dimensions of all such lists at two and three are
$2l-r$ and $3l-2r+e_1$, respectively.
\end{proof}

\subsection{Lowering the rank of the projection}\label{eff:project:sec}

Take a decomposition of $kH$-modules
\[
          L=R\oplus k^z\oplus\bigoplus_{i=1}^8P_i^{n_i}
\]
with $R$ as in Subsection~\ref{eff:second:sec}, and a submodule
$T$ of dimension $b$ projecting injectively to $T'\subset R$.
Suppose $T$ has no direct summand of type $k$ or $P_1$ and no proper
direct summand of $L$ contains $T$. Write $m=\dim L$,
$a=\dim I_H L$ and $D=\dim R$. Here $l=\dim I_H^2R$ as before.

\begin{theorem}\label{eff:project:main}
There are integers $a_2,a_3\ge0$ with
\[
          91m\le209(a+l)-8b+58a_2+30a_3+49
\]
such that, for all integers $0\le j_i\le a_i$ for $i=2,3$,
there is a split module projection onto
$P_2^{2j_2}\oplus P_3^{3j_3}$ whose restriction to $T$
has rank at most $7j_2+18j_3$.
\end{theorem}
\begin{proof}
As in Lemma~\ref{str:eight:joint}, view $T$ as a graph on $T'$.
No nonzero combination of the components of one type can
be a sum of a restriction from $R$ and maps through the
other types. Otherwise after a change of coordinates the
graph of that sum on all the other summands gives a
smaller direct summand containing $T$.

Write $g:T'\to k^z$ for the trivial component.
Put $Y=T'\cap Z$, and let $D'$ consist of those
$t'\in T'\cap W$ whose components in all the $P_i$
belong to $I_H P_i$. Then $g(D')=k^z$, since a coordinate
killing $D'$ extends on the graph with the trivial
component omitted by extending modulo its ambient radical.
Also $g$ kills the socle of $T'$, by the assumption on $T$.
Put $F=xD'+yD'\subseteq Y$, $u=\dim F$. Thus
\begin{equation}\label{eff:project:z}
       z\le r,\qquad z\le2u,\qquad l-u\le2(r-z).
\end{equation}
Indeed the image of $D'$ in $W/(W\cap\operatorname{soc}_H R)$
has dimension at least $z$, embeds by the two maps into
$F^2$, and its complement contributes at most $2(r-z)$
further image dimensions to $Z$.

We need more precisely
\begin{equation}\label{eff:project:extra}
       87z+68(l-u)\le75r+18l-\tfrac{75}2 e_1 .
\end{equation}
Split off all $C_1$ from the second pair. There are $e_1$
copies. The remaining pair has dimensions
$r_0=r-2e_1$, $l_0=l-e_1$ and no strings of index one.
Let $P$ be the image of $D'$ in $W/(W\cap\operatorname{soc}_H R)$.
Write $P_1'$ for its intersection with the domains of the
$C_1$ copies, $P_0'$ for its projection to the remaining
domain, and $u_i$ for the dimension of the span of both
images of $P_i'$ in the corresponding target, $i=0,1$.
Then $u\ge u_1+u_0$ by projection.

Let $\rho$ be the dimension of the image of $I_H T'$
in $W/(W\cap\operatorname{soc}_H R)$. Since $I_H T'\subset D'$
and $g$ kills $I_H T'$, we have $\dim P\ge z+\rho$.
Strings of index one with entries in $P_1'$ have dimension
at least $2\dim P_1'-3u_1$. Their common outputs determine
the two classes since the second pair has zero common kernel.
After lifting the entries to $D'$ the equations still hold,
so these outputs belong to $I_H^2T'$. Otherwise a functional
killing $I_H^2 T'$ and taking the output to one would
split off $P_1$ in $T'$ as in Lemma~\ref{eff:second:lift}.
Thus $2\dim P_1'-3u_1\le2\rho$.
Consequently
\[
                     z\le\tfrac32 u_1+\dim P_0' .
\]

For the remaining pair $2\dim P_0'\le3u_0$ by counting
the same equations with zero kernel. Also
$l_0-u_0\le 3(r_0-\dim P_0')/2$. Indeed quotient this
pair by $P_0'$ and its two images together.
Its new domain is spanned by the entries of pairs
$(a',b')$ obtained from $(xv,yv)$ for $v\in R$, which
still satisfy $ya'=xb'$. Their span as pairs has dimension
at least half the new domain dimension and lies in the
kernel of the surjection $(a',b')\mapsto ya'-xb'$ onto
the new target. This gives the claimed inequality.
Combining them yields
\[
    87\dim P_0'+68(l_0-u_0)
    \le87\dim P_0'+75(r_0-\dim P_0')+18l_0-12\dim P_0'
    =75r_0+18l_0.
\]
Adding the bound
$87\cdot3u_1/2+68(e_1-u_1)\le(261/2)e_1$
proves \eqref{eff:project:extra}.

A map into $P_1$ is given by a single bottom coefficient
killing the second radical power of the source. A map into
$P_2$ is given by two such coefficients $f_1,f_2$ subject
to $f_1x=f_2y$, with top coefficients $f_1y,f_1x,f_2x$.
On $Y$ the $P_1$ coefficients are independent and their
span is disjoint from the span of all the $P_2$ and $P_3$ coefficients.
In fact any bottom functional on $P_2$ or $P_3$ gives a map to $P_1$,
and a coefficient vanishing on $Y$ extends linearly to $R/Z$.
This proves both claims by minimality, as in Lemma~\ref{str:eight:joint}.
All these coefficients kill $F$ since the components
of $D'$ are fixed. Therefore
\[
            n_1\le l-u,\qquad c=l-u-n_1\ge0,
\]
and the span of the $P_2$ and $P_3$ coefficients on $Y$ has dimension
at most $c$.

\paragraph{Extending both rows.}
We first show
\begin{equation}\label{eff:project:both}
       n_2\le 2c+D-b-\tfrac12(z-l+u).
\end{equation}
On combinations of the $P_2$ components require both
coefficients to vanish on $Y$, at cost at most $2c$.
Use a single fixed linear extension operator for both rows from $(T'/Y)^*$ to $(R/Z)^*$.
The difference $f_1x-f_2y$ vanishes on $T'+W$, so belongs
to a space of dimension at most $D-b$.
At least $z-l+u$ independent combinations of the coordinates
of $g$ vanish on $Y$, since $g$ kills $F$. Extend these
also to $R/Z$. Their restrictions to $W$ are independent
since $g(D')=k^z$. We can change either row independently
by these extensions, corresponding on $T'$ to maps through
the trivial component into the bottom of $P_2$.
The resulting differences span at least $(z-l+u)/2$
dimensions, since a functional on $W$ is determined by
its composites with $x,y$ on $R$. They still vanish on
$T'+W$. If the original difference could be canceled for
a nonzero combination, the modified pair of rows would
extend as a module map, contrary to minimality.
This gives \eqref{eff:project:both}.

\paragraph{Extending one combination of rows.}
For $i=2,3$ use $F_i$ of Lemma~\ref{eff:second:rows}, with
$B_2=b_1$, $B_3=b_1+2b_2$. On $N$ copies of $P_i$,
take a linear combination of all $iN$ bottom rows.
Requiring the result on $T'$ to be a restriction from
$F_i$ costs at most $c+B_i$ conditions. Indeed killing
$Y$ costs at most $c$, after which any such functional
extends to $R/Z$.

If $N>c+B_i+i-1$, choose the $i$ coefficient vectors
in $k^N$ by shifting the same list of length $N-i+1$
successively by zero through $i-1$ places, padding with
zeros. A nonzero list meeting the conditions exists by
linearity. Its shifts are independent by their first
nonzero positions. Make these the first $i$ rows of
a change of multiplicity basis. On these $i$ copies the
sum, over $1\le j\le i$, of row $j$ in copy $j$ on $T'$
is therefore the restriction of a member of $F_i$.
By the definition of $F_i$ this member is a sum of rows,
one of each index, of possibly different maps from $R$.
Subtract these maps from the $i$ projections so the sum
vanishes on $T$. Its composites with $x,y$ vanish as well
by stability. The three conditions on the target are
independent, already by restriction to the first copy
and the displayed formulas for $P_i$ in Subsection~\ref{eff:second:sec}.

Set aside these copies and continue on the remaining ones.
The projections are jointly split since all adjustments
from $R$ vanish on the copies themselves. The first $j_i$
groups for each type give the claimed projections, with
three dimensions lost per group. The numbers $a_i$ of
groups so obtained satisfy
\[
       n_2\le c+b_1+1+2a_2,\qquad
       n_3\le c+b_1+2b_2+2+3a_3 .
\]

\paragraph{Adding the estimates.}
Since $91(2i+1)\le209i$ for $i\ge4$,
\[
     91m\le209(a-A)+91D+91z+64n_1+37n_2+10n_3 .
\]
Use \eqref{eff:project:both} for $8n_2$ and the last two
bounds for $29n_2+10n_3$. Insert
$99D\le209A+11s_8-99r$ by Lemma~\ref{eff:second:cost}.
The terms $64n_1+55c+4(l-u)$ are at most $68(l-u)$
since $n_1+c=l-u$. Hence
\[
 \begin{aligned}
    91m\le{}&209a-8b+58a_2+30a_3+49\\
            &+11s_8-99r+87z+68(l-u)+39b_1+20b_2 .
 \end{aligned}
\]
By Lemmas~\ref{eff:second:cost} and~\ref{eff:second:lift},
\[
 \begin{aligned}
 11s_8+39b_1+20b_2
 &\le 88l+33t_2+\tfrac73t_3+\tfrac{176}7 e_7
                   +39(3l-2r+e_1)\\
 &\le 88l+33(2l-r)+\tfrac{124}3(3l-2r+e_1)
                   +\tfrac{176}7 e_7 .
 \end{aligned}
\]
Here the omitted terms are $-29t_4/2-79q_2$.
By \eqref{eff:project:extra} it remains only to check
\[
           87l-\tfrac{419}3r+\tfrac{23}6e_1+\tfrac{176}7 e_7\le0.
\]
Split off the $C_i$ through index seven from the second
pair. The contribution for $C_1$ is $-25/2$.
For $2\le i\le7$ it is at most
$87i-419(i+1)/3+1056/7<0$. On the remainder $e_1=e_7=0$
and the target dimension is at most three halves the
domain dimension by the same commutation and surjection
argument as above. This proves the theorem.
\end{proof}

\subsection{A range of top summand dimensions}\label{eff:nine:sec}

Let $p\ge19$ be prime, $E=(\mathbb Z/p)^h$ with $h\ge1$,
$k=\overline{\mathbb F}_p$ and $J$ the augmentation ideal
of $kE$. Suppose the cohomology $M$ over $k$ of a connected
nonempty finite free $E$-CW complex is generated by $V=M_1$
with $J^p V=0$. Suppose the highest occupied degree is
$s=h-1$ and
\[
                 (J^{p-1}V)M_{s-1}=0,\qquad \dim M<2^h.
\]
Write $B=M_s$, $b=\dim B$ and
$U=V/\{v:vM_{s-1}=0\}$. Here $I_H$ denotes the augmentation ideal of $kH$ for any subgroup $H$. By Subsection~\ref{str:volpair:sec}, we may use $T=B^*\subset U$ via
volume and choose a pair of group elements detected by a
first connecting class from $J^{p-1}V$. Let $H$ be the rank-two subgroup
they generate. Write $a_U=\dim I_H U$, $\ell=\dim I_H^2 U$.

\begin{theorem}\label{eff:nine:main}
Let $q\ge9$ be an integer with $2q-2<p$ and
\begin{equation}\label{eff:nine:parameter}
              (q-11)p+52\le22\sqrt{qp+1}.
\end{equation}
Then $B$ has no $kE$-module direct summand of dimension $qp$.
\end{theorem}
\begin{proof}
Assume there is one. In particular $b\ge qp$. Take $L$ of
minimum dimension $m$ among direct $kH$-module summands of
$U$ containing $T$. By the proofs of Theorems~\ref{str:action:main}, \ref{str:volpair:main} and \ref{str:digits:main}
the support dimension $d$ satisfies
\begin{equation}\label{eff:nine:cost}
\begin{aligned}
  m&\ge(2q-1)p,\qquad 3a_U\ge m,\qquad d\ge p+a_U-1,\\
  a_U+\ell&\le d-p+2\le(q-1)p-2(\sqrt d-1).
\end{aligned}
\end{equation}
Indeed $m<(2q-1)p$ would give $m-b<(q-1)p<b$ and
$\binom m{(q-1)p}\ne0$ modulo $p$ since
$q\le\lfloor m/p\rfloor\le2q-2<p$.
The volume estimate and the bound $d+2\sqrt d\le qp$
apply since $p\nmid q$. Completing the square gives
\begin{equation}\label{eff:nine:root}
 a_U+\ell\le(q-1)p+4-2\sqrt{qp+1}.
\end{equation}

\paragraph{Finding the summand.}
Set $k_0=qp-1$, $\delta=m-2qp$. We seek a direct
$kH$-module summand $L'$ of $L$ with
\begin{equation}\label{eff:nine:window}
          m'=\dim L'\ge k_0,\qquad
          \dim L'/(T\cap L')<k_0.
\end{equation}
If $\delta\le-2$, take $L'=L$, keeping $j=v=0$ for
the two counts of groups removed below.
This covers $b\le445$ or $p\le23$. Indeed if $b\le204$ then $p=19$,
$q\le10$, and $d\ge20p/3-1$ by \eqref{eff:nine:cost}.
By Lemma~\ref{str:digits:min},
$m\le(5/2)(a_U+\ell)\le2qp-2$, since
$5\sqrt{20p/3-1}\ge(5/2)p+7$ at $p=19$.
If $b>204$, Lemma~\ref{str:eight:size} gives
\[
              23\delta\le(7q-56)p-112(\sqrt d-1).
\]
For $p\le23$ we have $q\le12$, so this is at most
$28\cdot23-112(\sqrt{125}-1)<-23$.
For $204<b\le445$ put $w=qp$, so $171\le w\le445$
and $q\le15$ (if $q\ge16$ then $p\ge31$).
In this case
\[
 23\delta\le\tfrac{49}{15}w-112(\sqrt{2w/3-1}-1)<-23
\]
by convexity and substitution at both endpoints.

Suppose now $\delta\ge-1$. Thus $p\ge29$, $b>445$.
Decompose $L$ as in Subsection~\ref{eff:project:sec}, splitting
off the indicated types until none remain in $R$.
The projection of $T$ to $R$ is injective. Otherwise the
kernel contains a nonzero fixed vector. After changing
multiplicity bases this vector lies in a summand of
dimension at most $1+\sum_{i=1}^8 i(2i+1)=445<b$.
This is impossible by the determinant test of
Subsection~\ref{str:digits:sec}. Also $T$ has no trivial or $P_1$
summand over $H$ by the detected-pair trace on $B$.

Apply Theorem~\ref{eff:project:main}, noting that
$a+l\le a_U+\ell$ by the direct sum decompositions. By \eqref{eff:nine:root} and
\eqref{eff:nine:parameter} we get
\[
 58(a_2+a_3)\ge (209-19q)p+91\delta+418\sqrt{qp+1}-885
               \ge91\delta+103 .
\]
Since $\delta\ge-1$, the last expression is strictly
greater than $58(\delta+1)/3$. Hence the integer
$a_2+a_3$ is at least $j=\lceil(\delta+2)/3\rceil$.
Choose $j$ groups as in that theorem, of which $v$ are
triples and the others pairs. Take $L'$ to be the kernel
of the corresponding split projection. We get
\[
 \begin{aligned}
 m'&=m-10j-11v\ge\dim R\ge b,\\
 m'-\dim(T\cap L')&\le m'-b+7j+11v=m-b-3j\le qp-2 .
 \end{aligned}
\]
Indeed only the indicated copies are removed and $T$ projects injectively to $R$.
This proves \eqref{eff:nine:window}.

\paragraph{Paying for the projection.}
Write $L'=\bigoplus L_i$ with the $L_i$ indecomposable,
$\dim L_i=h_i p+r_i$, $0\le r_i<p$. Put $h'=\sum_i h_i$.
Let $D_0$ be the sum of those with $\dim L_i\ge p$.
Apply the counts of the proof of Lemma~\ref{hmo:full:two} to each
of these summands separately and add. The hypotheses
used in those counts are just the absence of the trivial
module and the indicated $P_i$ in each indecomposable
of dimension at least $p$.

For $p\ge29$, lengths ten and eleven give
\[
 23p h'\le23\dim D_0\le48(a_U+\ell-4j-5v)
                \le48\big((q-1)p-4j-5v+4-2\sqrt{qp+1}\big).
\]
Indeed each pair removed consumes four dimensions of
the first radical image, each triple nine, and the second
radical images of the removed summands vanish.
We have $(2q-25)p+74<96(\sqrt{qp+1}-2)$, since
\eqref{eff:nine:parameter} gives $(2q-25)p\le44\sqrt{qp+1}-104-3p$.
It follows that $h'\le2q-2<p$, and $m'-ph'\ge p$ for
$j=0$ by \eqref{eff:nine:cost}. For $j>0$ use $v\le j$ and
$j\le(\delta+4)/3$ to obtain
\[
 \begin{aligned}
 23(m'-p-ph')&\ge(25-2q)p+96(\sqrt{qp+1}-2)+23\delta-38j-13v\\
     &>74+6\delta-68\ge0 .
 \end{aligned}
\]
For $p=19,23$ we have $j=0$ and lengths seven and eight give
\[
      17p h'\le36(a_U+\ell)
        \le36(q-1)p-72(\sqrt d-1)<(2q-1)17p,
\]
since $(2q-19)p\le115$ and $d\ge125$.
Again $h'\le2q-2<p$ and $m'-ph'\ge p$.

\paragraph{Testing the exterior power.}
By \eqref{eff:nine:window},
$\Lambda^{k_0}L'\subseteq T\wedge\Lambda^{k_0-1}U$,
as the projection to $\Lambda^{k_0}(U/T)$ is zero.
Since $0<k_0<b$, every direct summand of this exterior
power over $H$ has dimension divisible by $p$, by
Subsection~\ref{str:digits:sec} and the splitting of $L'$ in $U$.

But one can choose $0\le c_i\le h_i$ with
$\sum_i c_i=\min(h',q-1)$ and $0\le e_i'\le r_i$ with
$\sum_i e_i'=k_0-p\sum_i c_i$. Indeed for $h'\ge q-1$
the required remainder is $p-1$, and
$\sum_i r_i=m'-ph'\ge p$. For $h'<q-1$ use $m'\ge k_0$.
The direct summand
$\bigotimes_i\Lambda^{p c_i+e_i'}L_i$ has dimension prime
to $p$, by the binomial expansion in characteristic $p$
since every $h_i<p$. This contradiction proves the theorem.
\end{proof}

\begin{corollary}\label{eff:nine:range}
Drop the deficit assumption and the multiplication vanishing
assumption. Retain $p\ge19$, $h\ge1$, a connected nonempty
finite free $E$-CW complex, top degree $h-1$, generation by
$V=M_1$ and $J^pV=0$.
Let the integer $q\ge9$ satisfy the conditions of Theorem~\ref{eff:nine:main}.
If $h<p^2$ and $h\le2(q+1)p$, then $\dim M\ge2^h$.
In particular this includes the following ranges.
\[
\begin{array}{c|c}
    \text{prime}&\text{group rank}\\ \hline
    19\le p\le47 &h<p^2\\
    p=53 &h\le52p\\
    p=59 &h\le50p\\
    29\le p\le5703 &h\le26p\\
    p\ge29 &h\le24p .
\end{array}
\]
\end{corollary}
\begin{proof}
Suppose there is a deficit. Since $h<p^2$, Theorem~\ref{eff:sub:main} supplies the multiplication vanishing. Thus all the hypotheses before Theorem~\ref{eff:nine:main} hold.\par
Condition \eqref{eff:nine:parameter} holds for every integer
from nine through $q$ by concavity of the right hand
side and the immediate case of nine. Thus
Corollary~\ref{str:final:top} and Theorem~\ref{eff:nine:main}
give $b\ge(q+1)p$ since $p\mid b$. By Theorem~\ref{hmo:det:main}
we must have $h=2b=2(q+1)p$. Now the proof of
Theorem~\ref{hmo:full:end} gives $p>36$ and
\[
  \tfrac{23}{24}b\le a_U+\ell\le b-p+4-2\sqrt{b+1},
\]
where the upper bound follows by completing the square
with the whole top group of dimension $b$.
This would force
\[
 (q-23)p\ge48\sqrt{(q+1)p+1}-96.
\]
But by \eqref{eff:nine:parameter},
$(q-23)p\le22\sqrt{qp+1}-52-12p$, impossible.

For the first row take $q=(p-1)/2$. Here
$p(p-23)/2+52\le22(p-1)/\sqrt2$ on $[19,47]$
by convexity and the endpoints, and $(p-1)^2/2\le qp+1$.
At $53,59$ take $q=25,24$ respectively and substitute
directly. For $q=12$ the squared inequality is
$p^2-5704p+2220\le0$, valid on $[29,5703]$ by the endpoints.
Finally $q=11$ works for every prime $p\ge29$.
\end{proof}

\part{Quadratic generator bounds and terminal connecting evaluations}

\section{Quadratic generator bounds and the prime fifty-three range}\label{sec:qgb}
\subsection{A lower bound in every intermediate layer}\label{qgb:width:sec}
Let $p$ be an odd prime, $P=p-1$, $h\ge1$, $E=(\mathbb Z/p)^h$,
$k=\overline{\mathbb F}_p$, $J$ the augmentation ideal of $kE$ and
$D=J/J^2$. Let $X$ be a connected nonempty finite free $E$-CW
complex. Suppose its first positive ordinary cohomology group $V$
over $k$ occurs in odd degree $m$ and generates the cohomology
algebra $M$. Put $M_i=H^{im}(X;k)$, $s=\max\{i:M_i\ne0\}$,
$B=M_s$ and $j=h-s$. Assume
\begin{equation}\label{qgb:width:hyp}
                       J^p V=0,\qquad \dim M<2^h .
\end{equation}
By Lemma~\ref{lt2p:transfer:cost} we have $1\le j\le h/p$, and transfer in
length $s$ is the quotient onto nonzero coinvariants.
Here and below $J^0=kE$. Let $L$ be the largest total order $\sum_\nu a_\nu$ of a product
of $s$ letters in $J^{a_\nu}V$ with nonzero transfer.
Thus $0\le L\le sp-hP$.

Use the first connecting morphism $f:V\to k[m+1]$ as in
Subsection~\ref{lt2p:transfer:sec}. For $v\in J^P V$ write $f(v)$ for its
composite with the map $k\to V$ sending one to $v$.
For a submodule $W\subseteq V$ put
\[
 G_i(W)=J^iW/\{v\in J^i W:f(av)=0\text{ for all }a\in J^{P-i}\}
                         \qquad(0\le i\le P),
\]
where $J^0=kE$. We abbreviate $G_i(V)$ to $G_i$.
These are quotients of the corresponding radical layers since
$J^{P+1}V=0$. The kernels are compatible with multiplication
by $J$, giving a graded module over the symmetric algebra on $D$.

\begin{theorem}\label{qgb:width:main}
Suppose a product of $s$ letters from $J^{a_\nu}W$ with
$\sum_\nu a_\nu=l$ has nonzero transfer. For $1\le i<P$
the maximum rank $r$ of $D\to G_i(W)$ given by multiplication
on one element of $G_{i-1}(W)$ satisfies
\[
         \dim G_i(W)\ge r\ge jP+\frac{P-1}P l .
\]
Moreover
\[
 \dim V/JV\ge s-L,\qquad \dim G_P\ge2,\qquad
 \dim V\ge h+j(P(P-1)-1)+2+(P-3+1/P)L .
\]
\end{theorem}
\begin{proof}
Choose $v$ maximizing the rank in question and let $H$ be
the kernel in $D$. Then
\[
           H G_{i-1}(W)\subseteq Dv,\qquad H(Dv)=0 .
\]
Indeed wedge the images of a basis modulo $H$ at $v+tu$
with the image of any $y\in H$ at $v+tu$. The coefficient
of $t$ vanishes by maximality over the infinite field,
giving the inclusion. The second assertion is commutativity.
Thus any degree-$P$ monomial $A$ with two factors from $H$
gives $f(Aw)=0$ for all $w\in W$. Apply $i-1$ other factors
first, then the reserved two and then the remaining factors.
If $r=\dim G_i(W)$, even one such factor suffices by
applying it after $i$ others.

Choose a basis of $D$ with the $r$ complementary positions
first and $H$ last. Lift by linear combinations of group
differences to variables $x_i$ in $J$. Use these as truncated
polynomial coordinates throughout. As in
\cite[Theorem~5.7, proof]{Goel26d}, they have zero $p$th powers,
the product of their $P$th powers spans the socle and is a
nonzero scalar multiple of the norm, and the linear diagonal
terms assign a variable to one input unchanged.

\paragraph{The leading entries.}
Use the paired representatives of \cite[Lemma~5.3, proof]{Goel26d}
and the proof of Lemma~\ref{lt2p:transfer:cost}, in the cyclic tensor injective
resolution in these coordinates. We recall the weight calculation
to cover arbitrary odd $m$. The cochain for a letter $w$ pairs
it with a signed primitive for the connecting cocycle $z(w)$,
where $z$ is $kE$-linear. A coefficient monomial has complement
given by subtracting its exponent vector from $(P,\ldots,P)$,
and weight the degree of this complement. All weights in $z(w)$
are at most $P$. Its coefficient at a complement $A$ of degree
$P$ is read at the socle on $z(Aw)$, which represents $f(Aw)$
with no boundaries on invariants.

Write a position in the resolution as $2\gamma+\epsilon$
with $\epsilon$ a zero-one vector. Call the support of
$\epsilon$ the exterior indices. At fixed $\gamma$ the linear
part of the differential is the Koszul cochain differential.
The weight-$P$ component is closed for that part by looking
at weight $P-1$, since the norm part lowers weight by $P$.
It has no entries with empty exterior index set, as the
common kernel of the variables consists of socle terms.
Every nonzero entry at this weight therefore has at least
two exterior indices, by the parity of $m+1$.

Each representative is killed by $J^{p+1}$. A surviving
operation of degree $p$ must use the complement of a weight-$p$
primitive term. The only such terms come from the linear
contraction on the weight-$P$ entries. Indeed the norm
errors after that step have weight at most one, the remaining
positive weights use primitives of weight at most $P$, and
socle primitives have weight at most $P$.
The contraction adds one factor at an exterior index by
dividing a positive coefficient power by its variable.
At each earlier index it uses the cohomology projection,
which in exterior degree one retains only exponent zero,
as in \cite[Theorem~5.1, proof]{Goel26d}.

\paragraph{Counting complementary positions.}
Every surviving degree-$p$ operation uses at least $P$
factors outside $H$. This holds if the original complement
has no factor in $H$, and it has at most one by the initial
vanishing. Suppose there is one. The exterior indices cannot
all be in $H$. Otherwise factor off a variable $x_a$ outside
$H$ from $A$, and apply the cocycle equation on
$z((A/x_a)w)$ at the exterior set enlarged by $a$, with
the same $\gamma$. There is no norm contribution since
$J^2(A/x_a)w=0$. The linear term at $a$ reads the nonzero
entry of $z(Aw)$ up to sign, while all other terms use
two factors from $H$ and vanish. This is the higher exterior
degree version of the proof of Lemma~\ref{alt:severalpairs:rank}.
An outside exterior index is thus present. Its coefficient
exponent is positive since the complement already contains
a factor from $H$. Its projection kills any attempt to
contract later at an index in $H$. This proves the claim.

Expand the prescribed letters in monomials of their given
orders on inputs from $W$. Some product still transfers
nontrivially. Apply the norm to its paired representatives
as in the proof of Lemma~\ref{sym:small:long}, counting also the $l$
input operations. A nonzero transfer requires that some
assignment survive on the tensor, since the cochain product
is equivariant and the kernel of the norm in a free term is
its radical. For excess $e$ in the diagonal above $hP$ let
$z_0$ count full slots, those receiving $p$ factors including
input operations. All others receive at most $P$. Thus
\[
       z_0\ge jP+l+e,\qquad P z_0\le rP+2e+l.
\]
The nonlinear terms use at most $2e$ factors as each term
of degree $a\ge2$ costs $a-1$ in excess. Eliminate $z_0$
and use $P\ge2$ to obtain the rank estimate.

Finally take a basis of $V$ adapted to $JV$. Some product
of $s$ distinct basis letters transfers nontrivially, and
at most $L$ of its letters are from $JV$. This proves the
zeroth layer estimate. The last is Lemma~\ref{lt2p:image:line},
by scalar extension from the prime field. Add the intermediate
estimates with $W=V$ and $l=L$ to obtain the total bound.
\end{proof}

\subsection{Near equality in an intermediate layer}\label{qgb:endpoint:sec}

Keep the hypotheses and notation of Subsection~\ref{qgb:width:sec}.
Write $L=\lambda P+\rho$ with $0\le\rho<P$ and put
$R=jP+L-\lambda$. This is the ceiling of the intermediate
rank bound.

\begin{lemma}\label{qgb:endpoint:main}
Suppose $1\le i<P$.
\begin{enumerate}
\item If $\dim G_i=R$, then $\dim G_P\ge jP+(P-1)\lambda$.
\item If $p\ge5$, $L=0$, $i\le P-2$ and $\dim G_i=jP+1$,
then $\dim G_P\ge(j-1)P$.
\end{enumerate}
\end{lemma}
\begin{proof}
Assume the hypotheses of either part. Choose $v\in G_{i-1}$ maximizing $r=\dim Dv$ and let
$H\subseteq D$ be its kernel of evaluation. Write
$r=R+\delta$ and $\epsilon=\dim G_i-r$. Both are
nonnegative integers with $\delta+\epsilon\le1$.
We have $H(Dv)=0$ by commutativity.
Put $W=\{w\in G_{P-1}:Hw=0\}$. For $\epsilon=0$ we have
$W=G_{P-1}$ by generation. We show what replaces this
when $\epsilon=1$.

\paragraph{One possible direction.}
Assume $\epsilon=1$, so $\delta=L=0$ and $i\le P-2$.
Take a functional $\mu$ on $G_i$ with kernel $Dv$.
For $h_0\in H$ write $h_0 a=\mu(a)b_{h_0}$ for all
$a\in G_i$, with $b_{h_0}\in G_{i+1}$.
Choose $u_0\in G_{i-1}$ with $\alpha(x)=\mu(xu_0)$
a nonzero functional on $D$. This is possible by generation.
Also $\alpha$ kills $H$ by the maximal-rank inclusion
$HG_{i-1}\subseteq Dv$. Commutativity gives
\[
             \alpha(x)y b_{h_0}=\alpha(y)x b_{h_0}
                       \qquad(x,y\in D).
\]
It follows that $\ker\alpha$ kills every $b_{h_0}$.
Thus a degree-$P$ product with one factor from $H$ and
another from $\ker\alpha$ kills $G_0$: first apply $i$
of the other factors, then those two. In particular
$x^{P-1}G_0\subseteq W$ for $x\in\ker\alpha$.

\paragraph{The last evaluation.}
Choose $w\in W$ maximizing $t=\dim Dw$ and put
$K=\{x\in D:xw=0\}\supseteq H$. Then
\[
                              K W\subseteq Dw .
\]
Indeed for $x\in K$ and $b\in W$, wedge $x(w+zb)=zxb$
with the evaluations at $w+zb$ of a basis modulo $K$.
The linear coefficient vanishes by maximality.

Choose a basis of $D$ with the $r$ directions outside
$H$ first, adapted also to $K$. In the case $\epsilon=1$
choose it simultaneously adapted to $\ker\alpha$.
This is possible by taking bases of the intersection
of the two subspaces modulo $H$, extending in each,
and completing. Denote the one basis variable outside
$\ker\alpha$ in this case by $a_*$. Thus a degree-$P$
monomial with an $H$ factor can act nontrivially on $G_0$ only if
its other $P-1$ factors are all $a_*$. Lift the basis by linear
combinations of the logarithms of the group generators as
in Subsection~\ref{ind:log:sec}. Use the corresponding cyclic tensor
resolution and the ordered Koszul contraction of
\cite[Theorem~5.1 and Lemma~5.3, proofs]{Goel26d}.

We record the needed cocycle equation in arbitrary odd
degree. Write a position in the resolution as
$2\gamma+\varepsilon$ with $\varepsilon$ a zero-one vector,
and identify $\varepsilon$ with its set of odd positions.
For a lift $\widetilde w\in J^{P-1}V$ of $w$, the norm
entries in the cocycle equation vanish since $J^2\widetilde w=0$.
For fixed $\gamma$ the equation at the odd positions $I$
therefore reads
\[
       \sum_{a\in I}\pm f(x_a\widetilde w)_{\gamma,I\setminus\{a\}}=0 ,
\]
where $x_a$ denotes the coordinate variable. The entries
are read at the socle and depend only on the classes
$x_a w\in G_P$. The same formula holds with any element
of $J^{P-1}V$ in place of $\widetilde w$.

In the diagonal norm with the $L$ extra input operations,
a full slot receives $p$ factors in total. Its monomial
is a degree-$P$ complement $A$ of a nonzero connecting
entry on an original letter $u$, with one factor added by
lowering an odd position. Equivalently the entry is nonzero
on $f(Au)$. Each full slot uses at least
$P$ factors outside $H$, by Theorem~\ref{qgb:width:main} and its proof.
That count works unchanged in the logarithmic coordinates,
which are also truncated polynomial variables, using the
same resolution and order of projections.

Consider a full slot with exactly $P$ outside factors.
When $\epsilon=1$, set aside any such slot using at least
$P-1$ copies of $a_*$. We claim every slot still under
consideration uses $P$ copies of one variable outside $K$.
Indeed $A$ has no $H$ factor. This is clear for
$\epsilon=0$ since $HG_{P-1}=0$, and follows from the
exception just set aside for $\epsilon=1$. Thus the
lowering occurs inside $H$.

The exterior indices cannot all be in $H$. Otherwise
factor $A=x_a A'$ with $x_a$ outside $H$ and use the
equation at $A'u$, adjoining $a$ to those indices.
All other terms use a factor from $H$, so vanish.
For $\epsilon=1$ this uses the fact that $A'$ still
has a factor different from $a_*$, since $A$ used at
most $P-2$ copies of $a_*$. For every outside odd
position the earlier projection must retain the
coefficient, which requires exponent zero there.
Its complementary exponent is therefore $P$. Hence
there is exactly one outside odd position, say $x$,
and $A=x^P$.

Now $x^{P-1}u$ represents an element of $W$, since
in the case $\epsilon=1$ we have $x\ne a_*$.
If $x\in K$, then $x^Pu$ represents a member of $Dw$
by the last evaluation. Every member of $Dw$ has zero
coefficient with $x$ as its only outside odd position.
Indeed take the generators $x_a w$ of $Dw$.
The ones from $K$ vanish. For any other $a$ adjoin $a$
to the odd positions and use the equation at $\widetilde w$.
All terms except the one at $a$ vanish since $x$ and
all the inside variables kill $w$. This proves the claim.

\paragraph{Counting the exceptional slots.}
Take a product realizing $L$, expand its input operations
in the chosen coordinates and retain a term still transferring
nontrivially. Let $e$ be the excess of the norm assignment
above $hP$, excluding the $L$ input operations, and let
$N$ be its number of nonlinear choices. In logarithmic
coordinates each nonlinear choice has degree at least $p$,
so $e\ge PN$, by Subsection~\ref{ind:log:sec}.
Let $z$ count the full slots and $a$ those among them using
$p$ outside factors. Then
\[
 z\ge jP+L+e,\qquad Pz+a\le rP+L+e+N ,
\]
since the nonlinear choices use $e+N$ factors in total.
Hence
\[
                       a\le\delta P+\rho-(P-1)e+N .
\]
If $p\ge5$ then $e>0$ would give
$(P-1)e-N\ge P(P-1)-1>2P-1$, impossible.
At $p=3$ only the first case is claimed, so $\delta=0$.
Then $e>0$ forces $e=2$, $N=\rho=1$ and $a=0$.

For $\epsilon=0$, the $z-a$ slots with exactly $P$
outside factors each use $P$ copies of a variable outside
$K$, of which there are $t$. Therefore
\[
                P(z-a)\le tP+L+e+N .
\]
When $e=0$, this implies
$t\ge jP+L-\delta P-\rho-\lfloor L/P\rfloor
=(j-\delta)P+(P-1)\lambda$, as required in both cases.
If $p=3$ and $e=2$, use $z\ge jP+L+2$, $a=0$ and
$L=2\lambda+1$ in the same inequality to obtain
$t\ge jP+\lambda$.

For $\epsilon=1$, $e=\delta=L=0$, so $a=0$ and
$z\ge jP$. At most one slot can use $P-1$ or more
copies of $a_*$ since $2(P-1)>P$. Thus
$tP\ge P(z-1)$ and $t\ge jP-1\ge(j-1)P$.
In all cases $\dim G_P\ge t$.
\end{proof}

\subsection{Consequences without a group rank cutoff}\label{qgb:all:sec}

\begin{lemma}\label{qgb:all:one}
Under the assumptions of Subsection~\ref{qgb:width:sec}, including
the deficit, suppose $p\ge13$ and $j=1$. Then $L\ge P+4$.
\end{lemma}
\begin{proof}
Suppose $L\le P+3$. Since $s=h-1\ge p-1$,
$\dim M<2^{s+1}$ and all length-$s$ products of order
exceeding $L$ lie in $JB$, the setup of Theorem~\ref{lt2p:support:main}
applies. Put
\[
       b=\dim B,\qquad U=V/\{v:vM_{s-1}=0\},\qquad n=P/2.
\]
For any module $A$ with $\sigma(A)=\sum_{i\ge1}\dim J^i A\le L$
we have $J^n A=0$ by strict descent and
$n(n+1)/2>2n+3$ for $n\ge6$.

\paragraph{Three or more top products.}
If $b\ge3$, that theorem gives $\dim U=h$,
$B^*\subseteq U$ as a module via volume, and
$\sigma(U/kw)\le L$ for a nonzero invariant $w\in B^*$.
Hence $J^{n+1}U=0$, giving
\[
                   J^P V\cdot M_{s-1}=0,\qquad J^{p-2}B=0 .
\]
Here the second assertion uses duality since inversion preserves
$J$ and $n+1\le p-2$.

\paragraph{At most two top products.}
Suppose $b\le2$. Then $J^2B=0$. By Lemma~\ref{lt2p:deep:count},
\[
                      J^P V\cdot M_{s-1}\subseteq JB .
\]
Indeed take its parameters $n+2$ and $P$. We have
$2(n+2)>L$, $n-2+1>2$ and
$(n-2)(n-1)/2>n+1\ge L-(n+2)$.

Suppose this product is nonzero, so $b=2$ and $\dim JB=1$.
Use the two-form argument in the proof of Theorem~\ref{lt2p:support:main},
starting with $J^P V$ as in Corollary~\ref{lt2p:deep:p}. The top functional
killing $JB$ gives a volume on $A=V/K$, where $K$ is its
contraction kernel. Thus $K$ contains $J^P V$, $\sigma(A)\le L$,
and $J^n V\subseteq K$. A second functional gives a form
$\beta$ nonzero on a product using $K$.
The proof there shows that at most two $K$ letters occur in
a product detected by $\beta$. Put
\[
       N=\{v\in K:\beta(v,K,V,\ldots,V)=0\}.
\]
If at most one occurs, $N=K$ and that proof gives an equivariant
map $K\to\Lambda^{s-1} A^*\simeq A$ with kernel annihilating
$M_{s-1}$. Thus $J^{2n}V\subseteq J^nK$ kills $M_{s-1}$,
a contradiction.

If two occur, $\dim K/N=2$ by the common quotient argument in
the same proof. We claim $N M_{s-1}=0$. Write $I=(K)$ in $M$.
Then $\dim I<2^s$ since the volume gives $2^s$ independent
divisors in $M/I$. As in the annihilator argument in
the proof of Lemma~\ref{lt2p:ideal:many}, if $v\in N$ occurred in a nonzero
word of length $s$, the divisors containing $v$ would give
$2^{s-1}$ independent elements of $(v)$. Now use a word
detected by $\beta$ with two $K$ letters. The $2^{s-1}$
divisors containing exactly one of these are independent
modulo $(v)$. Test each by its complement and $\beta$.
Every other term of the same length repeats a letter, and
the complement contains a $K$ letter so kills the term from
$(v)$ under $\beta$. This contradicts $\dim I<2^s$.
Since $N$ is stable and $J^2 K\subseteq N$, we obtain the
same contradiction to the nonzero product, using $n+2\le P$.
This proves both displayed vanishings for all $b$.

\paragraph{The last action.}
There is some $a\in J^P V$ with $f(a)\ne0$ by
Lemma~\ref{lt2p:image:line}. By the product vanishing and
the proof of Lemma~\ref{lt2p:change:class} we obtain $f(a)\otimes1_B=0$.
For $m>1$, the groups adjacent to the highest cohomological
degree are zero. The coefficient lift of the proof of Theorem~\ref{gt2p:away:main} applies independently of the numerical range there.
Indeed the top group over $\mathbb Z/p^2$ is an extension of
the prime-field top group by itself, with multiplication by
$p$ the composite of reduction and inclusion. Lifting a basis
gives a free module by Nakayama and the order count.
The group action lifts on this module, so the allowed block
sizes for each element after reduction are $1,p-1,p$ by
Lemma~\ref{gt2p:lift:short}. Since $J^{p-2}B=0$, only size one remains.
Thus $B$ is trivial and projection onto a line contradicts
$f(a)\ne0$.

For $m=1$, Corollary~\ref{str:final:top} gives $b\ge5p$.
Use the detected pair in Subsection~\ref{str:volpair:sec}. Such a pair exists
since the nonzero class is alternating by Lemma~\ref{alt:severalpairs:rank}.
Writing $J_H$ for the augmentation ideal of the subgroup $H$ it generates, Theorem~\ref{str:volpair:main} with parameter
five gives $3\dim J_H U\ge9p$. Yet
$\dim J_H U\le\dim JU\le L+1\le p+3$, a contradiction.
\end{proof}

\begin{theorem}\label{qgb:all:main}
Let $p\ge13$ be prime and $h\ge1$. Let $X$ be a connected
nonempty finite free $(\mathbb Z/p)^h$-CW complex whose first
positive ordinary mod-$p$ cohomology group $V$ is in odd
degree and generates the cohomology algebra $M$. Let $J$
be the augmentation ideal and assume $J^pV=0$.
Then $\dim M\ge2^h$ under any one of the following conditions.
\begin{enumerate}
\item $\dim J^iV/J^{i+1}V<2(p-1)$ for some $1\le i\le p-2$.
\item $\dim JV<2(p-1)^2-1$.
\item $\dim V<h+2(p-1)^2-3$.
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose there is a deficit. Extend scalars and take $P,j,L$
as in Subsection~\ref{qgb:width:sec}, and $R$ as in Subsection~\ref{qgb:endpoint:sec}.
By Theorem~\ref{qgb:width:main} we have
\[
  \dim V/JV\ge h-j-L,\quad \dim G_P\ge2,\quad
  \dim G_i\ge R\quad(1\le i<P).
\]
For $j=1$ use also the separate estimate $L\ge P+4$
of Lemma~\ref{qgb:all:one}. Thus $R\ge 2P$ in all cases,
which already excludes the first condition. We claim
\[
                 \dim JV\ge2P^2-1,\qquad
                 \dim V\ge h+2P^2-3 .
\]

For $j\ge2$, subtract $(P-1)jP+2$ from $\dim JV$
and denote the difference by $g$. Thus
\[
              g\ge \sum_{i=1}^{P-1}(\dim G_i-jP)+\dim G_P-2 .
\]
It suffices to prove $g-L\ge2P-3$, since then
\[
        \dim V-h\ge j(P(P-1)-1)+2+2P-3\ge2P^2-3 .
\]
For $L\ge3$ the ordinary intermediate bound gives
$g-L\ge(P-3+1/P)L\ge2P-3$.
For $L=0,1,2$, if any intermediate dimension equals
$R=jP+L$, Lemma~\ref{qgb:endpoint:main} gives
$\dim G_P\ge jP$, which suffices.
Otherwise all $P-1$ intermediate dimensions are at least
$jP+L+1$. This gives $g-L\ge(P-1)+(P-2)L$, enough
for $L=1,2$. At $L=0$, if any of the first $P-2$ layers
has dimension $jP+1$, we get $\dim G_P\ge(j-1)P$
by the same lemma, so $g\ge(P-1)+(P-2)$.
If none does then $g\ge2(P-2)+1$ directly.

For $j=1$, $L\ge P+4$ gives $R\ge2P+3$ and hence
$\dim JV\ge(P-1)(2P+3)+2\ge2P^2-1$.
For $L\ge P+5$ we have
\[
 \dim V-h\ge P(P-1)+1+(P-3+1/P)(P+5)\ge2P^2-3 .
\]
For $L=P+4$ the integer bound gives
$\dim V-h\ge(P-1)(2P+3)+2-1-(P+4)=2P^2-6$.
If equality in the intermediate bound occurs anywhere,
the terminal dimension is at least $2P-1$ by
Lemma~\ref{qgb:endpoint:main}, improving this estimate by
at least $2P-3$. Otherwise it improves by at least $P-1$.
Either gives the result.
\end{proof}

\subsection{Restrictions to subgroups}\label{qgb:many:sec}

Let $p\ge19$ be prime, $1\le h<p^2$, $E=(\mathbb Z/p)^h$,
$k=\overline{\mathbb F}_p$ and $J$ the augmentation ideal
of $kE$. Suppose the ordinary cohomology $M$ over $k$ of
a connected nonempty finite free $E$-CW complex is generated
by $V=M_1$ with $J^pV=0$, that the greatest occupied
degree is $s=h-1$, and that $\dim M<2^h$.
Write $B=M_s$, $b=\dim B$, $T=B^*$ and
$U=V/\{v:vM_{s-1}=0\}$.
For a subgroup $H\subseteq E$ write $J_H$ for its
augmentation ideal, and put
\[
 d_H=\dim\operatorname{supp}\big(f(J_H^{p-1}V)|_H\big),
 \qquad \sigma_H(A)=\sum_{i\ge1}\dim J_H^i A .
\]
Use $f$ from Subsection~\ref{qgb:width:sec} with $m=1$. Here support means the span of the contractions of all
the indicated alternating forms as in Lemma~\ref{alt:severalpairs:rank}.

Let $d=d_E$ and $P=p-1$. The automatic product theorem
and rank ranges of Theorem~\ref{eff:sub:main} and Corollary~\ref{eff:nine:range}
give $J^P U=0$ and $p\ge53$. By Theorem~\ref{hmo:det:main}
and Corollary~\ref{str:final:top}, we have $9p\le b\le h/2$
and $b=qp$ for an integer $9\le q<p/2$. We have $T\subset U$ by
volume and $J^P B=0$. Fix a nonzero $E$-invariant $w$ in $T$.

\begin{lemma}\label{qgb:many:joint}
For any subgroup $H$ of codimension $c$ and any $y\in J$
acting on $T$ as $Y$, put $A=J_H T$. Then
\[
   d-c\le\dim\ker(Y|_A)+\dim\ker Y,\qquad
   d\le b-\operatorname{rank} Y^2 .
\]
\end{lemma}
\begin{proof}
The trace condition of the proof of Theorem~\ref{str:action:main} applies
to arbitrary detected pairs in $J$ on $T$. Indeed apply
the statement on $B$ to their images under group inversion
in the group algebra, which negates the two directions,
and transpose. Block lengths on $T$ are below $p$.
Take a generic $t,\phi$ in $T\times T^*$ and write
\[
                 F(x)=(xt,\phi x),\qquad x\in J .
\]
The kernel lies in the inverse image of the common radical
of the connecting forms by Theorem~\ref{str:joint:main}.
Put $Z=kE J_H$ and $S=F(Z)$. The image of $Z$ in $J/J^2$
has codimension $c$. The space $S$ is stable under
$Y'=Y\oplus Y^{\mathrm{tr}}$, where the second action is
precomposition. We have $Y'S=F(yZ)\subset F(J^2)$.
Thus
\[
       d-c\le\dim S/Y'S=\dim(S\cap\ker Y').
\]
In fact the inverse image of $Y'S$ in $Z$ lies in the
common radical modulo $J^2$. The first assertion follows
since $S\subseteq A\oplus T^*$.

Take $H=E$. The subspace $F(J)$ is isotropic for the standard
alternating pairing between $T$ and $T^*$ by commutativity.
For $n=\dim\ker Y$, the restriction of this pairing to
$\ker Y'$ has rank $2a_1$, where $a_1$ is the number of
Jordan blocks of $Y$ of length one. Indeed the annihilator
of $\ker Y^{\mathrm{tr}}$ in $T$ is the image of $Y$.
Thus $d\le2n-a_1=b-\operatorname{rank}Y^2$ by counting
at most two entries from each block.
\end{proof}

\begin{theorem}\label{qgb:many:main}
For every subgroup $H$ of codimension $c\le1+7q/24$,
\[
     d_H\ge\left(\tfrac78q+\tfrac{33}{56}-c\right)p-2>b/2 ,
\]
and $B$ is indecomposable as a $kH$-module.
\end{theorem}
\begin{proof}
We estimate the support on $H$ first from one direction
and then from a detected pair inside $H$.
\paragraph{Input orders on the subgroup.}
For any subgroup $H$ of codimension $c$ we have
\begin{equation}\label{qgb:many:sub}
                  d_H\ge(1-c)p+\sigma_H(U/kw).
\end{equation}
Indeed take a basis of $U/kw$ adapted to the $J_H$ powers
and lift it at those orders. The product evaluates nontrivially
against $w$, hence is nonzero in the coinvariants for $H$
and transfers nontrivially for $H$ by the top cancellation
of the proof of Lemma~\ref{lt2p:transfer:cost}. This assertion about the
coinvariants uses only the top degree of the free cochains.
It does not require $\dim M<2^{h-c}$.
Use the count of the proof of Lemma~\ref{sym:small:long} on $H$
with $L=\sigma_H(U/kw)$ input operations. Writing
$P=p-1$, a surviving assignment with excess $e$ above
$(h-c)P$ and $z$ slots of total degree $p$ satisfies
\[
         z\ge(1-c)P+L+e,\qquad pz\le d_H P+2e+L.
\]
This follows from the support calculation inside $H$,
since the full slots use only its support directions,
and gives \eqref{qgb:many:sub} by elimination.

\paragraph{Any detected pair.}
For any pair of group elements detected for $E$, let $H'$
be their subgroup. The smallest dimension $m$ of a direct
$kH'$-module summand of $U$ containing $T$ satisfies
\[
      (2q-1)p\le m,\qquad
      23m+3b\le56\big(\dim J_{H'}U+\dim J_{H'}^2 U\big)
\]
by Lemmas~\ref{str:volpair:wedge} and \ref{str:eight:size}, since $b>204$.
For the first bound use the exterior degree $(q-1)p$,
whose binomial coefficient would be nonzero modulo $p$
if the bound failed since $2q-2<p$.
Consequently any subgroup containing such a pair has
\[
                \sigma_H(U/kw)\ge(49q-23)p/56-2 .
\]
In particular $d\ge(7q/8+33/56)p-2$ by \eqref{qgb:many:sub}
at $E$, since some pair is detected by Lemma~\ref{alt:severalpairs:rank}.

\paragraph{Forcing a pair in $H$.}
Since $c<d$, choose a group element of $H$ and a partner
in $E$ detected with it, with differences $x,y$.
By the detected-pair trace on $T$ and $J^P T=0$,
Lemma~\ref{ind:single:block} gives
$\dim\ker(y|_T)\le2\dim xT\le2\dim J_H T$.
By Lemma~\ref{qgb:many:joint} we obtain
$d-c\le3\dim J_H T$. Thus
\[
  3d_H\ge3(1-c)p+d-c-3
        \ge\tfrac{33}{56}p-c-5>0 ,
\]
using \eqref{qgb:many:sub}, $c\le1+7q/24$, $q<p/2$ and
$p\ge53$. Hence $H$ contains a detected pair.
Inserting the preceding estimate on $\sigma_H(U/kw)$
into \eqref{qgb:many:sub} gives the claimed bound. Its
difference from $b/2$ is at least
$(q/12-23/56)p-2>0$.

For a nonzero $kH$-module direct summand of $B$, the
mixed equation in the proof of Theorem~\ref{eff:sub:main}
applies to the restricted classes by projection to
the summand. In particular every detected pair of elements
of $J_H$ has all common summand dimensions divisible by $p$.
The maximal block length is below $p$. By
Theorem~\ref{str:joint:main} the chosen summand has dimension at
least $d_H+1>b/2$. This proves indecomposability.
\end{proof}

\subsection{Layers on a submodule of the generators}\label{qgb:active:sec}

Keep the hypotheses of Subsection~\ref{qgb:many:sec}. Put
$Q=U/kw$ and $L=\sigma_E(Q)$ for any nonzero invariant
$w$ in $T$. Let $W\subseteq V$ be a $kE$-submodule mapping
onto $Q$ under the natural projection. Use the layers $G_i(W)$ defined in Subsection~\ref{qgb:width:sec}.
Here we take $L=\sigma_E(Q)$, which need not be the maximum
order from Subsection~\ref{qgb:width:sec}.

\begin{theorem}\label{qgb:active:width}
For each $1\le i<P$ we have
\[
 \dim G_i(W)\ge P+\frac{P-1}{P}L,\qquad
 L\ge \frac{49q-23}{56}p-2.
\]
Consequently every such $W$ satisfies
\[
           \dim W\ge h+P(P-1)+
                   \left(P-3+\frac1P\right)L .
\]
\end{theorem}
\begin{proof}
The second estimate for $L$ is the detected-pair bound
in the proof of Theorem~\ref{qgb:many:main}, applied at $E$.
Choose a basis of $Q$ adapted to its radical filtration and
lift it in $W$ at the same orders, possible by surjectivity.
The product evaluates nontrivially against $w$ by volume, so
has nonzero transfer. Its input orders sum to $L$.
Apply Theorem~\ref{qgb:width:main} to this $W$ with $j=1$ and $l=L$.
The zeroth radical layer of $W$ has dimension at least
$\dim Q/JQ\ge h-1-L$. Also $\dim J^P W\ge1$, since
at least one full slot occurs in the proof of Theorem~\ref{qgb:width:main}. Adding these two bounds to
the $P-1$ intermediate estimates proves the result.
\end{proof}

\subsection{A projection estimate at two lengths}\label{qgb:mix:sec}
Use the notation of Subsections~\ref{eff:second:sec} and \ref{eff:project:sec}. Let $p$ be an odd prime,
$H=(\mathbb Z/p)^2$ and $k=\overline{\mathbb F}_p$.
Write $x,y$ for the differences from one of a group basis
and $I_H=(x,y)$ for the augmentation ideal.
Take a finite $kH$-module
\[
          L=R\oplus k^z\oplus\bigoplus_{i=1}^9P_i^{n_i}
\]
with no trivial or $P_i$ summand for $1\le i\le9$ left in $R$.
Let $T\subset L$ be a submodule projecting injectively to $T'$ in
$R$. Assume $T$ has no trivial or $P_1$ direct summand. Assume no proper
direct summand of $L$ contains $T$. Write
\[
 m=\dim L,\quad b=\dim T,\quad a=\dim I_H L,\quad D=\dim R,
\]
\[
 W=I_H R,\quad Z=I_H W,\quad A=\dim W,\quad l=\dim Z .
\]

\begin{lemma}\label{qgb:mix:project}
There are nonnegative integers $a_2,a_3$ with
\[
      1820m+165b\le4179(a+l)+1154a_2+609a_3+983
\]
such that for integers $0\le j_i\le a_i$ with $i=2,3$ there is a split
projection onto $P_2^{2j_2}\oplus P_3^{3j_3}$ whose restriction
to $T$ has rank at most $7j_2+18j_3$.
\end{lemma}
\begin{proof}
All estimates before the final summation in the proof of
Theorem~\ref{eff:project:main} apply unchanged. The extra type $P_9$
also maps into its fixed space under $I_H$. The graph,
minimality argument and modifications on $R$ use no bound of
eight on the remaining types. We keep the projections constructed
there. With $r=\dim W/(W\cap\operatorname{soc}_H R)$,
$u=\dim(xD'+yD')$ for $D'$ in that proof and $c=l-u-n_1$,
the bounds used below are
\[
\begin{aligned}
 &n_1+c=l-u,\quad c\ge0,\quad
 n_2\le2c+D-b-\tfrac12(z-l+u),\\
 &n_2\le c+b_1+1+2a_2,\qquad
 n_3\le c+b_1+2b_2+2+3a_3 .
\end{aligned}
\]
Here $b_1,b_2$ refer to the reduced pair from $R/W$ to $W/Z$.

In the notation of Lemmas~\ref{eff:second:lift}--\ref{eff:second:cost}, $s_j,e_j$ are
the string dimensions of the first and second pairs, $t_j$ the
dimensions of restricted compatible lists and $q_2$ the rank
of the middle output on strings of index two. We use
\[
 \begin{aligned}
  9D&\le19A+s_8-9r,\qquad 10D\le21A+s_9-10r,\\
 s_8&\le8l+3t_2+\tfrac43t_3+\tfrac12t_4+
                                  \tfrac{16}7e_7-9q_2,\\
 s_9&\le9l+\tfrac72t_2+\tfrac53t_3+\tfrac34t_4+
                        \tfrac15t_5+\tfrac52e_8-12q_2.
 \end{aligned}
\]
At index nine the same proof counts eleven equations on ten
entries modulo the common kernel. Its string cost uses the
maximum $20$ of $(10-i)(i-1)$, with value $8$ at $i=2$,
and the nine outputs giving eight adjacent values give $8u_9\le e_8$ in the
notation of that proof. The functional cost uses the positive
increments of $i(10-i)$, namely $9,7,5,3,1$, with $t_i/i$.
Both truncations give $t_5/5\le t_4/4$ as in
the proof of Lemma~\ref{str:seven:cost}.

For the trivial components the proof of Theorem~\ref{eff:project:main}
also gives
\[
 \tfrac{3475}2 z+\tfrac{2727}2(l-u)\le1492r+370l-747e_1 .
\]
Indeed use its splitting into $C_1$ copies and the remaining
second pair, with the notation there. Write $v=\dim P_0'$.
Then $z\le3u_1/2+v$, $u\ge u_1+u_0$,
$2v\le3u_0$ and $l_0-u_0\le3(r_0-v)/2$. Thus
\[
 \tfrac{3475}2v+\tfrac{2727}2(l_0-u_0)
                  \le1492r_0+370l_0
\]
by $3475/2-1492\le370\cdot2/3$ and
$(2727/2-370)\cdot3/2\le1492$.
The other contribution is at most
$10425e_1/4\le(2\cdot1492+370-747)e_1$ since $u_1\le e_1$.

We now combine the inequalities. For $i\ge4$ we have
$1820(2i+1)\le4179i$. Hence
\[
 1820m\le4179(a-A)+1820D+1820z+1281n_1+742n_2+203n_3.
\]
Use the first estimate for $165n_2$ and the other for $577n_2$.
The coefficient of $c$ is $1110\le1281$. For the resulting
$1985D$ use the counts at eight and nine with multipliers
$105,104$, giving exactly $4179A$ in those terms.
After subtracting the desired right side from the left side,
the remainder is bounded by
\[
 \begin{aligned}
 &105s_8+104s_9+780b_1+406b_2\\
 &\qquad{}-1985r-4179l+\tfrac{3475}2 z+\tfrac{2727}2(l-u).
 \end{aligned}
\]
For the first line use $b_1\le3l-2r+e_1-t_3$ and
$b_2\le4t_3/3-t_4+q_2$ from Lemma~\ref{eff:second:lift}.
The coefficients on $t_4$ and $q_2$ are nonpositive after
bounding $t_5$. The coefficient on $t_3$ is $224/3$.
Using $t_2\le2l-r$ and $t_3\le3l-2r+e_1$ gives at most
\[
   1776l+679(2l-r)+\tfrac{2564}3(3l-2r+e_1)+240e_7+260e_8 .
\]
By the trivial component bound it suffices to show
\[
                 1889l-2881r+108e_1+240e_7+260e_8\le0.
\]
Split off the $C_i$ through index eight from the second pair.
A $C_1$ contributes $-5$. For $2\le i\le8$ the contribution
is at most $1889i-2881(i+1)+240\cdot6+260\cdot7<0$.
On the remainder the string dimensions vanish and the target
dimension is at most three halves the domain dimension by
the same projected commutation argument as in
Theorem~\ref{eff:project:main}. This proves the lemma.
\end{proof}

\begin{theorem}\label{qgb:mix:prime}
Let $p=53$, $1\le h<p^2$, and let $X$ be a connected nonempty
finite free $(\mathbb Z/p)^h$-CW complex. Suppose the highest
occupied degree of its ordinary mod-$p$ cohomology $M$ is
$h-1$, that $V=H^1(X;\mathbb F_p)$ generates $M$ and $J^pV=0$, with
$J$ the augmentation ideal. Then $\dim M\ge2^h$.
\end{theorem}
\begin{proof}
Suppose otherwise and extend scalars to the algebraic closure.
By Theorem~\ref{eff:sub:main} we have the product vanishing
$(J^{p-1}V)M_{h-2}=0$. Write $B=M_{h-1}$, $b=\dim B$.
As in the proof of Corollary~\ref{eff:nine:range} with $q=25$,
the summand exclusions force $b\ge26p$. We have $p\mid b$
and $2b\le h<p^2$ by Theorem~\ref{hmo:det:main} and its setup.
Thus $b=26p=1378$.

Use the notation and argument of Theorem~\ref{eff:nine:main}
with $q=26$, without assuming its numerical inequality.
Choose a detected pair generating $H$ and a smallest
direct $kH$-module summand $L$ of the effective quotient $U$
containing $T=B^*$. Here $U=V/\{v:vM_{h-2}=0\}$ after
extension to $k$, with $M_i=H^i(X;k)$. Put
$a_U=\dim I_H U$ and $\ell=\dim I_H^2U$. The opening bounds there give
\[
 m=\dim L\ge51p,\qquad a_U+\ell\le25p+4-2\sqrt{1379}<1255 .
\]
We use
$\sqrt{1379}>37$. Split off the trivial and $P_i$ types
through index nine. The projection of $T$ into the remaining
summand $R$ is injective, since any nonzero kernel would
contain a fixed vector lying in a direct summand of dimension
at most $1+\sum_{i=1}^9i(2i+1)=616<b$, contradicting
Subsection~\ref{str:digits:sec}. Also $T$ has no trivial or $P_1$
summand by the trace on a detected pair.

Put $\delta=m-2b$. If $\delta\le-2$, use $j=v=0$ and $L'=L$.
Otherwise Lemma~\ref{qgb:mix:project} gives
\[
 \begin{aligned}
 1154(a_2+a_3)&\ge1820m+165b-4179\cdot1254-983\\
              &=1820(\delta+1)+21>1154(\delta+1)/3.
 \end{aligned}
\]
Take $j=\lceil(\delta+2)/3\rceil$ groups as in that lemma,
$v$ of them triples, and let $L'$ be the projection kernel.
As in Theorem~\ref{eff:nine:main}, in either case
\[
 m'=\dim L'=m-10j-11v\ge b,\qquad
 m'-\dim(T\cap L')\le m-b-3j\le b-2 .
\]
Indeed the removed dimensions are at most the size of
the split small types, and the projected rank on $T$ is
at most $7j+11v$.

Write $h'$ for the sum of the integer parts of the dimensions
of the indecomposable summands of $L'$ divided individually
by $p$. The same use of the proof of Lemma~\ref{hmo:full:two} on those
of dimension at least $p$ gives
\[
         23ph'\le48(1254-4j-5v)<23\cdot51p .
\]
Thus $h'\le50$. If $j=0$ then $m'-ph'\ge p$.
For $j>0$ we have
\[
 23(m'-p-ph')\ge1977+23\delta-38j-13v
                  \ge1977+6\delta-68>0
\]
since $v\le j\le(\delta+4)/3$.
Consequently the sum of the remainders is always at least
$p$. At degree $k_0=b-1=25p+(p-1)$ the digit argument of
Theorem~\ref{eff:nine:main} now applies. Assign $\min(25,h')$
units in the $p$ position, then assign the remaining degree
among the remainders, possible by $m'\ge b$.
All quotient digits are at most $50<p$. The resulting direct
summand of $\Lambda^{k_0}L'$ has dimension prime to $p$,
whereas $m'-\dim(T\cap L')<k_0<b$ puts this exterior power
inside $T\wedge\Lambda^{k_0-1}U$, contradicting
Subsection~\ref{str:digits:sec}.
\end{proof}

\section{Terminal radical powers and connecting evaluation ranks}\label{sec:trm}
\subsection{A lower bound in the last layer}\label{trm:last:sec}

Use the setting of Subsection~\ref{qgb:width:sec} including the deficit.
Thus $p$ is an odd prime, $P=p-1$, $E=(\mathbb Z/p)^h$,
$h\ge1$, and $J$ is the augmentation ideal.
The first positive cohomology group $V$ of a connected
nonempty finite free $E$-CW complex $X$ occurs in odd
degree $m$ and generates the ordinary mod-$p$ cohomology
algebra $M$, with $J^pV=0$ and $\dim M<2^h$.
Write $s$ for the highest occupied length, $j=h-s\ge1$,
and $f:V\to\mathbb F_p[m+1]$ for the first connecting morphism in the derived category of modules over the group algebra. For invariant $v$ write $f(v)$ for its composite with the map sending one to $v$. Here $1\le j\le h/p$ by Lemma~\ref{lt2p:transfer:cost}.
Use the graded module
\[
 G_i=J^iV/\{u\in J^iV:f(Au)=0\text{ for all }A\in J^{P-i}\}
\]
of Subsection~\ref{qgb:width:sec}, for $0\le i\le P$, with $J^0$ the whole group algebra.
Work over $k=\mathbb F_p$ through Subsection~\ref{trm:ends:sec}. Write $D=J/J^2$ and identify $E$ with $D$
by taking differences modulo $J^2$. In particular $G_P$
identifies with the image of $f$ on $J^P V$. A product of
length $s$ with nonzero transfer exists by Lemma~\ref{lt2p:transfer:cost}
and generation. The total input order is bounded by $sP$.
The evaluation ranks defining the dimensions of the $G_i$
are unchanged by scalar extension, as is nonvanishing of the
multilinear transfer on any prescribed radical powers.

\begin{theorem}\label{trm:last:main}
Suppose a product of $s$ letters from $J^{a_i}V$ transfers
nontrivially. Put $B_0=\sum_i\max(0,a_i-1)$, with the $a_i$ nonnegative integers. Then
\[
                  \dim G_P\ge j+1+\lfloor B_0/P\rfloor .
\]
\end{theorem}
\begin{proof}
Construct a decreasing flag of subspaces $H\subseteq D$
and an increasing flag of subspaces $S\subseteq G_P$,
starting at $H=D$, $S=0$. While $HG_{P-1}\not\subseteq S$,
choose $w\in G_{P-1}$ with $Hw\not\subseteq S$. Replace
the pair by
\[
 H'=\{x\in H:xw\in S\},\qquad S'=S+Hw.
\]
The decrease in $\dim H$ equals the increase in $\dim S$,
which is positive. At termination write $K$ for the final
$H$, $S_*$ for the final $S$ and $r=\dim S_*$. Thus
\[
       \operatorname{codim}K=r,\qquad KG_{P-1}\subseteq S_*.
\]
Choose a group basis adapted to the entire flag, putting
the $r$ directions outside $K$ first. Use the differences
$x_a$ as coordinates of the cyclic tensor resolution.
As in Subsections~\ref{qgb:width:sec} and \ref{qgb:endpoint:sec}, retain a fixed even
shift $2\gamma$ and index the remaining exterior positions
by a subset of the coordinate indices.

At every stage, all entries of $S$ with exterior indices
entirely in $H$ are zero. This holds initially. To propagate
the assertion, it suffices to test $x_a w$ for basis
directions in $H$ outside $H'$, since the others in $H$
give members of $S$. For an exterior set $I$ in $H'$
apply the cocycle equation at $I\cup\{a\}$ to a lift of
$w$ to $J^{P-1}V$. The norm terms vanish since $J^2$
kills the lift. Every other linear term corresponds to
$x_i w\in S$ for $i\in I$ and uses exterior indices in $H$.
Thus the entry at $I$ of $x_a w$ vanishes as required.
This applies to every even shift in the same coordinates.

\paragraph{The subgroup weight.}
Choose the paired representatives $c_v$ of letters $v\in V$
using a common comparison to cochains, with the ordered
Koszul contraction in the chosen basis as in
the proof of Theorem~\ref{qgb:width:main}. They are killed by $J^{p+1}$. For a coefficient monomial, its complement has exponents obtained by subtracting its exponents from $P$ in each variable, and its weight is the total degree of the complement.
An operation of degree $p$ surviving in a slot must use
a degree-$P$ complement $A$ in the connecting cocycle
together with an extra factor at the lowered exterior
position. The coefficient is read at the socle on $f(Av)$.
If $A$ contains a factor from $K$ then the class lies in
$S_*$. Hence any contributing entry has an outside exterior
position. Its coefficient exponent is positive, as $A$
contains a factor from $K$. The projection at that position
kills any attempt to lower a later position in $K$.

It follows that $J_K^p c_v=0$, where $J_K$ is the subgroup
augmentation ideal. We retain the paired representatives
in the model before the common equivariant map to cochains.
Here $c_v$ projects to $v$ and the bottom part of the
model is the injective resolution $I^\bullet$ of the trivial
module. The differential on the $V$ summand in degree $m$
is the signed connecting cocycle $z:V\to I^{m+1}$.
These are the same weight statements in that model, since
the $V$ part is killed by $J^p$ and the preceding contraction
argument applies to the primitive in $I^m$.

Expand each given letter as a sum of degree-$a_i$ monomials
on elements of $V$, keeping one resulting word with nonzero
transfer. Write $A_i$ for the respective monomials and
$A_i c_{v_i}$ for the representatives.
Set $d_i=P-\max(0,a_i-1)$. Each representative is killed by
$J_K^{d_i+1}$: for $a_i=0$ this was proved above, and otherwise
use $J^{p+1}c_{v_i}=0$. Since $0\le a_i\le P$, all $d_i\ge1$.

\paragraph{The saturated case.}
Use the equivariant cochain comparisons of
the proof of Theorem~\ref{top:last:criterion} to singular cochains, where
subgroup invariants compute cochains of the quotient and
successive norms compute the successive transfers.
The norm for $K$ has degree $(h-r)P$. Thus
\[
                (h-r)P\le\sum_i d_i=sP-B_0 .
\]
Suppose equality holds. Every surviving term of the first
transfer is a product of images of $K$-invariant model
cocycles $u_i=C_i A_i c_{v_i}$, with $C_i$ a monomial in
the $K$ variables of degree $d_i$. Their projections
$s_i=C_i A_i v_i$ lie in $J^P V$ since $a_i+d_i\ge P$.
In fact if $a_i>0$ then $s_i=0$.
Otherwise $f(s_i)$ belongs to $S_*$ since $d_i=P$ and
$K G_{P-1}\subseteq S_*$.

In the span of all these model cocycles, the class modulo
$K$-invariant boundaries and $E$-invariant cocycles depends
only on $f$ applied to the projection to $V$.
To see this let a linear combination project to $s'$ with
$f(s')=0$. Since $s'$ is invariant and the chosen resolution
is minimal, $z(s')=0$ at the cochain level. Subtract the
$E$-invariant cocycle with component $s'$ and bottom part zero.
What remains is a cocycle in $(I^\bullet)^K$.
Its cohomology class has an $E$-invariant representative:
the resolution remains injective on restriction, and the
induced map from $(I^\bullet)^E$ in cohomology is restriction
from $E$ to $K$, surjective by the group retraction onto $K$.
This proves the assertion, which passes through the common
comparison map.

Consequently in $H^m(X/K;k)$ these outputs are spanned by
classes with $E$-invariant representatives and at most $r$
further classes represented by the indicated $u_i$.
Each $u_i$ is killed by $J^2$ since $a_i+d_i\ge P$.
By odd degree, repetitions give zero in cohomology.
Each remaining product thus has a representative killed by
the $(r+1)$st power of the augmentation ideal of $E/K$:
at most $r$ factors are noninvariant, each killed by its
square. The final norm has degree $rP>r$ since equality
requires $r\ge j\ge1$. This contradicts the nonzero transfer.
We have proved $(r-j)P>B_0$. Since $\dim G_P\ge r$,
the asserted bound follows.
\end{proof}

\subsection{Counting full inputs by alternating in blocks}\label{trm:blocks:sec}
Use the notation and hypotheses of Subsection~\ref{trm:last:sec},
in particular the deficit, $P=p-1$ and $j=h-s$.
An input slot is called full if it receives $p$ operations, including those prescribed on the input letter. Let $L$ be the maximum total input order of a product of
$s$ letters having nonzero transfer. For integers $b\ge0$ put
\[
    C_s(b)=\lfloor s/P\rfloor\min(P,b)
                         +\min(s-P\lfloor s/P\rfloor,b).
\]

\begin{theorem}\label{trm:blocks:main}
Take the rational flag in the proof of Theorem~\ref{trm:last:main}
with terminal subgroup $K$ and terminal space $S_*$ of dimension
$r=\operatorname{codim} K$. Then
\[
              jP^2+(P-1)L\le rP+(P-1) C_s(r^2).
\]
In particular if $h\le cP$ for a positive integer $c$, then
\[
           \dim G_P\ \ge\
               \frac{\sqrt{1+4c(jP+L-L/P)}-1}{2c}.
\]
\end{theorem}
\begin{proof}
Use the group basis of that proof and the common paired
representatives $c_v$ in the model. Regard them in cochains
by the same equivariant map whenever taking cup products.
The first $r$ positions are the ones outside $K$.

\paragraph{A common output space.}
Let $D_0$ be a monomial of degree $p$ in the group differences
containing at least two factors from $K$, counted with
multiplicity. The vectors $D_0 c_v$, for all such $D_0$ and
$v\in V$, lie in one fixed space of dimension at most $r^2$.
Indeed the ordinary input component vanishes. For the primitive
component the contraction of the proof of Theorem~\ref{qgb:width:main}
can contribute only by lowering an exterior index $a$ with
$x_a$ dividing $D_0$, on the complementary monomial $A=D_0/x_a$.
This still has a factor from $K$, so $f(Av)\in S_*$.
As shown in Theorem~\ref{trm:last:main}, the lowering must be
at an outside index.

For each such $a$ the contribution is a fixed linear function
of $f(Av)$, with zero allowed. To check this in the ordered
contraction, recall that every earlier outside coefficient
exponent is positive since $A$ has a factor from $K$.
Thus an earlier exterior index kills the term. Every earlier
even position must have exponent $P$ to pass the projection.
If $D_0$ has an earlier outside factor, all terms for this
$a$ therefore vanish. Otherwise these even exponents are
automatically $P$. At $a$ the exponent before division is
positive since the exponent of $x_a$ in $A$ is less than $P$.
Consequently one simply retains the entries with $a$ the first
exterior index, lowers that index with its prescribed sign and
reads the result at the socle. This linear operation on $S_*$
does not depend on $A$. Summing the $r$ images of dimension
at most $r$ proves the assertion. In fact at most the first
outside variable dividing $D_0$ can contribute.

\paragraph{A product with the same transfer.}
Choose a word attaining $L$ and expand as in
Theorem~\ref{qgb:width:main}, retaining a product with nonzero
transfer. Divide its ordered list of inputs into successive
blocks of size $P$ followed, if necessary, by one shorter
block. Within each block of size $d$ replace cup multiplication
by its signed alternation divided by $d!$. This is defined
since $d<p$ and gives the original class since the cocycles
have the same odd degree. Multiply these block products
in order. The resulting multilinear operation is equivariant
and alternating within each block at the cochain level,
as in the proof of Theorem~\ref{top:last:criterion}. The blocks are fixed
before expanding the diagonal norm.

Since transfer is nonzero, the norm of this representative
is nonzero. Choose one term of its diagonal expansion with
nonzero output. Write $e$ for the excess from the norm and
$z$ for the number of slots receiving $p$ factors including
the prescribed input operations. As in Theorem~\ref{qgb:width:main},
$z\ge jP+L+e$. Let $u$ count those full slots receiving
at least two factors from $K$. The common space bound and
alternation imply $u\le C_s(r^2)$, since a dependence among
any sublist within a block would make that block zero.
Every one of these $u$ slots still uses at least one outside
factor since $J_K^p c_v=0$. All other full slots use at
least $P$ outside factors. Each term of the diagonal of
a group difference uses copies of that same difference.
Counting outside factors gives
\[
                 P(z-u)+u\le rP+e+L .
\]
Substitute the lower bound on $z$ and drop $(P-1)e$ to
obtain the result. For the last assertion $C_s(r^2)\le cr^2$,
so $jP+(1-1/P)L\le r+cr^2$ and $r\le\dim G_P$.
\end{proof}

\subsection{The size of the common output space}\label{trm:tri:sec}

Keep the hypotheses and notation of Subsection~\ref{trm:blocks:sec}. Write $d_1,\ldots,d_n$ for the successive positive increases
in $\dim S$ in the flag of Theorem~\ref{trm:last:main}.
Thus $\sum_i d_i=r$. Order the $r$ outside positions by
increasing step of removal from the flag of subspaces of $D$.
Use the notation $C_s$ of Subsection~\ref{trm:blocks:sec} above.

\begin{theorem}\label{trm:tri:main}
In the block estimate we can replace $C_s(r^2)$ by $C_s(b)$,
where
\[
 b=\binom{r+1}2+\sum_{i=1}^n\binom{d_i}2 .
\]
In degree $m=1$ we may further replace $b$ by
$\min(b,\binom{r+1}2+r-1)$.
\end{theorem}

\begin{proof}
In the minimal resolution retain the full list of coordinates
of the socle in degree $m$, before comparison to cochains.
For each outside index $a$, let $\pi_a$ be the linear operation
retaining just those entries with first exterior index $a$
and lowering that index, as in the common space argument.
It suffices to bound the sum of the images $\pi_a(S_*)$,
where by sum we mean the span. At step $i$, denote the
set of new outside indices by $B_i$. Choose the $d_i$
generators $\eta_b=f(x_b w)$ for $b\in B_i$ of the new
space modulo the preceding one, with $w$ lifted as in the
flag calculation. All exterior entries of each $\eta_b$
contain an index removed by the end of step $i$. Thus
$\pi_a(\eta_b)=0$ if $a$ is in a strictly later step, and
the total count is at most
\[
                \sum_i d_i\sum_{l\le i}d_l
                   =\binom{r+1}2+\sum_i\binom{d_i}2 .
\]

Project the outputs to their coordinates having no outside
exterior index. At fixed even shift, the projected output
from $\pi_a(\eta_b)$ with $a,b\in B_i$ is the same, up to the
consistent choice of signs, as that from $\pi_b(\eta_a)$.
Indeed test on an exterior set $I$ of inside positions.
For $a\ne b$ use the cocycle equation at $w$ on
$I\cup\{a,b\}$. Every term indexed by $I$ evaluates a
member of the previous space on a set entirely in the previous
subgroup, hence vanishes. The two remaining terms have
opposite signs when $a<b$, as they are the first two
positions. Lowering a first position uses the same sign in
each, independently of $I$ and the even shift. This proves
the projection bound $\binom{r+1}2$ by retaining only one
vector for each unordered pair of new indices in a step.

More precisely take these retained vectors together with
all the contributions involving $a$ from strictly earlier
steps. To span the original output space it suffices to add
the signed differences for the omitted pairs. Each difference
is supported on outputs with at least one outside exterior
index. None can use the first outside index as an exterior
index, since the operation always removes the first exterior
index in its source. For $m=1$ the difference space therefore
has dimension at most $r-1$. This proves the assertion.
\end{proof}

\subsection{A comparison involving just the two endpoint dimensions}\label{trm:ends:sec}
Keep the preceding hypotheses, and write
\[
              a=\dim G_0,\qquad t=\dim G_P.
\]
In particular $a$ counts generator directions modulo those
where the last connecting evaluation vanishes on every
input of order $P$.

\begin{theorem}\label{trm:ends:main}
For $b$ as in Theorem~\ref{trm:tri:main}, we have
\[
                jP^2\le rP+(P-1)C_{\min(a,s)}(b),
           \qquad a\ge jP .
\]
In particular the end dimensions alone satisfy
\[
              (a+P-1)(P-1)t^2+P^2t\ge jP^3 .
\]
\end{theorem}
\begin{proof}
Take a vector-space basis of $V$ adapted to the kernel
of $V\to G_0$. Some word of length $s$ in this basis transfers
nontrivially by multilinearity. Its letters are distinct since
the degree is odd. In this calculation give every input order
zero, including those that lie in $JV$. Call the letters
outside the kernel active. Move all active inputs to the
beginning, preserving nonzero transfer up to sign.

A letter in the kernel cannot give a full slot. In fact all
its weight-$P$ connecting coefficients vanish since they are
read on the last radical power and $f$ vanishes there for this
letter. The weight calculation of the proof of Theorem~\ref{qgb:width:main}
then gives representatives of weight at most $P$.
Apply the alternating construction of Subsection~\ref{trm:blocks:sec}
only to the initial list of active inputs, leaving the others
in their given order. There are at most $\min(a,s)$ active
inputs, so at most $C_{\min(a,s)}(b)$ full slots with at
least two factors from $K$. The counting argument with
zero prescribed operations gives the first inequality.
There are at least $jP$ full slots, giving the second.

Finally $r\le t$, $b\le t^2$, and
$C_{\min(a,s)}(b)\le \lceil a/P\rceil t^2\le(a+P-1)t^2/P$.
Substitution proves the claim.
\end{proof}

\subsection{A strict improvement of the generator criteria}\label{trm:extra:sec}
Use the deficit hypotheses of Subsection~\ref{trm:last:sec}. Extend scalars to the algebraic closure and use $L$ for the maximum total input order on a word of length $s$ with nonzero transfer, as in
Subsection~\ref{qgb:width:sec}.

\begin{lemma}\label{trm:extra:gap}
Suppose $p\ge5$, $j\ge2$ and $L=0$. If $\dim G_i=jP+1$
for some $1\le i\le P-2$, then $\dim G_P\ge(j-1)P+1$.
\end{lemma}
\begin{proof}
We sharpen the proof of Lemma~\ref{qgb:endpoint:main}. In its notation
$\epsilon=1$ already gives $t\ge jP-1$, sufficient here.
For $\epsilon=0$ we have $r=jP+1$, $\delta=1$,
$W=G_{P-1}$ and $K=\{x:xw=0\}$ with $w$ maximizing
$t=\dim Dw$. We have $KG_{P-1}\subseteq Dw$. Order the
coordinates outside $K$ first, followed by those in $K$
outside $H$, then those in $H$. This is an allowed order
for that proof.

Every full slot uses at least one factor outside $K$.
In fact if a complement $A$ of degree $P$ uses only $K$,
then $Au$ represents a member of $Dw$. Every entry of this
space with exterior indices entirely in $K$ is zero:
for a coordinate $x_a$ outside $K$, adjoin its index to
these exterior indices in the cocycle equation at a lift
of $w$. Every other term uses a coordinate in $K$ on $w$.
Thus an outside exterior index is present, with coefficient
exponent $P$, and the ordered contraction cannot lower
inside $K$. This argument concerns the logarithmic coordinates
of Lemma~\ref{qgb:endpoint:main} and does not use rationality of $K$.

The $z-a$ full slots using exactly $P$ factors outside $H$
already use $P$ factors each outside $K$ by that proof.
The remaining $a$ full slots now use at least one each.
There are no nonlinear terms, and $z\ge jP$, $a\le P$.
Consequently
\[
            tP\ge P(z-a)+a\ge jP^2-(P-1)P .
\]
This proves the bound since $t\le\dim G_P$.
\end{proof}

\begin{theorem}\label{trm:extra:main}
Under the deficit hypotheses of Subsection~\ref{trm:last:sec},
if $p\ge13$ then
\[
                  \dim JV\ge2P^2,\qquad
                  \dim V\ge h+2P^2-2 .
\]
\end{theorem}
\begin{proof}
For $j\ge2$ put $g=\dim JV-(P-1)jP-2$ as in
the proof of Theorem~\ref{qgb:all:main}. It suffices to show
$g-L\ge2P-2$, since the zeroth layer has dimension
at least $h-j-L$. For $L\ge3$, that proof gives
$g-L\ge (P-3+1/P)L\ge2P-2$.
For $L\le2$ every intermediate dimension is at least
$jP+L$. If equality occurs, the last is at least $jP$
by Lemma~\ref{qgb:endpoint:main}, giving the desired improvement.
Otherwise all intermediate dimensions are at least
$jP+L+1$, and $\dim G_P\ge3$ by Theorem~\ref{trm:last:main}.
Hence $g-L\ge P+(P-2)L$, sufficient for $L=1,2$.
At $L=0$ if one of the first $P-2$ intermediate layers has dimension
$jP+1$ then Lemma~\ref{trm:extra:gap} gives
$g\ge(P-1)+(P-1)$. Otherwise $g\ge2(P-2)+1+1$ directly.

For $j=1$ we have $L\ge P+4$ by Lemma~\ref{qgb:all:one}.
The proof of Theorem~\ref{qgb:all:main} gives
$\dim JV\ge(P-1)(2P+3)+2\ge2P^2$.
For $L=P+4$, its estimate $2P^2-6$ for $\dim V-h$
improves by at least $P-1$. For $L\ge P+5$ it gives
$\dim V-h\ge2P^2+P-13+5/P$. Both suffice for $P\ge12$.
\end{proof}

\subsection{A linear bound for a fixed first degree}\label{trm:flag:sec}

Use the setting of Subsection~\ref{qgb:width:sec}. Let $p$ be an odd
prime, $P=p-1$, $h\ge1$, $E=(\mathbb Z/p)^h$,
$k=\overline{\mathbb F}_p$, $J$ the augmentation ideal of $kE$
and $D=J/J^2$. Assume $X$ is a connected nonempty finite free
$E$-CW complex whose ordinary cohomology $M$ over $k$ is
generated by the first positive group $V$ in odd degree $m$,
with $J^p V=0$ and $\dim M<2^h$.
Use $s$ for the highest occupied length, $j=h-s$ and $L$ for
the largest total input order in a product of length $s$ with
nonzero transfer. Thus $1\le j\le h/p$ by Lemma~\ref{lt2p:transfer:cost}.
Use the graded module $G$ of Theorem~\ref{qgb:width:main} and
$G_P=f(J^P V)$ for the first connecting class $f$. In particular
$G$ is generated in degree zero over $\operatorname{Sym}D$.
For $A\subseteq D$ a subspace, $A^a$ acts by all products of $a$
directions in $A$, with $A^0$ acting by scalars.

\begin{theorem}\label{trm:flag:main}
Let $d=m+1$ and assume $d\le P-2$. Then
\[
   d\dim G_P\ \ge\ d\max_{w\in G_{P-1}}\dim Dw\
            \ge\ j(p-d)+\frac{P-d}{P}L .
\]
In particular for fixed odd $m$ the bound is linear in the prime
without any upper cutoff on the group rank.
\end{theorem}
\begin{proof}
Put $H_0=D$, $S_0=G_P$. Inductively for $i=0,\ldots,d-1$ let
\[
 W_i=H_i^i G_{P-1-i},\qquad
 S_{i+1}=H_i w_i,\qquad H_{i+1}=\{x\in H_i:xw_i=0\}
\]
where $w_i\in W_i$ maximizes $\dim H_i w_i$.
Then
\[
  H_{i+1}W_i\subseteq S_{i+1},\qquad
  H_{i+1}^{i+1}G_{P-i-1}\subseteq S_{i+1}
                        \subseteq DW_i\subseteq S_i .
\]
Indeed the first inclusion follows from the linear coefficient
of the maximal minors, as in the proof of Theorem~\ref{qgb:width:main}.
For $x\in H_{i+1}$ and $u\in W_i$, wedge the evaluations at
$w_i+tu$ of a basis modulo $H_{i+1}$ in $H_i$ with $t xu$.
Maximality over $k$ makes the linear coefficient zero.
The second inclusion uses $H_{i+1}\subseteq H_i$. The last
follows from the preceding stage by commutativity.
In particular
\[
      \operatorname{codim}_D H_d=\sum_{i=1}^d\dim S_i\le d\dim S_1 .
\]

\paragraph{Exterior positions.}
Choose one basis adapted to the entire flag with each $H_i$
a final segment. Use linear lifts in the original differences
as truncated polynomial coordinates. In this resolution use
a fixed even shift and index the remaining entries by their
set of exterior positions, as in the proof of Lemma~\ref{qgb:endpoint:main}.
Each of these sets for $G_P$ has size at most $d$.
For a lift of $w\in G_{P-1}$ to $J^{P-1}V$, the cyclic norm
terms are zero and the equation at an exterior set $I$
in the next degree is
\[
             \sum_{a\in I}\pm (x_a w)_{I\setminus\{a\}}=0 ,
\]
where subscripts refer to the entries in $G_P$ in this shift.
The equation holds for every even shift.

We claim that an entry of $S_i$ vanishes if its set contains
a position of $H_i$ and at most $i-1$ positions outside $H_i$.
This is vacuous at $i=0$. For the induction test $x_b w_i$
for a position $b$ in $H_i$ outside $H_{i+1}$. Take an exterior
set $I$ meeting $H_{i+1}$ with at most $i$ positions outside
$H_{i+1}$. If $b\in I$, then $I$ has at most $i-1$ positions
outside $H_i$, so the previous assertion on $S_i$ suffices.
Otherwise adjoin $b$ to $I$ and use the equation at $w_i$.
Terms indexed by $H_{i+1}$ vanish. Every other term besides
$b$ has class in $DW_i\subseteq S_i$ and is tested on a set
still meeting $H_{i+1}$, with at most $i-1$ positions outside
$H_i$. Indeed we removed one of the at most $i$ positions
outside $H_{i+1}$ and added $b$ inside $H_i$. All these terms
vanish by induction. This proves the claim.

Consequently no nonzero entry of $S_d$ uses an exterior
position in $H_d$. Moreover
\[
                         H_d^{d+1}G_{P-d-1}=0 .
\]
To see this, for $w\in H_d^d G_{P-1-d}$ we have $Dw\subseteq S_d$.
To test $x_a w$ for $a$ in $H_d$ we need only consider exterior
sets disjoint from $H_d$. Adjoin $a$ and use the same equation,
since every other term now has an exterior index in $H_d$.

\paragraph{Full slots.}
In the count of the proof of Theorem~\ref{qgb:width:main} take a word
realizing $L$. Each full slot is obtained by adding one
factor at an exterior position to the degree-$P$ complement
of a nonzero connecting entry. That complement has at most
$d$ factors from $H_d$. If it has exactly $d$, the entry
belongs to $S_d$, so the added factor lies outside $H_d$.
Thus every full slot uses at least $p-d$ outside factors.
With $z$ full slots and diagonal excess $e$ we have
\[
 z\ge jP+L+e,\qquad (p-d)z\le P\operatorname{codim}_D H_d+2e+L.
\]
Use $p-d\ge2$ and the codimension estimate to conclude.
\end{proof}

\subsection{A linear terminal bound in degree one}\label{trm:twice:sec}

Use the deficit hypotheses of Subsection~\ref{trm:last:sec} with
$m=1$, and work over $k=\overline{\mathbb F}_p$.
Let $L$ be the greatest total input order on a word of
length $s$ having nonzero transfer.
Write $F=G_{P-1}$, $T=G_P$ and for $w\in F$ write
$M_w:D\to T$ for $a\mapsto aw$.
The ranks below are over $k$, independent of the rational
flag of Subsection~\ref{trm:last:sec}.

\begin{theorem}\label{trm:twice:main}
Suppose $p\ge5$. Choose $w_0\in F$ maximizing the rank
$R$ of $M_{w_0}$. Write $K=\ker M_{w_0}$, $S=Dw_0$ and
\[
 W=\{w\in F:Dw\subseteq S\},\qquad q=\max_{w\in W}\dim Kw.
\]
Then
\[
 2\dim T\ \ge\ 2R\ \ge\
     jp+\frac{P-1}{P}L.
\]
In particular $\dim G_P\ge jp/2$ at every group rank.
\end{theorem}

\begin{proof}
Choose $w_1\in W$ attaining $q$, and put
\[
 U=K w_1,\qquad H=\ker(M_{w_1}|_K),\qquad
 Q=M_{w_0}^{-1}(U).
\]
Thus $H\subseteq K\subseteq Q$ and their codimensions in $D$
are $R+q,R,R-q$ respectively. Maximality gives
\begin{equation}\label{trm:twice:im}
                 KF\subseteq S,\qquad HW\subseteq U,
                 \qquad QF\subseteq S.
\end{equation}
For the first and second inclusions use the linear coefficient
of minors of one size above the maximal rank, on $F$ for the
first evaluation and on $W$ for the second. For the third,
choose splittings with $M_{w_0}$ the identity from a
complement of $K$ to $S$ and zero elsewhere. Write
\[
 M_v=\begin{pmatrix}A_v&B_v\\ C_v&0\end{pmatrix}
 \quad (v\in F)
\]
using the first inclusion. The rank of
$M_{w_0}+uM_{w_1}+tM_v$ over $k(u,t)$ is at most $R$ by
the polynomial identity for minors. Its upper left block is
invertible at the origin, so its Schur complement vanishes.
Taking the coefficient of $ut$ and using $C_{w_1}=0$ gives
$C_v B_{w_1}=0$. This is the third inclusion. In particular
$QG_{P-2}\subseteq W$ by commutativity.

Choose an ordered basis of $D$ adapted to the chain,
first outside $Q$, then in $Q$ outside $K$, then in $K$
outside $H$, and finally in $H$. Lift by linear combinations
of group differences, as in Theorem~\ref{qgb:width:main}. In the
cyclic tensor resolution in these coordinates, write
$\eta(c)$ for the alternating two-form of the exterior
entries of $c\in T$. It detects $c$, since there are no
entries with empty exterior set on this last layer by the
weight-$P$ calculation of the proof of Theorem~\ref{qgb:width:main}.
The cocycle equation at a lift of any $v\in F$ is
\begin{equation}\label{trm:twice:cyclic}
 \eta(av)(b,c)+\eta(bv)(c,a)+\eta(cv)(a,b)=0
                         \qquad(a,b,c\in D)
\end{equation}
by multilinearity, as the norm terms vanish.

At $w_0$, taking $b,c\in K$ gives $\eta(S)(K,K)=0$.
At $w_1$, taking $a\in K$ and $b\in H$ then gives
$\eta(U)(H,D)=0$ since $cw_1\in S$. At $w_0$ again, now
with $b\in H$ and $c\in Q$, this gives $\eta(S)(H,Q)=0$.

For $x\in H$ and $w\in W$ we have
$\eta(xw)(Q,Q)=0$ by \eqref{trm:twice:cyclic}, since the
other terms evaluate $\eta(S)$ on $H,Q$. Also
\begin{equation}\label{trm:twice:kill}
                         H^2 Q G_{P-3}=0.
\end{equation}
Indeed take $x,y\in H$ and $v\in QG_{P-3}$. Apply
\eqref{trm:twice:cyclic} at $yv$ to test $\eta(xyv)(a,b)$.
The two other terms use $yav,ybv\in HW\subseteq U$ since
$av,bv\in W$. Both evaluate $\eta(U)$ against $x$, giving
zero. The two-forms detect all entries, as required.

\paragraph{A weighted count.}
Assign cost two to each variable outside $Q$, one to each
in $Q$ outside $H$, and zero to each in $H$.
Their costs sum to $(R-q)+(R+q)=2R$.
Apply the diagonal norm to a word realizing $L$, using
the ordered contraction of the proof of Theorem~\ref{qgb:width:main}.
A full slot uses a monomial of degree $p$ obtained from
a degree-$P$ complement $A$ with a nonzero entry of
$\eta(Av)$, $v\in G_0$, by adding a variable at one
of its two exterior indices.

We claim this monomial has cost at least $p$, or equivalently
uses at least as many factors outside $Q$ as in $H$.
If $A$ has a factor in $H$ then $Av\in S$, so there is
an exterior index outside $K$. Its coefficient exponent
is positive since $A$ has a factor in $K$. The earlier
projection kills any attempt to lower inside $K$. Thus
no additional $H$ factor occurs in this case.
If $A$ has two factors in $H$, all its other $P-2\ge2$
factors are outside $Q$ by \eqref{trm:twice:kill}, proving
the claim. In particular three factors in $H$ are impossible.

It remains to consider a full slot with exactly one
factor in $H$, supposing all factors lie in $Q$.
If $A=xB$ with $x\in H$, then $Bv\in W$ because $B$
has a factor in $Q$. Thus $\eta(Av)(Q,Q)=0$.
If the $H$ factor arises from lowering, then $Av\in S$
by \eqref{trm:twice:im}, so the other exterior index is outside
$Q$ by $\eta(S)(H,Q)=0$. In either case an exterior
index outside $Q$ occurs with coefficient exponent $P$
because $A$ lies entirely in $Q$. Its projection forbids
any lowering inside $Q$, a contradiction.

Take a nonzero assignment as in Theorem~\ref{qgb:width:main}.
Let $e$ be the excess degree in the diagonal and $z$ the
number of full slots. We obtain
\[
       z\ge jP+L+e,\qquad pz\le 2RP+2L+4e .
\]
Indeed the linear terms retain their variables. Each
nonlinear term of degree $a\ge2$ costs at most $2a\le4(a-1)$,
and each input operation of degree one costs at most two.
Hence $2RP\ge jpP+(p-2)L+(p-4)e$, proving the assertion.
\end{proof}

\subsection{Criteria using only the final radical power}\label{trm:lastapp:sec}

\begin{theorem}\label{trm:lastapp:main}
Let $p\ge13$ be prime, $h\ge1$ and $X$ a connected nonempty
finite free $(\mathbb Z/p)^h$-CW complex. Assume that the
first positive ordinary mod-$p$ cohomology group $V$ occurs
in odd degree $m$ and generates the cohomology algebra $M$.
Let $J$ be the augmentation ideal and suppose $J^p V=0$.
Let $t$ be the dimension of the image of the first connecting
evaluation $f$ on $J^{p-1}V$ as in Subsection~\ref{trm:last:sec}.
Then $\dim M\ge2^h$ if either
\[
              (m+1)(t+2)<2p
              \qquad\text{or}\qquad m=1\text{ and }t<p .
\]
In particular either test with $\dim J^{p-1}V$ in place of $t$
also suffices.
\end{theorem}
\begin{proof}
Suppose there is a deficit and use the notation of
Subsection~\ref{trm:flag:sec}. We have $t=\dim G_P\ge2$ by
Lemma~\ref{lt2p:image:line}. Put $d=m+1$. If $d>p/2$, then
$d(t+2)>2p$. Otherwise $d\le P/2$ and
Theorem~\ref{trm:flag:main} applies. For $j\ge2$ it gives
$dt\ge2(p-d)$. For $j=1$ use $L\ge P+4$ from
Lemma~\ref{qgb:all:one} to get
\[
       dt\ge p-d+(1-d/P)(P+4)
                  =2(p-d)+3-4d/P>2(p-d) .
\]
Finally for $m=1$ Theorem~\ref{trm:twice:main} gives $2t\ge2p$
when $j\ge2$, and when $j=1$ it gives
$2t\ge p+(1-1/P)(P+4)=2p+2-4/P>2p$.
The image dimension is at most the domain dimension.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}